\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,tabularx,xcolor}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning}

\definecolor{ink}{RGB}{24,68,101}
\definecolor{slatefill}{RGB}{226,236,245}
\definecolor{warmfill}{RGB}{250,236,220}
\definecolor{mintfill}{RGB}{224,242,232}
\definecolor{sandfill}{RGB}{244,242,232}
\definecolor{accentred}{RGB}{168,46,42}
\definecolor{accentgreen}{RGB}{32,118,74}
\definecolor{accentamber}{RGB}{176,108,18}

\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{
  pdftitle={Parallel Query Depth for Smooth Convex Minimization on ℓₚ Balls and General Convex Bodies},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Parallel query complexity of smooth convex optimization},
  bookmarksnumbered=true
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{widethm}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}

\newcommand{\eps}{\varepsilon}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\ri}{\operatorname{relint}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Pois}{\mathrm{Pois}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\allowdisplaybreaks[2]
\title{Parallel Query Depth for Smooth Convex Minimization\\on $\ell_p$ Balls and General Convex Bodies}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 23, 2026; expanded December 25, 2026}

\begin{document}
\maketitle
\vspace{-0.5\baselineskip}

\begin{abstract}
On the unit $\ell_1$ ball and the probability simplex in $\ell_1$,
the randomized depth of $L$-smooth convex minimization is
$\Theta((d^\alpha\log d)^{1/3})$ at error $\eps=Ld^{-\alpha}$ for
fixed $0<\alpha<3/2$ and sufficiently large polynomial batch width.
In particular the smooth $\widetilde\Omega((L/\eps)^{2/5})$ bound
stated by Diakonikolas and Guzm\'an cannot hold throughout its stated
range. We count adaptive rounds with free local computation. Upper
bounds use interior gradients, and lower bounds allow joint values and
gradients anywhere on globally smooth inputs. The rates apply to
expected error and to success probability at least $2/3$.

For fixed $p$ and $\alpha>0$ the depth on the unit $\ell_p$ ball is
$d^{\theta+o(1)}$, where
\[
 \theta=\begin{cases}
 \min\{\alpha/2,(\alpha+2-2/p)/3,1/2\},&1\le p\le2,\\
 \min\{\alpha/(1+2/p),1/2\},&2\le p\le\infty .
 \end{cases}
\]
The simplex has the $p=1$ exponent. At the same polynomial width the
Euclidean minimax error is $(1+o(1))L/T^2$ if $T\to\infty$ and $T^2\log d=o(d)$.
In the norm with unit ball $K-K$, simplices and cubes attain the two
extreme exponents, which coincide for $\alpha\ge3/2$.

For batches of width $Q\ge e^{\sigma d}$ we obtain a dimension-uniform
law on every known body in this norm. At $0<\eps/L\le d^{-1-\xi}$
the depth is $\Theta_{\sigma,\xi}(1+d\log(L/\eps)/\log(1+Q))$ for
fixed $\sigma,\xi>0$. On the unit $\ell_p$ ball for $2\le p\le\infty$
this holds up to $\eps=L$. The deterministic upper bound uses a volume cut
based on the half-space depth of
sample averages. It also yields weak nets for uniform spherical area
of log size $\Theta(b+\sqrt{db})$ at mass $e^{-b}\le1/10$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Consider two unit balls in dimension $d$ and ask for normalized error $1/d$. On the $\ell_1$ ball a polynomial batch brings the depth down to order $(d\log d)^{1/3}$. On the Euclidean ball even a batch of arbitrary fixed polynomial size needs more than $\sqrt{d/\log d}$ rounds by a diverging factor. Both geometries admit deterministic sequential acceleration with error of order $1/T^2$ up to logarithms. What makes the first problem particularly amenable to parallel queries?

The distinction is how much of an optimizer can be learned before the next gradient becomes available. On the simplex one can predict a distribution of coordinates and sample a neighborhood of its mean. The new information in a batch changes the prediction. The main upper-bound problem is to reuse that batch after the change, especially if a nearly absent coordinate suddenly becomes important. The matching obstruction must hide many such changes even from probes arbitrarily far outside the domain. In Euclidean geometry a different question becomes accessible. When parallelism leaves the power of $T$ unchanged, how much of the optimal sequential constant can it save?

There is a second transition when the batch itself grows beyond
polynomial size. Suppose that $Q=\lceil e^d\rceil$ and the target is
$L/d^2$. A grid based on Euclidean inradius may be too large even for
a single useful cut. Yet on \emph{every} known body, normalized to
diameter one in its difference norm, the answer is $\Theta(\log d)$
rounds. We construct probes by averaging uniform samples and bound
how much volume can survive all the cuts. A nested family of hidden
balls gives the matching obstruction.

\subsection{Model, Normalization, and Computational Framing}\label{sec:model}

Let $K$ be a known nonempty compact convex set of affine dimension $d\ge1$, identified with a subset of $\RR^d$ in affine coordinates (a singleton requires zero queries). Equip the difference space $E=\aff K-\aff K\cong\RR^d$ with a norm $\|\cdot\|$ and dual norm $\|\cdot\|_*$. An objective $f:K\to\RR$ is convex and $L$-smooth ($L>0$) with respect to $\|\cdot\|$ if it is \emph{continuous on the compact set $K$}, continuously differentiable on $\ri K$, and its gradient extends continuously to $K$ and satisfies
\[
 \|\nabla f(x)-\nabla f(y)\|_*\le L\|x-y\|\qquad\text{for all }x,y\in K.
\]
Equivalently, any convex function differentiable on $\ri K$ whose interior gradient is $L$-Lipschitz admits a unique continuous extension to $K$ (which necessarily attains its minimum on the compact set $K$), and we identify $f$ with this continuous extension on $\partial K$ so that boundary values are controlled by interior limits and cannot exhibit jumps. We place no a priori bound on the affine part of $f$, and write $\eta=\eps/L$ for the dimensionless target accuracy; dividing $f$ by $L$ reduces to $L=1$ throughout unless stated otherwise. For specific geometries, $B_p^d=\{x\in\RR^d:\|x\|_p\le 1\}$ carries its defining norm $\|\cdot\|_p$, and the probability simplex $\Delta_m=\{x\in\RR_{\ge 0}^m:\sum_{i=1}^m x_i=1\}$ (of affine dimension $m-1$, hence $\Delta_{d+1}$ when the dimension is $d$) carries the $\ell_1$ norm. For an arbitrary compact convex body $K$ of affine dimension $d$, following~\cite{PWGen}, we normalize displacements by the affine-invariant difference body $D=K-K$, whose gauge $\|\cdot\|_D$ gives $K$ diameter $1$ and whose dual norm is the support function $h_D(g)=\sup_{z\in D}\langle g,z\rangle$. On symmetric norm balls, passing to $D=2B$ rescales $L$ by $4$; on a probability simplex, $\|\cdot\|_D$ is total variation (half the $\ell_1$ norm). Numerical constants absorb these normalization factors.

\lead{Queries and risk}
The input is fixed before the private seed is drawn. A round consists of at most $Q$ simultaneous probes chosen from the seed and the preceding transcript. After the last replies the algorithm outputs $\hat x\in K$, possibly on the boundary. Write $Z=f(\hat x)-\min_K f$. We bound the minimum number of rounds for either $\PP(Z\le\eps)\ge2/3$ or $\EE Z\le\eps$, uniformly over inputs. We require measurability of the relevant event or loss in the seed for each input. For the continuous hard distribution in the one-batch expectation bound of Theorem~\ref{thm:gain}, we require joint measurability of the rules in replies and seed. Our comparisons with distributional bounds below also use jointly measurable implementations of our upper bounds. Local computation, exact operations on the known set, and finite game solutions are free. Width counts every queried point, including those used for quadrature.

The default upper oracle returns only $\nabla f(x)$ for $x\in\ri K$. The lower oracle returns $(f(x),\nabla f(x))$ anywhere in $\aff K$, on a hard subclass of globally convex, globally $L$-smooth functions. Restricting those functions to $K$ and ignoring surplus replies simulates the first model in the second, at unchanged width and depth. Thus the bounds also hold for feasible joint probes including the boundary. Sections~\ref{sec:finite-game}, \ref{sec:high-acc} and~\ref{sec:fixed-width} give additional values-only upper bounds. We state separately where an upper bound needs a global smoothness promise (Section~\ref{sec:exact}) or also uses off-domain queries (Theorem~\ref{thm:transition-up}, part~2).

\lead{Asymptotic conventions}
Logarithms are natural unless a base is shown. Tildes suppress powers of $\log(2d)+\log_+(1/\eta)$, where $\log_+ x=\max\{0,\log x\}$. At $\eta=d^{-\alpha}$ the width $\poly(d,1/\eta)$ is bounded by $d^a$ for a sufficiently large fixed $a$. For matching statements use this same width on both sides, padding unused slots. Lower bounds hold for every fixed $a$, with constants and dimension thresholds allowed to depend on $a,\alpha,p$. Sections~\ref{sec:high-prec} and~\ref{sec:fixed-width} hold width fixed as precision increases, and Section~\ref{sec:fixed-d} lets width and dimension grow together.

\subsection{Main Results}\label{sec:results}

\begin{theorem}[Parallel smooth query depth on $\ell_p$ balls and the simplex]\label{thm:lp}
Fix $p\in[1,\infty]$, $\alpha>0$ and $\eta=d^{-\alpha}$. For either criterion and sufficiently large fixed polynomial width the depth is $d^{\theta+o(1)}$ as given in Table~\ref{tab:lp}. Moreover, at each geometry's critical threshold $\alpha_c(p)$ listed in Table~\ref{tab:lp}, the depth is at least $\Omega(\sqrt{d/\log d}\,\log\log d)$ at $\alpha=\alpha_c(p)$ and at least $\Omega(\sqrt{d\log d})$ for every fixed $\alpha>\alpha_c(p)$.
\end{theorem}

\begin{table}[t]
\centering
\caption{Parallel smooth query depth on unit $\ell_p$ balls and the $d$-dimensional probability simplex at dimensionless accuracy $\eta=\eps/L=d^{-\alpha}$ (fixed $p\in[1,\infty]$ and fixed $\alpha>0$), together with each geometry's saturation threshold $\alpha_c(p)$ (Corollary~\ref{cor:trans-lb}).}
\label{tab:lp}
\smallskip
\renewcommand{\arraystretch}{1.25}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Geometry & Depth up to $\poly\log(2d/\eta)$ & Exponent $\theta(\alpha,p)$ & Threshold $\alpha_c(p)$ \\
\midrule
$B_p^d$, $1\le p\le 2$ & $\min\bigl\{\eta^{-1/2},\,(d^{2-2/p}/\eta)^{1/3},\,\sqrt{d}\bigr\}$ & $\min\bigl\{\tfrac{\alpha}{2},\,\tfrac{\alpha+2-2/p}{3},\,\tfrac{1}{2}\bigr\}$ & $\max\bigl(1,\,\tfrac{2}{p}-\tfrac{1}{2}\bigr)$ \\
$B_p^d$, $2\le p<\infty$ & $\min\bigl\{\eta^{-p/(p+2)},\,\sqrt{d}\bigr\}$ & $\min\bigl\{\tfrac{\alpha p}{p+2},\,\tfrac{1}{2}\bigr\}$ & $\tfrac{1}{2}+\tfrac{1}{p}$ \\
$B_\infty^d$ ($p=\infty$) & $\min\bigl\{\eta^{-1},\,\sqrt{d}\bigr\}$ & $\min\bigl\{\alpha,\,\tfrac{1}{2}\bigr\}$ & $\tfrac{1}{2}$ \\
Simplex $\Delta_{d+1}$ (dim.\ $d$) & $\min\bigl\{\eta^{-1/3},\,\sqrt{d}\bigr\}$ & $\min\bigl\{\tfrac{\alpha}{3},\,\tfrac{1}{2}\bigr\}$ & $\tfrac{3}{2}$ \\
\bottomrule
\end{tabular}
\end{table}

The middle branch in the first row of Table~\ref{tab:lp} is strictly smallest precisely when $1\le p<4/3$ and $4(1-1/p)<\alpha<2/p-1/2$. For fixed $1<p<2$, Section~\ref{sec:fixed-p} saves a factor $\log d$ in the cubic error term compared with $d^{2-2/p}/T^3$. Its constants depend on $p$. Section~\ref{sec:uniform-p} keeps the constants in the cubic upper estimate uniform down to $p=1$ up to logarithms. Figure~\ref{fig:phase} shows where the exponent changes. Table~\ref{tab:refine} records information invisible at the exponent scale.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0, every node/.style={font=\small}]
\begin{scope}[xshift=0cm]

  \fill[slatefill] (0,1.3) -- (2.7,2.6) -- (4.05,2.6) -- (5.4,3.9) -- (5.4,5.0) -- (0,5.0) -- cycle;
  \fill[sandfill] (0,0) -- (2.7,0) -- (2.7,2.6) -- (0,1.3) -- cycle;
  \fill[warmfill] (2.7,0) -- (5.4,0) -- (4.05,2.6) -- (2.7,2.6) -- cycle;
  \fill[mintfill] (4.05,2.6) -- (5.4,0) -- (5.4,3.9) -- cycle;

  \draw[-{Latex[length=2.2mm]}, thick] (0,0) -- (5.85,0) node[right] {$1/p$};
  \draw[-{Latex[length=2.2mm]}, thick] (0,0) -- (0,5.3) node[above] {$\alpha$};

  \draw[very thick, ink] (0,1.3) -- (2.7,2.6) -- (4.05,2.6) -- (5.4,3.9);
  \draw[thick, dashed, black!65] (2.7,0) -- (2.7,2.6);
  \draw[thick, accentgreen] (4.05,2.6) -- (5.4,0);
  \draw[thin, dotted, black!55] (0,3.9) -- (5.4,3.9);
  \draw[thin, dotted, black!55] (0,2.6) -- (2.7,2.6);
  \draw[thin, dotted, black!55] (4.05,0) -- (4.05,2.6);

  \foreach \x/\lab in {0/{$0$\\[-2pt]{\scriptsize($p=\infty$)}}, 2.7/{$\tfrac12$\\[-2pt]{\scriptsize($p=2$)}}, 4.05/{$\tfrac34$\\[-2pt]{\scriptsize($p=\tfrac43$)}}, 5.4/{$1$\\[-2pt]{\scriptsize($p=1$)}}} {
    \draw (\x,0) -- (\x,-0.1);
    \node[below, align=center] at (\x,-0.1) {\lab};
  }
  \foreach \y/\lab in {1.3/{$\tfrac12$}, 2.6/{$1$}, 3.9/{$\tfrac32$}} {
    \draw (0,\y) -- (-0.1,\y);
    \node[left] at (-0.1,\y) {\lab};
  }

  \node[align=center, text=ink] at (2.7, 4.42) {\textbf{Saturation regime} ($\alpha>\alpha_c(p)$)\\{\scriptsize$\theta=1/2$}};
  \node[align=center, text=ink] at (1.10, 2.34) {\scriptsize$\alpha=\alpha_c(p)$};
  \node[font=\scriptsize] at (1.35, 1.32) {$p\ge 2$};
  \node at (1.35, 0.63) {$\theta=\dfrac{\alpha}{1+2/p}$};
  \node at (3.375, 1.05) {$\theta=\dfrac{\alpha}{2}$};
  \node[text=accentgreen] at (4.85, 2.32) {$\theta_3$};

  \foreach \pt in {(0,1.3),(2.7,2.6),(4.05,2.6),(5.4,3.9),(5.4,0)} {
    \fill[ink] \pt circle (1.7pt);
  }
  \node[below] at (2.7,-1.05) {(a) Phase diagram in the $(1/p,\alpha)$ plane};
\end{scope}

\begin{scope}[xshift=7.4cm]

  \fill[slatefill, opacity=0.75] (0,0) -- (1.35,4.0) -- (4.05,4.0) -- cycle;

  \draw[-{Latex[length=2.2mm]}, thick] (0,0) -- (5.8,0) node[right] {$\alpha$};
  \draw[-{Latex[length=2.2mm]}, thick] (0,0) -- (0,5.2) node[above] {$\theta(\alpha,p)$};

  \draw[thin, dotted, black!55] (0,4.0) -- (5.4,4.0);
  \draw[thin, dotted, black!55] (1.35,0) -- (1.35,4.0);
  \draw[thin, dotted, black!55] (2.7,0) -- (2.7,4.0);
  \draw[thin, dotted, black!55] (4.05,0) -- (4.05,4.0);

  \draw[very thick, accentred] (0,0) -- (1.35,4.0) -- (5.4,4.0);
  \draw[thick, accentamber, densely dashed] (0,0) -- (2.025,4.0);
  \draw[very thick, ink] (0,0) -- (2.7,4.0);
  \draw[thick, accentgreen, dash dot] (0,0) -- (1.8,{8/3}) -- (3.15,4.0);
  \draw[very thick, accentgreen] (0,0) -- (4.05,4.0) -- (5.4,4.0);

  \draw[ultra thick, ink] (4.05,4.0) -- (5.4,4.0);
  \fill[ink] (4.05,4.0) circle (2.0pt);

  \foreach \x/\lab in {1.35/{$\tfrac12$}, 2.7/{$1$}, 4.05/{$\tfrac32$}, 5.4/{$2$}} {
    \draw (\x,0) -- (\x,-0.1);
    \node[below] at (\x,-0.1) {\lab};
  }
  \foreach \y/\lab in {2.0/{$\tfrac14$}, 4.0/{$\tfrac12$}} {
    \draw (0,\y) -- (-0.1,\y);
    \node[left] at (-0.1,\y) {\lab};
  }

  \node[align=center, text=ink] at (4.72, 4.45) {\scriptsize all bodies ($\alpha\ge\tfrac32$)};
  \draw[rounded corners=2pt, fill=white, draw=black!25] (2.92, 0.18) rectangle (6.18, 2.42);
  \draw[very thick, accentred] (3.08, 2.18) -- (3.52, 2.18);
  \node[right] at (3.56, 2.18) {\scriptsize$p=\infty$ (cube)};
  \draw[thick, accentamber, densely dashed] (3.08, 1.82) -- (3.52, 1.82);
  \node[right] at (3.56, 1.82) {\scriptsize$p=4$};
  \draw[very thick, ink] (3.08, 1.46) -- (3.52, 1.46);
  \node[right] at (3.56, 1.46) {\scriptsize$p=2$ (Euclidean)};
  \draw[thick, accentgreen, dash dot] (3.08, 1.10) -- (3.52, 1.10);
  \node[right] at (3.56, 1.10) {\scriptsize$p=6/5$};
  \draw[very thick, accentgreen] (3.08, 0.74) -- (3.52, 0.74);
  \node[right] at (3.56, 0.74) {\scriptsize$p=1$, simplex};
  \fill[slatefill, draw=black!25] (3.12, 0.31) rectangle (3.48, 0.47);
  \node[right] at (3.56, 0.39) {\scriptsize body envelope};

  \node[below] at (2.7,-1.05) {(b) Depth exponent $\theta(\alpha,p)$ vs.\ $\alpha$};
\end{scope}
\end{tikzpicture}
\caption{Depth at $\eta=d^{-\alpha}$ with sufficiently large polynomial width. The dark boundary on the left is the threshold $\alpha_c(p)$ of Corollary~\ref{cor:trans-lb}. In the green region $\theta_3=(\alpha+2-2/p)/3$ and posterior sampling improves the deterministic sequential power. On the right the shaded region lies between the simplex and cube curves. Every body in the difference norm lies between these envelopes up to subpolynomial factors.}
\label{fig:phase}
\end{figure}

\begin{table}[t]
\centering\small
\caption{Refinements for $L=1$, large $d$ and both criteria. Width is a sufficiently large fixed polynomial in $d$ unless $Q$ is explicit. All upper bounds here use interior gradients. Only the last row requires global smoothness. One-batch expectation uses jointly measurable rules.}
\label{tab:refine}
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Domain & Depth or minimax error & Theorem\\
\midrule
$\Delta_{d+1}, B_1^d$ & $\Theta((d^\alpha\log d)^{1/3})$ rounds for $0<\alpha<3/2$ & \ref{thm:logsimp}\\
$\Delta_{d+1}, B_1^d$ & $\Theta(\min\{T^{-2},\log(2d)/T^3\})$ error up to $d^{1/2-\xi}$ rounds for fixed $0<\xi<1/4$ & \ref{thm:short-simp}\\
$B_p^d$, fixed $1<p<2$ & $\Theta_{p,a}(\min\{T^{-2},d^{2-2/p}/(T^3\log d)\})$ error up to $c_{p,a}\sqrt{d/\log d}$ rounds & \ref{thm:fixed-p}\\
$B_p^d$, fixed $2\le p\le\infty$ & $\Theta(T^{-1-2/p})$ error up to $c\sqrt{d/\log d}$ rounds & \ref{thm:ordered-trans}\\
$B_\infty^d$ & $O(\sqrt d/(\log d)^{1/3})$ rounds at $\alpha=1/2$ & \ref{thm:transition-up}\\
$B_2^d$, one round & $1/6-\Theta(\min\{1,(\log Q)/d\})$ error for $Q\ge2$ & \ref{thm:gain}\\
$B_2^d$, fixed $T$ & $R_T+o(1)$ error for $1\le Q\le d^a$, with $R_T$ given by the OptISTA recurrence & \ref{thm:integer}\\
\bottomrule
\end{tabularx}
\end{table}

Our second theorem characterizes the extremes over all known compact convex bodies in the affine-invariant difference-body norm $D=K-K$.

\begin{theorem}[Universal extremes over all known convex bodies]\label{thm:bodies}
Let $K\subset\RR^d$ be any known compact convex body of affine dimension $d$, normalized by the difference norm $\|\cdot\|_D$ with unit ball $D=K-K$. Under the model of Theorem~\ref{thm:lp}, every such body requires at least
\[
 \widetilde{\Omega}\!\left(\min\bigl\{\eta^{-1/3},\,\sqrt{d}\bigr\}\right)
\]
adaptive rounds (and specifically $\Omega(\sqrt{d\log d})$ for fixed $\alpha>3/2$, and $\Omega(\sqrt{d/\log d}\,\log\log d)$ at $\alpha=3/2$), and every such body admits an algorithm using at most
\[
 \widetilde{O}\!\left(\min\bigl\{\eta^{-1},\,\sqrt{d}\bigr\}\right)
\]
adaptive rounds. Both envelopes are attained in powers (on simplices and hypercubes, respectively). Consequently, for every fixed $\alpha\ge 3/2$ the query-depth exponent equals $1/2$ on every body, and the uniform saturation threshold $3/2$ cannot be lowered. Below $\alpha=3/2$, the universal envelopes separate and do not compute the exponent of an arbitrary specified sequence of bodies.
\end{theorem}

We next consider the high-precision regime in which the batch width $Q=\poly(d)$ is fixed \emph{independently} of $\eta$, while $\log(1/\eta)$ may be arbitrarily large (even superpolynomial in $d$).

\begin{theorem}[Lower bound at high precision]\label{thm:high-prec-lb}
Fix any polynomial width bound $Q\le d^a$ and write $U=\log(10^5(Q+1)d^3)$. For all sufficiently large $d$ (depending on $a$) and every $\eta=\eps/L\le\exp(-80U)$, randomized parallel minimization on \emph{every} compact convex body $K$ of affine dimension $d$ (in its difference norm, or on any symmetric unit ball in its defining norm) requires at least
\[
 c\,\sqrt{\frac{d}{U}}\,\log\!\left(\frac{1}{\eta}\right)
\]
adaptive rounds under either error criterion, where $c>0$ is an absolute constant. This lower bound holds for globally convex $L$-smooth objectives and exact joint value-and-gradient queries at arbitrary points in $\RR^d$, with no upper restriction on $\log(1/\eta)$.
\end{theorem}

\begin{theorem}[Fixed width at every positive tolerance]\label{thm:fixed-width-ub}
Equip each known compact convex body $K$ of affine dimension $d$ with the difference norm $\|\cdot\|_D$, $D=K-K$, and measure smoothness in this norm. There is a polynomial $Q_0(d)$ independent of $\eta=\eps/L>0$ such that, for every $Q\ge Q_0(d)$, a randomized algorithm using only relative-interior gradients and unrestricted local computation achieves either error criterion in at most
\[
 C\sqrt{d}\,\log^{5/2}(2d)\left(1+\frac{\log_+(1/\eta)}{\log(2d)}\right)
\]
adaptive rounds, where $C>0$ is an absolute constant and $\log_+ u=\max(0,\log u)$.
\end{theorem}

For fixed $a$ and sufficiently large $d$, the bounds of Theorems~\ref{thm:high-prec-lb} and~\ref{thm:fixed-width-ub} differ by a factor of at most $O_a(\log^2(2d))$ on every such body in the common range
\[
 Q_0(d)\le Q\le d^a,\qquad 0<\eta\le e^{-80U},\qquad U=\log(10^5(Q+1)d^3).
\]
Indeed $U=O_a(\log(2d))$ and $\log(1/\eta)\ge80U$. There is no upper bound on $\log(1/\eta)$.

How much does the depth fall when a batch can be exponentially large?
Write $T_Q(K,\eta)$ for the depth under either criterion, with $K$ in its
difference norm. The next bounds have absolute constants, including
when the dimension and the width grow together.

\begin{widethm}[Width and precision on each body]\label{thm:width}
Let $0<\eta\le1$, $S=\log(1+Q)$, $U=\log(10^5(Q+1)d^3)$ and
$\tau=\min\{1,\sqrt{U/d}\}$. For absolute constants $c,C>0$,
\begin{align}
 T_Q(K,\eta)&\ge c\left(1+\min\{\sqrt{d/U},d/U\}
                \log_+\frac{c\tau}{d\eta}\right) &&(Q\ge1),\label{eq:width-all-lb}\\
 T_Q(K,\eta)&\le C\left(1+\frac{d\log(2/\eta)}
                                {1+\min\{S,S^2/d\}}\right) &&(Q\ge1).\label{eq:width-all-ub}
\end{align}
The upper bound is deterministic and uses only interior gradients.
The lower bound allows randomized algorithms with global joint probes.
For every fixed $\sigma,\xi>0$, uniformly on every body,
\begin{equation}\label{eq:width-match}
 S\ge\sigma d,\quad 0<\eta\le d^{-1-\xi}
 \quad\Longrightarrow\quad
 T_Q(K,\eta)=\Theta_{\sigma,\xi}\!\left(1+\frac dS\log\frac1\eta\right).
\end{equation}
On $B_p^d$ in its defining norm the last formula holds for
$0<\eta\le d^{-(1+\xi)\max\{2/p-1,0\}}$. In particular, for all
$2\le p\le\infty$ it holds throughout $0<\eta\le1$, with constants
depending only on $\sigma$.
\end{widethm}

At $Q=\lceil e^d\rceil$ and $\eta=d^{-2}$ this gives order $\log d$
rounds on every body. At the same width and $\eta=1/d$ the cube
still needs order $\log d$, while a constant number of rounds suffices
on the simplex by Proposition~\ref{prop:vertex-grid}. For $\log d\ll S\ll d$, there is still a gap.
For instance at $S\asymp d^{4/5}$ and $\eta=d^{-2}$, the lower
and deterministic upper estimates give orders $d^{1/10}\log d$ and
$d^{2/5}\log d$, respectively. One may also take the smaller of the
upper bounds in Theorems~\ref{thm:fixed-width-ub} and~\ref{thm:width}.

\subsection{Relation to earlier bounds}\label{sec:prior}

\lead{Sequential benchmarks and parallel lower bounds}
For continuous convex losses in $[0,1]$ on the cube, Nemirovski~\cite{Nem} obtained a deterministic first-order lower bound with dimension factor $(d/\log(2Qd))^{1/3}$ multiplying $\log(1/\eps)$. For smooth objectives the deterministic local-oracle bounds of Guzm\'an and Nemirovski~\cite[Corollary~1 and Proposition~3]{GN15} give, in their large-scale ranges, lower bounds of order
\[
 \frac{T^{-1-2/p}}{\min\{p,\log d\}}\quad(p\ge2),
 \qquad \frac{T^{-2}}{\log(T+1)}\quad(1\le p\le2).
\]
The signed-coordinate quotient in Section~\ref{sec:dense-lb} transfers the $\ell_1$ ball benchmark to the simplex. Compare the sequential upper bounds in Section~\ref{sec:seq} and~\cite{Nes}. The simplex improvement here is over this deterministic sequential benchmark. The randomized one-query smooth problem on the simplex is a separate comparison.

Woodworth and Srebro~\cite{WS} treated randomized sequential optimization of nonsmooth Lipschitz functions. Balkanski and Singer~\cite[Theorems~1--2]{BS} obtained parallel lower bounds for nonsmooth convex and strongly convex losses on boxes, with a gap event of probability $\omega(1/d)$ in their statements. For smooth stochastic optimization, the graph oracle bound of Woodworth et al.~\cite[Theorem~1]{WoodGraph} already exhibits a Euclidean depth term of order $\min\{M/\sqrt T,L/T^2\}$ at unit radius with Lipschitz constant $M$ and smoothness $L$. Their dimension requirement depends on the total number of nodes as well as depth, and the additional sampling term requires stochastic replies. Bubeck et al.~\cite[Theorem~1]{BJLLS} proved a Euclidean nonsmooth lower bound of order $T^{-1/2}$ up to depth $\widetilde\Omega(\sqrt d)$ at polynomial width, measuring the best query. One can include the output as an extra query in a final round. For higher-order smoothness Garg et al.~\cite{GKNS} prove near-optimal randomized and quantum query lower bounds. Their first-order specialization gives the sequential accuracy power $1/2$. Recent lower bounds on the simplex and other balls~\cite{CGS,CGSZ} also concern Lipschitz objectives. Relative smoothness with respect to entropy~\cite{AO26} and stochastic oracles with heavy tails~\cite{NSB26} have different hypotheses.

\lead{The smooth endpoint on the $\ell_1$ ball}
There is a direct conflict with Diakonikolas and Guzm\'an~\cite[Theorem~15, p.~19]{DG}. Take $\kappa=1$, $p=1$, $X=B_1^d$, $d=\lceil\eps^{-2}\rceil$, fixed confidence and sufficiently large fixed polynomial width. Their dimension hypothesis holds, and the stated lower bound is $\widetilde\Omega(\eps^{-2/5})$. Theorem~\ref{thm:simplex-ub} uses $\widetilde O(\eps^{-1/3})$ rounds. To compare with~\cite[\S1.4.3]{DG}, use the exact first-order local oracle, amplify to the prescribed constant confidence, and query the feasible output in one more round. For any Borel input distribution, the countable Borel initialization and finite table rules of Section~\ref{sec:finite-game} make success jointly measurable in the objective and the independent seed. Fubini's theorem then gives a fixed seed attaining at least the prescribed success probability under that distribution, even on restrictions of globally smooth losses.

In fact the comparison applies to each fixed $1\le p<12/11$.
Choose $\beta>6/5$ with $\beta(1-1/p)<1/10$ and let
$d=\lceil\eps^{-\beta}\rceil$. The dimension requirement for
$\kappa=1$ in~\cite[Theorem~15]{DG} is of order
$\eps^{-6/5}\log^{2/5}(dQ)$ at fixed confidence. The cubic branch
of Theorem~\ref{thm:fixed-p}, or Theorem~\ref{thm:simplex-ub} at
$p=1$, gives depth at most $\widetilde O(\eps^{-a})$, where
\[
 a=\frac{1+2\beta(1-1/p)}{3}<\frac25<\frac\beta2.
\]
The last inequality puts the branch inside the proved depth range.
At $p=12/11$ these strict inequalities on $\beta$ are incompatible.

The difference occurs in the rescaling on p.~29 of~\cite{DG}.
The inscribed cube has radius $r=1/(2\sqrt T)$. For a unit-smooth
$f$ on the unit cube, put $g(x)=r^2 f(x/r)$. Then
$\nabla g(x)=r\nabla f(x/r)$, so the rescaling preserves the
gradient Lipschitz bound and converts local first-order replies by a
fixed linear map. An error $\eps$ for $g$ corresponds to
$\eps/r^2=4T\eps$ for $f$, by Remark~4 of~\cite{DG} with $\kappa=1$.
The tolerance $2\sqrt T\,\eps$ used on p.~29 scales only the radius.
Substitution of $4T\eps$ in the two terms there gives, up to logarithms,
$\min\{1/(T\eps),T^3\eps^2\}$, balanced at $T=\eps^{-3/4}$.
That calculation yields the formal exponent $1/4$ and does not
establish $2/5$.

The full text accompanying Contreras, Guzm\'an and Mart\'inez-Rubio~\cite[pp.~11, 42--45]{CGMR} discusses a $1/2$ endpoint. At $p=1$ its parameter $\widetilde M=d^{2/p^*}$ is one. Condition (iv) of Theorem~26 then requires $\Theta\ge64T\sqrt{\log(TK/\eta)}$ in their notation, impossible for growing $T$ on the unit ball where $\Theta\le1$. The obstruction is to the endpoint application of that conditional theorem.

\lead{High precision and the cost of a batch}
The smooth high-probability conjecture of Diakonikolas and Guzm\'an~\cite[\S4, p.~12]{DG19} would require order $(d/\log Q)\log(1/\eta)$ rounds at fixed confidence in the high-precision regime. Theorem~\ref{thm:fixed-width-ub} refutes this dependence for sufficiently large fixed polynomial width. Its coefficient of $\log(1/\eta)$ is $O(\sqrt d\log^{3/2}(2d))$. For the distributional comparison at high precision, round the initial gradient with Borel tie breaking as in Section~\ref{sec:finite-game}, to dual error at most $\eta/2$ in the diameter-one normalization. Solve the corrected problem at tolerance $\eta/2$. For each rounded gradient fix the initial slab and its chart in advance. Use the measurable selections of Section~\ref{sec:price-stop} throughout, including deterministic tie breaking in validation. The subsequent chart updates and certification tests are Borel functions of the data. This gives joint measurability, so Fubini's theorem again permits fixing a seed for each Borel prior. One extra round suffices to query the output. The randomized value-oracle consequence in Corollary~\ref{cor:value-cube} leaves the deterministic question associated with~\cite{Nem} open.

Carmon et al.~\cite[Theorem~6]{Ball} use $\widetilde O((R/r)^{2/3})$ calls to a radius-$r$ ball optimizer under a global strict-convexity and smoothness assumption with initial distance at most $R$. Carmon, Jambulapati, Jin and Sidford~\cite{CJJS} develop a regularized ball oracle for minimizing a maximum of losses. These calls can themselves require many gradient queries. ReSQue~\cite[Theorem~1]{ReSQue} controls the second moment of reweighted gradients and obtains stochastic Euclidean depth $\widetilde O(d^{1/3}\eps^{-2/3})$ at unit radius and unit Lipschitz and noise scales. Jambulapati, Sidford and Tian~\cite{JST} address computational depth as well. Our reuse argument must handle a law chosen \emph{after} the batch, and our depth measure permits unrestricted computation between batches.

\lead{Volume cuts in high dimension}
A batch for Section~\ref{sec:fixed-d} is a weak $\varepsilon$-net
for convex subsets of a known body with its uniform volume measure.
Classical weak nets must also handle arbitrary finite point sets.
Rubin~\cite[Theorem~1.1]{Rubin} gives bounds for that problem in
fixed dimension, and the lower bounds of Bhore, Browne and
Zheng~\cite[Theorem~1]{BBZ} use discrete inputs. Matou\v{s}ek~\cite[Theorem~1 and the remark on p.~47]{Mat}
proved an $\exp(\Omega(\sqrt d))$ lower bound for mass $1/50$ using
uniform area on the sphere and singled out the upper bound for that
measure. Corollary~\ref{cor:sphere} gives matching order on the log
scale there. For both spherical area and worst-case uniform volume
the log size at mass $e^{-b}\le1/10$ is $\Theta(b+\sqrt{db})$.
The upper bound uses the structure of these measures.
Brazitikos, Giannopoulos and Pafis~\cite[Theorem~1.1]{BGP} study
the depth of a random point. Pafis~\cite[Theorem~1.1]{Pafis}
relates its negative logarithm to the Cram\'er transform.
We need a bound for the depth in the original body of the
\emph{mean} of $2n$ points. Conditioning half the sample on that
mean costs at most $d\log 2$ in expected relative entropy.
Sharing this cost among $n$ coordinates gives the dimension dependence
in Lemma~\ref{lem:depth-mean}. It allows a single batch to cut
the volume by a factor exponential in $d$ even at width $e^{\sigma d}$.

\lead{The exact Euclidean constant}
Drori~\cite{Drori} established the exact deterministic information bound for unconstrained smooth minimization with a prescribed initial distance. For constrained problems the optimum may have nonzero gradient. In work first circulated in 2023, Jang, Das Gupta and Ryu~\cite[Theorems~1--2]{Opt} obtained the OptISTA constant for composite optimization. Their lower bound under the double-function span condition varies the indicator function. Our lower bound keeps the unit ball fixed and known, allows randomization and global parallel probes, and approaches their upper constant as dimension grows. The distinction between full-space and restricted smoothness is substantive for the interpolation inequalities~\cite{DroriOpen}. Sections~\ref{sec:asym-euclid} and~\ref{sec:gain} give separate arguments for the restricted case.

\lead{Dependence on the companion papers}
The Euclidean high-accuracy obstruction of Section~\ref{sec:euclid-lb} follows by choosing parameters in~\cite[equations (B1)--(B2)]{PWEuc}. Section~\ref{sec:angular} modifies the tilted supports there to control angular loss to second order. The general-body paper~\cite{PWGen} already gives the universal smooth lower bound, including its critical logarithms, and the Gaussian frame method of Section~\ref{sec:high-acc}. We supply the proofs used here, localize for an arbitrary affine term, and identify both extreme geometries. Section~\ref{sec:simplex-lb} adapts the predictable sign weights of~\cite[\S6.2]{PWLp}. The fit in Section~\ref{sec:fit} is needed for the matching logarithm.

\subsection{How the proofs fit together}\label{sec:overview}
\lead{Keeping a probe from revealing the suffix}
A lower-bound transcript can be simulated one direction at a time if every later score is locally irrelevant. A distant probe could amplify even a tiny component along an unknown direction. Sections~\ref{sec:lb} and~\ref{sec:ordered-trans} combine a projection barrier with a common convex correction and an ordered smooth maximum. On the $\ell_1$ ball we also need to reuse the same coordinates on many scales. We thin the coordinates seen by the barrier and fit displacements of the comparison point before charging its curvature.

\lead{Reusing a batch}
After a finite reduction, the optimizer is a random variable on a known finite space. Sections~\ref{sec:posterior}--\ref{sec:small-p} predict its conditional mean. Two Poisson jump sizes permit a rare increase of a coordinate to be represented by inserting labels. This limits the cost of changing the sampling law while spending only the entropy of the prediction. Section~\ref{sec:uniform-p} retains a deterministic part of a positive representation to control feasibility near $p=1$. Section~\ref{sec:transition-up} instead averages predictions across dyadic time intervals. This pays for the motion of an entire distribution using a single martingale variance budget.

\lead{Keeping width independent of precision}
Sections~\ref{sec:universal-lb}--\ref{sec:fixed-width} first obtain general-body estimates at polynomial accuracy. The lower bound at higher precision hides nested copies of a Euclidean instance inside one smooth envelope. The upper bound solves and certifies successively rescaled problems. The two arguments control the expected number of exceptional levels and the cost of retries, respectively, even for an arbitrarily long sequence of scales.

\lead{When a wider batch changes the answer}
Section~\ref{sec:fixed-d} treats exponential width. For the volume
bound we measure progress by the log volume ratio $\log(|P|/|P'|)$
for a cut from $P$ to $P'$. For the lower bound it is the radius
of a hidden ball. On norm balls with $p\ge2$ the volume of an
affine image permits a large packing even when its inradius is small. Sections~\ref{sec:exact} and~\ref{sec:gain} return
to the Euclidean ball and keep track of how much each additional
query can save at a fixed number of rounds.

\section{Conventions, Elementary Tools, and Sequential Baselines}\label{sec:conv}

Work with $L=1$ unless specified. Because $f$ is continuous on the compact set $K$ and continuously differentiable on $\ri K$ with gradient $g=\nabla f$ extending continuously to $K$, applying the fundamental theorem of calculus on open interior subsegments and passing to limits gives, by convexity and $1$-smoothness,
\begin{equation}\label{eq:smooth-pair}
 0\le f(y)-f(x)-\langle g(x),y-x\rangle\le\tfrac{1}{2}\|y-x\|^2\qquad\text{for all }x,y\in K.
\end{equation}
In particular, $f$ attains its minimum on $K$. Conversely, on the full space $\RR^d$, the pair of inequalities~\eqref{eq:smooth-pair} with upper constant $M/2$ implies that $g$ is $M$-Lipschitz from $\|\cdot\|$ to $\|\cdot\|_*$. Indeed, subtracting the affine tangent at $y$ from the upper model at $x$ and minimizing over $z-x$ along a unit direction maximizing $\langle g(y)-g(x),v\rangle$ gives
\[
 f(x)-f(y)-\langle g(y),x-y\rangle\ge\frac{\|g(x)-g(y)\|_*^2}{2M}.
\]
Adding the reversed inequality and applying duality $\langle g(x)-g(y),x-y\rangle\le\|g(x)-g(y)\|_*\|x-y\|$ gives $\|g(x)-g(y)\|_*\le M\|x-y\|$. On a compact set $K$, the Lipschitz promise ensures that $g$ extends uniquely and continuously to $K$ by limits from $\ri K$.

\lead{Initial localization, residual quadrature, and value-only initialization}
One gradient query at a fixed interior point $o\in\ri K$ reveals $l=g(o)$. Let $z_{\rm init}\in\arg\min_{x\in K}\langle l,x\rangle$ on a body $K$ of diameter $B$. By~\eqref{eq:smooth-pair} (which holds up to the boundary by continuity of $f$ on $K$), $f(z_{\rm init})-\min_K f\le B^2/2$, and every minimizer of $f$ on $K$ lies in the localized slab
\begin{equation}\label{eq:K0}
 K_0=\{x\in K:\langle l,x-z_{\rm init}\rangle\le B^2/2\}.
\end{equation}
Indeed, for any minimizer $x_*\in K$, $f(o)+\langle l,x_*-o\rangle\le f(x_*)\le f(z_{\rm init})\le f(o)+\langle l,z_{\rm init}-o\rangle+B^2/2$. The residual $F(x)=f(x)-f(o)-\langle l,x-o\rangle$ has dual gradient bounded by $B$ and satisfies $0\le F(x)\le B^2/2$ on $K$. In the high-accuracy algorithms (Sections~\ref{sec:high-acc} and~\ref{sec:fixed-width}), we optimize $f$ on $K_0$ after removing the constant $f(o)$, exploiting its bounded oscillation there; in Sections~\ref{sec:posterior}--\ref{sec:small-p} and~\ref{sec:uniform-p}, we retain the known linear term $l$ explicitly. For any requested inverse-polynomial accuracy, one parallel batch along the segment $[o,x]$ approximates $F(x)=\int_0^1 \langle\nabla F(o+t(x-o)),x-o\rangle\,dt$ by a Riemann sum of $k$ equal subintervals (querying strictly interior points) to error at most $B^2/k$ (holding up to $x\in\partial K$ by continuity of $f$ on $K$). Similarly, any boundary gradient $\nabla F(x)$ can be evaluated to dual error $\xi$ by querying the interior point $(1-\tau)x+\tau o$ with $\tau\le\xi/B$. All these error bounds are completely independent of $l$.

When only \emph{exact relative-interior function values} are available (as an optional variant of Sections~\ref{sec:high-acc} and~\ref{sec:fixed-width}), we obtain an equivalent localized slab in one initial parallel batch of $d+1$ interior value queries without any gradient query. Place $\aff K$ in a known affine chart with origin $o\in\ri K$ and standard basis $u_1,\dots,u_d$ such that $o+r_0 B_2^d\subset K$ ($r_0>0$). Choose the known step size
\[
 h=\min\!\left(\frac{r_0}{2},\;\frac{2B}{\bigl(\max_{1\le i\le d}\|u_i\|^2\bigr)\bigl(\sup_{\|w\|=1}\|w\|_1\bigr)}\right)>0,
\]
query $f(o)$ and $f(o+hu_i)$ ($i=1,\dots,d$) simultaneously, and form the forward-difference vector $\hat l_i=(f(o+hu_i)-f(o))/h$. By~\eqref{eq:smooth-pair}, $0\le\hat l_i-\langle g(o),u_i\rangle\le\tfrac{h}{2}\|u_i\|^2$ for each $i$, so $\|\hat l-g(o)\|_*\le B$ by H\"older's inequality. Letting $\hat z_{\rm init}\in\arg\min_{x\in K}\langle\hat l,x\rangle$ and widening the slab by $B\|\hat l-g(o)\|_*\le B^2$ to
\[
 \widehat K_0=\{x\in K:\langle\hat l,x-\hat z_{\rm init}\rangle\le\tfrac{3}{2}B^2\},
\]
every minimizer $x_*$ of $f$ on $K$ satisfies $\langle\hat l,x_*-\hat z_{\rm init}\rangle\le\langle g(o),x_*-\hat z_{\rm init}\rangle+B^2\le\tfrac{3}{2}B^2$ and hence lies in $\widehat K_0$. Moreover, for all $x\in\widehat K_0$,~\eqref{eq:smooth-pair} yields $f(o)+\langle\hat l,\hat z_{\rm init}-o\rangle-B^2\le f(x)\le f(o)+\langle\hat l,\hat z_{\rm init}-o\rangle+3B^2$, so $f$ has oscillation at most $4B^2$ and Lipschitz constant at most $\tfrac{7}{2}B^2$ in $\|\cdot\|_{\widehat K_0-\widehat K_0}$ on $\widehat K_0$. Rescaling $f$ by an absolute constant reduces verbatim to the unit-oscillation, unit-Lipschitz starting hypotheses of Sections~\ref{sec:high-acc} and~\ref{sec:fixed-width}, where every subsequent query evaluates exact values of $f$ at strictly interior points (in Section~\ref{sec:high-acc}, replacing any boundary point $\pi y$ by its strictly interior contraction $(1-\tau)\pi y$ as specified in Section~\ref{sec:global-val}).

For a singleton $K$, return its unique point with zero queries. Linear objectives ($L=0$) take at most one gradient. When $\eta=\Omega(1)$, constant upper bounds apply. Conversely, whenever $K$ contains a nontrivial line segment, opposite steep linear objectives rule out zero-round algorithms under either error criterion.

\subsection{Sequential Upper Bounds Used for Comparison}\label{sec:seq}

We record the classical sequential upper bounds (one gradient per round, with exact linear minimization and prox operations counted as local computation) used both as benchmarks (alongside the deterministic sequential lower bounds of Guzm\'an--Nemirovski~\cite[Corollary~1 and Proposition~3]{GN15}, which leave a $\log d$ factor on $B_\infty^d$ removed in the short range by our Theorem~\ref{thm:ordered-trans}(1)) and as fallbacks in low-accuracy or small-slack regimes.

\begin{proposition}[Universal Frank--Wolfe bound~\cite{Jag}]\label{prop:fw}
On any compact convex set $K$ of diameter $B$, $j\ge 1$ sequential gradient queries (counting initialization at $o\in\ri K$ as query~$1$) achieve error at most $2B^2/(j+2)$ (with an additive $B\xi$ error if each subsequent gradient is perturbed by dual error at most $\xi$, e.g.\ when approximating boundary queries from $\ri K$).
\end{proposition}
\begin{proof}
Using query~$1$ at $o\in\ri K$, initialize at $x_1=z_{\rm init}\in\arg\min_{x\in K}\langle g(o),x\rangle$, which has error $e_1\le B^2/2\le 2B^2/(1+2)$ by~\eqref{eq:smooth-pair}. At query $j\ge 2$, evaluate $g(x_{j-1})$, pick $v_j\in\arg\min_{v\in K}\langle g(x_{j-1}),v\rangle$, and set $x_j=(1-\theta_j)x_{j-1}+\theta_j v_j$ with $\theta_j=2/(j+2)$. By~\eqref{eq:smooth-pair} and convexity, $e_j=f(x_j)-\min_K f$ satisfies $e_j\le(1-\theta_j)e_{j-1}+\tfrac{1}{2}B^2\theta_j^2$; assuming $e_{j-1}\le 2B^2/(j+1)$ gives
\[
 e_j\le\frac{j}{j+2}\cdot\frac{2B^2}{j+1}+\frac{2B^2}{(j+2)^2}=2B^2\frac{j^2+3j+1}{(j+1)(j+2)^2}<\frac{2B^2}{j+2}.
\]
Perturbing gradients at steps $j\ge 2$ by dual error at most $\xi$ adds at most $\theta_j B\xi$ per step, preserving the bound $e_j\le 2B^2/(j+2)+B\xi$ inductively for all $j\ge 1$.
\end{proof}

\begin{proposition}[Sequential acceleration on $\ell_p$ balls and the simplex]\label{prop:seq-acc}
Let $K=B_p^d$ (with $1\le p<\infty$) or $K=\Delta_{d+1}$ (with $p=1$), of diameter $B$. With exact gradient queries on $K$ (including boundary points), $T\ge 1$ sequential queries of accelerated mirror descent achieve error:
\begin{itemize}
\setlength{\itemsep}{1pt}
\item $O(T^{-1-2/p})$ for $2\le p<\infty$;
\item $O\bigl((p-1)^{-1}T^{-2}\bigr)$ for $1<p\le 2$, and more generally $O\bigl(\|u-c_0\|_p^2/((p-1)T^2)\bigr)$ relative to any minimizer $u\in K$ when centered at $c_0\in K$;
\item $O\bigl(\log(2d)/T^2\bigr)$ for $p=1$ ($B_1^d$ or $\Delta_{d+1}$).
\end{itemize}
When only exact relative-interior gradient queries are permitted (approximating each query $y\in K$ by $(1-\tau)y+\tau o\in\ri K$ with $\tau\le\xi/B$, for any prescribed $\xi>0$), the same $T$-query algorithm achieves each bound above plus a deterministic additive error at most $2B\xi$.
\end{proposition}
\begin{proof}
Choose a regularizer $\psi$ as follows. For $2\le p<\infty$, set $\psi(x)=\|x\|_p^p$. In one coordinate, for all $a,b\in\RR$, $\tfrac{1}{2}(|a+b|^p+|a-b|^p)\ge(a^2+b^2)^{p/2}\ge|a|^p+|b|^p$ (by convexity of $s\mapsto s^{p/2}$ and superadditivity of $s^{p/2}$). Applying this at the midpoint $(x+y)/2$ with offset $(x-y)/2$ and using a supporting tangent at $(x+y)/2$ shows that the Bregman remainder of $\psi$ is at least $2^{1-p}\|x-y\|_p^p$. For $1<p\le 2$, set $\psi(x)=\tfrac{1}{2}\|x-c_0\|_p^2$ (with $c_0=0$ unless translated). Along any line, discarding the nonnegative rank-one square in the second directional derivative and applying H\"older's inequality yields
\[
 \|w\|_p^{2-p}\sum_{i=1}^d |w_i|^{p-2}h_i^2\ge\|h\|_p^2,
\]
so integrating along segments (splitting at finitely many coordinate zero crossings, across which the first derivative is continuous, and ignoring identically zero coordinates) proves that the Bregman remainder of $\psi$ is at least $\tfrac{p-1}{2}\|x-y\|_p^2$. For $p=1$ and $d\ge 2$, take the same quadratic regularizer with exponent $r=1+1/\log(2d)$ and center $c_0\in K$. There are at most $d+1\le 2d$ coordinates, so $\|x\|_1\le e\|x\|_r$. For $d=1$ use $\psi(x)=(z(x)-z(c_0))^2/2$ in the isometric coordinate $z(x)=x_1$ on $B_1^1$ and $z(x)=2x_1$ on $\Delta_2$, where $\|x-y\|_1=2|x_1-y_1|$.

Now set $A_j=cj^2$ and $a_j=A_j-A_{j-1}$ for $j=1,\dots,T$, with $c=T^{2/p-1}/4$ for $p\ge 2$ and $c=\kappa_0/4$ in the quadratic case (where $\kappa_0$ is the quadratic strong-convexity parameter). Initialize $v_0=x_0=\arg\min_K\psi$, and iterate
\begin{align*}
 y_j&=\frac{A_{j-1}x_{j-1}+a_j v_{j-1}}{A_j},\qquad
 x_j=\frac{A_{j-1}x_{j-1}+a_j v_j}{A_j},\\
 v_j&=\arg\min_{v\in K}\Bigl(\psi(v)+\sum_{i=1}^j a_i\bigl[f(y_i)+\langle g(y_i),v-y_i\rangle\bigr]\Bigr).
\end{align*}
The constant function values $f(y_i)$ are analysis-only and require no oracle queries. Let $m_j$ denote the displayed minimum. Optimality of $v_{j-1}$ at step $j-1$ gives $m_j\ge m_{j-1}+R_j+a_j[f(y_j)+\langle g(y_j),v_j-y_j\rangle]$, where $R_j$ is the Bregman remainder of $\psi$ from $v_{j-1}$ to $v_j$. Using convexity $f(x_{j-1})\ge f(y_j)+\langle g(y_j),x_{j-1}-y_j\rangle$, the identity $A_j(x_j-y_j)=a_j(v_j-v_{j-1})$, and the upper tangent bound~\eqref{eq:smooth-pair} at $x_j$ from $y_j$, we obtain
\[
 A_j f(x_j)-m_j\le A_{j-1}f(x_{j-1})-m_{j-1}+\frac{a_j^2}{2A_j}\|v_j-v_{j-1}\|_p^2-R_j.
\]
Note $a_j^2/A_j\le 4c$. In the quadratic case, $\tfrac{a_j^2}{2A_j}\|v_j-v_{j-1}\|_p^2-R_j\le(2c-\kappa_0/2)\|v_j-v_{j-1}\|_p^2=0$. In the power case ($p\ge 2$), if $\|v_j-v_{j-1}\|_p\le 4T^{-1/p}$ then the positive term is at most $2c\cdot 16T^{-2/p}=8/T$; if $\|v_j-v_{j-1}\|_p>4T^{-1/p}$ then $R_j\ge 2^{1-p}\|v_j-v_{j-1}\|_p^p\ge 2c\|v_j-v_{j-1}\|_p^2$ dominates (since $2^{1-p}\cdot 4^{p-2}T^{-(p-2)/p}=2^{p-3}T^{2/p-1}\ge\tfrac{1}{2}T^{2/p-1}=2c$). Summing $j=1,\dots,T$ and comparing $m_T$ against any optimizer $u\in K$ yields all stated exact-boundary bounds. With approximate gradients of dual error at most $\xi$ (obtained from interior queries $(1-\tau)y_j+\tau o$ with $\tau\le\xi/B$), the comparison at $u$ adds at most $B\xi A_T$ and the one-step gradient error on $a_j(v_j-y_j)$ adds another $B\xi A_T$, giving total additive error at most $2B\xi$ after dividing by $A_T$. (Notice that for arbitrary boundary centers $c_0\in\partial K$, strictly interior queries cannot achieve a pure multiplicative $O(\|u-c_0\|_p^2/T^2)$ bound without this additive term: on $K=[0,1]$ with $c_0=0$ and $f_0(x)=x^2/4$, a pure multiplicative guarantee forces exact output $0$; given any finite deterministic interior transcript, pick $\rho>0$ strictly below the smallest queried point---or, for a randomized method, pick $\rho>0$ so that probing $(0,\rho)$ on $f_0$ has probability below $1/10$ and couple the coins---and keep $f_\rho=f_0$ on $[\rho,1]$ while setting $f'_\rho(x)=x-\rho/2$ on $[0,\rho]$, which is continuous, nondecreasing, and $1$-Lipschitz, produces identical replies on all probes above $\rho$, moves the minimizer to $u=\rho/2$, and leaves suboptimality $\rho^2/8$ at $0$, precluding an absolute multiple of $(\rho/2)^2/T^2$ for large $T$. Choosing $\xi\le T^{-4}$ renders $2B\xi$ negligible in all applications below.)
\end{proof}

\subsection{Regularized Maxima with Exact Exclusion}\label{sec:max-excl}

Write $\Delta_{\le}=\{w\in\RR_{\ge 0}^N:\sum_{i=1}^N w_i\le 1\}$. For $1<q\le 2$ and $\lambda>0$, define
\begin{equation}\label{eq:Mlq}
 M_{\lambda,q}(s)=\max_{w\in\Delta_{\le}}\left\{w\cdot s-\tfrac{\lambda}{2}\|w\|_q^2\right\}.
\end{equation}
Because $\|w\|_q^2/2$ is strictly convex, the maximizer $w(s)$ is unique and continuous in $s$ by compactness, and $\nabla M_{\lambda,q}(s)=w(s)$. Clearly $\max(0,\max_i s_i)-\lambda/2\le M_{\lambda,q}(s)\le\max(0,\max_i s_i)$.

\begin{lemma}[Exact exclusion and composite smoothness]\label{lem:Mlq}
Let $1<q\le 2$, $r=q/(q-1)$, and $\lambda>0$.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item \emph{Exact exclusion:} If $s_i>s_j+\lambda$, then $w_j(s)=0$; hence $M_{\lambda,q}$ and its gradient do not depend on coordinate $j$ in a neighborhood of $s$.
\item \emph{Lipschitz gradient:} $w(s)=\nabla M_{\lambda,q}(s)$ is $\bigl[\lambda(q-1)\bigr]^{-1}$-Lipschitz from $\ell_r$ to $\ell_q$.
\item \emph{Composite directional curvature:} Along a unit-speed line, if each scalar score $s_i(t)$ has Lipschitz continuous first derivative with constant at most $B_0$ and the derivative vector $s'(t)$ satisfies $\|s'(t)\|_r\le D_0$, then $(M_{\lambda,q}\circ s)'(t)$ is Lipschitz with constant at most $B_0+D_0^2/[\lambda(q-1)]$.
\item \emph{Two-score competition:} For $\tau>0$, define
\[
 J_\tau(s,t)=\max_{u\in[0,1]}\left\{us+(1-u)t-\tfrac{\tau}{2}u^2\right\}.
\]
Then $\max(s,t)-\tau/2\le J_\tau(s,t)\le\max(s,t)$, $J_\tau(s,t)\ge t$ everywhere (taking $u=0$), $J_\tau(s,t)=t$ whenever $s<t$, $\partial_s J_\tau(s,t)=\clip_{[0,1]}((s-t)/\tau)$, and the added directional curvature along a line is at most $(|s'|+|t'|)^2/\tau$.
\item \emph{Common convex shift:} Both $M_{\lambda,q}$ and $J_\tau$ are convex and coordinatewise nondecreasing. If adding a function $H$ makes each constituent convex, then $H+J_\tau(s,t)$ is convex (as weights sum to $1$), and if $H$ itself is also convex then $H+M_{\lambda,q}(s)$ is convex (placing the unused mass $1-\sum w_i$ on the zero score).
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), each partial derivative of $\tfrac{1}{2}\|w\|_q^2$ on $\Delta_{\le}$ is $\|w\|_q^{2-q}w_k^{q-1}\in[0,1]$; shifting infinitesimal mass from $j$ to $i$ increases $w\cdot s$ at rate $s_i-s_j>\lambda$ while changing $\tfrac{\lambda}{2}\|w\|_q^2$ by at most $\lambda$. For~(2), adding the first-order optimality inequalities at $s$ and $\tilde s$ and invoking the quadratic strong convexity of $\tfrac{1}{2}\|w\|_q^2$ from Proposition~\ref{prop:seq-acc} yields $\lambda(q-1)\|w(s)-w(\tilde s)\|_q^2\le\langle w(s)-w(\tilde s),s-\tilde s\rangle\le\|w(s)-w(\tilde s)\|_q\|s-\tilde s\|_r$. For~(3), write $w(t_1)\cdot s'(t_1)-w(t_2)\cdot s'(t_2)=w(t_1)\cdot(s'(t_1)-s'(t_2))+(w(t_1)-w(t_2))\cdot s'(t_2)$, bounding the first term by $B_0|t_1-t_2|$ (since $\sum w_i\le 1$) and the second by $\|w(t_1)-w(t_2)\|_q\|s'(t_2)\|_r\le D_0^2|t_1-t_2|/[\lambda(q-1)]$. Claims~(4) and~(5) follow directly by explicit maximization over $u\in[0,1]$ and representation as a supremum of convex combinations.
\end{proof}

\section{Lower Bounds on \texorpdfstring{$\ell_p$}{lp} Balls and the Simplex}\label{sec:lb}

We record the finite simulation argument for the lower bounds in the following sections (Sections~\ref{sec:disjoint-lb}, \ref{sec:dense-lb}, \ref{sec:euclid-lb}, \ref{sec:universal-lb}, \ref{sec:high-prec}, \ref{sec:ordered-trans}, and~\ref{sec:simplex-lb}). Fix a finite random family of convex $1$-smooth objectives indexed by hidden directions $h_1,\dots,h_N$. Against any deterministic algorithm of $N-1$ rounds and width $Q$, append its output as an extra query in round $N$ (so each round $i=1,\dots,N$ has at most $Q+1$ probes). Run the algorithm against a simulator whose replies in round $i$ depend only on the prefix $(h_1,\dots,h_i)$ and the algorithm's queries through round $i$; hence the query centers of round $i$ are determined solely by $(h_1,\dots,h_{i-1})$. Without conditioning on prior success events, show that with probability at least $0.99$ the true and simulated replies (values and gradients) coincide identically at every probe of every round and the final output has suboptimality at least $g$. By induction on rounds, the simulated and true executions agree on this event. For a randomized algorithm, condition on its private coins and average over the finite family: an average probability at least $0.99$ of gap at least $g$ implies the existence of a fixed objective in the family with that property. Taking $g>2\eta$ defeats both the probability-$2/3$ and expected-error criteria (for measurability of the success event alone, average the indicator of failure at tolerance $\eta$).

Extend an algorithm arbitrarily on impossible transcripts. A fallback to the zero objective is made only for a failed property of the hidden family itself, never in response to a probe. In the simulation always use the prescribed deterministic scaling, even on failed tests. The union bound charges bad geometry and erroneous replies separately. This avoids conditioning future directions on past agreements. The use of a continuous distribution in Section~\ref{sec:mask} will be explicit.

\subsection{Disjoint Blocks with a Common Convex Correction (\texorpdfstring{$2\le p\le\infty$}{2 <= p <= inf})}\label{sec:disjoint-lb}

\begin{proposition}[Smooth lower bound for $2\le p\le\infty$]\label{prop:disjoint-lb}
Let $2\le p\le\infty$, $N\ge 2$, $Q\ge 1$, and $U=\log(1000(Q+1)N^2)$. Whenever $d\ge C N^2 U$ (for an absolute constant $C$), any randomized algorithm using $N-1$ rounds of at most $Q$ global joint value-and-gradient queries on $B_p^d$ can be forced to incur suboptimality at least
\begin{equation}\label{eq:disjoint-lb}
 \frac{c}{\min(p,\max(2,\log N))\,N^{1+2/p}}
\end{equation}
under either error criterion, where $c>0$ is an absolute constant (with $2/p=0$ at $p=\infty$).
\end{proposition}

\begin{proof}
Set $m=\lceil 2^{23} N U\rceil$ and $n=2mN\le d$, acting only on the first $n$ coordinates. Define the rescaled variable $y=n^{1/p}x_{[n]}$ with averaged norm $|y|_p=(\tfrac{1}{n}\sum_{j=1}^n |y_j|^p)^{1/p}$ (and $|y|_\infty=\|y\|_\infty$ at $p=\infty$), so that $x\mapsto y$ is contractive from $\|\cdot\|_p$ to $|\cdot|_p$. Choose uniformly random disjoint blocks $B_1,\dots,B_N\subset\{1,\dots,n\}$ of size $m$ and independent uniform signs $\sigma_j\in\{\pm 1\}$. Let $h_i\in\{-1,0,1\}^n$ be the signed indicator of $B_i$, and let $g_i(y)=h_i^\top y/m$. Conditional on $(B_1,\dots,B_{i-1})$ and their signs, every unknown block $B_j$ ($j\ge i$) is marginally uniform on the unused coordinate pool of size $n'\ge n/2$.

Define the odd $C^1$ clipping map $c:\RR\to[-3/2,3/2]$ by its values on $z\ge 0$, together with the common correction $k$ and $H$:
\[
 c(z)=
 \begin{cases}
  z, & 0\le z\le 1,\\
  \tfrac{3}{2}-\tfrac{1}{2}(2-z)^2, & 1\le z\le 2,\\
  \tfrac{3}{2}, & z\ge 2,
 \end{cases}
 \qquad k(z)=|z|-|c(z)|,\qquad H(y)=\frac{1}{m}\sum_{j=1}^n k(y_j).
\]
Then $k$, $k+c$, and $k-c$ are convex: on $(1,2)$ and $(-2,-1)$ we have $k''=1$ and $c''=\pm 1$, while elsewhere both vanish, and all first derivatives are continuous. Crucially, $k(\pm 1)=k(0)=0$, so $H$ preserves convexity of every score while vanishing at $u=\sum_{i=1}^N h_i$.

Set $\gamma=1/64$, $r=\min(p,\max(2,\log N))$, $q=r/(r-1)$, and $\lambda=1/(16N)$. Define
\begin{equation}\label{eq:disjoint-F}
 \begin{split}
 s_i(y)&=1-\frac{i}{4N}-g_i(c(y)),\qquad B(y)=M_{\lambda,q}(s(y)),\\
 W(y)&=\frac{N}{n}\max\left\{\langle v,y\rangle-\tfrac{1}{2}\|v\|_2^2:\|v\|_\infty\le 1,\;\|v\|_2\le\sqrt{n/N},\;|g_i(v)|\le\frac{\gamma}{N}\;\forall i\right\},\\
 F(y)&=H(y)+J_{1/8}\bigl(B(y),W(y)\bigr),
 \end{split}
\end{equation}
where $c(y)$ acts coordinatewise. Since $|c|\le 3/2$, $B(y)\le 5/2$ everywhere. Each $H+s_i$ is convex (including across the knots $|y_j|\in\{1,2\}$), and $H$ itself is convex, so Lemma~\ref{lem:Mlq}(5) proves that $H+B$ and $F$ are globally convex.

\lead{Curvature bound}
The maximizer $v(y)$ in $W(y)$ is the Euclidean projection of $y$ onto the constraint set $\mathcal{V}_W$. Adding the two projection variational inequalities yields $\|v(y)-v(y')\|_2^2\le\langle v(y)-v(y'),y-y'\rangle$. Along a line of unit speed $|h|_p=1$, we have $|h|_2\le|h|_p=1$, i.e., $\|h\|_2\le\sqrt{n}$. Thus $W$ has directional derivative bounded by $(N/n)\sqrt{n/N}\sqrt{n}=\sqrt{N}$ and derivative Lipschitz constant at most $(N/n)n=N$. Along the same line, $|H'(y)\cdot h|\le\tfrac{1}{m}\|h\|_1\le\tfrac{n}{m}|h|_1\le 2N$, and $H$ has derivative Lipschitz constant at most $\tfrac{1}{m}\|h\|_2^2\le 2N$. For each score $s_i$, the derivative Lipschitz constant is likewise at most $2N$, while by Jensen on disjoint blocks (with the $\ell_\infty$ interpretation at $p=\infty$) and $N^{1/r-1/p}\le e$ whenever $r<p$:
\[
 \|(s_i')_{i=1}^N\|_p\le (2N)^{1/p},\qquad \|(s_i')_{i=1}^N\|_r\le e(2N)^{1/p}.
\]
Because $1/(q-1)=r-1\le r$ and $\lambda=1/(16N)$, Lemma~\ref{lem:Mlq}(3) bounds the directional derivative Lipschitz constant of $B$ by $2N+16e^2 r N(2N)^{2/p}$, and $|B'|\le(2N)^{1/p}$. Because $J_{1/8}$ uses a \emph{constant} smoothing scale $1/8$, its added curvature is only $8(|B'|+|W'|)^2\le 8((2N)^{1/p}+\sqrt{N})^2=O(N)$ (whereas scaling the competition parameter as $1/N$ would have lost a factor of $N$). Summing the curvature of $H$ and $J_{1/8}(B,W)$ gives a global gradient Lipschitz constant of $F$ in $|\cdot|_p$ at most $1024\,r N^{1+2/p}$ (and a Lipschitz constant at most $5N$).

\lead{Comparison point}
At $u=\sum_{i=1}^N h_i\in\{-1,0,1\}^n$ we have $|u|_p\le 1$, $H(u)=0$, $s_i(u)=-i/(4N)\le 0$ (hence $B(u)=0$), and $W(u)\le\tfrac{N}{n}\sum_{i=1}^N m\cdot\tfrac{\gamma}{N}=\gamma/2=1/128$. Thus $F(u)\le 1/128$.

\lead{Sampling estimate without replacement}
Let a pool of $n'\ge n/2$ coordinates contain a fixed vector $v$ with $|v_j|\le 2$ and $\tfrac{1}{n'}\sum_j v_j^2\le 128/N$. For a uniformly random signed average $g(v)$ of $m$ distinct entries from the pool,
\begin{equation}\label{eq:wor-conc}
 \PP\bigl(|g(v)|>\gamma/N\bigr)\le 2\exp\!\left(-\frac{m\gamma^2}{512N}\right).
\end{equation}
To prove~\eqref{eq:wor-conc}, taking expectations over the independent signs first yields
\[
 \EE\bigl[e^{\theta m g(v)}\bigr]=\EE\Bigl[\prod_{j\in B}\cosh(\theta v_j)\Bigr].
\]
For any nonnegative vector $a=(a_1,\dots,a_{n'})$, the $m$-th elementary symmetric average $e_m(a)/\binom{n'}{m}$ cannot decrease when two entries $(a_k,a_\ell)$ are replaced by their mean $\bar a=(a_k+a_\ell)/2$, because $a_k a_\ell\le\bar a^2$ while $a_k+a_\ell=2\bar a$. Repeatedly averaging a largest and a smallest entry reduces $\sum_j(a_j-\mu)^2$ by half the squared range at each step, proving convergence to equal entries and hence $\EE[\prod_{j\in B}\cosh(\theta v_j)]\le\bigl(\tfrac{1}{n'}\sum_j\cosh(\theta v_j)\bigr)^m$. For $0\le\theta\le 1/2$, we have $|\theta v_j|\le 1$, where $\cosh x\le 1+x^2$ by Taylor series. Therefore $\EE[e^{\theta m g(v)}]\le(1+128\theta^2/N)^m\le\exp(128m\theta^2/N)$. Setting $\theta=\gamma/256\in(0,1/2)$ and applying Markov's inequality for both signs yields~\eqref{eq:wor-conc}.

\lead{Exact simulation}
At round $i$, simulate with scores $s_1,\dots,s_i$ and only the slabs $|g_k(v)|\le\gamma/N$ for $k<i$ inside $W$; denote the relaxed barrier by $W_0$ and its unique optimizer by $v_0$. Both are fixed before observing $B_i,\dots,B_N$. Since $\|v_0\|_\infty\le 1$ and $\|v_0\|_2^2\le n/N$, the restriction of $v_0$ to the unused pool of size $n'\ge n/2$ has mean square at most $2/N$. Applying~\eqref{eq:wor-conc} to $v_0$ shows that $|g_j(v_0)|\le\gamma/N$ for all $j\ge i$ with high probability, on which $W=W_0$ and $\nabla W=\nabla W_0$ by uniqueness of projection.

If $W_0(y)\ge 4$, then both the true and simulated $B(y)$ lie in $[0,5/2]$, so $B(y)<W_0(y)$ and Lemma~\ref{lem:Mlq}(4) forces $F(y)=H(y)+W_0(y)$ with exact gradient agreement. Otherwise $W_0(y)<4$: set $z$ equal to $c(y)$ off $B_1\cup\dots\cup B_{i-1}$ and $0$ on those blocks, and let $R^2=N\|z\|_2^2/n$. Testing $v=z/\max(2,R)$ in $W_0$ (which satisfies $\|v\|_\infty\le 3/4<1$, $\|v\|_2\le\sqrt{n/N}$, and $g_k(v)=0$ for $k<i$) and noting $\langle y,z\rangle\ge\|z\|_2^2$ gives
\[
 4>W_0(y)\ge\frac{N}{n}\left(\frac{\|z\|_2^2}{\max(2,R)}-\frac{\|z\|_2^2}{2\max(2,R)^2}\right)\ge\frac{R^2}{2\max(2,R)},
\]
whence $R<8$ and $z$ has mean square at most $2R^2/N<128/N$ on the unused pool (with $|z_j|\le 3/2<2$). Applying~\eqref{eq:wor-conc} to $z$ for all $j\ge i$ gives $|g_j(c(y))|=|g_j(z)|\le\gamma/N$ for all $j\ge i$, so $s_i(y)\ge 1-i/(4N)-\gamma/N$ and $s_i(y)-s_j(y)\ge(1/4-2\gamma)/N>\lambda$ for every $j>i$. By Lemma~\ref{lem:Mlq}(1), $B(y)$ and $\nabla B(y)$ depend solely on $s_1,\dots,s_i$. At the final output probe (round $N$), either $W_0\ge 4$ or $B\ge 3/4-\gamma/N-\lambda/2$; accounting for the $1/16$ smoothing offset of $J_{1/8}$, we get $F(y_{\rm out})-F(u)>1/2$ in both cases. There are at most $2N^2(Q+1)$ applications of~\eqref{eq:wor-conc}, whose union bound is below $0.01$ by our choice of $m$. Dividing by the curvature bound $1024\,rN^{1+2/p}$ proves~\eqref{eq:disjoint-lb}.
\end{proof}

\subsection{Dense Orthogonal Barrier (\texorpdfstring{$1\le p\le 2$}{1 <= p <= 2}) and Simplex Pullback}\label{sec:dense-lb}

\begin{proposition}[Smooth lower bound for $1\le p\le 2$ and $\Delta_m$]\label{prop:dense-lb}
Let $1\le p\le 2$, $\beta=1/p$, $1/q=1-\beta$, $D_p=d^{1/q}$, $b_q=\sqrt{\min(q,\log(2d))}$, $U=\log(10^5(Q+1)d^3)$, and $t=8\sqrt{U/d}$. For sufficiently large $d$, whenever $N\ge 2$ satisfies $Nt\le 10^{-4}$, any randomized algorithm using $N-1$ rounds of at most $Q$ global joint value-and-gradient queries on $B_p^d$ can be forced to incur suboptimality at least
\begin{equation}\label{eq:dense-lb}
 \frac{c}{N^2 b_q^2 + N^3 U / D_p^2}
\end{equation}
under either error criterion, where $c>0$ is an absolute constant. In particular, at $p=1$ (where $D_1=1$ and $b_\infty^2=\log(2d)\le U$) the forced gap is at least $c'/(N^3 U)$ with an absolute constant $c'>0$; for fixed $p>1$ it is at least $c_p/(N^2+N^3 U/D_p^2)$; and the same $p=1$ lower bound holds on the probability simplex $\Delta_m$ (replacing $d$ by $\lfloor m/2\rfloor$).
\end{proposition}

\begin{proof}
We construct a finite random orthonormal frame $h_1,\dots,h_N\in\RR^d$ (assembled as columns of $V\in\RR^{d\times N}$). Write $P_i$ for orthogonal projection onto $\operatorname{span}(h_1,\dots,h_{i-1})^\perp$. Draw $h_1,\dots,h_N$ sequentially: given $h_1,\dots,h_{i-1}$, pick a uniform unit vector in the remaining $(d-i+1)$-dimensional sphere and round it within Euclidean distance $d^{-4}$ to a fixed deterministic $d^{-4}$-net on that sphere (using a canonical deterministic orthonormal basis at each node of the resulting finite tree).

\lead{Spherical cap and operator-norm bounds}
For any fixed unit vector in $\RR^k$, a uniform random unit vector $u$ satisfies $\PP(|u_1|>r)\le 2(1-r^2)^{(k-1)/2}$ for $r\in(0,1)$. Indeed, write $u=G/\|G\|_2$ for $G\sim\mathcal{N}(0,I_k)$ and condition on $S=\sum_{j=2}^k G_j^2$: the event $|u_1|>r$ is $|G_1|>(r/\sqrt{1-r^2})\sqrt{S}$, whose conditional probability is at most $2\exp(-\tfrac{r^2}{2(1-r^2)}S)$; integrating against the $\chi_{k-1}^2$ Laplace transform $\EE[e^{-\lambda S}]=(1+2\lambda)^{-(k-1)/2}$ gives $2(1-r^2)^{(k-1)/2}$. Given $(h_1,\dots,h_{i-1})$ and a fixed center $y$, conditioning further through $h_{j-1}$ for $j\ge i$ can only reduce $\|P_j y\|_2\le\|P_i y\|_2$. Applying the cap bound at $r=t/2$ (with $d^{-4}\le t/2$) and a union bound over all $(Q+1)N^2$ tests ensures that with failure probability below $0.001$, every simulated center $y$ in round $i$ satisfies
\begin{equation}\label{eq:cap-test}
 |\langle h_j,y\rangle|\le t\|P_i y\|_2\qquad\text{for all }j\ge i.
\end{equation}

We also verify that with failure probability below $0.001$ (for large $d$),
\begin{equation}\label{eq:V-op}
 \|V\|_{2\to q}\le C\left(\frac{b_q D_p}{\sqrt{d}}+\sqrt{\frac{N}{d}}\right).
\end{equation}
First consider an unrounded rotation-invariant frame $V_0$. Any Euclidean $1$-Lipschitz function $h:\RR^d\to\RR$ satisfies the Gaussian concentration bound
\begin{equation}\label{eq:gauss-lip}
 \PP\bigl(|h(G)-\EE h(G)|>u\bigr)\le 2\exp(-2u^2/\pi^2).
\end{equation}
Indeed, for an independent copy $G'$ of $G\sim\mathcal{N}(0,I_d)$, Jensen's inequality and symmetry of $(G,G')$ give $\EE[e^{\lambda(h(G)-\EE h(G))}]\le\EE[e^{\lambda(h(G')-h(G))}]$. Smooth approximation by convolution justifies writing $h(G')-h(G)=\int_0^{\pi/2}\langle\nabla h(G\cos v+G'\sin v),-G\sin v+G'\cos v\rangle\,dv$, where at each $v$ the velocity is a standard Gaussian independent of the position; Jensen on the normalized interval $[0,\pi/2]$ gives $\EE[e^{\lambda(h(G')-h(G))}]\le\exp(\lambda^2\pi^2/8)$, and optimizing $\lambda$ yields~\eqref{eq:gauss-lip}. Now apply~\eqref{eq:gauss-lip} to the $1$-Lipschitz function $h(x)=\|x\|_q$ (since $q\ge 2$). Because $(\EE|G_1|^q)^{1/q}\le C\sqrt{q}$ and $\EE\|G\|_\infty\le C\sqrt{\log(2d)}$, we have $\EE\|G\|_q\le C b_q D_p$. Moreover, $\PP(\|G\|_2<\sqrt{d}/2)\le e^{-\Omega(d)}$ by the exponential moment of $-\|G\|_2^2$. Taking a $1/2$-net of the Euclidean unit sphere in $\RR^N$ of size at most $5^N$ (by packing disjoint $1/4$-balls), union-bounding at deviation $C'\sqrt{N}$ for $V_0\theta\stackrel{d}{=}G/\|G\|_2$, and approximating a maximizing $\theta$ proves~\eqref{eq:V-op} for $V_0$. To couple the rounded frame $V$ with $V_0$, after rounding column $i$ apply the plane rotation mapping the unrounded column to the rounded one (fixing $h_1,\dots,h_{i-1}$); each rotation differs from $I$ in operator norm by at most $d^{-4}$, preserves conditional uniformity in the remaining subspace, and changes $V_0$ by at most $N d^{-4}$ in operator norm, transferring~\eqref{eq:V-op} to $V$.

\lead{Objective, unbounded-score exclusion, and curvature}
Define
\[
 y=\sqrt{N}\,d^{\beta-1/2}x,\qquad R=(512 N t)^{-1},\qquad s_i(y)=1-\frac{i}{4N}-h_i^\top y,
\]
\begin{align*}
 W(y)&=\max\left\{\langle v,y\rangle-\tfrac{R^2}{2}\|v\|_2^2:\|v\|_2\le\frac{1}{R},\;|h_j^\top v|\le\frac{1}{64N}\;\forall j\right\},\\
 F(y)&=J_{1/8}\bigl(M_{1/(16N),2}(s(y)),\,W(y)\bigr).
\end{align*}
At $y_*=\sum_{i=1}^N h_i$, $\|y_*\|_2=\sqrt{N}$, so $\|y_*\|_p\le d^{\beta-1/2}\|y_*\|_2=d^{\beta-1/2}\sqrt{N}$ and the corresponding $x_*$ lies in $B_p^d$. We have $s_i(y_*)=-i/(4N)\le 0$ and $W(y_*)\le\sum_{i=1}^N\tfrac{1}{64N}=1/64$, hence $F(y_*)\le 1/64$.

Simulate round $i$ with scores $s_1,\dots,s_i$ and slabs strictly before $i$ in $W$. The relaxed optimizer $v_0$ of $W_0(y)$ is the Euclidean projection of $y/R^2$ onto its constraint set; holding its coordinates along $h_1,\dots,h_{i-1}$ fixed, its orthogonal component in $\operatorname{im}P_i$ is a nonnegative scalar multiple of $P_i y$ of norm at most $1/R$. By~\eqref{eq:cap-test} and $Nt\le 10^{-4}$, $|h_j^\top v_0|\le t/R=512Nt^2\le 1/(512N)<1/(64N)$ for every $j\ge i$, so $W=W_0$ and $\nabla W=\nabla W_0$.

Now distinguish two cases for $W_0(y)$:
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \emph{Case 1 ($W_0(y)<4$):} Testing $v=P_i y/(R\|P_i y\|_2)$ when $P_i y\ne 0$ gives $\|P_i y\|_2/R-1/2\le W_0(y)<4$, hence $\|P_i y\|_2<4.5R$. By~\eqref{eq:cap-test}, $|h_j^\top y|\le 4.5 t R<1/(64N)$ for all $j\ge i$, so $s_i(y)-s_j(y)\ge(1/4-2/64)/N>1/(16N)$ for every $j>i$, and exact exclusion (Lemma~\ref{lem:Mlq}(1)) identifies both $M$ and $\nabla M$.
\item \emph{Case 2 ($W_0(y)\ge 4$):} Because the scores $s_j(y)$ are \emph{unbounded}, we compare them directly with $W_0(y)$. Set $r_0=\|P_i y\|_2/R$; then $W_0(y)\ge\max(4,r_0-1/2)$, whereas for every $j>i$,~\eqref{eq:cap-test} gives $s_j(y)\le 1+t R r_0=1+r_0/(512N)<W_0(y)-1$. If some retained score $s_k(y)$ ($k\le i$) exceeds $W_0(y)-1/2$, then $s_k(y)-s_j(y)>1/2>1/(16N)$, so Lemma~\ref{lem:Mlq}(1) excludes every omitted score $j>i$. Otherwise all scores (retained and omitted) are strictly below $W_0(y)$, so both the true and simulated $M_{\lambda,2}(s)$ lie strictly below $W_0(y)$, whence $J_{1/8}$ equals $W_0(y)$ with identical gradient by Lemma~\ref{lem:Mlq}(4).
\end{itemize}
Thus simulated and true replies agree identically in all cases, and at the final probe $F(y_{\rm out})-F(y_*)>1/2$.

For smoothness in $x$, the linear score map $x\mapsto\sqrt{N}d^{\beta-1/2}V^\top x$ has $\ell_p\to\ell_2$ operator norm $\sqrt{N}d^{\beta-1/2}\|V\|_{2\to q}\le C\sqrt{N}(b_q+\sqrt{N}/D_p)$ by duality and~\eqref{eq:V-op} (noting $d^{\beta-1/2}D_p/\sqrt{d}=1$ and $d^{\beta-1/2}/\sqrt{d}=1/D_p$). The barrier $W$ has dual $\ell_q$-gradient norm at most $\sqrt{N}d^{\beta-1/2}/R$ and derivative Lipschitz constant at most $N d^{2\beta-1}/R^2=C'N^3 U/D_p^2$. By Lemma~\ref{lem:Mlq}(3)--(4), the total smoothness constant in $\|\cdot\|_p$ is at most
\[
 C''\bigl(N^2 b_q^2+N^3 U/D_p^2\bigr).
\]
Replace any frame draw violating~\eqref{eq:V-op} by the identically zero objective (the simulator still uses the original frame without testing for replacement) and divide the remaining objectives by the deterministic curvature bound above. This proves~\eqref{eq:dense-lb}.

Finally, for the simplex $\Delta_m$, define the linear surjection $T:\Delta_m\to B_1^k$ ($k=\lfloor m/2\rfloor$) by $(Tx)_j=x_{2j-1}-x_{2j}$. By the triangle inequality $T(\Delta_m)\subset B_1^k$ and $T$ is $1$-Lipschitz in $\|\cdot\|_1$; conversely, every $z\in B_1^k$ lifts to $x\in\Delta_m$ via $x_{2j-1}=z_{j,+}$, $x_{2j}=z_{j,-}$, adding $(1-\|z\|_1)/2$ to both $x_1$ and $x_2$. Pulling back any $1$-smooth objective on $B_1^k$ along $T$ yields a $1$-smooth objective on $\Delta_m$ with identical optimum, transferring~\eqref{eq:dense-lb} directly to $\Delta_m$.
\end{proof}

\subsection{The Stronger Euclidean High-Accuracy Obstruction}\label{sec:euclid-lb}

The following bound is a parameter consequence of Peng and Wu~\cite[finite-neighborhood theorem, equations (B1)--(B2)]{PWEuc}. We include a complete first-order proof here both for self-containment and because its unsmoothed core function $F$ is reused verbatim in Section~\ref{sec:high-prec}.

\begin{proposition}[Euclidean smooth lower bound for all $\alpha>0$]\label{prop:euclid-lb}
Let $d\ge 4$, $Q\ge 1$, $U=\log(10^5(Q+1)d^3)$, $2\le N\le d/2$, and $16\sqrt{U/d}\le t\le 1/8$. Any randomized algorithm using $N-1$ rounds of at most $Q$ global joint value-and-gradient queries on $B_2^d$ can be forced to incur suboptimality at least
\begin{equation}\label{eq:euclid-lb}
 \frac{t^2 e^{-15 N t}}{2048}.
\end{equation}
In particular, setting $t=\max(16\sqrt{U/d},1/(8N))$ gives depth $\Omega(\eta^{-1/2})$ for $\eta=d^{-\alpha}$ with $0<\alpha<1$, and for fixed polynomial width $Q=d^a$ and fixed $\alpha>1$ yields $\Omega(\sqrt{d\log d})$ rounds.
\end{proposition}

\begin{proof}
Use the finite rounded orthonormal frame $h_1,\dots,h_N$ of Section~\ref{sec:dense-lb}, enforcing the cap bound~\eqref{eq:cap-test} at half threshold $t/2$ (which holds with failure probability below $0.001$ since $t\ge 16\sqrt{U/d}$ and $d^{-4}\le t/4$). Define
\begin{gather*}
 b=1-t,\qquad s=\frac{1-t}{1+3t},\qquad M=\frac{1-t}{1+t},\qquad
 A=\Bigl(4\sum_{j=0}^{N-1}b^{2j}\Bigr)^{-1/2},\\
 a_i=Ab^{i-1},\qquad w_i=s^{i-1},\qquad \tau=a_{N+1}.
\end{gather*}
For each $i\in\{1,\dots,N\}$, set
\[
 W_i(x)=\max\left\{v^\top x+\tau z:\;v=P_i v,\;\|v\|_2^2+z^2\le 1,\;z\ge 0,\;|h_j^\top v|\le t\text{ for all }j\ge i\right\},
\]
and let $F(x)=\max\bigl(\{0\}\cup\{w_i(a_i-h_i^\top x),\,w_i(W_i(x)-a_i):1\le i\le N\}\bigr)$. Then $F$ is globally convex and $1$-Lipschitz in $\|\cdot\|_2$. At $u=\sum_{i=1}^N a_i h_i$, we have $\|u\|_2=1/2$ (by definition of $A$), $a_i-h_i^\top u=0$, and $W_i(u)\le t\sum_{j=i}^N a_j+\tau=a_i$ (because $t\sum_{j=0}^{N-i}b^j+b^{N-i+1}=1$), so $F(u)=0$.

At round $i$, simulate $F$ by keeping only indices $\le i$ and dropping all slabs $|h_j^\top v|\le t$ ($j\ge i$) inside every retained $W_k$ ($k\le i$). Fix a tested center $x_0$ and any point $x$ within Euclidean distance $\rho=t\tau/8$ of $x_0$. Writing $D=(\|P_i x\|_2^2+\tau^2)^{1/2}\ge\tau$, the half-threshold cap bound at $x_0$ and the triangle inequality give
\[
 |h_j^\top x|\le\frac{t}{2}\|P_i x_0\|_2+\rho\le\frac{t}{2}\|P_i x\|_2+\frac{t}{2}\rho+\rho\le tD\qquad\text{for all }j\ge i.
\]
For any retained $W_k$ ($k\le i$), fixing the older components $v_0$ in $\operatorname{span}(h_k,\dots,h_{i-1})$, the remaining maximizer in $\operatorname{im}P_i\times\RR_{\ge 0}$ is $\sqrt{1-\|v_0\|_2^2}\,(P_i x,\tau)/D$, whose pairing with every $h_j$ ($j\ge i$) has magnitude at most $t$. Thus every dropped slab is automatically satisfied throughout $B_2^d(x_0,\rho)$.

Moreover, in units of $w_i a_i$ with $R=D/a_i$, the retained $i$-th pair gives value at least $\max(1-tR,R-1)$, whose minimum is $M=(1-t)/(1+t)$ attained at $R_*=2/(1+t)$. For any omitted index $j=i+k$ ($k\ge 1$), the two terms $w_j(a_j-h_j^\top x)$ and $w_j(W_j(x)-a_j)$ divided by $w_i a_i$ are bounded above by $s^k(b^k+tR)$ and $s^k(R-b^k)$, respectively. Since their slopes in $R$ lie in $[-t,1]$ (between the slopes $-t$ and $1$ of $1-tR$ and $R-1$), it suffices to verify both bounds at $R=R_*$: first, $s^k(b^k+tR_*)\le s(1+tR_*)=M$; second, $s^k(R_*-b^k)\le M\iff R_*-b^k\le s^{-k}M\iff 1-b^k\le (s^{-k}-1)M$, which holds because $(s^{-k}-1)M\ge k(s^{-1}-1)M=4kt/(1+t)\ge 2kt\ge 1-b^k$ (using $t\le 1/8$). Hence the full and simulated functions agree identically on the entire ball $B_2^d(x_0,\rho)$ and are at least $G=MA(bs)^{N-1}$ there.

Now take the global Moreau envelope $F_\mu(x)=\inf_{z\in\RR^d}\{F(z)+\tfrac{1}{2\mu}\|x-z\|_2^2\}$ with $\mu=\min(t\tau/32,G/8)$. The infimum is attained uniquely at $z_x$, with $(x-z_x)/\mu\in\partial F(z_x)$ by testing segments from $z_x$; since $F$ is $1$-Lipschitz, $\|x-z_x\|_2\le\mu\le\rho/4$. The same supporting slope lower-bounds $F_\mu$ at $x$, while fixing $z_x$ gives $F_\mu(x+h)\le F_\mu(x)+\langle(x-z_x)/\mu,h\rangle+\|h\|_2^2/(2\mu)$, proving $F_\mu$ is $1/\mu$-smooth. Because both the true and simulated proximal minimizers at $x_0$ lie in $B_2^d(x_0,\mu)\subset B_2^d(x_0,\rho)$, where the two functions coincide, the Moreau envelopes and their gradients coincide at $x_0$. Finally, $F_\mu(u)=0$ while $F_\mu(x_0)\ge F(x_0)-\mu/2\ge G/2$. Multiplying by $\mu$ gives a $1$-smooth objective with final gap at least $\mu G/2$. Since $t\le 1/8$, we have $A^2\ge(1-b^2)/4\ge t/4$, $b\ge e^{-2t}$, $s\ge e^{-5t}$, and $M\ge 1/2$, whence $\mu G/2\ge t^2 e^{-15Nt}/2048$. For fixed $\alpha>1$ and $Q=d^a$, taking $t=16\sqrt{U/d}$ and $N=\lfloor c_\alpha\sqrt{d\log d}\rfloor$ (with $c_\alpha$ small enough depending on $\alpha$ and $a$) makes $e^{-15Nt}\ge d^{-(\alpha-1)/2}$ and~\eqref{eq:euclid-lb} exceed $2d^{-\alpha}$.
\end{proof}

\section{Posterior Predictions and Reusable Poisson Batches}\label{sec:posterior}

An adaptive choice of a sampling law creates a dependence problem. We will estimate all the relevant expectations in a neighborhood simultaneously, so the updated posterior can select one of them using the same batch. The reduction below also explains why the prior may be chosen on a finite set.

\subsection{The Finite Minimax Game}\label{sec:finite-game}

Fix the target gap $e>0$ first. For a domain of diameter $B>0$, choose a final comparison accuracy $0<\tau\le\min\{e,B^2\}$ and a mesh $0<\delta\le\tau/(16B)$ before constructing any game. Unless specified otherwise take $\tau=\min\{e,B^2\}$. Decrease the mesh further if needed for the intermediate observations below. These choices are uniform over initial gradients and priors.

The only unbounded observation is $l_0=g(o)$ at the initial interior point. Round $l_0$ to $l$ within dual error $\delta$ on a fixed countable grid with Borel tie breaking. Solve the problem for $f(x)+\langle l-l_0,x-o\rangle$, whose gradients we simulate exactly by addition and whose gaps differ by at most $B\delta$. Its residual $F$ is unchanged. Fix $l$ and denote the corrected objective by $f$.

Fix a finite $\delta$-net $\mathcal N\subset\ri K$ covering $K$. At its points round $\nabla F$ to dual error $\delta$ on a finite grid in the dual ball of radius $B$, with fixed tie breaking. For each realizable table $\omega\in\Omega$ retain one $1$-smooth representative $f_\omega$ with $g(o)=l$. The strategy sees only the entries it requests. A lookup at the nearest net point to $x\in K$ takes one interior gradient query and gives $\nabla F(x)$ to dual error $2\delta$. Thus two objectives sharing a table have residual gradients within $4\delta$ on $K$. Integration along a segment between any two points bounds the discrepancy of their value differences by $4B\delta$. Including initial rounding, the gap at any output changes by at most $5B\delta$ between the representative and the original input.

By Section~\ref{sec:conv}, a batch of $N$ equally spaced table lookups along $[o,x]$ estimates $F(x)$ to error at most $B^2/N+2B\delta$. Take $N=\lceil 2B^2/\tau\rceil$ for the final comparison and restore the known linear term exactly. For any finer intermediate precision choose $\delta$ and the corresponding quadrature size by the same bounds before fixing $\Omega$.

For each representative $\omega\in\Omega$, continuity on $K$ ensures attainment of $\min_K f_\omega$, so fix once and for all a global minimizer $u(\omega)\in K_0$. Given any prior distribution $\pi$ over the finite set $\Omega$, posterior probabilities are computed explicitly from $\pi$, the table responses observed to date, and the algorithm's observed internal randomness. Each batch's query locations depend only on the pre-batch history $\mathcal{H}_{\rm before}$, while the posterior update uses the completed batch $\mathcal{H}_{\rm after}$. On zero-probability histories, the strategy defaults to the initial linear minimizer $z_{\rm init}\in K_0$. All algorithmic outputs below either lie in $K_0$ as convex combinations of points in $K_0$, or are replaced by $z_{\rm init}$ whenever they leave the enlarged slab $K_1=\{x\in K:\langle l,x-z_{\rm init}\rangle\le B^2\}$ (outside $K_1$, the tangent inequalities~\eqref{eq:smooth-pair} guarantee $f(x)\ge f(z_{\rm init})$); thus on every execution path, even upon failure, the final suboptimality is bounded by an absolute constant $O(B^2)$.

\begin{lemma}[Finite minimax and expected-error boost]\label{lem:minimax}
Fix $e,\tau,\delta$ and form the tables as above. Suppose that for each rounded $l$ and every prior on its representative list there is a table strategy, within common finite width and horizon bounds, whose prior-averaged probability of gap greater than $e$ is below $0.1$. Then a single randomized strategy has gap at most $e+5B\delta$ with probability at least $0.8$ on every original input. With $O(1+\log_+(B^2/e))$ independent parallel copies and one final comparison batch the expected gap is $O(e)$.
\end{lemma}
\begin{proof}
For a fixed seed only finitely many transcripts are reachable, since the table alphabet, width and horizon are finite. Choices at zero-probability nodes may be completed arbitrarily. Each deterministic strategy defines a failure-probability vector in $[0,1]^\Omega$. If the closure of the convex hull of these vectors missed $(-\infty,0.1]^\Omega$, hyperplane separation would produce a nonzero nonnegative weight vector (hence a prior $\pi$ after normalization) on which every strategy fails with probability strictly exceeding $0.1$, a contradiction. Approximating an intersection point by a finite mixture gives a single randomized strategy with failure probability below $0.2$ uniformly over $\Omega$. The transfer bound above proves the first assertion. Each mixture can be sampled using a uniform variable. Countably many initial choices and finite table tests make the decisions jointly Borel in the seed and the input, using uniform convergence of functions and gradients on $K$ (on compact sets for global probes).

Take $k=1+\lceil\log_+(B^2/e)/\log 5\rceil$ independent copies. On any fixed input the probability that all fail is at most $5^{-k}\le e/B^2$. Otherwise the least estimated value gives representative gap at most $e+2\tau$, hence original gap at most $e+2\tau+5B\delta$. Even on total failure the slab safeguard bounds the gap by $O(B^2)$ since $B\delta\le B^2/16$. Taking expectations proves the claim.
\end{proof}

In the applications below with error scale $r$, the bounds $\EE[Z\ind_{\rm completion}]\le C_*r$ and $\PP(\text{abort})\le0.01$ hold uniformly over priors and all sufficiently fine tables. Thus we may prescribe $e=20C_*r$ before forming the game. Markov's inequality gives failure probability at most $0.06$. We choose the mesh and quadrature to meet all intermediate accuracy requirements, including those for truncated likelihoods. In these applications inverse-polynomial precision suffices. The leading-constant argument in Section~\ref{sec:asym-euclid} specifies its own target and amplification.
\lead{Exact values in place of table queries}
The depth exponents in Theorems~\ref{thm:lp} and~\ref{thm:bodies}
and the matching simplex rate in Theorem~\ref{thm:logsimp} also hold
using only exact interior values at sufficiently large polynomial
width. Here is the transfer, including the unbounded affine term.
At each interior net point and at $o$, use the forward differences
of Section~\ref{sec:conv} with step decreased to give dual error at
most $\delta/16$. Each stencil costs $d+1$ simultaneous values.
Round the estimate at $o$ to within $\delta/2$ to obtain $l$.
For a table entry subtract the two estimated gradients and choose a
nearest point of a fixed $\delta/2$-net of the dual ball of radius $B$.
Its distance to the true residual gradient is at most
$2(\delta/8)+\delta/2<\delta$.

For each table realized by these stencils retain the corrected
representative of one realizing input, using its true $l_0$ in the
correction. This is a choice in defining the game. The strategy needs
only $l$ and the requested entries. The residual comparison above
therefore holds with the same constants, without recovering $l_0$.
For the sequential branches, take arbitrarily accurate stencils after
contracting boundary points into the interior. Propositions~\ref{prop:fw}
and~\ref{prop:seq-acc} allow these errors, including an extra $B\xi$
for initializing Frank--Wolfe with slope error $\xi$.
Sections~\ref{sec:high-acc} and~\ref{sec:fixed-width} handle the
high-accuracy branches directly. The lower oracle already supplies
values. This transfer increases width and gives no comparison at a
prescribed small $Q$.

\subsection{Two Elementary Information Estimates}\label{sec:info}

Let $Z=(Z_1,\dots,Z_m)$ be a nonnegative random vector on the finite prior space with $\EE\|Z\|_1^2\le S^2$ ($S\ge 0$), and let $v_j=\EE[Z\mid\mathcal{H}_j]$ ($j=0,1,\dots,J$) be its martingale of posterior means along a finite filtration (padding stopped histories by holds). With the convention $0/0=0$, define the triangular discrimination
\[
 d_\triangle(w,v)=\sum_{i=1}^m\frac{(w_i-v_i)^2}{w_i+v_i}\qquad(w,v\in\RR_{\ge 0}^m).
\]

\begin{lemma}[Discrimination, running maxima, and clipped changes]\label{lem:info}
For every finite horizon $J$ and every starting history with $\EE[\|Z\|_1^2\mid\mathcal{H}_0]\le S^2$,
\begin{equation}\label{eq:info-bound}
 \EE\Bigl[\sum_{j=0}^{J-1} d_\triangle(v_{j+1},v_j)\Bigm|\mathcal{H}_0\Bigr]
 +\EE\Bigl[\sum_{i=1}^m \max_{0\le j\le J} v_{j,i}\Bigm|\mathcal{H}_0\Bigr]
 \le C S\log(2m),
\end{equation}
where $C>0$ is an absolute constant. Moreover, for any $v,w\in\RR_{\ge 0}^m$, letting $\delta_i=\clip_{[-v_i,v_i]}(w_i-v_i)$ be the coordinatewise clipped increment,
\begin{equation}\label{eq:clip-dtri}
 \sum_{i:v_i>0}\frac{\delta_i^2}{v_i}\le 3\,d_\triangle(w,v),\qquad
 \|w-v-\delta\|_1\le 3\,d_\triangle(w,v).
\end{equation}
\end{lemma}
\begin{proof}
For $S=0$ both assertions are immediate; assume $S>0$. For the first sum in~\eqref{eq:info-bound}, observe that the Bregman divergence of $\phi(s)=s\log s$ satisfies $a\log(a/b)-(a-b)\ge (a-b)^2/[2(a+b)]$ for all $a,b>0$ (by integrating $1/s$ twice and using $1/s\ge 1/(a+b)$ on the segment between $a$ and $b$, extending to $a=0$ by continuity; if $v_{j,i}=0$ then $v_{j+1,i}=0$ almost surely). Taking conditional expectations cancels the linear terms $v_{j+1,i}-v_{j,i}$, telescopes over $j$, and applies Jensen's inequality at the terminal time to yield
\[
 \tfrac{1}{2}\EE\sum_j d_\triangle(v_{j+1},v_j)
 \le\EE\sum_i Z_i\log\frac{Z_i}{S}-\sum_i v_{0,i}\log\frac{v_{0,i}}{S}.
\]
Now $\sum_i z_i\log(z_i/S)\le\|z\|_1\log(\|z\|_1/S)\le\|z\|_1^2/S$, whose expectation is at most $S$, while by convexity of $s\mapsto s\log s$, $\sum_i v_{0,i}\log(v_{0,i}/S)\ge\|v_0\|_1\log(\|v_0\|_1/(mS))\ge -S\log(2m)-S/e$. This gives $O(S\log(2m))$.

For the running maxima, let $M_i^*=\max_{0\le j\le J}v_{j,i}$. Stopping at the first crossing of $a>0$ gives Doob's maximal inequality $a\PP(M_i^*\ge a)\le\EE[Z_i\ind_{M_i^*\ge a}]$, which implies both $\sum_i\PP(M_i^*\ge a)\le\EE\|Z\|_1/a\le S/a$ and (upon integrating $2a$ against Doob's bound and applying Cauchy--Schwarz) $\EE[(M_i^*)^2]\le 4\EE[Z_i^2]$, hence $\sum_i\PP(M_i^*\ge a)\le 4\EE\|Z\|_2^2/a^2\le 4S^2/a^2$. Integrating $\sum_i\PP(M_i^*\ge a)$ over $(0,S/m)$, $(S/m,S)$, and $(S,\infty)$ using the respective upper bounds $m$, $S/a$, and $4S^2/a^2$ yields $\EE\sum_i M_i^*\le S+S\log m+4S$, proving~\eqref{eq:info-bound}.

Finally, for~\eqref{eq:clip-dtri}: if $w_i\le 2v_i$ then $\delta_i=w_i-v_i$, $w_i+v_i\le 3v_i$, so $\delta_i^2/v_i\le 3(w_i-v_i)^2/(w_i+v_i)$ and $w_i-v_i-\delta_i=0$; if $w_i>2v_i$ then $\delta_i=v_i<w_i-v_i$ and $w_i+v_i<3(w_i-v_i)$, so both $\delta_i^2/v_i=v_i<w_i-v_i$ and $|w_i-v_i-\delta_i|=w_i-2v_i<w_i-v_i<3(w_i-v_i)^2/(w_i+v_i)$. Summing over $i$ proves~\eqref{eq:clip-dtri}. Triangular discrimination is used for nonnegative variables. In Section~\ref{sec:fixed-p} signed means will instead be measured by a power-function remainder.
\end{proof}

\subsection{One Batch for a Continuum of Poisson Laws}\label{sec:poisson-batch}

Let $P_\nu$ denote the law of a vector of independent Poisson random variables with mean vector $\nu=(\nu_1,\dots,\nu_m)\in\RR_{\ge 0}^m$. For any $\nu'\in\RR_{\ge 0}^m$ satisfying $\nu'_i=0$ whenever $\nu_i=0$, the likelihood ratio $R=dP_{\nu'}/dP_\nu$ has exact second moment
\begin{equation}\label{eq:pois-chi2}
 \EE_\nu[R^2]=\exp\!\left(\sum_{i:\nu_i>0}\frac{(\nu'_i-\nu_i)^2}{\nu_i}\right),
\end{equation}
verified immediately by summing $\sum_{k=0}^\infty e^{-\nu_i}(\nu_i^k/k!)e^{-2(\nu'_i-\nu_i)}(\nu'_i/\nu_i)^{2k}=\exp((\nu'_i-\nu_i)^2/\nu_i)$ coordinatewise (including $\nu'_i=0$). We also repeatedly use the Poisson shift (Stein) identity
\begin{equation}\label{eq:pois-stein}
 \EE[P\,b(P)]=\lambda\,\EE[b(P+1)]\qquad\text{for }P\sim\Pois(\lambda),
\end{equation}
and the fact that adding an independent Poisson increment adds the means.

\begin{lemma}[Uniform posterior importance sampling in one batch]\label{lem:uniform-is}
Fix a base mean vector $\nu\in\RR_{\ge 0}^m$ and an admissible set $\mathcal{V}\subset\RR_{\ge 0}^m$ of target mean vectors $\nu'$ such that $\nu'_i=0$ whenever $\nu_i=0$, $\|\nu'\|_1\le\Lambda$, and $\EE_\nu[(dP_{\nu'}/dP_\nu)^2]\le\rho^2$. Suppose we observe $r$ bounded scalar functions $h_1,\dots,h_r$ of the count vector (with $|h_s|\le B_0$, evaluated up to deterministic error $\zeta$ at each sample). Then for any target accuracy $\xi>0$ and failure probability $\beta\in(0,1)$, a single batch of
\[
 k=O\!\left(\frac{B_0^4\rho^4}{\xi^4}\left(m\log\!\left(2+\frac{\Lambda B_0}{\xi}\right)+\log\!\left(\frac{2r}{\beta}\right)\right)\right)
\]
independent samples from $P_\nu$ suffices (provided $\zeta\le c\xi^2/(B_0\rho^2)$) to produce history-measurable estimates $\widehat{h}_s(\nu')$ satisfying $|\widehat{h}_s(\nu')-\EE_{\nu'}h_s|\le\xi$ simultaneously for all $s\in\{1,\dots,r\}$ and all $\nu'\in\mathcal{V}$ with probability at least $1-\beta$, conditional on any pre-batch history.
\end{lemma}
\begin{proof}
Cover $\mathcal{V}$ in $\ell_1$ at mesh $\delta_0=\xi/(8B_0)$ by retaining one admissible point in each occupied cell of a coordinate grid of spacing $\delta_0/m$; the number of nonnegative integer grid cells with coordinate sum at most $\lceil\Lambda m/\delta_0\rceil$ is $\binom{m+\lceil\Lambda m/\delta_0\rceil}{m}$, whose logarithm is $O(m\log(2+\Lambda B_0/\xi))$ even for arbitrarily small $\Lambda$ (never needing efficient enumeration). Two Poisson vectors with means $\nu',\tilde\nu'$ can be coupled by adding independent Poisson increments to their coordinatewise minimum, so their total variation distance is at most $\|\nu'-\tilde\nu'\|_1\le\delta_0$, controlling interpolation error by $2B_0\delta_0\le\xi/4$. At each net point $\tilde\nu$, truncate the likelihood ratio $R=dP_{\tilde\nu}/dP_\nu$ at level $M=4B_0\rho^2/\xi$, giving bias at most $B_0\EE_\nu[R\ind_{R>M}]\le B_0\EE_\nu[R^2]/M\le\xi/4$. Deterministic evaluation error $\zeta$ perturbs the truncated estimator by at most $M\zeta\le\xi/4$. Finally, for variables bounded in $[-B_0 M,B_0 M]$, Hoeffding's inequality (obtained via the tilted variance bound $\le(B_0 M)^2$ on the cumulant generating function) gives error probability at most $2\exp(-k\xi^2/(32 B_0^2 M^2))$ for deviation $\xi/4$; choosing $k$ as stated and taking a union bound over all $r$ functions and all net points completes the proof.
\end{proof}

For a random representative, first condition on it as well as on the
pre-batch history. This fixes the functions being estimated, while the
fresh counts still have law $P_\nu$. Average the uniform failure bound
over the conditional distribution of the representative.
Uniformity conditional on the pre-batch history permits the updated posterior to select $\nu'\in\mathcal V$ after all replies arrive. The sample size in Lemma~\ref{lem:uniform-is} is polynomial in $m,T$ if $B_0,\rho^2,\xi^{-1},\Lambda$ and $\log(2r/\beta)$ are polynomially bounded. For polynomial query width we also require polynomial cost per sample to attain $\zeta\le c\xi^2/(B_0\rho^2)$. When the total base rate is polynomially bounded, the Poisson exponential moment permits a polynomial count cutoff with arbitrarily small inverse-polynomial failure probability. Clip residual estimates to their known bounds on every path, so a failed estimate costs at most $2B_0$ per scalar. Restore affine terms exactly.

\section{The Simplex and \texorpdfstring{$\ell_1$}{l1}-Ball Upper Bound: \texorpdfstring{$T^{-3}$}{Cubic} Rate}\label{sec:simplex}

Let $K=\Delta_m$ with its $\ell_1$ norm. For $m\ge2$ the diameter is two. The upper bounds also apply to the convex hull of $m$ known atoms of diameter $B$. On zero-sum displacements the map from weights to mixtures has norm at most $B/2$, by separating positive and negative masses. Pullback multiplies smoothness by at most $B^2/4$. A strictly positive mixture lies in the relative interior, since any supporting equality there holds on all atoms. Thus each interior gradient of the pullback takes one interior gradient of the original objective by the chain rule. The signed standard basis gives $B_1^d$ with $m=2d$.

\begin{theorem}[Simplex and $\ell_1$ ball]\label{thm:simplex-ub}
On $\Delta_m$, and on $B_1^d$ with $m=2d$, $O(T)$ rounds of width polynomial in $m,T$ using only interior gradients suffice for both criteria at error
\begin{equation}\label{eq:simplex-rate}
 O(\log(2mT)/T^3),\qquad T\ge2.
\end{equation}
\end{theorem}
A posterior weight can grow from an arbitrarily small value to order $1/T$ in one batch. To handle such changes we reserve part of each coordinate's mass for larger Poisson jumps. This lets us estimate the effect of inserting a few extra labels, even when estimating a change of the entire Poisson mean would be too costly.

\subsection{The Perspective and Its Prices}\label{sec:persp}

Remove the known affine part $f(o)+\langle l,\cdot-o\rangle$ as in Section~\ref{sec:conv} to obtain the residual $F:\Delta_m\to[0,2]$ with intrinsic gradient of dual norm at most two. For an ambient representative subtract the midpoint of its largest and smallest entries. This realizes the dual norm, since a zero-sum unit vector is half the difference of two probability vectors. All pairings below use zero-sum displacements. On the nonnegative orthant $\RR_{\ge 0}^m$, define the perspective
\[
 H(Y)=|Y|\,F(Y/|Y|)\quad(Y\ne 0),\qquad H(0)=0,\qquad |Y|=\sum_{i=1}^m Y_i.
\]
Convexity of $H$ follows by weighting endpoints in proportion to their $\ell_1$ mass. For $Y\ne 0$ write $z=Y/|Y|\in\Delta_m$ and define the supporting slope vector $g(Y)\in\RR^m$ by
\[
 g_i(Y)=F(z)+\langle\nabla F(z),e_i-z\rangle\qquad(i=1,\dots,m),
\]
taking $g(0)=0$ at $Y=0$ (which supports $H$ at the apex since $F\ge 0$ everywhere on $\Delta_m$, whereas an arbitrary constant-shifted simplex gradient representative need not). Then $g(Y)\cdot Y=H(Y)$ and $g(Y)\cdot u\le F(u)$ for every $u\in\Delta_m$. Moreover, $\|g(Y)\|_\infty\le C_0$ for an absolute constant $C_0$, and for every $Y,D\in\RR_{\ge 0}^m$ with $Y\ne 0$,
\begin{equation}\label{eq:persp-lip}
 \|g(Y+D)-g(Y)\|_\infty\le C\min\!\left(1,\frac{|D|}{|Y|}\right),
\end{equation}
because $\| (Y+D)/|Y+D|-Y/|Y| \|_1\le 2|D|/|Y|$ and both $F$ and $\nabla F$ are $O(1)$-Lipschitz on $\Delta_m$ (intrinsic gradients suffice since all arguments of $\nabla F$ are zero-sum differences). Normalize $f$ upfront by subtracting the constant $f(o)-l\cdot o$ (which leaves all suboptimality gaps unchanged), so that $f(z)=F(z)+l\cdot z$ on $\Delta_m$, and restore the known linear part by setting $H_l(Y)=H(Y)+l\cdot Y=|Y|\,f(Y/|Y|)$ (with $H_l(0)=0$), which contributes its exact linear term to every expectation, including at $Y=0$.

For positive jump sizes $a=(a_1,\dots,a_m)\in\RR_{>0}^m$ and mean vector $C\in\RR_{\ge 0}^m$, let $P_a(C)$ denote the random vector with independent coordinates $a_i\Pois(C_i/a_i)$, and set $\Phi_a(C)=\EE[H_l(P_a(C))]$.

\begin{lemma}[Poisson mass lower tail and jump-size change cost]\label{lem:jump-cost}
Let $C\in\RR_{\ge 0}^m$ have total mass $A_0=|C|>0$, and let $a,a'\in(0,B_0]^m$ be two jump-size vectors. Then for absolute constants $c,C_1>0$,
\begin{equation}\label{eq:pois-tail}
 \PP\bigl(|P_a(C)|\le A_0/2\bigr)\le e^{-c A_0/B_0},
\end{equation}
and
\begin{equation}\label{eq:jump-change}
 \Phi_{a'}(C)-\Phi_a(C)\le\frac{C_1}{A_0}\sum_{i=1}^m C_i(a'_i-a_i)_+ + C_1 e^{-c A_0/B_0}\sum_{i=1}^m C_i\log_+\!\left(\frac{a'_i}{a_i}\right).
\end{equation}
\end{lemma}
\begin{proof}
For~\eqref{eq:pois-tail}, exponential Markov at $-\theta=-1/B_0$ gives
\begin{align*}
 \PP\bigl(|P_a(C)|\le A_0/2\bigr)
 &\le e^{A_0/(2B_0)}\prod_{i=1}^m \exp\!\left(\frac{C_i}{a_i}(e^{-a_i/B_0}-1)\right)\\
 &\le\exp\!\left(\frac{A_0}{2B_0}-(1-e^{-1})\frac{A_0}{B_0}\right)=e^{-c A_0/B_0},
\end{align*}
using $1-e^{-x}\ge(1-e^{-1})x$ on $[0,1]$ and $a_i/B_0\le 1$, with $c=\tfrac{1}{2}-e^{-1}>0.13$.

For~\eqref{eq:jump-change}, vary one coordinate $a_i$ at a time (if $a'_i\le a_i$, convexity implies the derivative is nonnegative so decreasing $a_i$ only decreases $\Phi_a(C)$). Differentiating the convergent Poisson series with respect to $a_i$ and applying the shift identity~\eqref{eq:pois-stein} yields, with $Y=P_a(C)$,
\begin{equation}\label{eq:dPhi-da}
 \frac{\partial\Phi_a(C)}{\partial a_i}=\frac{C_i}{a_i}\,\EE\!\left[g_i(Y+a_i e_i)-\frac{H(Y+a_i e_i)-H(Y)}{a_i}\right].
\end{equation}
Here the $k_i=0$ term at $Y_i=0$ contributes zero displacement and causes no differentiation singularity; absolute local convergence of the differentiated series follows from bounded slopes and the Poisson exponential moment. By convexity of $H$, the bracket in~\eqref{eq:dPhi-da} is nonnegative and at most $g_i(Y+a_i e_i)-g_i(Y)$. On the event $|Y|\ge A_0/2$,~\eqref{eq:persp-lip} bounds this bracket by $2C a_i/A_0$; on $|Y|<A_0/2$, it is bounded by $2C_0$, which by~\eqref{eq:pois-tail} contributes at most $2C_0 e^{-c A_0/B_0}$. Hence $\partial\Phi_a(C)/\partial a_i\le C_1 C_i/A_0 + C_1 (C_i/a_i) e^{-c A_0/B_0}$. Integrating from $a_i$ to $a'_i$ (when $a'_i>a_i$) across intermediate jumps bounded by $B_0$ gives~\eqref{eq:jump-change}.
\end{proof}

\subsection{Scales and two jump sizes}\label{sec:simplex-trial}
Round $T$ up to a power of two and fix the target $e=C_{\rm s}\log(2mT)/T^3$ with a sufficiently large absolute $C_{\rm s}$. Use Section~\ref{sec:finite-game} with diameter two and the precision specified in Section~\ref{sec:simplex-accept}. For an arbitrary prior let $u$ be the random optimizer and $p,p'$ its posterior means before and after a trial. Write $B=\log(2mT)$ and $D(p',p)=\sum_i d(p'_i,p_i)$, where $d(z,v)=z\log(z/v)-z+v$ with the usual limiting convention. Zero conditional means remain zero almost surely. The expected sum of $D$ up to any bounded stop is at most $\log m$, by the entropy telescoping in Lemma~\ref{lem:info}.

At successive scales $t=1,2,4,\ldots,T$ put $h=1/t$. Start at $C=tx$ for the preceding output $x$, initially the linear minimizer. Seek $31t$ acceptances, each adding $p'$ to $C$, and pass $C/(32t)$ to the next scale. Reject if $D(p',p)>Bh$, retaining the information. The expected number of rejections is at most $T$, so capping at a sufficiently large constant times $T$ total trials gives abort probability below $.01$. Return the linear minimizer on abort.

At scale entry store $M_i=\max(p_i,1/m)$. Before each trial replace $M_i$ by the current $\max(p_i,1/m)$ if the latter lies outside $[M_i/2,2M_i]$. Thus $p_i\le2M_i$ and $M_i\le2\max(p_i,1/m)$. Conditional on entry the expected sum of all positive increases of the $M_i$ is $O(B)$. Indeed sample coordinate $i$ at its bounded reset times, appending the scale end. Its posterior is still a martingale by iterated conditioning. An upward reset from a probability $v$ at the last reset to $z$ has $z>2v$, so $d(z,v)\ge(\log 2-1/2)z$. Telescoping the stopped entropy remainders separately and then summing over coordinates costs at most $\log m$.

For current $C,M$ use independent components with
\begin{equation}\label{eq:two-jump}
 Y_{0i}=h\,\Pois(\beta_i/h)+a_i\,\Pois((C_i-\beta_i)/a_i),\quad
 \beta_i=\min(C_i,M_i),\quad a_i=h\min(1,M_i/C_i),
\end{equation}
taking $a_i=h$ at $C_i=0$. The potential is $\EE H_l(Y_0)$. The jumps lie in $[h/(32mt),h]$ and $t\le|C|\le32t$, so $\PP(|Y_0|<t/2)\le e^{-ct^2}$ by~\eqref{eq:pois-tail} applied to the split counts. The batch samples these two counts per coordinate with $p_i$ added to the mass of the second component. Query the normalized vector through the interior table, estimating $g$ by gradient and residual quadrature, with $g(0)=0$. All expectations in a trial comparison use fresh mathematical copies at the fixed objective and parameters.

On acceptance freeze $\beta,a$ while adding $p'$ to the second masses, obtaining a vector $Z$. The total expected cost of resetting the laws between successive acceptances, including initialization from the noiseless point, is $O(B/t^2)$ per scale. To see this, recomputing~\eqref{eq:two-jump} after increasing $C$ at fixed $M$ can only lower jumps, since $\beta_i$ increases only when the old $a_i=h$. Decreasing $M$ also only lowers jumps. Increasing $M_i$ by $\Delta$ moves at most $\Delta$ mass to jump $h$ and $C_i(\Delta a_i)_+\le h\Delta$. Split off the reassigned mass and apply~\eqref{eq:jump-change} componentwise, allowing repeated labels. Compare only successive acceptances. The positive differences are paid by the reset estimate even across rejections, at cost $O(hB/t)$, and the tail terms cost $O(t^2 e^{-ct^2}\log(32mt))=O(B/t^2)$. For initialization, the sum of masses times jumps is at most $2h\sum M_i\le8h$. In general for independent jumps of sizes $a_j$ and masses $c_j$ in $V$, possibly with a separate independent nonnegative base $Y$, if $\PP(|Y+V|<t/2)\le e^{-ct^2}$, then
\begin{equation}\label{eq:init-pois}
 \EE[H_l(Y+V)-H_l(Y+\EE V)]
 \le\EE[g(Y+V)\cdot(V-\EE V)]
 \le C'\sum_j c_j(a_j/t+e^{-ct^2}).
\end{equation}
Use the tangent at $Y+V$, the shift~\eqref{eq:pois-stein} and~\eqref{eq:persp-lip}. This proves the initialization estimate with $Y=0$.

\subsection{Measuring the effect of a rare increase}\label{sec:simplex-accept}
On acceptance put $w_i=\min(p'_i,2p_i)$, $r=p'-w$ and $X=Y_0+I$ where $I_i=a_i\Pois(w_i/a_i)$ are independent increments. Only the second counts change. Since $M_i\ge p_i/2$, we have $a_i(C_i-\beta_i+p_i)\ge hp_i/2$. By~\eqref{eq:pois-chi2}, \eqref{eq:clip-dtri} and $d_\triangle(p',p)\le2D(p',p)$, the likelihood ratio $R_X$ of the count law for $X$ relative to the sampled counts satisfies
\[
 \log\EE R_X^2
 =\sum_{i:p_i>0}\frac{(w_i-p_i)^2}{a_i(C_i-\beta_i+p_i)}
 \le\frac{2}{h}\sum_{i:p_i>0}\frac{(w_i-p_i)^2}{p_i}
 \le\frac{12}{h}D(p',p)\le12B .
\]
Coordinates with $p_i=0$ have unchanged rates.

Group coordinates with $r_i>0$ by $b\le\log(p'_i/p_i)<2b$, $b=2^j\log 2$ for $j\ge0$. In a group $G$ let $R=\sum_{i\in G}r_i$ and $k=R/h$. Since $z\log(z/v)\le4d(z,v)$ at $z>2v$ (divide by $z$ and differentiate),
\[
 \sum_G b k\le4B,\qquad \sum_G k=O(B),\qquad |r_0|^2=O(h^2 B),
\]
where $r_0$ is $r$ restricted to groups with $k<1$. For the last estimate there are $O(\log(2+B))$ groups with $b\le B$, and the rest have total $k\le4$.

For each group with $k\ge1$, split off independent counts $V_i$ of jump $h$ and count mean $\nu_i=\min(p_i,r_i)/(2h)$. Use the first component of~\eqref{eq:two-jump} if $C_i>M_i$, otherwise use $I_i$ since $a_i=h$, $w_i=2p_i$. Their total $N$ is Poisson with mean $\mu\le k/2$. Let $\gamma=\PP(N\le4k)$, so $1-\gamma\le e^{-3k}$ by the exponential moment at one. If $N>4k$ insert nothing. Otherwise round $k/\gamma$ randomly between its two adjacent integers with this mean and add that many independent labels of mass $h$, with probabilities $\rho_i=r_i/R$. The inserted vector $D_G$ has expectation $r|_G$ and at most $3k$ labels. Do this independently over groups and put $Y=X+\sum_{k\ge1}D_G$, where the sum ranges over the large groups.

The modified count law is pointwise dominated by $\exp(O(B))$ times the law for $X$. For $j$ inserted labels and resulting counts $z$ the ratio, ignoring the cutoff for an upper bound, is at most
\[
 \sum_{i_1,\ldots,i_j}\left(\prod_{a=1}^j\rho_{i_a}\right)
       \prod_i\frac{(z_i)_{\alpha_i}}{\nu_i^{\alpha_i}}
 \le\left(\sum_i\rho_i z_i/\nu_i\right)^j,
\]
by dividing Poisson probabilities, with multiplicities $\alpha_i$ and falling factorials. For an actual insertion $\sum z_i\le7k$ and $\rho_i/\nu_i\le2e^{2b}/k$. Thus the ratio per group is at most $1+(14e^{2b})^{3k}$ including no insertion. Multiply and use $\sum b k\le4B$. Summing probabilities preserves domination on recombining the split counts. The second likelihood moment relative to the trial law is therefore bounded by $\exp(O(B))=\exp(O(\log(2mT)))$, since pointwise domination enters squared.

For $\bar g=\EE g(Y)$ use the proof of Lemma~\ref{lem:uniform-is} with $2m$ count coordinates, $r=m$ slopes, $B_0=C_0$, $\xi=\beta=(2mT)^{-40}$ and $\rho^2=(2mT)^{C_2}$ for an absolute $C_2$ large enough for the preceding bound. The sampled and target Poisson rates before insertions have total at most $\Lambda=32mt^2(32t+1)$ by the minimum jump size. Splitting preserves this total. Before forming the game take $\zeta=c\xi^2/(C_0\rho^2)$, $\delta=\min\{\tau/32,\zeta/16\}$ and $N_{\rm quad}=\lceil8/\zeta\rceil$ quadrature intervals per sample. At diameter two the error in each slope is at most $4/N_{\rm quad}+8\delta\le\zeta$.

For the additional insertion parameters, record group membership only for large groups ($O(\log(2+B))$ possible indices), integer cutoffs and insertion counts ($O(B)$). For each choice mesh the split Poisson means, label probabilities and rounding probabilities in $\ell_1$. Common Poisson increments and coupling at most $O(B)$ label and rounding draws give total variation error at most $\xi/(8C_0)$ at mesh $c'\xi/(C_0(1+B))$ for small absolute $c'$. Retain one admissible law per occupied cell. There are polynomially many parameters of polynomial range, so the log cardinality is polynomial. Truncation and concentration thus give simultaneous accuracy $\xi$ at failure probability $\beta$ with polynomial query width, even for arbitrarily small positive posterior weights.

\subsection{Cost of the insertions}\label{sec:simplex-sum}
For $A=Y$ or $X+r$ we first show
\begin{equation}\label{eq:insert-cost}
 |\EE[g(A)\cdot(D_G-r|_G)]|\le C k(h^2/t+h e^{-ct^2}).
\end{equation}
Condition on the original counts and other insertions. Given the inserted number $J$, center each independent label about its mean. For $A=Y$ subtract the slope with that label removed, which is independent of the label. The slope change is $O(h/t)$ off $|Y_0|<t/2$ by~\eqref{eq:persp-lip}, and the centered label has norm at most $2h$. At $X+r$ there is no label dependence. Replacing $J$ in the mean pairing by $m(N)=k\ind_{N\le4k}/\gamma$ costs $O(h(h/t+e^{-ct^2}))$ by coupling the two possible counts with common initial labels. Finally subtract the slope obtained by deleting $hV$ for this group and $D_G$ if present. The remaining argument is independent of $N$. The slope difference off the same tail is $O(h(N+3k)/t)$, by~\eqref{eq:persp-lip} if at most half the mass was removed and boundedness otherwise. Now $|m(N)-k|\le2k$ and
\[
 \EE[(N+3k)|m(N)-k|]\le C k^2 e^{-c'k}\le C' k
\]
by the cutoff tail and $\EE[N\ind_{N>4k}]=\mu\PP(N>4k-1)$. This proves~\eqref{eq:insert-cost}, allowing constants in tail exponents to decrease.

For the original increment $I$, the shift identity on each split count gives
\[
 |\EE[g(Y)\cdot(I-w)]|\le C\sum_i w_i(a_i/t+e^{-ct^2}).
\]
Indeed adding a count changes the argument by $a_i e_i$ unless it also switches a cutoff. This can occur only for a split part of $I_i$ with $a_i=h$ and $N=\lfloor4k\rfloor$, of probability $O(e^{-c'k})$. Coupling the same label and rounding randomness, the extra slope change off the tail is at most $Ckh/t$, and both arguments contain $Y_0$. Multiply by the component masses and sum.

The law of $Z$ is $X$ plus independent jumps of masses $r_i$ and sizes $a_i$. Replacing those jumps by their means in the upper estimate costs $O(h|r|/t+e^{-ct^2})$ by~\eqref{eq:init-pois}. Compare $H_l(X+r)$ with $H_l(Y+r_0)$ by support at $X+r$ and~\eqref{eq:insert-cost}. From $Y$ to $Y+r_0$ integrate~\eqref{eq:persp-lip} at cost $O(|r_0|^2/t+e^{-ct^2})$ beyond the tangent. Compare $H_l(Y)$ with $H_l(Y_0)$ by support at $Y$ using the two centered estimates. The means add to $p'$, giving
\[
 \EE[H_l(Z)-H_l(Y_0)]\le(l+\bar g)\cdot p'
 +O\left(t^{-1}\sum_i a_iw_i+h^2B/t+(1+B)e^{-ct^2}\right).
\]

The expected sum of $\sum_i a_iw_i$ over acceptances in a scale is $O(hB)$. If $p'_i<p_i/2$ charge $hp'_i\le C h d(p'_i,p_i)$ to entropy. Otherwise $M_i\le4\max(p'_i,1/m)$, so
\[
 a_iw_i\le C h(p'_i+1/m)\frac{p'_i}{C_i+p'_i+1/m}
\]
by splitting at $C_i=p'_i+1/m$. Sum this nonnegative bound over all coordinates and acceptances. In expectation replace $p'_i$ in the first factor by $u_i$ since the fraction and acceptance are observable. For fixed $i$ the fractions sum pathwise to at most $\log(1+32mt)$ by integrating $1/(x+1/m)$ over the increments of $C_i$. Now $\sum_i(u_i+1/m)=2$.

For clarity, let $\mathcal H^-$ and $\mathcal H^+$ be the histories
before and after this trial, $E$ its acceptance event, and
$\widehat g$ the observable estimate of $\bar g$. Then
\[
 \EE[\ind_E\langle\widehat g,p'-u\rangle\mid\mathcal H^-]
 =\EE[\ind_E\langle\widehat g,p'-\EE[u\mid\mathcal H^+]\rangle
       \mid\mathcal H^-]=0.
\]
This uses the complete transcript, including rejected trials. The
event that a numerical estimate is accurate can depend on $u$, so
we charge its complement by clipping, without conditioning this
identity on accuracy.

For the leading term replace $\bar g$ by its bounded observable estimate. In expectation with the acceptance indicator, $p'$ can then be replaced by $u$, and restoring $\bar g$ gives $(l+\bar g)\cdot u\le f(u)$. The total error from both replacements is negligible by the trial cap, since $l$ is exact. Subtract the optimum times the mass from the potential. The total expected cost per scale conditional on entry is $O(B/t^2)$ including law changes. Jensen gives nonnegative excess on every stopped path and at least $32t$ times the output gap on completion. Thus the expected gap with the completion indicator is at most $1/32$ times the entering gap with its entry indicator plus $O(B/t^3)$. The geometric sum has ratio $8/32$. Markov's inequality, the abort bound and Lemma~\ref{lem:minimax} prove Theorem~\ref{thm:simplex-ub}. \qed

\section{Feasible Sampling on \texorpdfstring{$1<p\le 2$}{1 < p <= 2}}\label{sec:small-p}

The enclosing $\ell_1$ ball around $B_p^d$ has radius $D_p=d^{1-1/p}$, suggesting a parallel smooth error rate of order $D_p^2/T^3$. Because the vertices $\pm D_p e_i$ of this larger ball lie outside $B_p^d$ for $d>1$ and $p>1$, we construct a second posterior-prediction method using symmetric Poisson differences whose radial excursions stay strictly inside $B_p^d$ by exploiting the radial slack $1-\|c\|_p$ of the posterior mean.

\begin{theorem}[Feasible parallel rate on $B_p^d$ for $1<p\le 2$]\label{thm:small-p}
Let $1<p\le 2$, $\kappa=p-1$, $D_p=d^{1-1/p}$, and $T\ge 2$, and set $\ell=\log(2dT)$. In the parallel query-depth model with exact interior gradient queries inside $B_p^d$ and batch width $Q=\poly(d,T)$, there exists a randomized algorithm using $O(T\ell^4)$ adaptive rounds that achieves suboptimality
\[
 O\!\left(\frac{\ell^8 D_p^2}{\kappa^3 T^3}\right)
\]
under both the probability-$2/3$ and expected-error criteria (with an absolute implied constant; in Section~\ref{sec:uniform-p} we remove all $1/\kappa$ blow-up as $p\to 1^+$).
\end{theorem}

Throughout this section write $D=D_p=d^{1-1/p}$, $h=1/T$, and $\ell=\log(2dT)$. We may assume $D^2\le T$, since otherwise sequential acceleration with interior queries at perturbation $\xi\le T^{-4}$ (Proposition~\ref{prop:seq-acc}) already gives $O(\kappa^{-1}T^{-2})+4T^{-4}\le O(\kappa^{-1}D^2/T^3)$ in $T$ rounds. We may also assume
\begin{equation}\label{eq:small-p-T}
 B=C_0\ell^3,\qquad T\ge 2^{32} B^2\ell^2/\kappa^2,
\end{equation}
where $C_0$ is a sufficiently large absolute constant; if~\eqref{eq:small-p-T} fails, then $T=O(\kappa^{-2}\ell^8)$, so $T$ steps of Proposition~\ref{prop:seq-acc} (with interior perturbation $\xi\le T^{-4}$) already achieve $O(\kappa^{-1}T^{-2})+4T^{-4}=O(\kappa^{-3}\ell^8/T^3)\le O(\kappa^{-3}\ell^8 D^2/T^3)$.

\subsection{Epochs and Stopping}\label{sec:small-p-epochs}

Fix $e=C\ell^8D^2/(\kappa^3T^3)$ and form the table of Section~\ref{sec:finite-game} at precision sufficient for the batch estimates below and gradient error at most $T^{-4}$. Take an arbitrary prior. At the start of an epoch, let $c=\EE[u\mid\text{entry}]\in B_p^d$ be the posterior mean of the fixed optimizer $u\in B_p^d$, and let $1-\|c\|_p$ be its radial slack. By the $\kappa$-strong convexity of $\tfrac{1}{2}\|\cdot\|_p^2$ (Proposition~\ref{prop:seq-acc}) and $\|u\|_p\le 1$,
\[
 \tfrac{1}{2}\|u\|_p^2\ge\tfrac{1}{2}\|c\|_p^2+\langle\nabla(\tfrac{1}{2}\|\cdot\|_p^2)(c),u-c\rangle+\tfrac{\kappa}{2}\|u-c\|_p^2;
\]
taking conditional expectations given the entry history kills the linear term and yields
\begin{equation}\label{eq:slack-disp}
 \EE\bigl[\|u-c\|_p^2\bigm|\text{entry}\bigr]\le\frac{1-\|c\|_p^2}{\kappa}\le\frac{2(1-\|c\|_p)}{\kappa}.
\end{equation}
If $1-\|c\|_p\le 2/T$, terminate the algorithm by running $T$ sequential accelerated steps centered at $c_0=c$ using interior gradient queries with perturbation $\xi\le T^{-4}$ (Proposition~\ref{prop:seq-acc}): by~\eqref{eq:slack-disp} and the additive $2\diam(K)\xi=4\xi\le 4T^{-4}$ bound for interior queries on $K=B_p^d$ (of diameter~$2$), the conditional expected error is $O\bigl(\EE[\|u-c\|_p^2\mid\text{entry}]/(\kappa T^2)\bigr)+4T^{-4}=O(\kappa^{-2}T^{-3})$.

Otherwise $1-\|c\|_p>2/T$. Put $s=(1-\|c\|_p)/2>1/T$ and
\[
 S=4D\sqrt{\frac{s}{\kappa}},\qquad Z=\bigl((u-c)_+,(c-u)_+\bigr)\in\RR_{\ge 0}^{2d}.
\]
Because $\|x\|_1\le D\|x\|_p$ and $\|Z\|_1=\|u-c\|_1$,~\eqref{eq:slack-disp} gives $\EE[\|Z\|_1^2\mid\text{entry}]\le D^2(2(2s)/\kappa)\le S^2$. Initialize $x=c$. During the epoch write $v=\EE[Z\mid\mathcal{H}]=(v^+,v^-)\in\RR_{\ge 0}^{2d}$, so that the current posterior mean of $u$ is $p_0=c+v^+-v^-$. Track the coordinatewise running maximum $M_i$ of $v_i^++v_i^-$, floored at $S/d$. Abort the run as a failure if $\sum_{i=1}^d M_i>BS$.

Each trial runs one parallel batch (Section~\ref{sec:small-p-batch}) and updates the posterior mean of $Z$ to $v'$, with updated optimizer mean $p_1=c+(v')^+-(v')^-$.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \emph{Epoch restart:} If the new slack $1-\|p_1\|_p<s$, end this epoch and start a fresh epoch at $p_1$ (the entering slack has more than halved, so there are at most $2+\log_2 T\le 3\ell$ epochs in total before the small-slack termination triggers).
\item \emph{Rejection:} Otherwise, if $d_\triangle(v',v)>S/T$, reject the trial, keep $x$ unchanged, and retain the posterior update.
\item \emph{Acceptance:} Otherwise, accept the trial and update $x^+=(1-h)x+hp_1$.
\end{itemize}
Every point $x,p_0,p_1$ used on an accepted step has radial slack at least $s$ (by convexity of $\|\cdot\|_p$). Stop the algorithm successfully after $J=\lceil 10T\ell\rceil$ acceptances within the same epoch, returning $x$; abort as a failure if an epoch exceeds $J+\lceil BT\rceil$ trials. On any abort, fall back to the safe initial linear minimizer $z_{\rm init}$ from Section~\ref{sec:conv}.

By Lemma~\ref{lem:info} applied conditionally at epoch entry (in dimension $2d$, including the floor $S/d$ contributing $S$), the probability of either abort ($\sum M_i>BS$ or more than $\lceil BT\rceil$ rejections) in a given epoch is at most $C\log(4d)/B$ by Markov's inequality. Choosing $C_0$ large enough makes the sum over all at most $2+\log_2 T\le 3\ell$ epochs below $0.01$ (as $B=C_0\ell^3$). Total rounds are at most $(3\ell)(J+\lceil BT\rceil)+T=O(T\ell^4)$.

\subsection{The Batch and the Feasible Perturbations}\label{sec:small-p-batch}

Within an epoch of slack threshold $s$, set the common jump size $a$ and coordinate variances $V_i$ by
\begin{equation}\label{eq:small-p-pois}
 a=\frac{512 B D h^{5/2}}{\kappa},\qquad V_i=S M_i h^3,\qquad
 W_i=a(P_i^+-P_i^-),\qquad P_i^\pm\sim\Pois\!\left(\frac{V_i}{2a^2}\right)
\end{equation}
independently across coordinates and signs. Set $y=(1-h)x+hp_0$ (which has slack at least $s$). The batch draws independent copies of $W$ and evaluates the residual gradient $\nabla F(y+W)$ whenever $y+W\in\operatorname{int} B_p^d$, returning the zero vector otherwise; hence every query is strictly feasible in $\operatorname{int} B_p^d$.

For the mathematical analysis only, extend $F$ globally to $\RR^d$ as the supremum of its supporting tangents on $B_p^d$. Because $F$ is continuous on the closed ball $B_p^d$ with continuous gradient satisfying $\|\nabla F\|_q\le 2$, this extension is globally convex, $2$-Lipschitz in $\|\cdot\|_p$, and agrees identically with $F$ everywhere on $B_p^d$ (including $\partial B_p^d$). Choose an attaining supporting slope outside $B_p^d$, restore the exact linear part $l$, and write $f,g$ for the extended function and its chosen supporting slope. Every expectation below at a fixed state is an absolutely convergent countable sum.

On an accepted trial, apply~\eqref{eq:clip-dtri} to $v,v'\in\RR_{\ge 0}^{2d}$ to obtain signed clipped component increments $\delta^+,\delta^-\in\RR^d$ (with $\delta_i^\pm\in[-v_i^\pm,v_i^\pm]$) and set $\delta=\delta^+-\delta^-$ and $r=p_1-p_0-\delta$. Since $(u_1-u_2)^2/(x_1+x_2)\le u_1^2/x_1+u_2^2/x_2$ for all real $u_1,u_2$ and $x_1,x_2>0$, and $v_i^++v_i^-\le M_i$ with $\sum_i M_i\le BS$ and $d_\triangle(v',v)\le Sh$,~\eqref{eq:clip-dtri} and Cauchy--Schwarz give
\begin{equation}\label{eq:small-p-clip}
 \sum_{i=1}^d\frac{\delta_i^2}{M_i}\le 3Sh,\qquad
 \|\delta\|_1\le\sqrt{3B}\,S\sqrt{h},\qquad
 \|r\|_1\le 3Sh.
\end{equation}
Let $P$ be independent of $W$, with coordinate $i$ a one-sided Poisson jump of size $a$ and sign $\operatorname{sgn}(\delta_i)$ having mean $h\delta_i$ (so count rate $h|\delta_i|/a$), and put $Y=y+W+P$. Realizing $Y$ increases exactly one of the two rates $V_i/(2a^2)$ per coordinate by $h|\delta_i|/a$, so the Poisson likelihood-ratio exponent~\eqref{eq:pois-chi2} relative to the sampled law $y+W$ is
\[
 \sum_{i=1}^d\frac{(h|\delta_i|/a)^2}{V_i/(2a^2)}=2h^2\sum_{i=1}^d\frac{\delta_i^2}{V_i}
 =\frac{2}{Sh}\sum_{i=1}^d\frac{\delta_i^2}{M_i}\le 6.
\]
Hence by Lemma~\ref{lem:uniform-is}, the single batch uniformly estimates $\bar g=\EE[g(Y)]$ (with $l$ added exactly) to dual error and failure probability $(2dT)^{-40}$ each, using $\poly(d,T)$ queries (all count means are bounded by $O(T^2)$ under~\eqref{eq:small-p-T}).

\lead{Radial slack guard}
The total $\ell_1$ length of all jumps in $W$ and $P$ before cancellations equals $aZ$ for a Poisson count $Z$. Its expected length is
\[
 \sum_{i=1}^d\frac{V_i}{a}+h\|\delta\|_1
 \le\frac{BS^2 h^3}{a}+h^{3/2}\sqrt{3B}\,S
 \le\frac{Ds}{32\sqrt{T}}+4\sqrt{\frac{3B}{\kappa}}\,D\sqrt{s}\,T^{-3/2}
 \le\frac{s}{16},
\]
using~\eqref{eq:small-p-T}, $s>1/T$, and $D\le\sqrt{T}$. Moreover, $s/a\ge\kappa T/(512B)\ge 10^4\ell$ by~\eqref{eq:small-p-T}. Apply exponential Markov to $aZ$ at parameter $1/a$, with count mean $\lambda_0\le s/(16a)$,
\[
 \PP\bigl(\text{sum of absolute jumps}>s/4\bigr)\le\exp\!\left(-\frac{s}{4a}+\lambda_0(e-1)\right)\le\exp\!\left(-\frac{s}{8a}\right)\le(2dT)^{-100}.
\]
The bound holds for $W+P$ and for $W$ alone. It also holds for independent symmetric Poisson differences with the same jump size $a$ and reduced rates. Within each coordinate thin both signs independently with a common retention probability. The total absolute jump length can only decrease. Since $\|\cdot\|_p\le\|\cdot\|_1$ and $y$ has slack at least $s$, the omitted exterior observations cost at most $2\exp(-s/(8a))<(2dT)^{-100}$ in expected residual gradient norm.

\subsection{A Transport Inequality}\label{sec:small-p-transport}

For a fixed objective and state, define the noisy value $F_V(x)=\EE[f(x+W)]$ under~\eqref{eq:small-p-pois} (with fresh mathematical variables $W,P$ separate from the actual batch). Because $P$ is independent of $W$ with $\EE[P\mid W]=h\delta$, we have $\EE[Y+hr\mid W]=y+W+h(\delta+r)=x^++W$; applying Jensen's inequality conditionally on $W$ gives $f(x^++W)\le\EE[f(Y+hr)\mid W]$, and averaging over $W$ yields $F_V(x^+)\le\EE[f(Y+hr)]$. Observe $h\|r\|_1\le 3Sh^2\le s/4$ under~\eqref{eq:small-p-T}. Off the tail event above (of probability $\le(2dT)^{-100}$), both $Y$ and $Y+hr$ lie strictly inside $B_p^d$ (with remaining slack at least $s/2$), so $1$-smoothness~\eqref{eq:smooth-pair} applies along $[Y,Y+hr]$; on the tail, the global $2$-Lipschitz residual bounds the excess while canceling $l$ identically. Thus
\[
 F_V(x^+)\le\EE\bigl[f(Y)+g(Y)\cdot hr\bigr]+\tfrac{1}{2}h^2\|r\|_1^2+(2dT)^{-30}.
\]
Next apply the convexity tangent inequality at $Y$ to $x+W$ (weight $1-h$) and $u$ (weight $h$). Because $(1-h)(x+W)+hu-Y=h(u-p_1)+hr-(hW+P-h\delta)$, rearranging yields
\begin{equation}\label{eq:transport}
 \begin{split}
 F_V(x^+)-f(u)\le{}&(1-h)\bigl(F_V(x)-f(u)\bigr)+h\bar g\cdot(p_1-u)+\tfrac{1}{2}h^2\|r\|_1^2\\
 &+\EE\bigl[g(Y)\cdot(hW+P-h\delta)\bigr]+(2dT)^{-30},
 \qquad\bar g=\EE[g(Y)].
 \end{split}
\end{equation}
Using the identical symmetric noise $W$ in both $F_V(x)$ and $Y$ is what makes the error term $hW+P-h\delta$ mean-zero.

To bound $\EE[g(Y)\cdot(hW+P-h\delta)]$, apply the Poisson shift identity~\eqref{eq:pois-stein} to each component Poisson variable $P_i^+,P_i^-,P_i$: the centered pairing of a jump of size $\pm a$ and mean $\mu$ with $g_i(Y)$ equals $\mu\,\EE[g_i(Y\pm a e_i)-g_i(Y)]$. Off the radial tail (where $Y$ and $Y\pm a e_i$ still lie inside $B_p^d$ since $a\ll s$), $1$-smoothness bounds $|g_i(Y\pm ae_i)-g_i(Y)|\le a$; on the tail, bounded residual slopes (and exact cancellation of $l$) give at most $4$. Summing the absolute means ($h\sum V_i/a$ for $hW$ and $h\|\delta\|_1$ for $P$) gives
\[
 \EE\bigl[g(Y)\cdot(hW+P-h\delta)\bigr]\le h\sum_{i=1}^d V_i+ah\|\delta\|_1+(2dT)^{-25}.
\]
Substituting~\eqref{eq:small-p-pois} and~\eqref{eq:small-p-clip} bounds $h\sum V_i+ah\|\delta\|_1+\tfrac{1}{2}h^2\|r\|_1^2\le C\kappa^{-3/2}B^{3/2}D^2 h^4\le C\kappa^{-2}B^2 D^2 h^4$ (noting $S^2\le 16D^2/\kappa$ and $a\sqrt{B}S h^{3/2}=O(\kappa^{-3/2}B^{3/2}D^2 h^4)$). As in Section~\ref{sec:simplex-accept}, replacing $\bar g$ by its history-measurable batch estimate makes the expected contribution of $h\bar g\cdot(p_1-u)$ vanish (even when multiplied by the acceptance indicator and any deterministic factor depending on the acceptance count), up to negligible estimation error.

Finally, we pay for increasing the variances $V_i=SM_ih^3$ as $M_i$ grows (including from rejections and initial turn-on from $0$).

\begin{lemma}[Symmetric Poisson variance-increase cost]\label{lem:var-inc}
Let $F_V$ use independent symmetric Poisson differences as in~\eqref{eq:small-p-pois}, with jump size $a$ fixed throughout. For any fixed $x\in B_p^d$ with slack $1-\|x\|_p\ge s$ and any variance vectors $0\le V\le V'$ satisfying $\sum_i V'_i\le B S^2 h^3$,
\begin{equation}\label{eq:var-inc}
 F_{V'}(x)-F_V(x)\le 2\sum_{i=1}^d(V'_i-V_i).
\end{equation}
\end{lemma}
\begin{proof}
Differentiating the convergent Poisson series with respect to $V_i$ (justified by linear growth of $f$ and bounded rate intervals, taking the right derivative at $V_i=0$) and using~\eqref{eq:pois-stein} gives
\[
 \frac{\partial F_V(x)}{\partial V_i}=\EE\!\left[\frac{f(x+W+a e_i)+f(x+W-a e_i)-2f(x+W)}{2a^2}\right].
\]
At every intermediate variance vector, thin the independent counts of rates $V'_i/(2a^2)$ equally for both signs. The radial estimate applies at $V'$ by the assumed total variance bound. Off this tail of probability at most $(2dT)^{-100}$, all three points lie in $B_p^d$ and $1$-smoothness~\eqref{eq:smooth-pair} bounds the displayed quotient by $1/2$. On the tail, the affine term $l$ cancels identically and the $2$-Lipschitz residual bounds the integrand by $2/a$. Since $(2/a)(2dT)^{-100}\ll 1$, the derivative is at most $2$, and integrating coordinatewise from $V$ to $V'$ proves~\eqref{eq:var-inc}.
\end{proof}

\subsection{Closing the Epoch and Proof of Theorem~\ref{thm:small-p}}\label{sec:small-p-close}

Within an epoch of threshold $s$, start at $x_0=c$ with deterministic initial gap $f(c)-f(u)\le C$. Apply Lemma~\ref{lem:var-inc} at initialization ($0\to V^{(1)}$) and between consecutive acceptances (absorbing intervening rejections into the variance jump), multiplying~\eqref{eq:transport} at acceptance number $j$ by $(1-h)^{J-j}$. Because $V$ is coordinatewise nondecreasing and $\sum V_i\le BS^2h^3$, the total weighted variance-increase cost is at most $2BS^2h^3$. On any path stopping with $k\le J$ acceptances (whether due to epoch restart, abort, or completion), the telescoped left-hand side is $(1-h)^{J-k}(F_V(x_k)-f(u))\ge 0$ by Jensen's inequality and feasibility of $x_k\in B_p^d$ (with $k=0$ using $f(c)-f(u)\ge 0$). Taking conditional expectations given epoch entry (before restricting to paths completing the epoch) yields
\begin{align*}
 \EE\bigl[\ind_{\text{complete epoch}}\bigl(f(x_J)-f(u)\bigr)\bigm|\text{entry}\bigr]
 &\le C(1-h)^J+\frac{C\kappa^{-2} B^2 D^2 h^4}{h}+2BS^2h^3+(2dT)^{-10}\\
 &\le C'\frac{B^2 D^2}{\kappa^2 T^3},
\end{align*}
since $(1-h)^J\le e^{-10\ell}=(2dT)^{-10}$ and $BS^2h^3\le 16BD^2/(\kappa T^3)$.

Now sum over all at most $2+\log_2 T\le 3\ell$ possible epoch indices, and include the final small-slack termination epoch ($1-\|c\|_p\le 2/T$), whose conditional expected error is $O(\kappa^{-2}T^{-3})$ by Section~\ref{sec:small-p-epochs}. Since $B=C_0\ell^3$, the total expected error on the successful completion event is at most
\[
 (3\ell)\cdot C'\frac{B^2 D^2}{\kappa^2 T^3}+O\!\left(\frac{1}{\kappa^2 T^3}\right)
 =O\!\left(\frac{\ell^7 D^2}{\kappa^2 T^3}\right)
 \le O\!\left(\frac{\ell^8 D^2}{\kappa^3 T^3}\right).
\]
Combining this bound with the $0.01$ total abort probability via Markov's inequality, applying Lemma~\ref{lem:minimax}, and recalling the small-$T$ fallback $O(\kappa^{-3}\ell^8 D^2/T^3)$ when~\eqref{eq:small-p-T} fails proves Theorem~\ref{thm:small-p}. \qed

\subsection{The inverse logarithm for a fixed norm}\label{sec:fixed-p}
The preceding argument is useful when $p$ approaches one. For a fixed $p>1$ there is a more precise choice of variances. Instead of splitting a displacement into its positive and negative parts, we measure the change of its signed conditional mean by the curvature of $|x|^p$.

\begin{theorem}\label{thm:fixed-p}
Fix $1<p<2$ and write $q=p/(p-1)$, $D=d^{1/q}$, $\ell=\log(2d)$ and $P=D^2/\ell$. For $2\le T\le\sqrt d$, $O_p(T)$ rounds of polynomial width give error $O_p(\min\{T^{-2},P/T^3\})$ under either criterion. In particular for sufficiently large fixed polynomial width the depth at $0<\eta\le1$ is
\[
 \Theta_{p,a}\left(\min\{\eta^{-1/2},(P/\eta)^{1/3}\}\right)
\]
whenever the displayed minimum is at most $c_{p,a}\sqrt{d/\log(2d)}$.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:seq-acc} covers $T\le P$ and, by increasing the constant depending on $p$, bounded dimensions. Otherwise put $\kappa=p-1$ and $\nu=\kappa^2/1000$. In sufficiently large dimension
\[
 \ell\le T^\nu,\qquad P\ge T^{3/q},\qquad D\le T^{(1+\nu)/2}.
\]
Indeed $T\ge d^{2/q}/\ell$ and $d\ge T^2$. All thresholds in this proof may depend on $p$.

\lead{Information and schedule}
Fix $e=C_p P/T^3$ and the table of Section~\ref{sec:finite-game}, with gradient error at most $T^{-4}$ and the finer precision required for the estimates below. Take any prior. At epoch entry write $c=\EE[u\mid\mathcal H]$, $2s=1-\|c\|_p$. As in Section~\ref{sec:small-p-epochs}, conditionally $\EE\|u-c\|_p^2\le4s/\kappa$. At $s\le P/T$ terminate with $T$ localized accelerated steps at $c$, costing $O_p(P/T^3)$ in conditional expected error. Otherwise start $x=c$. Let $v,v'$ be the conditional means of $u-c$ before and after a batch. For each coordinate let $M_i$ be the running maximum of $|v_i|^{2-p}$ floored at $s^{(2-p)/2}d^{-(2-p)/p}$. Put
\[
 I(v,v')=\sum_i\frac{(v_i'-v_i)^2}{(|v_i|+|v_i'|)^{2-p}},\qquad 0/0=0 .
\]
Up to any bounded stop, conditionally on entry,
\begin{equation}\label{eq:fixed-info}
 \EE\sum I(v,v')\le C_p s^{p/2},\qquad
 \EE\sum_i\max M_i\le C_p D^2 s^{(2-p)/2}.
\end{equation}
For the first estimate the tangent remainder of $|x|^p$ is at least $p\kappa(x-y)^2/(2(|x|+|y|)^{2-p})$ by integration. Telescope, using the martingale property and Jensen. For $Z_i=\max|v_i|$, stopping at the first crossing gives $b\PP(Z_i\ge b)\le\EE[|u_i-c_i|\ind_{Z_i\ge b}]$. Integrating against $p b^{p-2}$ and using H\"older yields $\EE Z_i^p\le q^p\EE|u_i-c_i|^p$. Now $\sum Z_i^{2-p}\le D^2(\sum Z_i^p)^{(2-p)/p}$, and the floors have the required total.

Write $T_s=\lceil Ts^\nu\rceil$. Take scales $t=\lceil T_s/2^j\rceil$ in decreasing order of $j$ from $\lfloor\nu\log_2 T_s\rfloor$ to zero. At each scale use $h=1/t$ and seek $\lceil100t/\nu\rceil$ acceptances. Restart at $c+v'$ whenever its slack is below $s$. Otherwise reject if $I(v,v')>s^{p/2}h$, and on acceptance set $x^+=(1-h)x+h(c+v')$. Return the last iterate on completing the schedule.

Before sampling, abort to the linear minimizer if $\sum M_i>B_p D^2s^{(2-p)/2-\nu}$. By~\eqref{eq:fixed-info} this costs conditional probability $O_p(s^\nu/B_p)$, and the expected number of rejections is $O_p(T_s)$. Each restart at least halves the entering slack. Thus $\sum s^\nu=O_p(1)$ pathwise and $\sum T_s=O_p(T)$ over active epochs since $s>1/T$. Take $B_p$ sufficiently large and impose a sufficiently large global cap $C_p'T$ on trials. Applying~\eqref{eq:fixed-info} to the capped process and then Markov gives combined abort probability below $.01$.

\lead{Fitting inside the ball}
Keep the symmetric Poisson experiment of~\eqref{eq:small-p-pois}, now with
\[
 a=D h^{5/2}/\ell,\qquad V_i=h^3s^{p/2}M_i/\ell,\qquad y=(1-h)x+h(c+v).
\]
Clip $v_i'-v_i$ to $[-|v_i|,|v_i|]$ to obtain $\delta_i$, and set $r=v'-v-\delta$. Splitting at $|v_i'-v_i|=|v_i|$ and using $|v_i|+|v_i'|\le3\max(|v_i|,|v_i'-v_i|)$ gives on acceptance
\[
 \sum_i\delta_i^2/M_i\le3s^{p/2}h,\quad
 \|\delta\|_1\le C_p D s^{(1-\nu)/2}\sqrt h,\quad
 \|r\|_p^p\le3s^{p/2}h .
\]
The middle estimate uses Cauchy--Schwarz and the abort threshold. Extra independent one-sided jumps of mean $h\delta$ have log second likelihood moment at most $6\ell$ relative to the base counts after superposition. The floors and $s\ge1/T$ give polynomial bounds on all count means and the reciprocal positive base means.

Let $A_i$ now denote total absolute jump length in coordinate $i$, including the extra jumps before cancellation. Its mean is $V_i/a+h|\delta_i|$. Since $M_i\le2$, $h\le T^{-1+3\nu}$ and $s>P/T$,
\begin{align*}
 s^{-1}\EE\|A\|_1
 &\le C_p D(s^{-\nu}\sqrt h+s^{-(1+\nu)/2}h^{3/2})\le T^{4\nu},\\
 s^{-1}\max_i\EE A_i&\le 2\sqrt h\,s^{p/2-1}/D+2h/s\le T^{-\kappa/3},
 &a/s&\le T^{-4/5}.
\end{align*}
For the first line the powers before constants are at most $3\nu$ and $-1/2+6\nu$. For the second use $T^{-\kappa/2+3\nu/2}$ and $T^{3\nu-3/q}$, respectively. Exponential Markov at one for each Poisson count and their sum bounds all lengths by twice their means plus $300a\log(2dT)$ except with probability $(2dT)^{-100}$. Thus
\[
 \|A\|_p^p/s^p\le(\|A\|_1/s)(\|A\|_\infty/s)^{p-1}
 \le T^{5\nu-\kappa^2/4}<4^{-p}.
\]
Also $h\|r\|_p/s\le C h^{1+1/p}/\sqrt s<1/4$ and $a<s/4$. This proves the required slack even for the extra shift in the Poisson identity. The same bounds hold along a variance increase at this scale by thinning the independent symmetric Poisson counts at the upper endpoint, keeping the jump size $a$ fixed. Use the feasible observations and supporting extension of Section~\ref{sec:small-p-batch}, estimating residual means uniformly to error and failure probability $(2dT)^{-40}$ by Lemma~\ref{lem:uniform-is}.

\lead{Discounted cost}
In~\eqref{eq:transport} we may now use $\|r\|_p^2$ by the slack just proved. The three costs satisfy
\[
 h\sum_i V_i\le C_p P s^{1-\nu}h^4,\quad
 ah\|\delta\|_1\le C_p P s^{(1-\nu)/2}h^4,\quad
 h^2\|r\|_p^2\le C_p s h^{2+2/p}\le C_p P s h^4 ,
\]
using $t^{2/q}\le P$. The proof of~\eqref{eq:var-inc} bounds variance increases, including initialization, by $C_p P s^{1-\nu}/t^3$ per scale. At a scale boundary drop the noise by Jensen before changing the jump size.

Discount each accepted inequality by the product of $1-h'$ over all later \emph{scheduled} acceptances in the epoch. This weight is known before the batch, so the posterior substitution in Section~\ref{sec:small-p-transport} still applies with its acceptance indicator. On a stop the remaining discounted excess is nonnegative. Within one scale the weights sum to at most $t$ and every later scale discounts by at most $e^{-100/\nu}$. Thus the conditional expected gap times the completion indicator is bounded by
\[
 C_p\frac{P s^{(1-\nu)/2}}{T_s^3}\sum_{j\ge0}8^j e^{-100j/\nu}
       +O_p(T^{-10})
 \le C_p'\frac{P}{T^3}s^{(1-7\nu)/2}+O_p(T^{-10}).
\]
Here the initial bounded gap receives at least $\nu\log_2 T_s$ full discounts with $T_s\ge T^{1-\nu}$, and the estimation and tail costs are negligible even at the trial cap. Sum over epochs by geometric decrease, include the localized termination and apply Markov and Lemma~\ref{lem:minimax}. Finally~\eqref{eq:dense-lb} with $b_q^2\le q$ and $U=O_a(\ell)$ gives the matching depth by taking a small multiple of the stated minimum, using the affine obstruction for bounded depths. For a prescribed budget $T\le c_{p,a}\sqrt{d/\ell}$, use a constant fraction of $T$ as the internal horizon (one linear step for bounded budgets) and take $N=T+1$ in~\eqref{eq:dense-lb}. This gives the error estimate in Table~\ref{tab:refine}.
\end{proof}

\section{The Obstruction Common to All Known Convex Bodies}\label{sec:universal-lb}

We now establish the universal lower envelope of Theorem~\ref{thm:bodies} for \emph{every} compact convex body $K\subset\RR^d$ in its difference norm $\|\cdot\|_D$ ($D=K-K$). As noted in Section~\ref{sec:prior}, our earlier general-body paper~\cite[Sections~3--5 and the geometry appendix]{PWGen} already states these smooth universal lower rates (including the critical logarithmic refinement at and above $\alpha=3/2$); we give a complete self-contained proof here via a direct radius argument and a single accuracy-independent smoothing scale so that the objective is globally $1$-smooth without needing an interior minimizer or explicit neighborhood agreement around every query.

\subsection{A Proportional-Dimension Quotient with Controlled Volume Radius}\label{sec:quotient}

Using an arbitrary John ellipsoid directly in a smooth lower bound can lose a dimension factor. Instead, we extract a proportional-dimension affine image with simultaneous inner Euclidean ball, $O(\sqrt{k})$ outer radius, and bounded projected volume radii.

\begin{lemma}[Proportional-dimension well-conditioned quotient]\label{lem:quotient}
There exist absolute constants $c_0,C_0>0$ such that for every sufficiently large $k$ and every compact convex body $K\subset\RR^k$, there is an affine projection onto $K'\subset\RR^m$ of dimension $m=\lfloor k/3\rfloor\ge c_0 k$ whose difference body $D'=K'-K'$ satisfies
\begin{equation}\label{eq:quotient}
 \begin{gathered}
 B_2^m\subset K',\qquad \max_{x\in D'}\|x\|_2\le C_0\sqrt{k},\\
 \left(\frac{|\Pi_F D'|}{|B_2^{\dim F}|}\right)^{1/\dim F}\le C_0\qquad\text{for every subspace }F\text{ with }\dim F\ge m/2,
 \end{gathered}
\end{equation}
where $\Pi_F$ denotes orthogonal projection onto $F$ and $|\cdot|$ denotes volume.
\end{lemma}

\begin{proof}
We first establish the classical simultaneous covering fact (Milman's $M$-ellipsoid theorem~\cite{Mil,Pisier}): for any symmetric convex body $S\subset\RR^k$, there exist linear coordinates in which both $S$ and its polar $S^\circ$ are covered by $\exp(Ck)$ translates of $B_2^k$.

\lead{Step 1: Pisier--Milman $MM^*$ bound}
Suppose a symmetric body $C\subset\RR^k$ satisfies $B_2^k\subset C\subset\Delta B_2^k$ ($\Delta\ge 2$). We show there is a linear image $A=T^{-1}C$ with
\begin{equation}\label{eq:MMstar}
 w(A)w(A^\circ)\le C_1 k(1+\log\Delta),\qquad\text{where }w(A)=\EE[h_A(G)],\;G\sim\mathcal{N}(0,I_k).
\end{equation}
Minimize $\EE[h_{C^\circ}(TG)]$ over $T\in\mathrm{SL}_k(\RR)$; a minimizer exists by continuity and the coercivity bound $\EE[h_{C^\circ}(TG)]\ge\Delta^{-1}\EE\|TG\|_2\ge\sqrt{2/\pi}\|T\|_\op/\Delta$. Set $A=T^{-1}C$, and let $u(x)\in A^\circ$ and $v(x)\in A$ maximize $\langle u,x\rangle$ and $\langle v,x\rangle$ respectively. Both maximizers are unique almost everywhere (since one-dimensional convexity and Fubini make all partial derivatives exist almost everywhere, and compactness identifies the gradient with the unique support maximizer). Differentiating $\EE[h_{C^\circ}(T e^{tH}G)]$ at $t=0$ over all traceless matrices $H$ (justified by dominated convergence via bounded slopes and $\EE\|G\|_2<\infty$) yields $\EE[u(G)G^\top]=\tfrac{w(A^\circ)}{k}I_k$.

Record the Ornstein--Uhlenbeck semigroup $\mathcal{U}_t b(x)=\EE[b(tx+\sqrt{1-t^2}G')]$ (for independent standard Gaussians $G,G'$ and $t\in[-1,1]$). In $L^2(\gamma_k)$, $\mathcal{U}_t$ multiplies degree-$j$ Hermite polynomials by $t^j$: expanding $\exp(z^\top x-\|z\|^2/2)$ in $z^\alpha/\sqrt{\alpha!}$ and integrating the product of two generating functions yields $\exp(z^\top z')$, proving orthonormality, while $\mathcal{U}_t$ maps $z\mapsto tz$; completeness follows because any function orthogonal to all polynomials has vanishing complex exponential transform, hence vanishing Fourier transform and zero Gaussian convolutions of every variance.

Now consider $\phi(t)=\EE[\langle\mathcal{U}_t u(G),v(G)\rangle]$. Since $u\in A^\circ$ and $v\in A$, $|\phi(t)|\le 1$ for all $t\in[-1,1]$. Writing $\phi(t)=\sum_{j\ge 0} c_j t^j$ via the Hermite expansion $u(G)=\sum_{j\ge 0}\hat u_j$ and $v(G)=\sum_{j\ge 0}\hat v_j$, noting $c_j=\EE[\langle T^{-\top}\hat u_j,T\hat v_j\rangle]$, Parseval's identity and Cauchy--Schwarz bound $\sum_{j\ge 0}|c_j|$ by the product of the two $L^2$ norms:
\[
 \sum_{j\ge 0}|c_j|\le\sum_{j\ge 0}\bigl(\EE\|T^{-\top}\hat u_j\|_2^2\bigr)^{1/2}\bigl(\EE\|T\hat v_j\|_2^2\bigr)^{1/2}
 \le\bigl(\EE\|T^{-\top}u(G)\|_2^2\bigr)^{1/2}\bigl(\EE\|Tv(G)\|_2^2\bigr)^{1/2}\le 1\cdot\Delta=\Delta,
\]
since $T^{-\top}u(G)\in C^\circ\subset B_2^k$ and $Tv(G)\in C\subset\Delta B_2^k$. By $\EE[u(G)G^\top]=\tfrac{w(A^\circ)}{k}I_k$, the degree-$1$ Hermite projection of $u$ is $\tfrac{w(A^\circ)}{k}x$, so the linear coefficient is $c_1=\tfrac{w(A^\circ)}{k}\EE[\langle G,v(G)\rangle]=\tfrac{w(A^\circ)w(A)}{k}$. Truncating the series at the first positive odd integer $M\ge\log_2\Delta$ yields a polynomial $p(t)$ of degree at most $M$ satisfying $|p(t)|\le 1+\Delta 2^{-M}\le 2$ on $[-1/2,1/2]$. On $[-1,1]$, any polynomial $q$ of odd degree at most $M$ satisfies $|q'(0)|\le M\max_{[-1,1]}|q|$: Lagrange interpolation at the Chebyshev extrema $x_j=\cos(j\pi/M)$ ($0\le j\le M$) has even node product $P(x)=\prod(x-x_j)$, so the derivative weights at $0$ are $-P(0)/(x_j^2 P'(x_j))$ with strictly alternating signs, attained by $T_M(x)=\cos(M\arccos x)$ with $|T_M'(0)|=M$. Rescaling $[-1/2,1/2]$ to $[-1,1]$ gives $c_1=|p'(0)|\le 4M$, proving~\eqref{eq:MMstar}.

\lead{Step 2: Gaussian covering and Brunn--Minkowski}
We use two elementary facts. First (Sudakov's minoration): any maximal $R$-separated subset $\{x_1,\dots,x_b\}\subset A$ ($b\ge 2$) satisfies $\log b\le C_2 w(A)^2/R^2$. Indeed, compare the Gaussian vector $X_i=\langle x_i,G\rangle$ with $Y_i=\tfrac{R}{\sqrt{2}}g_i$ ($g_i$ i.i.d.\ $\mathcal{N}(0,1)$), which satisfy $\EE(X_i-X_j)^2\ge R^2=\EE(Y_i-Y_j)^2$. Interpolating $Z(t)=\sqrt{t}X+\sqrt{1-t}Y$ and differentiating $\psi_\beta(t)=\beta^{-1}\EE\log\sum_i e^{\beta Z_i(t)}$ via Gaussian integration by parts gives
\[
 \psi'_\beta(t)=\frac{\beta}{4}\sum_{i,j}\EE[p_i p_j]\bigl(\EE(X_i-X_j)^2-\EE(Y_i-Y_j)^2\bigr)\ge 0,
\]
where $p_i=e^{\beta Z_i}/\sum_\ell e^{\beta Z_\ell}$. Letting $\beta\to\infty$ gives $w(A)\ge\EE\max_i X_i\ge\tfrac{R}{\sqrt{2}}\EE\max_i g_i\ge c R\sqrt{\log b}$ (bounding the positive tail of $\max g_i$ on $[\tfrac{1}{2}\sqrt{\log b},\tfrac{1}{2}\sqrt{\log b}+1]$ and its negative part by one normal, with $\EE\max(g_1,g_2)=1/\sqrt{\pi}$ for bounded $b\ge 2$).

Second: for symmetric convex bodies $C,U,Z$, if $b$ translates of $U$ cover $C$, then $|C+Z|\le b|(C\cap U)+Z|$. Indeed, for each covering piece $V=(C\cap(y+U))+Z$, symmetry gives $(V-V)/2\subset(C\cap U)+Z$, while Brunn--Minkowski $|(A+B)/2|\ge\sqrt{|A||B|}$ implies $|(V-V)/2|\ge|V|$. (To verify Brunn--Minkowski inductively from $1$-dimensional intervals: slice $A,B$ along one coordinate with positive interior slice volumes $a(x),b(y)$ parameterized by volume quantiles $x(t),y(t)$, $t\in(0,1)$; at the midpoint $(x(t)+y(t))/2$ the slice volume is at least $\sqrt{a(x(t))b(y(t))}$ by induction, while the derivative of the midpoint is $\tfrac{1}{2}(|A|/a(x(t))+|B|/b(y(t)))\ge\sqrt{|A||B|/(a(x(t))b(y(t)))}$, whose product integrates to $\sqrt{|A||B|}$.)

\lead{Step 3: Pisier iteration to simultaneous covers}
Start from a symmetric body $S\subset\RR^k$ with a basis of maximal determinant in $S$; determinant replacement and symmetry put $S$ between $B_1^k$ and $B_\infty^k$, giving initial distortion $\Delta=k$. While $l=\log_2\Delta$ exceeds a sufficiently large absolute constant, place the current symmetric body in position~\eqref{eq:MMstar} (body $A$), set $R=l w(A)/\sqrt{k}$ and $r=\sqrt{k}/(l w(A^\circ))$, replace $A$ by $\conv((A\cap R B_2^k)\cup rB_2^k)$, and transform back. The replacement contains $A\cap R B_2^k$, and its polar contains $A^\circ\cap r^{-1}B_2^k$. By Sudakov's minoration and the volume-cover bound, adding \emph{any} symmetric body $Z$ reduces volumes by at most $\exp(C_2 k/l^2)$ in both primal and polar coordinates. Since $w(A)w(A^\circ)\ge(\EE\|G\|_2)^2\ge 2k/\pi$ by polarity, the new distortion satisfies $1\le R/r=l^2 w(A)w(A^\circ)/k\le C_3 l^3$, so $l$ at least halves at every step and $\sum l^{-2}=O(1)$. At termination, an ellipsoid $E$ lies in the final body which lies in $O(1)E$. Reading the volume bounds backwards with $Z=E$ (primal) and $Z=E^\circ$ (polar) bounds $|S+E|/|E|$ and $|S^\circ+E^\circ|/|E^\circ|$ by $\exp(O(k))$. Maximal disjoint half-sized translates give $\exp(Ck)$ covers of both $S$ and $S^\circ$ by unit balls after sending $E\mapsto B_2^k$.

\lead{Step 4: From covers to~\eqref{eq:quotient}}
For general compact convex $K\subset\RR^k$, integrating $|K\cap(z-K)|$ over $z\in 2K$ yields a center $c$ such that $S=(K-c)\cap(c-K)$ satisfies $|S|\ge 2^{-k}|K|$. By Rogers--Shephard~\cite{RS}, $|D|\le 4^k|K|$ (since $\int|K\cap(K+z)|\,dz=|K|^2$ and $K\cap(K+(a-b)/2)\supset(K+a)/2$ for $a,b\in K$). Packing translates of $S/2$ inside $D+S/2$ covers $D$ by $\exp(O(k))$ translates of $S$. Placing $S$ in the covering coordinates of Step~3 gives $\exp(Ck)$ unit-ball covers for both $D$ and $S^\circ$. Projecting the cover of $D$ shows that every orthogonal projection of $D$ onto a subspace of dimension $j\ge k/10$ has volume radius at most $e^{10C}$.

Next, iteratively project out orthogonal directions in which $D$ has length exceeding $B\sqrt{k}$. This process must halt before $j=\lfloor k/4\rfloor$ steps: otherwise the chosen points in the removed span form a triangular matrix with diagonal entries exceeding $B\sqrt{k}$, whose symmetric convex hull has volume at least $2^j(B\sqrt{k})^j/j!$, contradicting the volume-radius bound for large constant $B$ (since $|B_2^j|^{1/j}\le\sqrt{2\pi e/j}$ and $j!\le j^j$). Thus on the remaining subspace of dimension $j'\ge 3k/4$, $D$ lies inside $B\sqrt{k}\,B_2^{j'}$.

Finally, select a uniformly random $m=\lfloor k/3\rfloor$-dimensional subspace $F$ inside this remaining space. If $F\cap S^\circ$ contains a point of norm $R_0$, then some covering center $y$ of $S^\circ$ with $\|y\|_2\ge R_0-1$ lies within distance $1$ of $F$. For a fixed center $y$, writing $a=(R_0-1)^{-1}$, the probability that $\|\Pi_{F^\perp}y\|_2\le 1$ is at most $\PP(X\le 2a^2 Y)$ where $X\sim\chi^2_{j'-m}$ and $Y\sim\chi^2_m$ are independent (representing a random subspace by normalizing a Gaussian). If $y$ has a component outside the remaining space, the event still requires its normalized remaining component to have projection length at least $\sqrt{1-a^2}$ onto $F$ (and is impossible for zero remaining component). Exponential Markov on $-X/(8a^2)+Y/4$ bounds this probability by $(1+1/(4a^2))^{-(j'-m)/2}2^{m/2}$, which beats the $\exp(Ck)$ cover size for large constant $R_0$. Thus some $m$-dimensional subspace $F$ satisfies $F\cap S^\circ\subset R_0 B_2^m$. Taking polars, $\Pi_F(K-c)\supset\Pi_F S\supset R_0^{-1}B_2^m$. Rescaling $F$ by $R_0$ gives $K'=R_0\Pi_F(K-c)$ satisfying all three properties in~\eqref{eq:quotient}.
\end{proof}

\subsection{Translated Regularized Supports and Universal Lower Envelope}\label{sec:trans-supp}

\begin{proposition}[Universal smooth lower bound on every convex body]\label{prop:universal-lb}
Let $K\subset\RR^d$ be any compact convex body of affine dimension $d$ normalized by $\|\cdot\|_D$ ($D=K-K$). For every $Q\ge 1$ and $2\le k\le d$ (sufficiently large), set $m=\lfloor k/3\rfloor$, $U=\log(10^5(Q+1)k^4)$, and let $2\le N\le m/2$ satisfy $t=16\sqrt{U/m}\le b^2/100$ (for an absolute constant $b\in(0,1/16]$). Writing $r=1-64t/b$, $q=(1+4096t/b^2)^{-1}$, $s=rq$, and $A=(32\sqrt{\sum_{j=0}^{N-1}r^{2j}})^{-1}$, whenever $s^{N-1}\ge\log(2N)/(kt)$, any randomized algorithm using $N-1$ rounds of at most $Q$ global joint value-and-gradient queries can be forced to incur suboptimality at least
\begin{equation}\label{eq:universal-gap}
 \frac{c A^2 s^{N-1}}{k}
\end{equation}
under either error criterion, for an absolute constant $c>0$. Consequently:
\begin{itemize}
\setlength{\itemsep}{1pt}
\item Taking $k=\lceil C N^2\log(2d(Q+1))\rceil\le d$ forces gap $\Omega\bigl(1/[N^3\log(2d(Q+1))]\bigr)$, proving the universal $\widetilde{\Omega}(\min\{\eta^{-1/3},\sqrt{d}\})$ lower envelope in Theorem~\ref{thm:bodies}.
\item For fixed polynomial width $Q=d^a$ and $\eta=d^{-\alpha}$, taking $k=d$ forces $\Omega(\sqrt{d\log d})$ rounds for every fixed $\alpha>3/2$, and $\Omega(\sqrt{d/\log d}\,\log\log d)$ rounds at $\alpha=3/2$.
\end{itemize}
\end{proposition}

\begin{proof}
Project $K$ onto any $k$-dimensional quotient and apply Lemma~\ref{lem:quotient} to obtain $K'\subset\RR^m$ ($m=\lfloor k/3\rfloor\ge c_0 k$) with $D'=K'-K'$ satisfying~\eqref{eq:quotient}. Because the linear part of the affine projection maps $D$ onto $D'$, $1$-smoothness relative to $D'$ pulls back to $1$-smoothness relative to $D$ with no loss, and any feasible comparison point in $K'$ lifts to $K$. Set $V=(D')^\circ\subset\tfrac{1}{2}B_2^m$ (since $B_2^m\subset K'$ gives $2B_2^m\subset D'$).

\lead{Mean support width on large subspaces}
Let $h^0$ be $G/\sqrt{m}$ ($G\sim\mathcal{N}(0,I_m)$) radially projected onto $B_2^m$. We claim that for every subspace $F\subset\RR^m$ of dimension $j\ge m/2$,
\begin{equation}\label{eq:mean-width}
 \EE\bigl[h_{V\cap F}(h^0)\bigr]\ge b
\end{equation}
for an absolute constant $b\in(0,1/16]$. Indeed, $V\cap F$ is the polar of $\Pi_F D'$ in $F$, so on any unit vector $u\in F$, $h_{V\cap F}(u)=1/\rho_{\Pi_F D'}(u)$ where $\rho_{\Pi_F D'}$ is the radial function of $\Pi_F D'$. By polar integration and~\eqref{eq:quotient}, the mean of $\rho_{\Pi_F D'}(u)^j$ over the unit sphere of $F$ equals $|\Pi_F D'|/|B_2^j|\le C_0^j$, so Jensen's inequality gives $\EE[1/\rho_{\Pi_F D'}(u)]\ge 1/C_0$. Because the direction and length of $\Pi_F h^0$ are independent, $\EE[\|\Pi_F U\|_2]\ge\EE[\|\Pi_F U\|_2^2]=j/m\ge 1/2$ for uniform unit $U\in S^{m-1}$, and $\EE[\min(1,\|G\|_2/\sqrt{m})]\ge 1/24$ (applying Cauchy--Schwarz on $\{\|G\|_2^2\ge m/2\}$ using $\EE\|G\|_2^4=m(m+2)$), multiplying yields~\eqref{eq:mean-width}.

\lead{Construction and exact exclusion}
Set $a_i=Ar^{i-1}$ and $w_i=As^{i-1}$ for $i=1,\dots,N$. Draw independent copies $h_1^0,\dots,h_N^0$ of $h^0$, rounding each coordinate toward zero on mesh $t/(8\sqrt{m})$ to obtain finite symmetric centered vectors $h_1,\dots,h_N\in B_2^m$. Define
\[
 V_i=V\cap\operatorname{span}(h_1,\dots,h_{i-1})^\perp,\qquad
 V_i^+=V_i\cap\bigl\{v:|\langle v,h_j\rangle|\le t\text{ for all }j>i\bigr\},
\]
\[
 \Lambda_Z(z)=\max_{v\in Z}\bigl\{\langle v,z\rangle-\tfrac{\rho}{2}\|v\|_2^2\bigr\},\qquad\rho=\frac{b}{8},\qquad
 S_i(y)=w_i\bigl[\Lambda_{V_i^+}(y/a_i-h_i)-b/8\bigr].
\]
Take the objective $F(y)=M_{\lambda,q_*}(S(y))$ from~\eqref{eq:Mlq} with $q_*'=q_*/(q_*-1)=\max(2,\log N)$ and $\lambda=btw_N/64$.

At the comparison point $u=\sum_{i=1}^N a_i h_i$, $\EE\|u\|_2^2\le\sum_{i=1}^N a_i^2=1/1024$, so $\|u\|_2\le 1$ (hence $u\in B_2^m\subset K'$) except with probability at most $1/1024$. For every $i$ and $v\in V_i^+$, $\langle v,u/a_i-h_i\rangle=\sum_{j>i} r^{j-i}\langle v,h_j\rangle\le t\sum_{\ell\ge 1} r^\ell\le t/(64t/b)=b/64<b/8$, so every score $S_i(u)\le 0$ and $F(u)=0$.

In round $i$, simulate with scores $S_1,\dots,S_i$ and drop all slabs indexed $\ge i$ from every retained $V_\ell^+$ ($\ell\le i$). For each retained score, the relaxed maximizer $v_\ell\in V_\ell$ (determined by $(h_1,\dots,h_i)$) has $\|v_\ell\|_2\le 1/2$. For $\ell<i$ the relaxed maximizer is already fixed before $h_i$. For $\ell=i$ the dropped constraints involve only indices strictly greater than $i$, as there is no self-slab. In each test we therefore condition only on the prefix fixing the maximizer. Because Euclidean projection onto $B_2^m$ is $1$-Lipschitz, the map $G\mapsto\langle v_\ell,h^0(G)\rangle$ is centered and $1/(2\sqrt{m})$-Lipschitz in $G\sim\mathcal{N}(0,I_m)$. Applying~\eqref{eq:gauss-lip} at deviation $t/2$ and adding at most $t/16$ for coordinate rounding shows each dropped slab holds except with probability at most $2e^{-U}$. Similarly, for each center $y$ in round $i$, $z=y/a_i$ and $V_i$ are fixed given $(h_1,\dots,h_{i-1})$, and $G\mapsto\Lambda_{V_i}(z-h^0(G))$ is $1/(2\sqrt{m})$-Lipschitz (as $\|v\|_2\le 1/2$ for $v\in V_i$); hence all $\Lambda_{V_i}(z-h_j)$ ($j\ge i$) lie within $t$ of their common unrounded mean $\mu(z)$ except with probability at most $2e^{-U}$ per test. Because $\mu(z)$ is convex and even (by symmetry of $h^0$ and $V_i$), $\mu(z)\ge\mu(0)\ge b-\rho/2=15b/16$ by~\eqref{eq:mean-width}. Thus $H=\Lambda_{V_i}(z-h_i)-b/8\ge b/2$.

For any omitted index $j=i+\ell>i$, multiplying the definition of $\Lambda_{V_j^+}(y/a_j-h_j)$ by $r^\ell$, enlarging $V_j^+$ to $V_i$, and comparing $z-r^\ell h_j$ with $z-h_j$ gives
\[
 \frac{S_j(y)}{w_i}\le q^\ell\bigl[\Lambda_{V_i}(z-h_j)-\tfrac{b}{8}+(1-r^\ell)\bigl(\tfrac{1}{2}+\tfrac{\rho}{2}+\tfrac{b}{8}\bigr)\bigr]
 \le q^\ell\bigl[H+2t+2(1-r^\ell)\bigr],
\]
using no bound whatsoever on $\|z\|_2$. Since $q=(1+4096t/b^2)^{-1}$ implies $q^{-\ell}\ge 1+4096\ell t/b^2$ and $1-r^\ell\le 64\ell t/b$,
\[
 H-\frac{S_j(y)}{w_i}\ge\frac{(4096\ell t/b^2)H-2t-128\ell t/b}{1+4096\ell t/b^2}.
\]
Because $H\ge b/2$, the numerator is at least $1920\ell t/b-2t\ge 1900\ell t/b$, and $\ell/(1+4096\ell t/b^2)$ is increasing in $\ell\ge 1$, so the right-hand side exceeds $bt/16$ for all $\ell\ge 1$. Hence $S_i(y)-S_j(y)>btw_i/16>\lambda$, so Lemma~\ref{lem:Mlq}(1) guarantees exact equality of $F$ and $\nabla F$ with the simulation. Fewer than $3(Q+1)k^4$ concentration tests occur, giving total failure probability below $0.005$. At the final probe, $F(y_{\rm out})\ge bw_N/2-\lambda/2\ge bw_N/4$.

\lead{Smoothness and final parameter choices}
For any displacement $v$ with $\|v\|_{D'}\le 1$, polarity of $V=(D')^\circ$ gives $|\nabla S_i(y)\cdot v|\le w_i/a_i=q^{i-1}\le 1$. Because the maximizer of $\Lambda_{V_i^+}$ is the Euclidean projection of $(y/a_i-h_i)/\rho$ onto $V_i^+$, its directional Lipschitz constant along $v$ is at most $\|v\|_2^2 w_i/(\rho a_i^2)\le C k w_i/a_i^2\le Ck/A$ by~\eqref{eq:quotient} and $s\le r^2$. By Lemma~\ref{lem:Mlq}(3) (using $\|S'(y)\cdot v\|_{q_*'}\le e$ and $1/[\lambda(q_*-1)]\le C'\log(2N)/(tw_N)$), the global smoothness constant in $\|\cdot\|_{D'}$ is at most $C''(k/A+\log(2N)/(tw_N))$. Whenever $s^{N-1}\ge\log(2N)/(kt)$, the first term dominates (up to a constant factor since $w_N=As^{N-1}$), so dividing $bw_N/4$ by $C''k/A$ yields~\eqref{eq:universal-gap}. Choosing $k=\lceil C N^2\log(2d(Q+1))\rceil\le d$ gives $Nt=O(1)$, $s^{N-1}=\Omega(1)$, and gap $\Omega(1/[N^3\log(2d(Q+1))])$. For fixed $Q=d^a$ and $k=d$, we have $\log(1/s)\le C_b t$ and $A^2\ge ct$: when $\alpha>3/2$, taking $N=\lfloor c_\alpha\sqrt{d\log d}\rfloor$ gives $s^{N-1}\ge d^{-\min((\alpha-3/2)/2,1/4)}$ and gap $>2d^{-\alpha}$; at $\alpha=3/2$, taking $N=\lfloor c\sqrt{d/\log d}\,\log\log d\rfloor$ gives $s^{N-1}\ge(\log d)^{-1/4}$ and gap $>2d^{-3/2}$.
\end{proof}

\section{High-Accuracy Gaussian-Frame Algorithm on Any Known Body}\label{sec:high-acc}

For $0<\eta\le1$ we prove the general high-accuracy upper bound
\begin{equation}\label{eq:high-acc-ub}
 O\!\left(\sqrt{d}\,\log^{5/2}\!\left(\frac{2d}{\eta}\right)\right)\quad\text{rounds with width }\poly(d,1/\eta)
\end{equation}
on any known compact convex body in its difference norm. The algorithm and the prediction rule are from Peng and Wu~\cite[Section~2 and Appendix~A]{PWGen}, building on~\cite{PWEuc}. The first step here absorbs the arbitrary affine term. The successive Gaussian laws then keep the objective at bounded scale in a changing coordinate system. A rejected local solution separates the unknown optimal law from the current prediction. We control the number of such cuts by pricing the mean and covariance changes together. Section~\ref{sec:fixed-width} will use only the polynomial-accuracy portion of this procedure.

\subsection{A Global Value Experiment}\label{sec:global-val}

Restrict to the localized slab $K_0\subset K$ from~\eqref{eq:K0} (or, in the value-only variant, the widened forward-difference slab $\widehat K_0$ constructed in Section~\ref{sec:conv} from $d+1$ interior value queries). Because the slab has positive width and contains a relative neighborhood of the linear minimizer in $K$, $K_0$ has nonempty relative interior in $\aff K$. With unit ball $K_0-K_0$, the objective $f$ is $O(1)$-Lipschitz on $K_0$; rescale $f$ by an absolute constant so that it is $1$-Lipschitz in $\|\cdot\|_{K_0-K_0}$ on $K_0$.

Place $K_0$ in affine coordinates satisfying $B_2^d/H_0'\subset K_0\subset B_2^d$ with $H_0'=4d^2(d+1)$. Specifically, map a maximal-volume inscribed simplex of $K_0$ to $\{0,e_1,\dots,e_d\}$: vertex-replacement optimality bounds every barycentric coordinate of $K_0$ by $1$ in modulus; subtracting the centroid $c_{\rm simp}$ and dividing by $4d$ puts $K_0\subset B_2^d$, while before division any perturbation of $c_{\rm simp}$ of Euclidean norm at most $1/[d(d+1)]$ preserves all barycentric inequalities, yielding $B_2^d/H_0'\subset K_0$. In these coordinates, write $f$ for the normalized objective, $r(y)=\max(1,\inf\{b>0:y\in bK_0\})$, and $\pi y=y/r(y)\in K_0$, and define
\begin{equation}\label{eq:sec8-e}
 e(y)=\frac{r(y)}{5H_0'}\bigl(2+f(\pi y)-f(0)\bigr)\qquad(y\in\RR^d).
\end{equation}
For variable $b\ge r(y)$, the perspective $b(2+f(y/b)-f(0))$ is jointly convex in $(b,y)$ and nondecreasing in $b$ (since $2+f(y/b)-f(0)\ge 1$ and $b\|y/b-y/b'\|_{K_0-K_0}\le b'-b$ for $b'\ge b$); hence $e(y)$ is convex as the minimum over $b\ge r(y)$. For $r(y)\le r(z)$, $r(y)\|\pi y-\pi z\|_{K_0-K_0}\le\|y-z\|_{K_0-K_0}+r(z)-r(y)$, and subadditivity of the gauge bounds $|r(z)-r(y)|\le H_0'\|z-y\|_2$. Thus $e$ is globally convex, Euclidean $1$-Lipschitz, satisfies $0\le e(y)\le 1+\|y\|_2$ and $e(\pi y)\le e(y)$, and minimizing $e$ to accuracy $c\eta/H_0'$ suffices. One parallel batch evaluates $e$ at polynomially many points of polynomial norm to any inverse-polynomial accuracy $\xi>0$ using interior gradient quadrature (Section~\ref{sec:conv}). In the value-only variant (on either $K_0$ or the widened slab $\widehat K_0$ in its centered chart $B_2^d/H_0'\subset K_0\subset B_2^d$), an exact value at $\pi y\in\partial K_0$ need not be an allowed interior query; instead query the strictly interior point $(1-\tau)\pi y\in\ri K_0\subset\ri K$ with $0<\tau\le\min\bigl(1/2,\,5H_0'\xi/r(y)\bigr)$ (along with $0\in\ri K_0$ once), which by the normalized $1$-Lipschitz bound in $\|\cdot\|_{K_0-K_0}$ incurs error at most $r(y)\tau/(5H_0')\le\xi$ in $e(y)$ (handling boundary points of $\widehat K_0$ identically).

Let $n$ be the first power of two exceeding $e^{65536}(2d/\min(\eta,1))^{64}$, and set $\ell=\log n$. Throughout Section~\ref{sec:high-acc}, $W,Z\sim\mathcal{N}(0,I_d)$ denote standard Gaussian vectors, and all matrix norms are operator norms unless subscripted by $F$ (Frobenius). Define $\tilde e(y)=\EE[e(y+Z/n)]$ and
\[
 h(y)=\tilde e(y)+\frac{\|y\|_2^2}{2n},\qquad
 \Phi_A(x,R)=A\,\EE\bigl[h(x+RW)\bigr]-\log|\det R|.
\]
By Jensen's inequality and $1$-Lipschitzness, $0\le\tilde e(y)-e(y)\le\sqrt{d}/n$. Keeping one bounded directional difference quotient on $e$ and integrating by parts once or twice against the Gaussian density (using the normal second and fourth moments) shows that $h$ is $C^\infty$ with global Hessian and third directional derivative norms bounded by $2n$ and $4n^2$, respectively. Moreover, Gaussian integration by parts gives exact unbiased observations for the mollified part $(\tilde e,\nabla\tilde e,\nabla^2\tilde e)$ at $y\in\RR^d$, and adding the deterministic quadratic derivatives yields the exact unbiased observation triple for $(h(y),\nabla h(y),\nabla^2 h(y))$:
\begin{equation}\label{eq:unbiased-h}
 \Bigl(e(y+Z/n)+\frac{\|y\|_2^2}{2n},\;\; n\,e(y+Z/n)Z+\frac{y}{n},\;\; n^2\,e(y+Z/n)(ZZ^\top-I)+\frac{I}{n}\Bigr).
\end{equation}

In any invertible Gaussian frame $(x,R)$, define the local objective and Gaussian potential
\[
 F(y)=A h(x+Ry),\qquad
 J(u,P)=\EE\bigl[F(u+PW)\bigr]-\log\det P\quad(P=P^\top\succ 0),
\]
which equals $\Phi_A(x+Ru,RP)$ up to a frame constant. Every nonsingular Gaussian law is uniquely represented by $(u,P)$ with $P\succ 0$ (right orthogonal rotations leave the law invariant), and $J$ has a unique global minimizer by quadratic growth, $-\log\det P$ barrier at the boundary, and strict convexity on $\RR^d\times\mathbb{S}_{++}^d$.

Initialize at $A=n^{-3}$ and frame $(0,n^2 I)$, and double $A\leftarrow 2A$ until $A$ reaches $n$, solving one restricted problem per doubling. Write $g_A(x,R)=\Phi_A(x,R)-\min\Phi_A$ for the unrestricted gap.

\begin{lemma}[Doubling gap and size bounds]\label{lem:doubling}
For any frame $(x,R)$ and $A>0$,
\begin{equation}\label{eq:doubling-gap}
 g_{2A}\le 2g_A+\sqrt{2dg_A}+d(1-\log 2),\qquad g_A\le g_{2A}+d.
\end{equation}
At $A=n^{-3}$ and $(0,n^2I)$, $g_A<0.001d$. At any $A\in[n^{-3},n]$ and frame with $g_A\le 2d$, one has $\|x\|+\|R\|_F\le n^3$.
\end{lemma}
\begin{proof}
Work in the optimal frame $(x_A^*,R_A^*)$ for $\Phi_A$, where first-order stationarity makes the expectation derivatives $(0,I)$. By convexity of the expectation term, $g_A(u,P)\ge\tr P-d-\log\det P$. Summing $\log p_i$ over positive $\log p_i$ and using $e^t-1-t\ge t^2/2$ for $t\ge 0$ gives $\log\det P\le\sqrt{2dg_A}$. At $2A$, the excess over $(x_A^*,R_A^*)$ is $2g_A+\log\det P$, whose minimum over all $(u,P)$ lies in $[d(\log 2-1),0]$ (comparing $2(p-1)-\log p$ at $p=1/2$ and $p=1$). Subtracting this minimum proves both inequalities in~\eqref{eq:doubling-gap}. At $(0,n^2I)$ and $A=n^{-3}$, comparison with the quadratic and entropy terms alone (for which $(0,n^2I)$ is optimal) gives $g_A<0.001d$. Finally, $\Phi_A(0,I)<0.01n^2$, while $\log p\le Ap^2/(4n)+2\ell$ for every singular value $p$ of $R$ leaves quadratic cost at least $(\|x\|^2+\|R\|_F^2)/(4n^4)-2d\ell$, giving $\|x\|+\|R\|_F\le n^3$ whenever $g_A\le 2d$.
\end{proof}

\subsection{Induction on Frames}\label{sec:frame-ind}

Set $c_0=1/16$, $C=4096\sqrt{d\ell}$, and $s=1/(16\sqrt{\ell})$. Within each doubling, let $(q,P_*)$ minimize $J(u,P)$ over $c_0 I\preceq P\preceq CI$ (with unrestricted $u\in\RR^d$), and define the compact search box
\[
 \mathcal{D}=\bigl\{(u,P):\|u\|\le 1280d\sqrt{\ell},\;c_0 I\preceq P\preceq CI,\;\|P\|_F^2\le 80Cd\bigr\}.
\]
A successful doubling returns $(\hat u,\hat P)\in\mathcal{D}$ with $J(\hat u,\hat P)\le J_*+n^{-100}$ (where $J_*=J(q,P_*)$), and updates the frame to $(x+R\hat u,R\hat P)$.

At entry to a doubling, let $\Pi$ be the orthogonal projector onto the eigenspace of eigenvalues $\ge C/2$ of the \emph{preceding} recorded factor $\hat P$ (with $\Pi=0$ initially), and set $g=\EE[\nabla F(W)]$ and $M_0=\EE[\nabla^2 F(W)]$. We maintain the five invariants
\begin{equation}\label{eq:frame-inv}
 g_A\le d,\qquad \|R^{-1}\|\le n^2,\qquad \|g\|\le\frac{10}{n},\qquad M_0+\Pi\succeq(1-n^{-5})I,\qquad \tr M_0\le 2.2d.
\end{equation}
At the first doubling ($A=2n^{-3}$, frame $(0,n^2I)$, $\Pi=0$), the deterministic quadratic term in $\nabla^2 F(y)=A R^\top\nabla^2 h(x+Ry)R$ equals $A R^\top(I/n)R=2I$, while the mollified part $A R^\top\nabla^2\tilde e(Ry)R$ has local gradient norm at most $A\|R\|=2/n$ and therefore (by Gaussian integration by parts against $W$) mean Hessian operator norm at most $2/n$ and trace at most $2\sqrt{d}/n$; thus $M_0\succeq(2-2/n)I$ and $\tr M_0\le 2d+2\sqrt{d}/n\le 2.2d$, verifying~\eqref{eq:frame-inv} together with Lemma~\ref{lem:doubling}. On any frame satisfying~\eqref{eq:frame-inv}, the size bound $\|x\|+\|R\|_F\le n^3$ yields global bounds $\|H_F\|_F\le n^9$ and $\|\nabla^3 F\|\le n^{13}$ (also after adding $\tfrac{1}{2}y^\top\Pi y$), value/gradient bounds $n^8(1+\|y\|^2)$ and $n^8(1+\|y\|)$, and derivative bounds $\le n^{30}$ for $J$ on $\mathcal{D}$ in the Euclidean product norm.

\begin{lemma}[Frame box, spectral gap, and invariant transfer]\label{lem:frame-ind}
Assume~\eqref{eq:frame-inv} holds at entry to a doubling, and (at any doubling after the first) that the preceding doubling's entry satisfied~\eqref{eq:frame-W} and its returned factor satisfied $\tr\hat P_{\rm prev}\le 80d$ and $g_{A/2}(\hat u_{\rm prev},\hat P_{\rm prev})<0.08d$ (which hold inductively from the initial frame where $\Pi=0$).
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Every comparison law $(u,P)$ of gap $g'$ at this entry satisfies
\begin{equation}\label{eq:frame-W}
 W_*=\tr P+s\|u\|\le 40(d+g').
\end{equation}
In particular, $(q,P_*)\in\mathcal{D}$.
\item Every $(\hat u,\hat P)\in\mathcal{D}$ with $J(\hat u,\hat P)\le J_*+n^{-100}$ satisfies $g_A(\hat u,\hat P)<0.08d$ and $\tr\hat P\le 80d$, and after doubling $A\leftarrow 2A$ the updated frame $(x+R\hat u,R\hat P)$ again satisfies~\eqref{eq:frame-inv} (so the inductive hypotheses propagate to the next doubling).
\item Defining $F_+(y)=F(y)+\tfrac{1}{2}y^\top\Pi y$, $g_f=\nabla F_+$, $H_f=\nabla^2 F_+$, and $H_0=\EE[H_f(W)]$, we have
\begin{equation}\label{eq:Fplus-inv}
 H_0\succeq\tfrac{1}{2}I,\qquad \tr H_0\le 4d,\qquad F_+(q)-\EE[F_+(W)]\le 24d.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
We establish~\eqref{eq:frame-W} inductively over doublings. First bound $W_\Pi=\tr(\Pi P)+s\|\Pi u\|$. Initially $\Pi=0$ so $W_\Pi=0$. At later doublings, represent the law $(u,P)$ in the \emph{preceding} frame as $(u',Q')$, so $u=\hat P^{-1}(u'-\hat u)$ and $P=\hat P^{-1}Q'O$ for an orthogonal $O$. Since $\|\Pi\hat P^{-1}\|\le 2/C$, taking the trace in an eigenbasis of $Q'$ bounds $\tr(\Pi P)\le(2/C)\tr Q'$, and applying the preceding~\eqref{eq:frame-W} to both $(u',Q')$ and $(\hat u,\hat P)$ together with $g_{A/2}\le g_A+d$ from~\eqref{eq:doubling-gap} yields
\begin{equation}\label{eq:Wpi}
 W_\Pi\le\frac{80}{C}(4d+g').
\end{equation}
Now let $v=u/\|u\|$ (any unit vector if $u=0$) and $M_t=\EE[\nabla^2 F(W+tv)]$ for $0\le t\le s$. On the event $|v^\top W|\le 10\sqrt{\ell}$, the shifted Gaussian density ratio lies in $[1/2,2]$ (since $s=1/(16\sqrt{\ell})$), while the $n^9$ Hessian bound times the Gaussian tail $e^{-50\ell}=n^{-50}$ controls the complement, giving
\begin{equation}\label{eq:Mt-comp}
 \tfrac{1}{2}M_0-n^{-20}I\preceq M_t\preceq 2M_0+n^{-20}I\qquad(0\le t\le s).
\end{equation}
At $(sv,I)$, integration by parts gives expectation derivatives $\bigl(g+\int_0^s M_t v\,dt,\,M_s\bigr)$. Applying the convex tangent at $(sv,I)$ to $(u,P)$ and bounding the value at $(sv,I)$ from below by the tangent at $(0,I)$, using~\eqref{eq:frame-inv} and~\eqref{eq:Mt-comp}, gives mean excess at least $-\|g\|\|u\|+(0.5-n^{-4})s\|u\|-\tfrac{s}{2}\|\Pi u\|-5ds^2$ and factor excess at least $(0.5-n^{-4})\tr P-\tfrac{1}{2}\tr(\Pi P)-5d$. Subtracting the entropy term via $\log p\le p/4+\log 4-1$ gives $g'\ge W_*/5-W_\Pi/2-7d$, and substituting~\eqref{eq:Wpi} yields~\eqref{eq:frame-W}. Because $J_*\le J(0,I)$ implies $g_A(q,P_*)\le d$,~\eqref{eq:frame-W} gives $\|q\|\le 80d/s=1280d\sqrt{\ell}$ and $\|P_*\|_F^2\le C\tr P_*\le 80Cd$, proving $(q,P_*)\in\mathcal{D}$.

For~(2), interpolate by $15/16$ from $(0,I)$ to the unrestricted optimum (ensuring the floor $c_0 I=I/16$ holds) and clip eigenvalues above $C$; decreasing covariance only lowers the expectation by Jensen's inequality, while clipping loses entropy at most $\sum_{p_i>C}\log(p_i/C)\le\sum p_i/C\le 40d/C$ by~\eqref{eq:frame-W}. Thus $g_A(\hat u,\hat P)\le d/16+40d/C+n^{-100}<0.08d$ (whence $\tr\hat P\le 40(d+0.08d)<80d$ by~\eqref{eq:frame-W}), and~\eqref{eq:doubling-gap} gives $g_{2A}\le d$ after doubling.

At $(q,P_*)$, $\EE[\nabla F(q+P_*W)]=0$ and, setting $L_*=\EE[\nabla^2 F(q+P_*W)]$, first-order optimality on $c_0 I\preceq P\preceq CI$ yields $(L_*P_*+P_*L_*)/2-P_*^{-1}=Z_--Z_+$ with $Z_-,Z_+\succeq 0$ supported on the floor $c_0$ and ceiling $C$ eigenspaces of $P_*$ respectively. Multiplying entry $(i,j)$ in a $P_*$-eigenbasis by $2p_ip_j/(p_i+p_j)$ gives
\[
 P_*L_*P_*=I+E_--E_+,\qquad E_-=c_0 Z_-,\qquad E_+=C Z_+\preceq\Pi_+,\qquad
 15\tr E_-+(1-1/C)\tr E_+\le d,
\]
where $\Pi_+$ projects onto the $C$-eigenspace of $P_*$ and the trace bound comes from testing the convex tangent of $J$ at $(q,P_*)$ against $(0,I)$. Applying $P_*L_*P_*\succeq I-\Pi_+$ to $v=(RP_*)^{-1}y$ gives $\|(I-\Pi_+)v\|\le\sqrt{2}n\|y\|$ from $\|\nabla^2 h\|\le 2n$, while $\|\Pi_+ v\|\le\|R^{-1}\|\|y\|/C$. Because $J$ is strongly convex with modulus at least $A/(n\|R^{-1}\|^2)\ge n^{-8}$ (from the quadratic term in $h$ and $\EE\|\Delta u+\Delta P W\|^2=\|\Delta u\|^2+\|\Delta P\|_F^2$), $J(\hat u,\hat P)\le J_*+n^{-100}$ implies $\|\hat u-q\|+\|\hat P-P_*\|_F\le\delta=n^{-45}$. Hence $\|\hat P^{-1}-P_*^{-1}\|\le 256\delta$, giving $\|(R\hat P)^{-1}\|\le n^2$. For any unit vector $v$ in $\operatorname{im}\Pi_+$, $\|(CI-\hat P)v\|\le\delta$ implies $\|(I-\Pi_{\rm new})v\|\le 2\delta/C$, so $\|\Pi_+ y\|\le\|\Pi_{\rm new}y\|+(2\delta/C)\|y\|$. Replacing $(q,P_*)$ by $(\hat u,\hat P)$ perturbs Gaussian arguments by at most $\delta(1+\|W\|)$ and therefore changes the doubled gradient $0$ and Hessian $2P_*L_*P_*$ by at most $n^{-10}$ (via the $n^9,n^{13}$ derivative bounds). Since $2(1+1/15)<2.2$, all five invariants in~\eqref{eq:frame-inv} transfer.

For~(3), $H_0=M_0+\Pi\succeq(1-n^{-5})I\succeq I/2$ and $\tr H_0\le 2.2d+\tr\Pi$; since $\tr\hat P_{\rm prev}\le 80d$, the number of eigenvalues $\ge C/2$ is at most $160d/C\le d$, giving $\tr H_0\le 4d$. Moreover,~\eqref{eq:Wpi} gives $\|\Pi q\|\le 400d/(Cs)\le 2\sqrt{d}$, while~\eqref{eq:frame-W} gives $\log\det P_*\le d\log 80$. Using $J_*\le J(0,I)$ and Jensen's inequality gives $F(q)-\EE F(W)\le\EE F(q+P_*W)-\EE F(W)\le\log\det P_*$, and adding $\tfrac{1}{2}\|\Pi q\|^2\le 2d$ yields~\eqref{eq:Fplus-inv}.
\end{proof}

\subsection{Local Optimization and Separation Cuts}\label{sec:local-cut}

For a fixed doubling, set $H=\sqrt{d\ell}$, $H_x=\sqrt{\ell}H$, $r=1/1024$, and $\theta=r/(4H)$. Rescale prediction coordinates $z=(X,Y)$ via $\mathcal{B}z=(H_x X,HY)$, letting $\mathcal{K}=\mathcal{B}^{-1}\mathcal{D}$ and $z_*=(X_*,Y_*)=\mathcal{B}^{-1}(q,P_*)$. Under the local norm $\|(u,P)\|_\loc^2=\|u\|^2/\ell+\|P\|_F^2$, we have $\|\mathcal{B}z\|_\loc=H\|z\|$. In parallel, run $\lceil16\ell\rceil$ independent copies for each upper endpoint $b$ of a uniform grid of spacing $n^{-500}$ on $[-n^{40},n^{40}]$; at least one guess satisfies $J_*\le b\le J_*+n^{-500}$, and we analyze this good bin. Discard only the affected copy if a constraint set is empty, a guard fails or the copy has not finished after $T=\lceil 2^{80}H\ell\rceil<n^4$ trials. A bin may yield no candidate. All other copies continue.

Initialize the iterate $y_c=(0,I)$. Given a prediction $m\in\mathcal{K}$, form the center $y=(1-\theta)y_c+\theta\mathcal{B}m$. One ordinary parallel batch (justified in Section~\ref{sec:price-stop}, including a separate independent sample group centered at $y_c$ whenever $y_c\notin\mathcal{L}_{\rm loc}$) yields uniform estimates $\widehat{J}$ and $\widehat{g}$ of $J$ and $\nabla J$ on the compact local ball $\mathcal{L}_{\rm loc}=\mathcal{D}\cap\{\|y'-y\|_\loc\le r\}$, together with $\widehat{J}(y_c)$, to error at most $n^{-2000}$. Pick $y'\in\mathcal{L}_{\rm loc}$ (e.g.\ on an $n^{-1200}$-net) satisfying
\[
 \langle\widehat{g}(y'),y''-y'\rangle\ge -n^{-800}\qquad\text{for all }y''\in\mathcal{L}_{\rm loc}.
\]
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \emph{Acceptance:} If $\widehat{J}(y')\le(1-\theta)\widehat{J}(y_c)+\theta b+n^{-400}$, update $y_c\leftarrow y'$ (keeping the prediction $m$ unchanged). After $\lceil 1024\ell/\theta\rceil$ acceptances, submit $y_c$ for validation. In the good bin on accurate data the gap $J(y_c)-J_*$ is at most $d e^{-1024\ell}+n^{-500}+2n^{-400}/\theta<n^{-350}$.
\item \emph{Rejection (cut):} Otherwise, keep $y_c$ and project $m$ onto the intersection of $\mathcal{K}$ with the closed half-space given by the cut
\[
 \bigl\{z\in\mathcal{K}:\langle\widehat{g}(y'),(1-\theta)y_c+\theta\mathcal{B}z-y'\rangle\le -n^{-400}/3\bigr\}.
\]
\end{itemize}
On accurate data, convexity of $J$, rejection, and $b\ge J_*$ ensure $z_*$ belongs to this halfspace, whereas every $z\in\mathcal{K}$ with $\|z-m\|\le 3$ satisfies $\|(1-\theta)y_c+\theta\mathcal{B}z-y\|_\loc=\theta H\|z-m\|=r\|z-m\|/4<r$, hence lies in $\mathcal{L}_{\rm loc}$ and is excluded by the variational inequality for $y'$. Letting $e_j$ be the unit vector from $m$ toward the projection yields a cut
\[
 s_j(z)=\langle e_j,z-m\rangle,\qquad s_j(z_*)\ge 3.
\]
Future predictions are restricted to $s_j(z)\ge 1$.

\subsection{The Two-Minimization Prediction Rule}\label{sec:pred-rule}

We establish the geometric accounting for arbitrary prices $c_j\in\RR^d$ and measured positive matrices $\widehat{G}\succeq I/8$ chosen before prediction $j$ (specified in Sections~\ref{sec:lin-price}--\ref{sec:price-stop}). Index by cuts $j\ge 1$, reusing predictions across acceptances. Initialize $D=I$ on the mean coordinates. On $\mathcal{K}_j=\{z\in\mathcal{K}:s_i(z)\ge 1\;\forall i<j\}$, define
\[
 B_j(z)=\tfrac{\beta}{2}\|Y\|_F^2+\beta\sum_{i<j} v_i^\top(X-c_i)+\sum_{i<j}\phi_i(s_i(z),t_i),\qquad
 \phi_i(s,t)=\frac{[(4a_i-s)_+^2-t]_+}{16a_i^2},\quad\beta=4096.
\]
Set $K_j=(D+\widehat{G}^{-1})^{-1}$ (so $D^{-1}/9\preceq K_j\preceq D^{-1}$), and for $u\in\RR^d$ write $b_u=\sqrt{1+u^\top K_j u}$ and
\[
 h_j(u)=b_u-1-\log\!\left(\frac{1+b_u}{2}\right),\qquad\nabla h_j(u)=\frac{K_j u}{1+b_u}.
\]
Convexity of $h_j$ follows in $K_j^{1/2}$-whitened coordinates from its radial and tangential Hessian eigenvalues $1/[b_u(1+b_u)]$ and $1/(1+b_u)$. Predict $m\in\arg\min_{z\in\mathcal{K}_j}\bigl[B_j(z)+\beta h_j(X-c_j)\bigr]$ (breaking ties deterministically).

Upon receiving cut $j$ ($s_j(z)\ge 1$), perform a second minimization over $\mathcal{K}_{j+1}=\mathcal{K}_j\cap\{s_j\ge 1\}$: take $B_j(z)+\beta h_j(X-c_j)-\tfrac{3}{8}\log s_j(z)$, and for each old cut $i<j$ with $r_i=4a_i-s_i(m)$ and $x_i=s_i(z)-s_i(m)$, replace $\phi_i$ by $0$ if $r_i\le 0$, or by $[(r_i-x_i)_+^2-(r_i-b_i)^2]_+/(16a_i^2)$ with $b_i=(r_i^2-t_i)/(2r_i)$ if $r_i>0$. Let $z'$ be a minimizer of this convex objective. Put $p_j=z'-m$, $u_0=m_X-c_j$, $u=z'_X-c_j$, and update
\[
 v_j=\nabla h_j(u),\quad D_+=D+2u_0u_0^\top+2uu^\top,\quad a_j=s_j(z')\ge 1,\quad t_j=0,\quad t_i\leftarrow t_i+\langle e_i,p_j\rangle^2\;(i<j).
\]

\begin{lemma}[Cut potential accounting]\label{lem:cut-acc}
For every prefix of $j$ cuts generated by the rule above,
\begin{equation}\label{eq:cut-acc}
 \frac{j}{2\beta}\le\frac{1}{2}\|Y_*\|_F^2+\sum_{i=1}^j v_i^\top(X_*-c_i).
\end{equation}
\end{lemma}
\begin{proof}
First, $z'$ minimizes $B_{j+1}$ with the updated parameters frozen. To see this, write $x=s_i(z')-s_i(m)$, and differentiate the old term at $z'$ with $t_i+x^2$ held fixed. For $r_i>0$ the sign of $(r_i-x)_+^2-(t_i+x^2)$ is positive exactly at $x<b_i$, and zero at $b_i$. Thus the active pieces and one-sided slopes agree with those of the replacement at $z'$. For $r_i\le0$, $(r_i-x)_+^2\le x^2$ for all $x$, so the
updated term is zero there and admits the zero subgradient. At a
tie the updated term can have an extra active slope. Its directional
derivative is then at least that of the constant replacement. The new logarithmic term has derivative $-3/(8a_j)=\partial_s\phi_j(a_j,0)$ and $\nabla h_j(u)=v_j$. Hence every feasible directional derivative of $B_{j+1}$ at $z'$ is nonnegative.

Second, at a tie the allowable slopes form the interval from the
quadratic slope to zero. The displaced term is nonnegative and
dominates the affine continuation of the active quadratic after the
$x^2$ cancellation below, hence it also dominates any convex
combination of these two supporting lines. In detail, for any
subgradient $b$ of $\phi_i(\cdot,t)$ at $s$, one has $\phi_i(s+x,t+x^2)\ge\phi_i(s,t)+bx$ (verified by expanding $(4a_i-s-x)^2-(t+x^2)=(4a_i-s)^2-t-2(4a_i-s)x$ on $x\le 4a_i-s$, beyond which the tangent is nonpositive). Evaluating at $m$ in direction $p_j=z'-m$, using first-order optimality of $m$ for $B_j+\beta h_j(\cdot-c_j)$, and noting $\phi_j(a_j,0)=9/16$ gives
\[
 \min B_{j+1}-\min B_j\ge\frac{9}{16}+\frac{\beta}{2}\|(p_j)_Y\|_F^2+\beta\bigl[\nabla h_j(u)^\top u-\nabla h_j(u_0)^\top(u-u_0)\bigr].
\]
By convexity of $h_j$, the bracket is at least $h_j(u_0)+\log((1+b_u)/2)$. Using $b-1\ge 2\log((1+b)/2)$ and $(1+b)/2\ge\sqrt{b}$ for $b\ge 1$, concavity of $\log$, $K_j\succeq D^{-1}/9$, and the rank-one determinant identity gives, counting the pair with multiplicity,
\[
 h_j(u_0)+\log\!\left(\frac{1+b_u}{2}\right)
 \ge\frac{1}{72}\sum_{x\in(u_0,u)}\log(1+2x^\top D^{-1}x)
 \ge\frac{1}{72}\bigl(\log\det D_+-\log\det D\bigr).
\]
Conversely, compare $\min B_{j+1}\le B_{j+1}(z_*)$. Any active $\phi_i$ in $B_{j+1}(z_*)$ is at most $1$ and requires $t_i=\sum_{k>i}\langle e_i,p_k\rangle^2<16a_i^2$; since $\langle e_i,p_i\rangle=a_i$, Cauchy--Schwarz gives $p_i^\top(I+\sum_{k>i}p_k p_k^\top)^{-1}p_i\ge a_i^2/(1+t_i)\ge 1/17$. Multiplying in reverse time and using $18\log(1+1/17)>1$ bounds $\sum_{i\le j}\phi_i(s_i(z_*),t_i)\le 18\log\det(I+\sum_{i\le j}p_i p_i^\top)\le 18\log\det D_{\rm end}+18\sum_{i\le j}\|(p_i)_Y\|_F^2$ (by Fischer's block-determinant inequality, $(p_i)_X=u-u_0$, and $\log(1+x)\le x$). Because $\beta/72=4096/72>18$ and $\min B_1\ge 0$, summing the lower bounds from $1$ to $j$ and comparing against $B_{j+1}(z_*)$ cancels the $\log\det D_{\rm end}$ and $\|(p_i)_Y\|_F^2$ terms, proving~\eqref{eq:cut-acc}.
\end{proof}

\subsection{Linear Price Estimation and Positive Random Time}\label{sec:lin-price}

To bound the unknown linear pairing $\sum_i v_i^\top(X_*-c_i)$ in~\eqref{eq:cut-acc} without knowing $q=H_x X_*$, we maintain an auxiliary Gaussian state $(M,S)$ with $0\preceq S\preceq I/2$ (initialized at $(0,0)$). For $0\le t\le 1$, set $C_t=I-t^2 S$ and $\mathcal{A}_t h=\EE[h(tM+C_t^{1/2}Z)]$; by addition of independent Gaussians, $\mathcal{A}_1\mathcal{U}_t=\mathcal{A}_t$ where $\mathcal{U}_t$ is the Ornstein--Uhlenbeck semigroup from Section~\ref{sec:quotient}. With $N=\lceil 128\ell\rceil$ and $\rho=1/64$, define the signed Lagrange nodes and weights
\[
 t_i=\frac{\rho i^2}{N^2},\qquad l_i=\prod_{j\ne i}\frac{j^2}{j^2-i^2}=(-1)^{i-1}\frac{2(N!)^2}{(N-i)!(N+i)!},\qquad
 b_i=|l_i|,\quad\gamma_i=\frac{b_i}{4i^2},\quad\nu=\frac{\rho}{4N^2}.
\]
Then $\sum_{i=1}^N l_i p(t_i)=p(0)$ for every polynomial $p$ of degree $<N$, $b_i\le 2$, $\sum\gamma_i\le 1$, and $\gamma_i t_i=\nu b_i$. Set
\[
 G=\sum_{i=1}^N b_i\mathcal{A}_{t_i}H_f,\qquad
 \psi(v)=\Bigl\|H_0-\sum_{i=1}^N l_i\mathcal{U}_{t_i}H_f(v)\Bigr\|_F^2,\qquad
 \mathcal{E}=\mathcal{A}_1\psi,
\]
recalling that $g_f(y)=A R^\top\nabla h(x+Ry)+\Pi y$ and $H_f(y)=A R^\top\nabla^2 h(x+Ry)R+\Pi$ incorporate both the frame-transformed quadratic term $(A/n)R^\top R$ from~\eqref{eq:unbiased-h} and the known projector $\Pi$. For every unit vector $v\in\RR^d$, positivity of $H_f$ and Cauchy--Schwarz give $1/2\le v^\top H_0 v\le v^\top G v+\sqrt{\mathcal{E}}$ (at the first doubling $A=2n^{-3},R=n^2I,\Pi=0$ and root $(M,S)=(0,0)$, every $\mathcal{A}_{t_i}H_f=H_0\succeq(2-2/n)I$ and $\sum b_i\ge b_1=2N/(N+1)\ge 1$, so $G\succeq(2-2/n)I$ passes the curvature test with wide margin). We measure $G$ to operator error $\le n^{-10000}$ (symmetrizing) and abort the copy if $\lambda_{\min}(\widehat{G})<1/4$ (which on accurate data forces $\mathcal{E}>1/32$); otherwise $\|G^{-1}\|,\|\widehat{G}^{-1}\|\le 8$. Initially $(M,S)=(0,0)$, where the Hermite expansion of $H_f$ (killed through degree $N-1$ by $\sum l_i\mathcal{U}_{t_i}$, with remaining multipliers bounded by $2N\rho^N$) and $\|H_f\|_F\le n^9$ imply $\mathcal{E}<n^{-900}$.

Define $d_f(y)=g_f(y)^\top y-F_+(y)$ and the nonnegative analysis Lyapunov potential
\[
 \mathcal{L}=\sum_{i=1}^N\gamma_i\bigl[F_+(q)+\mathcal{A}_{t_i}(d_f-g_f^\top q)\bigr]\ge 0.
\]
At the root,~\eqref{eq:frame-inv}, \eqref{eq:Fplus-inv}, and $\EE[g_f(W)^\top W]=\tr H_0$ yield $\mathcal{L}\le 29d$. Differentiating with respect to $M$ gives
\begin{equation}\label{eq:grad-L}
 \nabla_M\mathcal{L}=b_0-\nu Gq,\qquad b_0=\sum_{i=1}^N\gamma_i t_i\mathcal{A}_{t_i}\bigl[H_f(y)y\bigr].
\end{equation}
Notice that $b_0$, $G$, $\nabla_M\mathcal{E}$, and $\nabla_M G$ depend only on measurable averages (using the Gaussian score multiplier $tC_t^{-1/2}Z$ to differentiate $\mathcal{A}_t$).

\begin{lemma}[Positive random time for exact linear drift]\label{lem:rand-time}
Fix $w\in\RR^d$ and $T_0=2^{16}\ell$ such that $S+T_0 ww^\top\preceq I/2$. Let $\varphi_s$ denote the centered scalar normal density of variance $s$, and draw $s\in(0,T_0]$ with density proportional to $p(s)=4s^{-2}\varphi_s(2-s/2)$. Update $M'=M+(2-s/2)w$ and $S'=S+sww^\top$. For every measurable integrand $h:\RR^d\to\RR$ of at most polynomial growth (ensuring absolute integrability and differentiability under the relevant Gaussian shifts) whose reduced expectation $a_s(y)=\EE[h(t(M+yw)+(I-t^2(S+sww^\top))^{1/2}Z)]$ satisfies $\|a_{T_0}(\sqrt{T_0}Z_1)\|_{L^2}\le n^{800}$ ($Z_1\sim\mathcal{N}(0,1)$),
\begin{equation}\label{eq:rand-time}
 \bigl|\EE_s[\mathcal{A}'_t h]-\mathcal{A}_t h-w^\top\nabla_M\mathcal{A}_t h\bigr|\le n^{-1100}.
\end{equation}
\end{lemma}
\begin{proof}
Evaluating the untruncated Laplace transform via $s=u^{-2}$ and the classical identity $\int_0^\infty e^{-(a^2 u^2+b^2/u^2)/2}\,du=\sqrt{\pi/2}\,e^{-ab}/a$ ($a>0,b\ge 0$; verified via $v=au-b/u$, and differentiated in $a$ to evaluate the $u^2$-weighted integral) yields
\[
 \int_0^\infty e^{\theta s}p(s)\,ds=\bigl(\tfrac{1}{2}+\sqrt{\tfrac{1}{4}-2\theta}\bigr)e^{1-2\sqrt{1/4-2\theta}}\qquad(\theta<1/8),
\]
giving total mass $1$ and mean $2$. Writing $T'=T_0$ and $c=2-T'/2$, covariance completion expresses $a_s(y)=\EE[a_{T'}(y+\sqrt{T'-s}\,Z_1)]$. Substituting $u=\sqrt{(T'-s)/s}$ evaluates the unnormalized mixture density ratio relative to $\varphi_{T'}$ explicitly via the same two scalar integrals:
\begin{align*}
 \int_0^{T'}p(s)\frac{\varphi_{T'-s}(z-2+s/2)}{\varphi_{T'}(z)}\,ds
 &=\frac{8}{\sqrt{2\pi T'}\,T'}\int_0^\infty(1+u^2)\exp\!\left(-\frac{(2u+(c-z)/u)^2}{2T'}\right)du\\
 &=\begin{cases}
  1+z/T', & z\ge c,\\
  (4-z)e^{-4(c-z)/T'}/T', & z<c.
 \end{cases}
\end{align*}
This ratio differs from $1+z/T'$ only for $z<c\le -0.49T'$, by at most $3(1+|z|/T')$. Combining its $L^4$ norm with the fourth root of the Gaussian tail $\PP(\sqrt{T'}Z_1<c)$ gives $L^2(\varphi_{T'})$ error at most $10 e^{-T'/34}<n^{-1910}$ after normalizing the truncated mass (since $0.49^2/8>1/34$ and $T'/34>1927\ell$). Integrating $a_{T'}(z)$ against $(1+z/T')\varphi_{T'}(z)$ equals $\mathcal{A}_t h+w^\top\nabla_M\mathcal{A}_t h$ identically; Cauchy--Schwarz with $\|a_{T'}(\sqrt{T'}Z_1)\|_{L^2}\le n^{800}$ proves~\eqref{eq:rand-time}.
\end{proof}

\subsection{Paying for Changes in Covariance via Matrix Exponentials}\label{sec:cov-trace}

Because the desired step direction is proportional to $G^{-1}v_j$ and $G$ evolves between cuts, we control the accumulated covariance $S$ using a shifted inverse and matrix exponential trace. At a parent passing the curvature test ($\lambda_{\min}(\widehat{G})\ge 1/4$), set
\[
 R_0=D^{-1},\quad R_1=D_+^{-1},\quad V=(G+R_0)^{-1},\quad
 B=2^{14}\sqrt{\ell},\quad \zeta=2^{-10},\quad \xi=\frac{\zeta}{32},\quad \chi=\frac{\xi}{16},
\]
\[
 A_e=\chi B^2 S-\zeta V,\qquad P_e=\exp(A_e),\qquad \mathcal{M}=\tr P_e,\qquad Q_e=\zeta V P_e V.
\]
Abort the copy if $\|S\|\ge 1/4$. Otherwise, on a cut, apply Lemma~\ref{lem:rand-time} with $w=\widehat{G}^{-1}v_j/B$ and put $W_b=B^2 ww^\top$.

Keep the measured denominator $a=1+\sqrt{1+u^\top K_j u}$ (from the second minimization, using $K_j=(D+\widehat{G}^{-1})^{-1}$) fixed, set $\widehat{V}=(\widehat{G}+R_0)^{-1}$, and put $z=VR_0u/a$. Matrix multiplication verifies $K_j=(D+\widehat{G}^{-1})^{-1}=\widehat{G}\widehat{V}R_0$, so $Bw=\widehat{G}^{-1}v_j=\widehat{V}R_0u/a$ shares the exact same denominator $a$. Keeping only $uu^\top$ in $D_+-D\succeq uu^\top$ gives $R_0-R_1\succeq R_0uu^\top R_0/(1+u^\top R_0 u)$, and since $K_j\succeq R_0/9$ (as $\lambda_{\min}(\widehat{G})\ge 1/4$ and $D\succeq I$),
\[
 W=zz^\top\preceq 9L_D,\qquad L_D=V(R_0-R_1)V\preceq V\preceq 8I.
\]
The identical calculation with $\widehat{V}\preceq 8I$ gives $\|Bw\|\le\sqrt{72}<9$ deterministically from the measured matrix test (ensuring $S+T_0 ww^\top\preceq I/2$, as $T_0\cdot 81/B^2<1/4$), while $R_0^2\preceq R_0$ gives $\|R_0 u\|/a\le 3$ and hence $\|Bw-z\|=\|\widehat{V}(G-\widehat{G})V R_0 u/a\|\le 192 n^{-10000}$ whenever $\|\widehat{G}-G\|\le n^{-10000}$.

Because the child's actual curvature $G'$ is unknown when drawing $s$, define the pending trace potential (with $Y=\chi(s-16)W_b$)
\begin{equation}\label{eq:M-pend}
 \mathcal{M}'_{\rm pend}=\tfrac{1}{2}\bigl(\mathcal{M}+\tr\exp(A_e+2Y)\bigr)+\langle Q_e,G'-G\rangle+n^{-100}.
\end{equation}
Notice $\mathcal{M}'_{\rm pend}\ge 0$ (since $G'\succeq 0$ and $VGV\preceq 8I$, while $\zeta\cdot 8<1/2$).

\begin{lemma}[Matrix-exponential trace dominance and expected decrease]\label{lem:trace-exp}
On accurate data, at any child passing the curvature test, $\mathcal{M}'\le\mathcal{M}'_{\rm pend}$. Moreover, $\EE_s[\tr\exp(A_e+2Y)]\le\mathcal{M}$.
\end{lemma}
\begin{proof}
First establish the general symmetric trace-exponential bound: for symmetric $A,Z$,
\[
 \tr e^{A+Z}\le\tr e^A+\tr(e^A Z)+\tfrac{1}{2}e^{\|Z\|}\tr(e^A Z^2).
\]
Indeed, the Fr\'echet derivative of $e^B$ in direction $Y$ is $\int_0^1 e^{(1-t)B}Y e^{tB}\,dt$, whose pairing with $X$ defines a positive bilinear form with eigenbasis coefficients $\int_0^1 e^{(1-t)b_i+tb_j}\,dt\le(e^{b_i}+e^{b_j})/2$, giving quadratic form $\le\tr(e^B X^2)$. Along $B(t)=A+tZ$, $g(t)=\tr(e^{B(t)}Z^2)$ satisfies $|g'(t)|\le\|Z\|g(t)$ by Cauchy--Schwarz for this positive form, so $0\le\tfrac{d^2}{dt^2}\tr e^{A+tZ}\le g(t)\le e^{\|Z\|}g(0)$, and integrating twice proves convexity and the bound.

At a passing child, set $V'=(G'+R_1)^{-1}$ and $E=V'-V$. Expanding $V'-V=V(G+R_0-G'-R_1)V'$ gives $E+V(G'-G)V=L_D+E(G'+R_1)E\succeq L_D+E^2/8$. Setting $X=\xi W-\zeta E$, we have $2\|X\|\le 2(72\xi+8\zeta)<1/8$ and $W^2\preceq 72W$, so by $(A-B)^2\preceq 2A^2+2B^2$,
\[
 X+2X^2\preceq(\xi+288\xi^2)W-\zeta E+4\zeta^2 E^2\preceq\zeta V(G'-G)V,
\]
using $9(\xi+288\xi^2)<\zeta$ and $4\zeta^2<\zeta/8$. Applying the trace-exponential bound at $2X$ (using $e^{2\|X\|}<2$) gives $\tr\exp(A_e+2X)\le\mathcal{M}+2\langle Q_e,G'-G\rangle$. Replacing $W$ by $W_b$ perturbs the exponent by $<n^{-9900}$ while $\chi B^2=512\ell$ bounds the exponent eigenvalues by $257\ell$, costing $<n^{-100}$ in the trace. Since the child exponent is $A_e'=\chi B^2(S+sww^\top)-\zeta V'=\tfrac{1}{2}(A_e+2\xi W_b-2\zeta E)+\tfrac{1}{2}(A_e+2Y)$, convexity of $\tr\exp$ gives $\mathcal{M}'\le\mathcal{M}'_{\rm pend}$.

For $\EE_s[\tr\exp(A_e+2Y)]$, the Laplace transform of Section~\ref{sec:lin-price} gives $\EE_s[s]\le 3$ and $\EE_s[(s-16)^2 e^{162\chi|s-16|}]<2^{14}$ after truncation (the untruncated moment at $1/16$ is $<2$, $s^2\le 600e^{s/32}$, $162\chi<1/1024$, and retained mass exceeds $0.99$). Applying the trace bound to $2Y$ with $W_b^2\preceq 81 W_b$ gives expected increase at most $2\chi\tr(P_e W_b)(3-16+81\chi\cdot 2^{14})\le 0$.
\end{proof}

\subsection{Complete Potential, Batch Measurements, and Proof of the High-Accuracy Bound}\label{sec:price-stop}

Define the total potential $\mathcal{W}=\mathcal{L}+n^{30}\mathcal{E}+n^{-20}\mathcal{M}$ (using $\mathcal{M}'_{\rm pend}$ pending a child measurement), initialized at $\mathcal{W}\le 30d$. Before each prediction, compute the measured version of the price
\begin{equation}\label{eq:ideal-price}
 c^{\rm ideal}=(\nu H_x)^{-1}G^{-1}\bigl[b_0+n^{30}\nabla_M\mathcal{E}+n^{-20}(\nabla_M G)^* Q_e\bigr],
\end{equation}
where $[(\nabla_M G)^* Q_e]_k=\langle\partial_{M_k}G,Q_e\rangle$ holding $Q_e$ fixed.

It is useful to separate the observations that drive a copy from the
quantities that bound its running time. A trial uses at most two
successive batches. Copies and guesses run in parallel, padding a
missing batch if necessary. Table~\ref{tab:timing} gives the order.

\begin{table}[htbp]
\centering
\caption{Information available in a doubling. Only the middle column
is used for decisions. A cut starts a new prediction.}
\label{tab:timing}
\small
\renewcommand{\arraystretch}{1.19}
\begin{tabularx}{\linewidth}{@{}p{.17\linewidth}XX@{}}
\toprule
Stage & Observable data and actions & Used in the proof \\
\midrule
New prediction &
Estimate the price and curvature in an auxiliary batch. Check
$\widehat G$ before $S$, then minimize to get $m$. &
The proof identifies a good guess $b$ using $J_*$. A passing child permits replacing
the pending trace by the actual trace. \\
Local trial &
Form $y$ from $y_c,m$. Estimate on the local ball and at $y_c$
in one ordinary batch, then select $y'$. &
Uniform accuracy permits the selection of $y'$ after seeing the replies. \\
Acceptance &
Update $y_c$ and reuse $m$ and the auxiliary data. &
The gap to $J_*$ contracts up to the estimation errors.
The potential $\mathcal W$ stays fixed. \\
Cut &
Keep $y_c$, compute the separating direction and second minimizer,
then draw $s$ and update $M,S$. &
The cut keeps $z_*$. Use the pending trace
in~\eqref{eq:M-pend} before any child check. \\
Validation &
Use a fresh batch on the submitted list and the fallback. &
One accurate candidate suffices. The selected copy can come from any bin. \\
\bottomrule
\end{tabularx}
\end{table}

\lead{Estimating the two batches}
All required expectations and derivatives can be estimated in polynomial width:
\begin{itemize}
\setlength{\itemsep}{2pt}
\item \emph{Auxiliary batch:} Across at most $T=\lceil 2^{80}\sqrt{d\ell}\,\ell\rceil$ trials, $\|Bw\|\le 9$ from the measured matrix test bounds each increment to $M$ by $(2+T_0/2)9/B$, giving $\|M\|\le T(2+T_0/2)9/B\le 2^{86}\sqrt{d}\,\ell^2<n$ deterministically. Combined with Section~\ref{sec:frame-ind}'s derivative bounds, $\|\psi\|_\infty\le n^{22}$, $\|C_t^{-1/2}\|\le 2$, and $\|Q_e\|\le n^{260}$, every auxiliary integrand satisfies the polynomial-growth and $L^2$ bound $n^{800}$ of Lemma~\ref{lem:rand-time}. To form the ideal unbiased estimators of $G,b_0,\mathcal{E}$ and their $M$-gradients (prior to the tiny truncation and evaluation biases bounded below), sample the Gaussian arguments $v$ before any queries and set $y_{\rm phys}=x+Rv$. Form exact unbiased observations of $(h,\nabla h,\nabla^2 h)$ at $y_{\rm phys}$ via~\eqref{eq:unbiased-h}---adding the known quadratic triple $(\|y_{\rm phys}\|_2^2/(2n),\,y_{\rm phys}/n,\,I/n)$ to the mollification triple $e(y_{\rm phys}+Z/n)\cdot(1,nZ,n^2(ZZ^\top-I))$ \emph{before} the frame transformation---then transform to $(F,\nabla F,\nabla^2 F)$ via $(A,\,A R^\top,\,A R^\top(\cdot)R)$ and add the known projector terms $(\tfrac{1}{2}v^\top\Pi v,\,\Pi v,\,\Pi)$ to obtain exact unbiased observations of $(F_+(v),g_f(v),H_f(v))$. Use the inner product of two conditionally independent estimates of $H_0-\sum l_i\mathcal{U}_{t_i}H_f(v)$ at each $v$ for $\psi$ and the Gaussian shift score for $M$-gradients. Truncating elementary samples with any Gaussian coordinate exceeding $n$ in modulus (costing $<n^{-20000}$ by Cauchy--Schwarz), evaluating $e$ to $n^{-40000}$, and averaging $n^{30000}$ independent samples achieves errors $\le n^{-10000}$ and batch failure probability $\le n^{-30000}$ by Hoeffding's inequality and a union bound. Plugging measured inputs into~\eqref{eq:ideal-price} yields price error $\le n^{-3000}$ and $\|c\|\le n^{1500}$.
\item \emph{Ordinary batch:} Sample at the center $(u_0,P_0)$ of $\mathcal{L}_{\rm loc}$ to estimate $J$ and $\nabla J$ uniformly on $\mathcal{L}_{\rm loc}$, and simultaneously draw an independent sample group centered at $y_c$ whenever $y_c\notin\mathcal{L}_{\rm loc}$ to estimate $J(y_c)$ directly. For every sampled local vector $v$ with $y_{\rm phys}=x+Rv$, evaluate the unbiased observation of $F(v)=Ah(y_{\rm phys})$ by adding the known quadratic term $\|y_{\rm phys}\|_2^2/(2n)$ to $e(y_{\rm phys}+Z/n)$ before scaling by $A$ (just as in~\eqref{eq:unbiased-h}). Any $(u,P)\in\mathcal{L}_{\rm loc}$ has $a=P_0^{-1}(u-u_0)$ with $\|a\|\le 16r\sqrt{\ell}$ and factor $P_0^{-1}P$ whose singular values $p_i$ satisfy $\sum(p_i-1)^2\le(16r)^2$ (distance to the orthogonal group is at most distance to $I$). Writing $a_i$ in the left singular basis of $P_0^{-1}P$, direct Gaussian integration bounds the log likelihood-ratio second moment by
\[
 \sum_{i=1}^d\left[-\log p_i-\tfrac{1}{2}\log(2-p_i^2)+\frac{a_i^2}{2-p_i^2}\right]\le 3\sum_{i=1}^d(p_i-1)^2+2\|a\|^2\le\ell.
\]
Using the Gaussian shift and covariance density scores $P^{-1}b$ and $\operatorname{sym}(P^{-1}(bb^\top-I))$ ($b=P^{-1}(v-u)$), adding exact entropy terms $-\log\det P$, truncating observations at $n^{10000}$ and likelihoods at $n^{15000}$, evaluating $e$ to $n^{-40000}$, averaging $n^{70000}$ samples (both at $(u_0,P_0)$ and, separately, at $y_c$), and union-bounding over an $n^{-2500}$-net of $\mathcal{L}_{\rm loc}$ (log size $O(d^2\ell)$) achieves errors $\le n^{-2000}$ on $\mathcal{L}_{\rm loc}\cup\{y_c\}$ and failure probability $\le n^{-30000}$.
\end{itemize}

\lead{Implementation and uniformity}
Use the nearest net point for each requested value and derivative, including at data-dependent minimizers. The derivative bounds make this interpolation error less than $n^{-2100}$. For a target law, the omitted likelihood mass is at most $e^\ell n^{-15000}$ by the second moment. The target second moments of the observations, including the scores, are below $n^{1600}$ by the same Gaussian moment bounds. Clipping the observations first therefore bounds the two biases by $n^{1600-10000}$ and $n^{-4999}$, respectively. The deterministic evaluation error remains negligible even after both truncations. Use the same elementary Gaussian cutoff in both batches.

Before sampling, check that the common entry frame satisfies $\|x\|+\|R\|_F\le n^3$ and $\|R^{-1}\|\le n^2$. If a required inverse, price bound or constrained minimization fails within a copy, discard only that copy. These rules keep every query bounded on erroneous histories. Ties in compact convex minimizations can be resolved by choosing the point of smallest Euclidean norm. Equivalently one can minimize with a vanishing strictly convex penalty, taking limits of finite grid searches with vanishing constraint relaxation. For each fixed penalty, uniform continuity on the search box allows grid errors smaller than the relaxation, and compactness gives convergence to the unique minimizer. Resolve ties in finite searches by the first minimizing index. These limits and tests are Borel. The same argument with relaxed inequalities computes the extrema in Section~\ref{sec:certify} on a fixed compact ball.

\lead{Stopping time and completion of~\eqref{eq:high-acc-ub}}
Fix the good bin $b\in[J_*,J_*+n^{-500}]$. In the analysis only, freeze a copy immediately before using any inaccurate batch (keeping the pending trace if frozen after drawing $s$). At a child check curvature before the test on $S$, using the actual trace only after a pass. At the trial cap an unmeasured child keeps its nonnegative pending trace. All accuracy events here concern the current batch only. Their conditional failure bounds apply up to the first error and require no conditioning on future events. On accurate data, conditioning on the history through $v_j$ before drawing the random time $s$,~\eqref{eq:grad-L}, Lemma~\ref{lem:rand-time}, Lemma~\ref{lem:trace-exp}, and~\eqref{eq:ideal-price} give
\begin{equation}\label{eq:drift-W}
 \EE\bigl[\Delta\mathcal{W}\bigm|\text{history}\bigr]\le -\kappa v_j^\top(X_*-c_j)+n^{-50},\qquad
 \kappa=\frac{\nu H_x}{B}\ge 2^{-38}\frac{H}{\ell^2},
\end{equation}
because $w^\top\nabla_M\mathcal{W}$ pairs $w=G^{-1}v_j/B$ with $\nu H_x G c^{\rm ideal}-\nu G q$ up to measurement and random-time errors fitting inside $n^{-50}$. Replacing $\mathcal{M}'_{\rm pend}$ at a passing child does not increase $\mathcal{W}$, while any accurate guard stop either fails the curvature test ($\mathcal{E}>1/32$, so $\mathcal{W}\ge n^{30}/32>n^{25}$) or reaches $\|S\|\ge 1/4$ (where $\mathcal{M}\ge\exp(128\ell-8\zeta)$, so $n^{-20}\mathcal{M}>n^{25}$). Acceptances leave $\mathcal{W}$ unchanged. Summing~\eqref{eq:drift-W} through stopping and applying Lemma~\ref{lem:cut-acc} gives, for the number $j$ of actual cuts,
\[
 \EE\Bigl[\mathcal{W}_{\rm end}+\frac{\kappa j}{2\beta}\Bigr]\le 30d+T n^{-50}+\frac{\kappa}{2}\|Y_*\|_F^2\le 32d,
\]
since $\|Y_*\|_F^2=\|P_*\|_F^2/H^2\le 80Cd/H^2$ and $\kappa\cdot 40Cd/H^2\le d$. By Markov's inequality, guard stops have negligible probability and reaching $T/2$ cuts has probability $<0.01$; the acceptance cap $\lceil 1024\ell/\theta\rceil$ is below $T/2$. Thus each copy in the good bin succeeds with probability $>0.9$. Conditional on the incoming good history, the chance that none of the good bin's copies succeeds is at most $0.1^{\lceil16\ell\rceil}$. No other bin is required to succeed.

Validate every surviving candidate in $\mathcal D$ from every bin, together with the fallback $(0,I)$ even if no copy survives. Conditional on the resulting list, use fresh independent direct estimates of $J$ in one parallel batch and choose the smallest estimate. If one copy from the good bin succeeds and all validation errors are at most $n^{-2000}$, the selected gap is at most $n^{-350}+2n^{-2000}<n^{-100}$.

The ordinary estimate at each candidate gives total validation failure probability at most $n^{600}n^{-30000}$ by a union bound. Adding $0.1^{\lceil16\ell\rceil}$ gives conditional failure probability below $n^{-5}$ per doubling. Across all $O(\ell)$ doublings, total rounds are $O(\ell\cdot H\ell)=O(\sqrt{d}\,\ell^{5/2})=O(\sqrt{d}\,\log^{5/2}(2d/\eta))$. At $A=n$, comparing $\Phi_n(x,R)$ against the Gaussian centered at an $e$-minimizer with factor $I/n$ gives $\Phi_n(x,R)\le n\min e+O(d\ell)$. Using Jensen's inequality and $\log|\det R|\le 3d\ell$ gives $e(x)-\min e\le O(d\ell/n)$, and returning $\pi x\in K_0$ (with fallback in $K_0$ on abort) achieves~\eqref{eq:high-acc-ub} under both criteria. Indeed the contribution from any failed doubling is at most $O(\ell)n^{-5}$ times the normalized oscillation on $K_0$. \qed

\section{Nested instances at arbitrarily high precision}\label{sec:high-prec}

The upper bound~\eqref{eq:high-acc-ub} uses batch width $\poly(d,1/\eta)$. When the batch width $Q\le d^a$ is fixed independently of $\eta$, no uniform depth ceiling depending solely on $d$ is possible. We now prove Theorem~\ref{thm:high-prec-lb}, establishing a nested obstruction of depth $\Omega(\sqrt{d/U}\log(1/\eta))$ on \emph{every} compact convex body without any upper restriction on $\log(1/\eta)$.

\begin{proof}[Proof of Theorem~\ref{thm:high-prec-lb}]
Apply the inscribed-simplex affine chart of Section~\ref{sec:global-val} to the entire body $K$, scaled by its inner radius so that the image contains $B_2^d$ and is contained in $H B_2^d$ with $H=4d^2(d+1)$. The linear map from the difference norm $\|\cdot\|_D$ to $\|\cdot\|_2$ has operator norm at most $2H$, so pulling back any globally $1$-smooth Euclidean objective and dividing by $(2H)^2$ yields a globally $1$-smooth objective on $K$ (the same scaling applies to any symmetric unit ball in its defining norm).

Write $U=\log(10^5(Q+1)d^3)$ and $V=\log(2\cdot10^5d^3)\le U$.
We prove the stronger implication, for sufficiently large $d$,
\begin{equation}\label{eq:extended-high}
 U\le d/16384,\qquad 0<\eta\le e^{-80V}
 \quad\Longrightarrow\quad
 T_Q(K,\eta)\ge c\sqrt{d/U}\log(1/\eta).
\end{equation}
The width governs the threshold in a cap test. The loss of accuracy
within one level depends only on the product of this threshold and
the number of directions. To keep that product logarithmic in $d$
even when $U$ is larger, set
\[
 t=16\sqrt{U/d},\qquad N=\left\lfloor V/(64t)\right\rfloor.
\]
Then $2\le N\le d/2$, $N\asymp V\sqrt{d/U}$, $t\le1/8$ and
$d^{-4}\le t/4$. Take the \emph{unsmoothed} random maximum $F$ of Section~\ref{sec:euclid-lb} with all of its parameters $(b,s,M,A,a_i,w_i,\tau)$ and minimizer $u=\sum_{i=1}^N a_i h_i$ ($\|u\|_2=1/2$). For every draw, $F$ is convex, $1$-Lipschitz, nonnegative, vanishes at $u$, and admits a simulator over $N$ batches of up to $Q+1$ probes each revealing one new direction per batch. In each spherical cap test of Section~\ref{sec:euclid-lb}, because the net rounding error satisfies $d^{-4}\le t/4$, the unrounded cap threshold is at least $t/2-d^{-4}\ge t/4$; since the remaining subspace dimension is at least $d-N+1$, each cap test fails with probability at most
\[
 2\bigl(1-(t/4)^2\bigr)^{(d-N)/2}\le 2\exp\!\left(-\frac{16U}{d}\cdot\frac{d-N}{2}\right)\le 2e^{-4U}
\]
for large $d$. Taking a union bound over all $(Q+1)N^2$ tests shows that with probability above $0.999$, the actual and simulated functions agree identically on balls of radius $\rho=t\tau/8$ around every probe and are at least $G=MA(bs)^{N-1}$ there, for any deterministic post-processing of simulated replies and any fixed prefix history from earlier levels. Moreover, using $A^2\ge t/4$, $Nt\le V/64$, $b\ge e^{-2t}$, $s\ge e^{-5t}$, and $\log(1/t)\le\tfrac{1}{2}\log d\le V/6$, we have
\[
 e^{-V}\le\min(G,\rho)\qquad\text{and}\qquad G\le 1.
\]

Now choose $J\ge 1$ independent copies $(F_1,u_1),\dots,(F_J,u_J)$ and nest them inside shrinking balls: set
\[
 \theta=\frac{G}{128},\qquad R_j=\theta^{j-1},\qquad c_1=0,\qquad c_{j+1}=c_j+R_j u_j,
\]
\[
 B_j(x)=R_j^2\max\!\left\{F_j\!\left(\frac{x-c_j}{R_j}\right)-\frac{G}{4},\;\left\|\frac{x-c_j}{R_j}\right\|_2-1\right\},
 \qquad B(x)=\max\bigl(0,B_1(x),\dots,B_J(x)\bigr).
\]
Then $B$ is convex and $1$-Lipschitz (level $j$ is $R_j$-Lipschitz with $R_j\le 1$). The terminal center $c_{J+1}$ satisfies $\|c_{J+1}\|_2\le\tfrac{1}{2}\sum_{j=0}^{J-1}\theta^j<\tfrac{1}{2(1-\theta)}<1$, so $c_{J+1}\in B_2^d$. In level $j$, its normalized displacement from $u_j$ is $\|(c_{J+1}-c_j)/R_j-u_j\|_2\le\tfrac{\theta}{2(1-\theta)}<G/8$; by $1$-Lipschitzness of $F_j$ and $F_j(u_j)=0$, we have $F_j((c_{J+1}-c_j)/R_j)<G/8<G/4$ and $\|(c_{J+1}-c_j)/R_j\|_2<1$, hence $B(c_{J+1})=0$.

Fix any probe where level $j$'s simulation passes, and let $x$ lie anywhere in the Euclidean ball of radius $R_j\rho$ around that probe. Writing $z=\|x-c_j\|_2/R_j$, we have
\[
 \frac{B_j(x)}{R_j^2}\ge\max\!\left(\frac{3G}{4},\,z-1\right).
\]
On the other hand, for every later level $k>j$, since $\|c_k-c_j\|_2/R_j\le\tfrac{1}{2(1-\theta)}$ and $\|u_k\|_2=1/2$, $1$-Lipschitzness of $F_k$ and $F_k(u_k)=0$ yield
\[
 \frac{B_k(x)}{R_j^2}\le\theta^{k-j}\left(z+\frac{1}{2(1-\theta)}+\theta\right)
 \le\theta\left(z+\frac{1}{2(1-\theta)}+\theta\right)
 <\max\!\left(\frac{3G}{4},\,z-1\right),
\]
verified immediately by splitting at $z=2$ (the radial barrier $z-1$ enforces this dominance even arbitrarily far outside $B_2^d$). Consequently, \emph{every completion} by later levels agrees identically with the simulated maximum of levels $1,\dots,j$ throughout the ball of radius $R_j\rho$, using zero randomness from levels $>j$.

Apply one global Moreau envelope $B_\mu(x)=\inf_{y\in\RR^d}\{B(y)+\tfrac{1}{2\mu}\|x-y\|_2^2\}$ with deterministic parameter
\[
 \mu=\min\!\left(\frac{R_J\rho}{4},\;\frac{R_J^2 G}{16}\right),
\]
and pull back $\tfrac{\mu}{(2H)^2}B_\mu$ to $K$. Since both $B$ and every simulated prefix are $1$-Lipschitz, the proximal argument of Section~\ref{sec:euclid-lb} applies identically: every passed probe receives identical exact value and gradient from the true objective and the simulated prefix, and every such probe incurs suboptimality at least
\begin{equation}\label{eq:nested-gap}
 \frac{\mu R_J^2 G}{2(2H)^2}\ge e^{-20VJ}
\end{equation}
(using $\theta\ge e^{-2V}$, $2H\le e^{2V}$, and $\mu\ge e^{-4V(J-1)-2V}$ for large $d$).

To handle arbitrarily large $J$ without a union bound over $J$, consider any deterministic algorithm running for $R=\lfloor JN/2\rfloor-1$ rounds, and append its final output as batch $R+1$ (so there are at most $\lfloor JN/2\rfloor$ batches in total, including the output probe). Couple the $J$ levels sequentially via a \emph{skip-on-failure} simulator: given the complete preceding levels and committed transcript, simulate the next $N$ pending batches (padding after batch $R+1$ by repeated outputs) using level $j$ (evaluating levels $1,\dots,j-1$ in full and revealing one direction of level $j$ per batch). If all concentration tests of level $j$ pass, commit those $N$ batches to the transcript; if any test fails, discard the tentative replies, consume \emph{no} batches of the algorithm, freeze level $j$ into the known prefix, and retry the same $N$ pending batches with the independent level $j+1$. Because committed replies agree with the final fixed objective for every completion by later levels, induction identifies the committed transcript with actual execution (the simulator---never the algorithm---observes failed levels). Each level is discarded with conditional probability below $0.001$ given all earlier levels; hence the expected number of discarded levels is below $0.001J$, and Markov's inequality implies that with probability at least $0.998$ at least $\lceil J/2\rceil$ levels are committed, covering at least $\lceil J/2\rceil N\ge\lfloor JN/2\rfloor$ batches---and therefore all $R$ rounds plus the output probe. Averaging over the finite family as in Section~\ref{sec:lb} and taking $J=\lfloor\log(1/\eta)/(40V)\rfloor$ (valid whenever $\eta\le e^{-80V}$, giving $J\ge 2$ and $N\ge 2$) makes~\eqref{eq:nested-gap} exceed $2\eta$ while $R=\lfloor JN/2\rfloor-1=\Omega(\sqrt{d/U}\log(1/\eta))$, proving~\eqref{eq:extended-high}. For $Q\le d^a$ the dimension condition holds for large $d$, and $e^{-80U}\le e^{-80V}$, giving Theorem~\ref{thm:high-prec-lb}.
\end{proof}

\section{Keeping Batch Width Fixed While Refining the Tolerance}\label{sec:fixed-width}

We prove Theorem~\ref{thm:fixed-width-ub}. To keep width independent of the final tolerance, we run the Gaussian-frame algorithm of Section~\ref{sec:high-acc} exclusively at \emph{fixed polynomial precision in dimension}, deterministically certifying each affine coordinate contraction before reducing the sublevel tolerance by the factor $\lambda=1/(2d)$.

\subsection{A Normalized Perspective Oracle Using Only Interior Gradients}\label{sec:norm-oracle}

Start from the localized slab $K_0\subset K$ of~\eqref{eq:K0} (or $\widehat K_0$ of Section~\ref{sec:conv} in the value-only variant), rescaling $f$ by an absolute constant so that its oscillation on $K_0$ is at most $1$; restrict to $K_0$ throughout and write $S_\delta=\{x\in K_0:f(x)-\min_{K_0} f\le\delta\}$. Continuity of $f$ on the compact set $K_0$ ensures that every sublevel set $S_\delta$ is compact. Let $P$ be the first power of two at least $2^{1024}d$, and set the fixed dimension-only parameters
\[
 D=P^{10},\qquad n=P^{128},\qquad \ell=\log n,\qquad A_{\rm last}=P^4,\qquad \lambda=\frac{1}{2d}.
\]
(Here $D$ denotes a scalar outer radius.) We maintain an affine chart of $\aff K_0\cong\RR^d$ satisfying the sublevel sandwich invariant
\begin{equation}\label{eq:sandwich}
 B_2^d\subset S_\delta\subset D B_2^d.
\end{equation}
Initially $\delta=1$, and the inscribed-simplex chart of Section~\ref{sec:global-val} scaled by its inner radius $1/H_0'$ gives $B_2^d\subset K_0=S_1\subset H_0' B_2^d\subset D B_2^d$. In the current chart, reuse $K$ for the current feasible body and define the rescaled objective $\phi(y)=(f(y)-f(0))/\delta$, which is continuous on the compact set $K$. Since $0\in B_2^d\subset S_\delta\subset D B_2^d$, we have $-1\le\phi_*=\min_K\phi\le 0$, $|\phi(y)|\le 1$ for all $y\in B_2^d$, and every minimizer of $\phi$ lies in $D B_2^d$. Define globally on $\RR^d$
\begin{equation}\label{eq:sec10-e}
 e(y)=\min_{b\ge 1,\;y/b\in K}\frac{b}{4}\bigl(3+\phi(y/b)\bigr),\qquad e_*=\frac{3+\phi_*}{4}.
\end{equation}
Because $3+\phi(y/b)\ge 2$, the cost is at least $b/2$; by continuity of $\phi$ on $K$, the minimum is attained at some $b_*\in[1,2M]$ where $M=\max(1,\|y\|_2)$ (testing $b=M$ gives $y/M\in B_2^d\subset K$ and $e(y)\le M$). Partial minimization of a jointly convex perspective preserves convexity; testing $b=1$ at a minimizer shows $\min_{\RR^d} e=e_*\in[1/2,3/4]$, and every $y\in S_\delta$ has $e(y)\le 1$. Moreover, $e$ is globally Euclidean $1$-Lipschitz (extrapolating any secant to infinity along its ray using $e(y)\le\max(1,\|y\|_2)$), and satisfies
\[
 \tfrac{1}{2}\le e(y)\le\max(1,\|y\|_2)\le 1+\|y\|_2\qquad\text{for all }y\in\RR^d.
\]
Crucially, the optimizing multiplier $b_*$ in~\eqref{eq:sec10-e} may be strictly larger than the gauge radius of $K$, preventing arbitrary steepness near $\partial S_\delta$ from corrupting evaluation.

\begin{lemma}[One-batch scale-free upper oracle for $e(y)$]\label{lem:one-sided-quad}
For any $y\in\RR^d$ ($M=\max(1,\|y\|_2)$) and any $\xi\in(0,1)$, a single deterministic parallel batch of $\poly(M,1/\xi)$ exact interior gradient queries (independent of $\delta$ and of all boundary slopes of $\phi$) computes $U(y)$ satisfying
\[
 e(y)\le U(y)\le e(y)+\xi.
\]
\end{lemma}
\begin{proof}
Set $\tau=\xi/100$ and consider the uniform grid $b\in\{1,1+\tau,1+2\tau,\dots\}$ up to $2M+2$. Discard any grid point with $y/b\notin\operatorname{int} K$. For each remaining grid point $b$, approximate $\phi(y/b)=\int_0^1 \langle\nabla\phi(t y/b),y/b\rangle\,dt$ by the right-endpoint Riemann sum $R_{\rm right}(y/b)$ using $N_{\rm int}=\lceil 1000 M^2/(\tau\xi)\rceil$ equal subintervals (querying strictly interior points $(k/N_{\rm int})(y/b)$, $k=1,\dots,N_{\rm int}$). Because $t\mapsto\langle\nabla\phi(ty/b),y/b\rangle$ is nondecreasing by convexity, $R_{\rm right}(y/b)\ge\phi(y/b)$ deterministically at every retained grid point; hence $U(y)=\min_b \tfrac{b}{4}(3+R_{\rm right}(y/b))\ge e(y)$ deterministically.

For the upper bound, let $b_*\in[1,2M]$ attain~\eqref{eq:sec10-e}. There exists a grid point $b\in[b_*+\tau,b_*+2\tau]$; since $y/b=(b_*/b)(y/b_*)$ with $b_*/b<1$ and $0\in\operatorname{int} B_2^d\subset\operatorname{int} K$, $y/b$ is strictly interior to $K$ and is retained. By convexity along the ray and $\phi(0)=0$, $\tfrac{b}{4}(3+\phi(y/b))\le e(y)+\tfrac{3}{4}(b-b_*)\le e(y)+\tfrac{3}{2}\tau$. Furthermore, the directional derivative $g_{\rm end}=\langle\nabla\phi(y/b),y/b\rangle$ at $t=1$ is bounded by the secant slope to $y/b_*$:
\[
 g_{\rm end}\le\frac{\phi(y/b_*)-\phi(y/b)}{b/b_*-1}\le\frac{4M/b_*-3-(-1)}{\tau/b_*}\le\frac{4M}{\tau},
\]
using $\phi(y/b_*)\le 4M/b_*-3$ (since $e(y)\le M$) and $\phi(y/b)\ge -1$. At $t=0$, $|\phi|\le 1$ on $B_2^d$ bounds the initial directional derivative below by $-2M$. Hence the Riemann error satisfies $R_{\rm right}(y/b)-\phi(y/b)\le(g_{\rm end}+2M)/N_{\rm int}\le 6M/(\tau N_{\rm int})$, and multiplying by $b/4\le M$ gives total excess at most $\tfrac{3}{2}\tau+6M^2/(\tau N_{\rm int})<\xi$. No derivative bound is needed at any other grid point, eliminating all dependence on near-vertical walls of $S_\delta$.
\end{proof}

\subsection{Certifying a Proposed Change of Coordinates}\label{sec:certify}

Given a chart satisfying~\eqref{eq:sandwich}, run the Gaussian-frame doubling algorithm of Section~\ref{sec:high-acc} (using the exact unbiased quadratic-plus-projector estimators~\eqref{eq:unbiased-h} and separate $J(y_c)$ sampling of Section~\ref{sec:price-stop}) with $e$ from~\eqref{eq:sec10-e} and parameters $(n,\ell)$, stopping at \emph{entry} to the doubling with $A=A_{\rm last}=P^4$. Two structural compatibilities hold identically:
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Because $P$ is a power of two and the starting inverse temperature is $A_{\rm init}=n^{-3}=P^{-384}$, the ratio $A_{\rm last}/A_{\rm init}=P^{388}$ is an exact power of two, so doubling $A\leftarrow 2A$ lands on $A=A_{\rm last}$ identically in $388\log_2 P=O(\ell)$ doublings.
\item Since $e$ is convex, Euclidean $1$-Lipschitz, and satisfies $1/2\le e(y)\le\max(1,\|y\|_2)\le 1+\|y\|_2$, it meets all global convexity, Lipschitz, and growth hypotheses of Section~\ref{sec:global-val}.
\end{enumerate}
Only the selected frame from each doubling is carried forward. Before querying in any recorded frame $(x_j,R_j)$, including the final one, cancel the attempt if $R_j$ is singular, $\|x_j\|_2+\|R_j\|_F>n^3$ or $\|R_j^{-1}\|>n^2$. This cutoff keeps the width polynomial in $d$ on all histories, since the cost in Lemma~\ref{lem:one-sided-quad} depends on the query radius. Indeed, across at most $T=\lceil 2^{80}\sqrt{d\ell}\,\ell\rceil$ trials, the measured matrix test $\lambda_{\min}(\widehat{G})\ge 1/4$ enforces $\|Bw\|\le 9$ deterministically and hence $\|M\|\le T(2+T_0/2)9/B=O(2^{86}\sqrt{d}\,\ell^2)<n$; truncated Gaussian vectors have norm at most $n\sqrt{d}$, and ordinary centers and factors lie in the search box $\mathcal{D}$, so every local argument (even after smoothing perturbations) has norm below $n^2$. Applying the deterministic frame-size cutoff on every recorded frame therefore ensures $\|y\|_2\le n^3+n^3\cdot n^2+\sqrt{d}+1\le 2n^5$ deterministically on \emph{every} execution path, while good frames satisfy $\|x_j\|_2+\|R_j\|_F\le n^3$ and $\|R_j^{-1}\|\le n^2$ automatically by Lemma~\ref{lem:doubling} and~\eqref{eq:frame-inv}. Conditional on any incoming history satisfying~\eqref{eq:sandwich}, use fresh randomness and sum the per-doubling failure probability $<n^{-5}$ from Section~\ref{sec:price-stop} over all $388\log_2 P=O(\ell)$ doublings up to the first failure. Thus, except with probability at most $O(\ell)n^{-5}$, every recorded frame $(x_j,R_j)$ passes the cutoff and satisfies the invariants~\eqref{eq:frame-inv}. Index the recorded entries by $j=0,1,\ldots$ starting at the first doubled temperature $A_0=2n^{-3}$ with the initial frame, before solving at that temperature. Let $(x,R)$ be the final entry (at $A=A_{\rm last}$).

Before accepting a coordinate update, construct finitely many affine minorants of $e$ valid everywhere on $D B_2^d$ in one parallel batch via Section~\ref{sec:minorants}, and let $L_0(y)$ be their pointwise maximum. Set
\[
 \mathcal{P}=\bigl\{y\in\RR^d:\|y\|_2\le D,\;L_0(y)\le 1\bigr\},\qquad
 m_0=\min_{\|y\|_2\le D} L_0(y),\qquad a=1-\frac{\lambda}{4}.
\]
Because every minorant lies below $e$ on $D B_2^d$, we deterministically have $m_0\le e_*$ and $S_\delta\subset\mathcal{P}$. Perform two deterministic certification tests (using $\xi=n^{-100}$ in Lemma~\ref{lem:one-sided-quad} for the first test, and free geometric computation on the known finite polytope-ball intersection $\mathcal{P}$ for the second):
\begin{equation}\label{eq:cert-tests}
 \max_{i\in\{1,\dots,d\},\,\pm} U(x\pm R e_i)\le m_0+\frac{\lambda}{32},\qquad
 \sup_{y\in\mathcal{P}}\frac{\sqrt{d}}{a}\bigl\|R^{-1}(y-ax)\bigr\|_2\le D.
\end{equation}
Discarded copies and empty bins in Section~\ref{sec:high-acc} require no certificate data. Frame validity is checked by the explicit cutoffs above. The invariants~\eqref{eq:frame-inv} enter only the analysis. Cancel the entire attempt if a selected frame is invalid, any required certificate data are missing or invalid, the sampling in Section~\ref{sec:minorants} aborts on truncation, or either test in~\eqref{eq:cert-tests} fails. Cancellation leaves the old chart and $\delta$ unchanged. With complete valid data and both tests passed, update by
\[
 z\longmapsto ax+\frac{a}{\sqrt{d}}Rz,\qquad \delta_{\rm new}=\lambda\delta=\frac{\delta}{2d}.
\]

\begin{lemma}[Deterministic soundness of certification]\label{lem:cert-sound}
Whenever both tests in~\eqref{eq:cert-tests} pass (regardless of whether the preceding random run was accurate), the new chart satisfies the sandwich invariant~\eqref{eq:sandwich} at tolerance $\delta_{\rm new}=\lambda\delta$.
\end{lemma}
\begin{proof}
Each of the $2d$ axial points $v=x\pm R e_i$ satisfies $e(v)\le U(v)\le m_0+\lambda/32\le e_*+\lambda/32$. Let $b\ge 1$ achieve $e(v)=\tfrac{b}{4}(3+\phi(v/b))$. Because $\phi(v/b)\ge\phi_*$ and $e_*=(3+\phi_*)/4\ge 1/2$, we get $b e_*\le e_*+\lambda/32\implies b\le 1+\lambda/16$, and also $\tfrac{1}{4}(3+\phi(v/b))\le e_*+\lambda/32\implies\phi(v/b)-\phi_*\le\lambda/8$. Since $a=1-\lambda/4$, we have $ab\le(1-\lambda/4)(1+\lambda/16)<1$ and $1-ab\le\lambda/4$. Hence $av=(ab)(v/b)+(1-ab)\cdot 0$ is a convex combination of $v/b\in K$ and $0\in K$, so $av\in K$ and
\[
 \phi(av)-\phi_*\le ab\bigl(\phi(v/b)-\phi_*\bigr)+(1-ab)(-\phi_*)\le\frac{\lambda}{8}+\frac{\lambda}{4}<\lambda,
\]
meaning $a(x\pm R e_i)\in S_{\lambda\delta}$. By convexity of $S_{\lambda\delta}$ and $\|z\|_1\le\sqrt{d}\|z\|_2$, the convex hull of $\{a(x\pm R e_i)\}$ contains $\{ax+(a/\sqrt{d})Rz:\|z\|_2\le 1\}$, giving the inner inclusion $B_2^d\subset S_{\delta_{\rm new}}^{\rm new}$. Finally, since $S_{\lambda\delta}\subset S_\delta\subset\mathcal{P}$, the second test in~\eqref{eq:cert-tests} gives $\|(a/\sqrt{d})^{-1}R^{-1}(y-ax)\|_2\le D$ for every $y\in S_{\lambda\delta}$, proving the outer inclusion $S_{\delta_{\rm new}}^{\rm new}\subset D B_2^d$.
\end{proof}

\subsection{Obtaining the Affine Minorants in One Batch}\label{sec:minorants}

In each recorded frame $(x_j,R_j)$, independently draw $\lceil n^{100}\rceil$ pairs of independent standard Gaussians $(W,Z)$, setting $U_0=x_j+R_j W$ and $X=U_0+Z/n$. Abort the entire attempt before querying if any coordinate of any sampled $W$ or $Z$ exceeds $n$ in modulus. For each sample, evaluate $U(X)$ and $U(X\pm h_0 e_i)$ ($i=1,\dots,d$) via Lemma~\ref{lem:one-sided-quad} with $\xi=n^{-3000}$ and $h_0=n^{-1000}$. Since $e(w)\in[U(w)-\xi,U(w)]$ deterministically, the intervals
\[
 \left[\frac{(U(X)-\xi)-U(X-h_0 e_i)}{h_0},\;\frac{U(X+h_0 e_i)-(U(X)-\xi)}{h_0}\right]
\]
deterministically contain every coordinate of a supporting slope $p_X\in\partial e(X)$ (which exists by epigraph separation and has $\|p_X\|_2\le 1$). Let $p\in\RR^d$ be the vector of interval midpoints and $\omega\ge 0$ be the Euclidean norm of the vector of half-widths. Include the affine minorant
\begin{equation}\label{eq:minorant}
 L_{j,W,Z}(y)=U(X)-\xi+p^\top(y-X)-\omega(D+\|X\|_2)+\frac{2U_0^\top y-\|U_0\|_2^2-D^2}{2n}.
\end{equation}
On $\|y\|_2\le D$, the last term is $(2U_0^\top y-\|U_0\|_2^2-D^2)/(2n)\le(\|y\|_2^2-D^2)/(2n)\le 0$, while $U(X)-\xi+p^\top(y-X)-\omega(D+\|X\|_2)\le e(X)+p_X^\top(y-X)\le e(y)$ by Cauchy--Schwarz and $\|y-X\|_2\le D+\|X\|_2$. Thus $L_{j,W,Z}(y)\le e(y)$ holds \emph{deterministically} for all $\|y\|_2\le D$.

\begin{lemma}[Simultaneous shifted-tangent lower bound]\label{lem:minorants}
Fix good frames $(x_j,R_j)$ satisfying~\eqref{eq:frame-inv}, and write $F_j(v)=A_j h(x_j+R_j v)$ and $s=1/(16\sqrt{\ell})$. Let $L_0$ be the maximum of the retained minorants~\eqref{eq:minorant}. Except on an event of probability below $n^{-10}$, no sample is aborted by coordinate truncation and simultaneously for every frame $j$, every $\|y\|_2\le D$ (writing $v=R_j^{-1}(y-x_j)$), and every $\|z\|_2\le s$,
\begin{equation}\label{eq:sec10-L0}
 A_j L_0(y)\ge\EE\bigl[F_j(W+z)+\nabla F_j(W+z)^\top(v-W-z)\bigr]-1,
\end{equation}
where the expectation is over a fresh standard Gaussian $W\sim\mathcal{N}(0,I_d)$.
\end{lemma}
\begin{proof}
Work first under the \emph{original untruncated Gaussian law} for all samples $(W,Z)$; because the coordinate-truncation no-abort event $\mathcal{E}_{\rm trunc}=\{\max_{j,\text{sample},i}\max(|W_i|,|Z_i|)\le n\}$ has complement probability far below $n^{-500}$, we intersect $\mathcal{E}_{\rm trunc}$ with the untruncated concentration event proved below---on this intersection no sample is aborted, so the retained sample maximum $L_0$ coincides identically with the untruncated sample maximum.

Define the idealized minorant $L^0_{j,W,Z}(y)=e(X)+p_X^\top(y-X)+(2U_0^\top y-\|U_0\|_2^2-D^2)/(2n)$ (using $p_X=\nabla e(X)$ a.s.\ by coordinatewise convexity and absolute continuity of $Z$). Conditional on $U_0$ and the other coordinates, $X_i$ has density at most $n/\sqrt{2\pi}<n$, and the integral along $\RR$ of the forward-minus-backward slope difference of a convex $1$-Lipschitz function at mesh $h_0$ is at most $2h_0$ (integrating the difference between a nondecreasing slope average in $[-1,1]$ and its $h_0$-translate). Hence each uninflated interval has expected width at most $2nh_0$, while oracle noise $\xi$ adds at most $4\xi/h_0$. By Markov's inequality and a union bound over all $\lceil n^{100}\rceil$ samples and all frames/coordinates, every interval width is at most $n^{-80}$ except with probability below $n^{-500}$. On this event intersected with $\mathcal{E}_{\rm trunc}$ (so $\|X\|_2\le n^5$), $|L_{j,W,Z}(y)-L^0_{j,W,Z}(y)|\le n^{-60}$ uniformly on $D B_2^d$.

Under the shifted law $W\mapsto W+z$, averaging $\nabla e(U_0+Z/n)$ over $Z$ yields the gradient of the mollified term of $h$ at $U_0$, while $\EE[|\nabla e(U_0+Z/n)^\top(-Z/n)|]\le\sqrt{d}/n$, and the quadratic term in~\eqref{eq:minorant} equals $(\|y\|_2^2-D^2)/(2n)-\|U_0-y\|_2^2/(2n)$, matching $h(U_0)+\nabla h(U_0)^\top(y-U_0)$ up to $D^2/(2n)$. Thus the shifted mean of $L^0(y)$ differs from $A_j^{-1}\EE[F_j(W+z)+\nabla F_j(W+z)^\top(v-W-z)]$ by at most $\sqrt{d}/n+D^2/(2n)$.

Now fix a point $y\in D B_2^d$ and choose a shift $z_*\in s B_2^d$ maximizing the shifted mean $m$ of $L^0(y)$ (attained by continuity via Gaussian likelihood ratios and dominated convergence). Under the shifted law, $\EE[(L^0(y))^2]\le n^{30}$ (from size bounds, $\|p_X\|_2\le 1$, and Gaussian fourth moments). Setting $b=n^{-3}$, $\EE[(L^0(y)-m+b)_+]\ge b$, so Cauchy--Schwarz gives shifted probability $\PP_{z_*}(L^0(y)\ge m-b)\ge b^2/(2n^{30})\ge n^{-40}$. Because the squared likelihood ratio $d\PP_{z_*}/d\PP_0$ has mean $e^{\|z_*\|_2^2}<2$ under the original law, a second Cauchy--Schwarz gives original probability $\PP_0(L^0(y)\ge m-b)\ge n^{-81}$. Hence the maximum over $\lceil n^{100}\rceil$ independent draws misses $m-b$ with probability at most $(1-n^{-81})^{n^{100}}\le\exp(-n^{19})$. Taking a union bound over an $n^{-40}$-net of $D B_2^d$ (log size $O(d\ell)$) and interpolating on $\mathcal E_{\rm trunc}$ via the $n^{10}$ Lipschitz bound for sampled $L^0$ and its shifted means (use $\|p_X\|\le1$ and respectively the cutoff or the first moment of $\|U_0\|/n$) extends the bound uniformly to all $y\in D B_2^d$ and simultaneously all $\|z\|_2\le s$. Multiplying by $A_j\le A_{\rm last}=P^4=n^{1/32}$ absorbs $A_j(n^{-60}+\sqrt{d}/n+D^2/(2n)+n^{-3})\ll 1$, proving~\eqref{eq:sec10-L0}.
\end{proof}

\subsection{Why Good Frames Pass the Tests and Proof of Theorem~\ref{thm:fixed-width-ub}}\label{sec:pass-tests}

Condition on the full history entering an attempt with~\eqref{eq:sandwich}. The recorded frames satisfy~\eqref{eq:frame-inv} except with probability $O(\ell)n^{-5}$. Given any such frames, fresh samples give the conclusion of Lemma~\ref{lem:minorants}, including absence of truncation, except with probability below $n^{-10}$. On this joint event all required data are available and we show that both tests pass. Thus the conditional failure probability is at most $O(\ell)n^{-5}+n^{-10}\le n^{-4}$.

For every $y\in\mathcal{P}$, write $v_j=R_j^{-1}(y-x_j)$. We prove inductively over recorded frames $j$ that
\begin{equation}\label{eq:sec10-ind}
 s\|v_j\|_2\le 100(d+A_j).
\end{equation}
If $\|v_j\|_2<s$ (including $v_j=0$), then $s\|v_j\|_2<s^2<1\le 100(d+A_j)$ holds trivially. Now assume $\|v_j\|_2\ge s$, set $u=v_j/\|v_j\|_2$ and $z=su$, and apply~\eqref{eq:sec10-L0}. Note $v_j-z=(\|v_j\|_2-s)u$ with nonnegative coefficient $\|v_j\|_2-s\ge 0$. As in Section~\ref{sec:frame-ind}, $\EE[\nabla F_j(W+z)]=g+\int_0^s M_t u\,dt$ where $M_t=\EE[\nabla^2 F_j(W+tu)]$ satisfies~\eqref{eq:Mt-comp}, and $\EE[\nabla F_j(W+z)^\top W]=\tr M_s\le 5d$. Using $\EE[F_j(W+z)]\ge 0$, $\|g\|_2\le 10/n$, $M_t\succeq(\tfrac{1}{2}-n^{-5})I-\tfrac{1}{2}\Pi_j$, and $(\|v_j\|_2-s)u^\top\Pi_j u=(\|v_j\|_2-s)\|\Pi_j u\|_2^2\le\|\Pi_j v_j\|_2$, the right-hand side of~\eqref{eq:sec10-L0} is at least
\[
 (\|v_j\|_2-s)\!\left(-\frac{10}{n}+\Bigl(\frac{1}{2}-n^{-5}\Bigr)s\right)-\frac{s}{2}\|\Pi_j v_j\|_2-5d-1
 \ge 0.4s\|v_j\|_2-\frac{s}{2}\|\Pi_j v_j\|_2-7d.
\]
Meanwhile, since $y\in\mathcal{P}$ has $L_0(y)\le 1$, the left-hand side of~\eqref{eq:sec10-L0} is at most $A_j$. At the initial frame, $\Pi_0=0$ so $0.4s\|v_0\|_2\le A_0+7d$, giving~\eqref{eq:sec10-ind}. For later frames $j\ge 1$, the preceding induction hypothesis and recorded box $\|\hat u_{j-1}\|_2\le 1280d\sqrt{\ell}$ ($s\|\hat u_{j-1}\|_2\le 80d$) yield
\[
 s\|\Pi_j v_j\|_2\le\frac{2}{C}\bigl(s\|v_{j-1}\|_2+s\|\hat u_{j-1}\|_2\bigr)
 \le\frac{2}{C}\bigl(100(d+A_j/2)+80d\bigr),
\]
so $0.4s\|v_j\|_2\le A_j+7d+\tfrac{1}{C}(180d+50A_j)\le 40(d+A_j)$, completing the induction~\eqref{eq:sec10-ind}.

\lead{Verification of the two tests in~\eqref{eq:cert-tests}}
For the second test, note $0\in S_\delta\subset\mathcal{P}$, so~\eqref{eq:sec10-ind} holds for both $y\in\mathcal{P}$ and $0$ in the final frame $(x,R)$ at $A_{\rm last}=P^4$. Writing $R^{-1}(y-ax)=R^{-1}(y-x)+(1-a)R^{-1}(x-0)$, the triangle inequality gives
\[
 \sup_{y\in\mathcal{P}}\frac{\sqrt{d}}{a}\|R^{-1}(y-ax)\|_2
 \le\frac{\sqrt{d}}{a}(2-a)\frac{100(d+A_{\rm last})}{s}<D=P^{10},
\]
independently of the condition number of the incoming chart.

For the first test, let $y_0\in\mathcal{P}$ attain $m_0=\min_{\|y\|_2\le D}L_0(y)$. Applying~\eqref{eq:sec10-L0} at the final frame with shift $z=0$, using~\eqref{eq:sec10-ind}, $\|g\|_2\le 10/n$, $\tr M_0\le 2.2d$, and $h\ge e_*$, we get
\begin{equation}\label{eq:sec10-m0}
 m_0\ge e_*-\frac{2.2d+2}{A_{\rm last}}\ge e_*-\frac{\lambda}{128}.
\end{equation}
On the other hand, the final frame has gap $g_{A_{\rm last}}(x,R)\le d$ for $\Phi_{A_{\rm last}}$. Comparing with the Gaussian centered at a true minimizer of $e$ (norm $\le D$) with factor $I/n$ (whose expectation excess is at most $2\sqrt{d}/n+(D^2+d/n^2)/(2n)$) and using $\log|\det R|\le 3d\ell$ yields
\[
 \EE\bigl[e(x+RW)-e_*\bigr]\le\frac{2\sqrt{d}}{n}+\frac{D^2+d/n^2}{2n}+\frac{d+4d\ell}{A_{\rm last}}<\frac{\lambda}{10^5}.
\]
If $e(x+Ru)>e_*+\lambda/128$ held for any $\|u\|_2\le 1$, then a supporting hyperplane to $e$ at $x+Ru$ pulled back to standard coordinates would force $e(x+RW)\ge e_*+\lambda/128$ on a halfspace at distance at most $1$ from the origin, which has Gaussian probability $\PP(Z_1\ge 1)>0.04$ (integrating $\varphi_1$ over $[1,2]$), contradicting $\EE[e(x+RW)-e_*]<\lambda/10^5$. Thus $e(x\pm R e_i)\le e_*+\lambda/128$ for all $i,\pm$, which combined with~\eqref{eq:sec10-m0} and $\xi=n^{-100}$ guarantees the first test in~\eqref{eq:cert-tests}.

\lead{Completing the proof of Theorem~\ref{thm:fixed-width-ub}}
Conditional on any past history with a valid incoming chart~\eqref{eq:sandwich}, each attempt uses width $Q_0(d)=\poly(d)$ (independent of $\eta$), takes $O(\sqrt{d}\,\ell^{5/2})=O(\sqrt{d}\log^{5/2}(2d))$ rounds, and fails with probability at most $n^{-4}$. By Lemma~\ref{lem:cert-sound}, every pass is deterministically sound and shrinks $\delta\leftarrow\delta/(2d)$, while every failure leaves the chart unchanged. Let $M\ge1$ be the absolute factor restoring the original scale after normalizing the oscillation on $K_0$ to at most one. Put $c=1/(2M)$ and $J=\max(1,\lceil\log(1/(c\eta))/\log(2d)\rceil)$. Run at most $2J$ attempts, stopping early once $J$ passes occur, and output the origin of the last certified chart (always feasible in $K_0$). Set the failure indicator to zero after stopping. For any fixed $J$ positions among the $2J$ attempts, successive conditioning on the past bounds the probability of failures at all those positions by $n^{-4J}$. Fewer than $J$ passes require at least $J$ failures, so a union bound gives probability at most $\binom{2J}{J}n^{-4J}\le4^Jn^{-4J}$. Since $4n^{-4}\le\min\{0.01,1/(2d)\}$, this probability is at most $0.01$ and at most $(2d)^{-J}\le c\eta$. On success the gap is at most $M(2d)^{-J}\le\eta/2$, and failure contributes at most $Mc\eta=\eta/2$ in expectation. This proves both criteria in $O(J\sqrt{d}\log^{5/2}(2d))=O\bigl(\sqrt{d}\log^{5/2}(2d)[1+\log_+(1/\eta)/\log(2d)]\bigr)$ rounds. \qed

\begin{corollary}[Interior values for bounded oscillation]\label{cor:value-cube}
For every known compact convex body of dimension $d$, a continuous convex function of oscillation at most one can be minimized to absolute error $\eta>0$ under either criterion with the depth and fixed polynomial width of Theorem~\ref{thm:fixed-width-ub}, using only exact interior values. This includes the continuous bounded-range cube class of~\cite{Nem}.
\end{corollary}
\begin{proof}
Start with $K_0=K$, $\delta=1$ and the inscribed-simplex chart in Section~\ref{sec:norm-oracle}. In Lemma~\ref{lem:one-sided-quad}, replace the right-endpoint Riemann sum $R_{\rm right}(y/b)$ at every retained interior ray-grid point $b\in\{1,1+\tau,\dots\}$ ($y/b\in\operatorname{int} K$) by the exact value $\phi(y/b)=(f(y/b)-f(0))/\delta$ (requiring $1$ value query per grid point instead of $N_{\rm int}$ gradient queries). By convexity along the ray and $e(y)\le M$, $U_{\rm val}(y)=\min_b\tfrac{b}{4}(3+\phi(y/b))$ satisfies $e(y)\le U_{\rm val}(y)\le e(y)+\tfrac{3}{2}\tau<e(y)+\xi$ deterministically, using no smoothness whatsoever. Every subsequent argument in Sections~\ref{sec:certify}--\ref{sec:pass-tests} relies solely on convexity of $f$ and the bounds $e(y)\le U(y)\le e(y)+\xi$, establishing the claim.
\end{proof}

\section{Constants Uniform as \texorpdfstring{$p$}{p} Approaches One}\label{sec:uniform-p}

Theorem~\ref{thm:small-p} has polynomial dependence $\kappa^{-3}$ on $1/(p-1)$, which is harmless for $p\ge 1+1/\log(2d)$ (where $\kappa^{-1}\le\log(2d)$ gives error $O(\ell^{11}D_p^2/T^3)$ in $O(T\ell^4)$ rounds with absolute constants). To cover the remaining interval $1<p\le 1+1/\log(2d)$ with zero degradation as $p\to 1^+$, we introduce a partially randomized cone representation that replaces a fraction $r$ of the current iterate by coordinate atoms while retaining a strictly feasible deterministic core.

\begin{theorem}[Uniform-in-$p$ parallel rate as $p\to 1^+$]\label{thm:uniform-p}
For every $d\ge 2$, $1<p\le 1+1/\log(2d)$, and $T\ge 2$, in the parallel query-depth model with exact interior gradient queries inside $B_p^d$ and batch width $Q=\poly(d,T)$, there exists a randomized algorithm using $O(T\log^4(2dT))$ adaptive rounds that achieves suboptimality
\[
 O\!\left(\frac{\log^4(2dT)}{T^3}\right)
\]
under both the probability-$2/3$ and expected-error criteria, with absolute implied constants completely independent of $p$. Combined with Theorem~\ref{thm:small-p} for $p\ge 1+1/\log(2d)$, every $1<p\le 2$ admits a parallel algorithm achieving error $O(\log^{11}(2dT)\,D_p^2/T^3)$ in $O(T\log^4(2dT))$ rounds with absolute constants independent of $p$.
\end{theorem}

\subsection{A Positive Representation with a Deterministic Core}\label{sec:unif-core}

Let $D=d^{1-1/p}$, $\kappa=p-1$, $h=1/T$, and $\ell=\log(2dT)$. In the range $1<p\le 1+1/\log(2d)$, writing $x=\tfrac{\kappa}{1+\kappa}\log d\in(0,1)$ gives $\tfrac{\kappa}{2}\log d\le D-1=e^x-1\le e\kappa\log d$ and $D\le e$. If $T\le 128$, returning the initial linear minimizer $z_{\rm init}$ of Section~\ref{sec:conv} achieves bounded error $O(1)=O(T^{-3})$ by enlarging the absolute constant; assume $T>128$ throughout the remainder of Section~\ref{sec:uniform-p}.

Use $C\ell^4/T^3$ as the target in Lemma~\ref{lem:minimax}. Fix the table of Section~\ref{sec:finite-game} at the precision required for the slope estimates in Section~\ref{sec:unif-move} and gradient error at most $T^{-4}$. Take any prior. As in Section~\ref{sec:small-p-epochs}, start each epoch with posterior mean $c=\EE[u\mid\text{entry}]\in B_p^d$ and radial slack $2s=1-\|c\|_p$, and define the \emph{capped slack threshold}
\[
 s_0=\min(s,\,D-1).
\]
If $s\le 128(D-1)h$, terminate the algorithm with $T$ localized sequential accelerated steps centered at $c_0=c$ using the regularizer at $p'=1+1/\log(2d)$ and interior gradient queries at dual perturbation $\xi\le T^{-4}$ in $\|\cdot\|_{p^*}$ (Proposition~\ref{prop:seq-acc}, contributing additive error at most $2\diam(B_p^d)\xi=4\xi\le 4T^{-4}$). Since $\|z\|_{p'}\le\|z\|_p\le e\|z\|_{p'}$, the objective is $e^2$-smooth in $\|\cdot\|_{p'}$ while $\tfrac{1}{2}\|\cdot-c\|_{p'}^2$ is $\Omega(1/\log(2d))$-strongly convex; combined with~\eqref{eq:slack-disp} and $D-1\le e\kappa\log d$,
\[
 \EE\bigl[\|u-c\|_p^2\bigm|\text{entry}\bigr]\le\frac{4s}{\kappa}\le 512e\,h\log d,
\]
so Proposition~\ref{prop:seq-acc} yields conditional expected error $O(h^3\log^2(2d))+4T^{-4}=O(h^3\log^2(2d))$.

On an active epoch ($s>128(D-1)h$), because $T>128$ implies $D-1>128(D-1)h$ as well, we have $s_0>128(D-1)h$ in both cases ($s<D-1$ and $s\ge D-1$). Set
\[
 r=\frac{s_0}{8(s_0+D-1)},\qquad S=\min\!\left(6,\;16D\sqrt{\frac{s}{\kappa}}\right).
\]
We verify the four uniform parameter bounds
\begin{equation}\label{eq:unif-params}
 r\le\frac{1}{16},\qquad h\le r,\qquad S\ge\sqrt{h},\qquad \frac{S^2}{r}\le C\log(2d).
\end{equation}
Indeed, $s_0\le D-1$ gives $r\le 1/16$ and $r\ge s_0/[16(D-1)]>8h>h$; $D-1\ge(\kappa/2)\log d$ gives $s/\kappa>64h\log d$ and hence $S\ge\sqrt{h}$; and for $S^2/r$, if $s\ge D-1$ then $r=1/16$ and $S^2/r\le 576$, while if $s<D-1$ then $s_0=s$ and $S^2/r\le 8\cdot 36+8(16D)^2(D-1)/\kappa\le C\log(2d)$.

Let $V\in\RR^{d\times m}$ ($m=2d+1$) have columns $v_i=\pm e_j$ ($1\le j\le d$) and one zero column. Lift the random minimizer $u\in B_p^d$ to the nonnegative mass-$D$ vector $U=(u_+,(-u)_+,D-\|u\|_1)\in\RR_{\ge 0}^m$ (ordered to match $V$, so $VU=u$). Put $q_0=\EE[U\mid\text{entry}]$ and $Z=((U-q_0)_+,(q_0-U)_+)\in\RR_{\ge 0}^{2m}$. Because $u\mapsto U$ is $2$-Lipschitz in $\ell_1$ and $\|U-q_0\|_1\le 2D<6$, comparing with the lift of $c$ and using $\|u-c\|_1\le D\|u-c\|_p$ gives $\EE[\|Z\|_1^2\mid\text{entry}]\le S^2$. Write $p_0,z$ for the current posterior means of $U,Z$ and $q,z'$ for the updated ones after a batch (here $p_0\in\RR_{\ge 0}^m$ is a vector, distinct from the norm exponent $p$). Along any finite stopping time in this epoch,
\begin{equation}\label{eq:unif-info}
 \EE\Bigl[\sum_{\rm trials}\bigl(d_\triangle(p_0,q)+d_\triangle(z,z')\bigr)\Bigm|\text{entry}\Bigr]\le C S\ell.
\end{equation}
To prove~\eqref{eq:unif-info}, apply Lemma~\ref{lem:info} to $Z$. For $U$, the tangent remainder of $x\log x$ bounds $\tfrac{1}{2}\EE\sum d_\triangle(p_0,q)\le\EE\sum_i U_i\log U_i-\sum_i q_{0i}\log q_{0i}$; extending $x\log x$ linearly by its tangent below $S/(2m)$ changes values uniformly by at most $S/(2m)$ per coordinate and has Lipschitz constant $O(\ell)$ on $[0,D]$ by~\eqref{eq:unif-params}, so $\EE\|U-q_0\|_1\le S$ completes~\eqref{eq:unif-info}.

Initialize $C=q_0$ (of constant mass $D$, with iterate $x=VC$). At each trial track the coordinatewise running maximum $M_i$ of $z_i^++z_i^-$, floored at $S/m$ (where $z=(z^+,z^-)$). With $\widehat M_i$ including the final posterior, Lemma~\ref{lem:info} yields $\EE[\sum_i\widehat M_i\mid\text{entry}]\le C_1 S\log(2m)$. After observing a batch:
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \emph{Epoch restart:} If the updated mean $Vq$ has radial slack $1-\|Vq\|_p<s_0$, end this epoch and start a fresh epoch at $Vq$. (When the initial entering slack satisfies $s\ge D-1$, we do \emph{not} restart at halvings above $D-1$: the first restart drops the new entering slack strictly below $D-1$, and every subsequent restart at least halves the slack, so there are at most $2+\log_2 T=O(\ell)$ epochs in total regardless of how small $D-1$ is.)
\item \emph{Rejection:} Otherwise, if $d_\triangle(p_0,q)+d_\triangle(z,z')>Sh$, reject the trial and keep $C$ unchanged (retaining the posterior update).
\item \emph{Acceptance:} Otherwise, set $C^+=(1-h)C+hq$.
\end{itemize}
Stop successfully after $J=\lceil 10T\ell\rceil$ acceptances in an epoch, returning $VC$; abort the run (falling back to $z_{\rm init}$) if any epoch exceeds $J+\lceil C_2 T\ell^3\rceil$ trials. By~\eqref{eq:unif-info} and Markov's inequality, summing abort probabilities across all $O(\ell)$ epochs is below $0.01$ for sufficiently large absolute $C_2$, and total rounds are $O(T\ell^4)$. On every active step, $x=VC$ has radial slack at least $s_0$.

Write $\bar v_i=(1,v_i)\in\RR^{d+1}$. For a nonnegative vector $b$ of atom means, let $P_a(b)$ be the independent Poisson vector with coordinates $a_i\Pois(b_i/a_i)$ as in Section~\ref{sec:persp}. Define
\[
 B_C=(1-rD,\,(1-r)x),\qquad
 B_{\rm tr}=(1-h)B_C+h(1-D,0),\qquad
 a_i=\frac{Sh^3 M_i}{(1-h)rC_i+hM_i}.
\]
Both deterministic pairs lie strictly inside the cone $\{(t,y):\|y\|_p<t\}$ with $t>1/2$: indeed $(1-rD)-(1-r)\|x\|_p\ge s_0-r(s_0+D-1)=7s_0/8$, $(1-h)7s_0/8>h(D-1)$ (by $s_0>128(D-1)h$ and $T>128$), and $(1-h)(1-rD)+h(1-D)>0.8-2/128>1/2$. Moreover, $a_i\le Sh^2$ and $a_i$ is bounded below by an inverse polynomial in $(d,T)$ since $M_i\ge S/m$. For any nonnegative vector $\mu\in\RR_{\ge 0}^m$, define the random cone pair with incoming atom means $h\mu$ by
\begin{equation}\label{eq:unif-Y}
 Y_\mu=B_{\rm tr}+\sum_{i=1}^m\bar v_i\,P_a\bigl((1-h)rC+h\mu\bigr)_i;
\end{equation}
the trial executes one parallel batch probing the normalized interior points $y/t\in\operatorname{int} B_p^d$ of $Y_{p_0}$.
Because $\|v_i\|_p\le 1$, every realization of $Y_{p_0}$ lies strictly inside the cone with first coordinate $>1/2$. Replacing a fraction $r$ of the current point by coordinate atoms makes room for the entire incoming $\ell_1$ mass $hD$ (including its excess $h(D-1)$), keeping $1/\kappa$ completely out of the batch cost.

\subsection{Moving the Mean and Charging Law Changes}\label{sec:unif-move}

On an accepted trial, construct a nearby mean vector $w\in\RR_{\ge 0}^m$ as follows: apply~\eqref{eq:clip-dtri} to $z,z'\in\RR_{\ge 0}^{2m}$ to get signed clipped increments on the two halves, subtract them to form $b\in\RR^m$, and in each coordinate move $w_i-p_{0i}$ in the direction of $q_i-p_{0i}$ with magnitude $\min(|b_i|,p_{0i},|q_i-p_{0i}|)$. By Cauchy--Schwarz on the two halves and~\eqref{eq:clip-dtri} (since the shortfall from $|b_i|$ is at most $|b_i-(q_i-p_{0i})|$ and the shortfall from $p_{0i}$ is controlled by clipping $p_0\to q$),
\[
 \sum_{i=1}^m\frac{(w_i-p_{0i})^2}{M_i}\le 3d_\triangle(z,z'),\qquad
 \sum_{i=1}^m\frac{(w_i-p_{0i})^2}{p_{0i}}\le 3d_\triangle(p_0,q),\qquad
 \|q-w\|_1\le 3Sh.
\]
Hence the Poisson likelihood-ratio exponent~\eqref{eq:pois-chi2} from $Y_{p_0}$ in~\eqref{eq:unif-Y} to $Y_w$ satisfies
\[
 \sum_{i=1}^m\frac{h^2(w_i-p_{0i})^2}{a_i[(1-h)rC_i+hp_{0i}]}
 \le\frac{1}{Sh}\sum_{i=1}^m(w_i-p_{0i})^2\left(\frac{1}{M_i}+\frac{1}{p_{0i}}\right)\le 3
\]
(using $0/0=0$). This is the sole role of $w$; it need not have total mass $D$.

Normalize $f$ upfront by subtracting $f(o)-l\cdot o$ so that $f(v)=F(v)+l\cdot v$ on $B_p^d$. On the cone $\{(t,y):t>0,\|y\|_p\le t\}$, define the convex perspective $H(t,y)=tF(y/t)$ and $H_l(t,y)=H(t,y)+l\cdot y=tf(y/t)$, retaining the known linear part $(0,l)$ explicitly and measuring only $\nabla H$. For $t\ge 1/2$, $\nabla H(t,y)=(F(v)-\nabla F(v)^\top v,\nabla F(v))$ ($v=y/t$) is uniformly bounded and uniformly Lipschitz in the product norm $|t|+\|y\|_p$ (since $\|y/t-y'/t'\|_p\le 2(|t-t'|+\|y-y'\|_p)$). By Lemma~\ref{lem:uniform-is} and the $\chi^2$ bound $e^3$, the single batch~\eqref{eq:unif-Y} uniformly estimates $\bar g=\EE[\nabla H_l(Y_w)]$ to error and failure probability $(2dT)^{-30}$ each. Define the potential
\[
 \Phi_a(C)=\EE\!\left[H_l\!\left(B_C+\sum_{i=1}^m\bar v_i\,P_a(rC)_i\right)\right]\ge f(VC).
\]
We claim that on each accepted step,
\begin{equation}\label{eq:unif-accept}
 \Phi_a(C^+)\le(1-h)\Phi_{a/(1-h)}(C)+h\,\bar g^\top(1,Vq)+O\!\left(h\sum_{i=1}^m a_i q_i+S^2 h^4\right).
\end{equation}
Here all expectations are over fresh auxiliary samples at the indicated fixed state. Four steps prove~\eqref{eq:unif-accept}:
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Keeping the Poisson means $(1-h)rC+hrq$ in $Y_q$ and replacing the remaining $(1-r)hq$ jumps by their expectations (via conditional Jensen's inequality) produces deterministic part $(1-h)B_C+h(1-D,0)+h(1-r)(D,Vq)=B_{C^+}$, proving $\Phi_a(C^+)\le\EE[H_l(Y_q)]$.
\item Couple $Y_w$ as $(1-h)$ times the random cone pair of $\Phi_{a/(1-h)}(C)$ plus $h(1-D,0)$ and independent jumps of means $hw$. Applying the supporting slope of $H_l$ at $Y_w$ to the scaled old pair and using positive homogeneity and the Poisson shift identity~\eqref{eq:pois-stein} (each added jump changes $\nabla H$ by $O(a_i)$ uniformly for $t\ge 1/2$) gives
\[
 \EE[H_l(Y_w)]\le(1-h)\Phi_{a/(1-h)}(C)+h\bar g^\top\!\Bigl[(1-D,0)+\sum_{i=1}^m w_i\bar v_i\Bigr]+O\!\Bigl(h\sum_{i=1}^m a_i w_i\Bigr).
\]
\item Keep the incoming rate convention $h\mu$ of~\eqref{eq:unif-Y}, write $G(\mu)=\EE[H_l(Y_\mu)]$, and pass from $\mu=w$ to $\mu=q$ along the nonnegative segment connecting them. Differentiating the convergent Poisson series with respect to $\mu_i$ (using right derivatives at zero, or taking limits along the segment) yields
\[
 \partial_i G(\mu)=\frac{h}{a_i}\,\EE\bigl[H_l(Y_\mu+a_i\bar v_i)-H_l(Y_\mu)\bigr].
\]
At $\mu=w$, the linear part $(0,l)$ contributes $h(0,l)^\top\bar v_i$ identically while the uniform Lipschitz gradient of $H$ for $t\ge 1/2$ bounds the nonlinear remainder by $O(h a_i)$, so $\partial_i G(w)=h\bar g^\top\bar v_i+O(ha_i)$. For all mixed second partial derivatives (including repeated coordinates $i=j$), the unbounded affine part $(0,l)$ cancels identically in rectangular second differences:
\[
 \partial_i\partial_j G(\mu)=\frac{h^2}{a_i a_j}\,\EE\bigl[H(Y_\mu+a_i\bar v_i+a_j\bar v_j)-H(Y_\mu+a_i\bar v_i)-H(Y_\mu+a_j\bar v_j)+H(Y_\mu)\bigr]=O(h^2),
\]
since integrating the uniformly Lipschitz gradient of $H$ bounds the rectangular difference by $O(a_i a_j)$. Integrating along the segment from $w$ to $q$ therefore gives
\begin{equation}\label{eq:unif-mean-change}
 G(q)-G(w)=h\bar g^\top\sum_{i=1}^m(q_i-w_i)\bar v_i+O\!\left(h\sum_{i=1}^m a_i|q_i-w_i|+h^2\|q-w\|_1^2\right).
\end{equation}
\item Adding~\eqref{eq:unif-mean-change} to Step~2 replaces its leading bracket by $(1-D,0)+\sum_{i=1}^m q_i\bar v_i=(1,Vq)$ (since $\sum_i q_i=D$ and $\sum_i q_i v_i=Vq$), carrying any unbounded affine component identically. Replacing $w_i$ by $q_i$ in the Step~2 jump bound $h\sum_i a_i w_i$ costs at most $O(h\max_i a_i\|q-w\|_1)=O(S^2 h^4)$ (since $a_i\le Sh^2$ and $\|q-w\|_1\le 3Sh$), and $h^2\|q-w\|_1^2=O(S^2 h^4)$ as well. Combining with Step~1 establishes~\eqref{eq:unif-accept}.
\end{enumerate}
Replacing $\bar g$ by its history-measurable batch estimate substitutes $(1,u)$ for $(1,Vq)$ in expectation on accepted steps just as in Section~\ref{sec:simplex-accept}, and homogeneity gives $\bar g^\top(1,u)\le f(u)$.

\subsection{Total Cost and Proof of Theorem~\ref{thm:uniform-p}}\label{sec:unif-cost}

Index acceptances within an epoch by $j=1,\dots,J_{\rm end}\le J$. For one coordinate $i$, put $m_*=\widehat M_i\ge S/m>0$ (so $hm_*\ge h^{3/2}/m>0$ by~\eqref{eq:unif-params}). Because $|q_i-q_{0i}|,|C_i-q_{0i}|\le m_*$, we have $q_i\le C_i+2m_*$. By monotonicity in $M_i$,
\[
 h a_i q_i\le\frac{Sh^3 m_*}{r}\,\frac{hq_i}{(1-h)C_i+hm_*},
\]
with strictly positive denominator $(1-h)C_i+hm_*$ (even when $C_i=0$). The second fraction lies in $[0,3]$ (since $q_i\le C_i+2m_*$ and $1-h>1/2$); using $x\le 4\log(1+x)$ on $[0,3]$ and noting that $(1-h)C_i+hm_*\ge(1-h)(C_i+hm_*)$ while adding $hq_i$ to the numerator yields $C_i^++hm_*$, we obtain
\[
 \log\!\left(1+\frac{hq_i}{(1-h)C_i+hm_*}\right)
 =\log\!\left(\frac{C_i^++hm_*}{(1-h)C_i+hm_*}\right)
 \le\log\frac{C_i^++hm_*}{C_i+hm_*}-\log(1-h).
\]
Summing over all $j\le J$ gives $O(\ell)$ (since $Jh=O(\ell)$, $C_i\le D\le e$, and $hm_*\ge h^{3/2}/m$), with no singularity at $C_i=0$ or $\log(1/\kappa)$ dependence. Thus the first price in~\eqref{eq:unif-accept} sums across an epoch to $O(Sh^3\ell\sum_i\widehat M_i/r)$.

Next, changing jump sizes from $a$ to $a'/(1-h)$ at fixed $C^+$ costs at most $C_5\sum_i r C_i^+(a'_i/(1-h)-a_i)_+$, since the derivative formula~\eqref{eq:dPhi-da} now has a deterministic mass floor $t>1/2$ (eliminating the exponential tail) and bounds $\partial\Phi_a(C^+)/\partial a_i\in[0,C_5 r C_i^+]$. Suppressing the coordinate index, write $C'=C_i^+=(1-h)C+hq$, $M'\ge M>0$, and $f(M,C)=M/[(1-h)rC+hM]$ (so $a=Sh^3 f(M,C)$ and $a'=Sh^3 f(M',C')$). At fixed $C'$, $rC'\partial_M f(M,C')=(1-h)(rC')^2/[(1-h)rC'+hM]^2\le 1/(1-h)$. Furthermore, $(1-h)rC'+hM\ge(1-h)[(1-h)rC+hM]$ implies $f(M,C)\ge(1-h)f(M,C')$, while $rC'f(M,C')\le M/(1-h)$. Combining these two estimates (avoiding any division by $C$ or $C'$) yields
\[
 rC'\!\left[\frac{f(M',C')}{1-h}-f(M,C)\right]_+
 \le\frac{M'-M}{(1-h)^2}+\left(\frac{1}{1-h}-(1-h)\right)\frac{M}{1-h}
 \le 3(M'-M+hM)
\]
(using $h<1/128$), valid identically even when $C=0$ or $C'=0$. Multiplying by $Sh^3$ proves
\[
 rC_i^+\!\left(\frac{a'_i}{1-h}-a_i\right)_+\le 3 S h^3(M'_i-M_i+hM_i).
\]
Initializing from zero noise at $C=q_0$ costs at most $C_7 S h^3\sum_i M_i$ by the same derivative bound.

Telescoping~\eqref{eq:unif-accept} with weights $(1-h)^{J-j}$ as in Section~\ref{sec:small-p-close}, using~\eqref{eq:unif-params} and $\EE[\sum_i\widehat M_i\mid\text{entry}]\le C_1 S\ell$, bounds all expected epoch prices (including the $JS^2h^4=O(\ell h^3)$ term) by $O(h^3\ell^3)$. The initial gap carries weight $(1-h)^J\le(2dT)^{-10}$, and Jensen's inequality gives nonnegative terminal excess even on incomplete epochs. Summing $O(h^3\ell^3)$ over all $O(\ell)$ epochs, adding the small-slack termination bound $O(h^3\log^2(2d))$, applying Markov's inequality with the $0.01$ abort probability, and invoking Lemma~\ref{lem:minimax} yields error $O(h^3\ell^4)=O(\log^4(2dT)/T^3)$ and completes the proof of Theorem~\ref{thm:uniform-p}. \qed

\section{Ordered maxima and transition lower bounds}\label{sec:ordered-trans}

We now sharpen Proposition~\ref{prop:disjoint-lb} by eliminating its $\log N$ loss across all $2\le p\le\infty$ (including exact $c/N$ on the hypercube $B_\infty^d$) throughout the short range $d\ge CN^2\log(2N(Q+1))$ (covering $N\lesssim\sqrt{d/\log d}$ at polynomial width, including every fixed power $N=d^\theta$, $0<\theta<1/2$), and then prove one-sided logarithmic transition lower bounds $\Omega(\sqrt{d/\log d}\,\log\log d)$ at $\alpha=\alpha_c(p)$ and $\Omega(\sqrt{d\log d})$ for every fixed $\alpha>\alpha_c(p)$ across \emph{every} $p\in[1,\infty]$ and the probability simplex (matching logarithmic upper bounds at the transitions remain open).

\begin{theorem}[Sharp short-range rates for $p\ge 2$ and universal transition lower bounds]\label{thm:ordered-trans}
\leavevmode
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item \emph{Logarithm-free short-range bound for $2\le p\le\infty$:} For every $2\le p\le\infty$, $N\ge 2$, and $Q\ge 1$, whenever $d\ge CN^2\log(2N(Q+1))$ (for an absolute constant $C$), any randomized algorithm using $N-1$ rounds of at most $Q$ global joint value-and-gradient queries on $B_p^d$ can be forced to incur suboptimality at least
\begin{equation}\label{eq:sharp-pge2}
 c\,N^{-1-2/p}
\end{equation}
under either error criterion, with an absolute constant $c>0$ (and $2/p=0$ at $p=\infty$).
\item \emph{Multi-group lower bound across all $p\in[1,\infty]$:} Fix $a>0$ and let $Q\le d^a$, $U=\log(10^8(Q+1)d^5)$, $b=\lfloor c_0\sqrt{d/U}\rfloor$, and $1\le k\le\lfloor U\rfloor$ (with sufficiently small absolute $c_0>0$). For all sufficiently large $d\ge d_0(a)$, any randomized algorithm using $kb-1$ rounds of at most $Q$ global joint value-and-gradient queries on $B_p^d$ can be forced to incur suboptimality at least
\begin{equation}\label{eq:multigroup-lb}
 c\,e^{-Ck}\begin{cases}
 (b^2 b_q^2+b^3 U/D_p^2)^{-1}, & 1\le p\le 2,\quad q=p/(p-1),\\
 b^{-1-2/p}, & 2\le p\le\infty,
 \end{cases}
\end{equation}
where $D_p=d^{1-1/p}$ and $b_q=\sqrt{\min(q,\log(2d))}$ (and the $p=1$ bound transfers to $\Delta_{d'}$ with $d=\lfloor d'/2\rfloor$ via the signed-coordinate quotient).
\end{enumerate}
\end{theorem}

\begin{corollary}[One-sided transition lower bounds at and above $\alpha_c(p)$]\label{cor:trans-lb}
For every fixed $p\in[1,\infty]$, define the critical accuracy threshold
\[
 \alpha_c(p)=\begin{cases}
 \max\bigl(1,\,2/p-1/2\bigr), & 1\le p\le 2,\\
 1/2+1/p, & 2\le p\le\infty
 \end{cases}
\]
(with $\alpha_c=3/2$ on $\Delta_{d+1}$). For any fixed polynomial batch width $Q\le d^a$ and $d\ge d_0(a)$, randomized smooth minimization at $\eta=d^{-\alpha}$ requires at least $\Omega(\sqrt{d/\log d}\,\log\log d)$ rounds at $\alpha=\alpha_c(p)$, and at least $\Omega(\sqrt{d\log d})$ rounds for every fixed $\alpha>\alpha_c(p)$, across every fixed $p\in[1,\infty]$ and the simplex $\Delta_{d+1}$.
\end{corollary}

\subsection{The Asymmetric Ordered Maximum and Sharp Short-Range Bounds}\label{sec:ord-max}

Given $\gamma>0$ and a list of $b$ real scores $s_1,\dots,s_b$, start with $t=0$ and insert the scores from last ($s_b$) to first ($s_1$), replacing the current aggregate $t$ at each step by
\begin{equation}\label{eq:Dgamma}
 D_\gamma(s,t)=\max(s,t)+\gamma\exp\!\left(\min\!\left(0,\,\frac{s-t}{\gamma}\right)\right).
\end{equation}
Denote the final value by $D_\gamma(s_1,\dots,s_b;0)$.

\begin{lemma}[Properties of the ordered maximum $D_\gamma$]\label{lem:Dgamma}
For every $\gamma>0$:
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item $D_\gamma(s,t)$ is convex, nondecreasing in both arguments, $C^{1,1}$ across $s=t$ with partial derivatives $\partial_s D_\gamma=a$ and $\partial_t D_\gamma=1-a$ where $a=\exp(\min(0,(s-t)/\gamma))\in(0,1]$, and commutes with common translations: $D_\gamma(s+c,t+c)=D_\gamma(s,t)+c$.
\item Each insertion adds between $0$ and $\gamma$ to $\max(s,t)$. Moreover, if $s\ge t$ then $D_\gamma(s,t)=s+\gamma$ with $\partial_s D_\gamma=1$ and $\partial_t D_\gamma=0$ (including at exact equality $s=t$). Consequently, if a suffix starting at index $i$ consists of positive scores satisfying $s_k\ge s_{k+1}+\gamma$ for all $k\ge i$ (and $s_b\ge 0$), then the suffix aggregate is identically $s_i+\gamma$ with identical derivatives as if no score after $i$ had been inserted.
\item Along any line where every scalar score $s_k$ has $|s'_k|\le D_0$ and Lipschitz first derivative with constant at most $B_0$, the composite function $D_\gamma(s_1,\dots,s_b;0)$ has directional derivative magnitude at most $D_0$ and derivative Lipschitz constant at most $B_0+4D_0^2/\gamma$. Adding a common convex correction $H$ after aggregation preserves convexity whenever $H$ and every $H+s_k$ are convex.
\end{enumerate}
\end{lemma}
\begin{proof}
Properties~(1) and~(2) follow directly by differentiating~\eqref{eq:Dgamma} on $s<t$ (where $D_\gamma=t+\gamma e^{(s-t)/\gamma}$) and $s\ge t$ (where $D_\gamma=s+\gamma$): both one-sided partials equal $(1,0)$ at $s=t$ (making $D_\gamma$ $C^{1,1}$), and the second derivative in $(s-t)$ is nonnegative off $\{s=t\}$ (hence a.e.), proving convexity. For~(3), each directional derivative is locally absolutely continuous by composition. At almost every point of the line, $(D_\gamma(s,t))''=a s''+(1-a)t''+\ind_{s<t}\,a(s'-t')^2/\gamma$ (on the zero set $\{s=t\}$, $s'-t'=0$ almost everywhere so the formula remains valid a.e.). By induction with the bound $|t''|\le B_0+4D_0^2/\gamma$, noting $(s'-t')^2\le 4D_0^2$, the new second derivative is bounded in modulus by $a B_0+(1-a)(B_0+4D_0^2/\gamma)+a(4D_0^2/\gamma)=B_0+4D_0^2/\gamma$, staying invariant across any number of insertions. Translation equivariance assigns the common convex correction $H$ to the initial zero score as well, preserving convexity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ordered-trans}(1)]
In Section~\ref{sec:disjoint-lb}, replace $B(y)=M_{\lambda,q}(s(y))$ by the ordered maximum $B(y)=D_{\gamma_{\rm ord}}(s_1(y),\dots,s_N(y);0)$ with insertion parameter $\gamma_{\rm ord}=1/(16N)$, keeping all blocks, clipping $c$, correction $H$, barrier $W$, and slab threshold $\gamma=1/64$ unchanged. When $W_0(y)<4$, the simultaneous signed tests~\eqref{eq:wor-conc} ensure that all suffix scores $s_i,\dots,s_N$ are positive and strictly decrease by more than $\gamma_{\rm ord}=1/(16N)$ consecutively, so Lemma~\ref{lem:Dgamma}(2) gives exact value and gradient exclusion of all scores $j>i$. When $W_0(y)\ge 4$, $B(y)\le 5/2+1/16<4$ still yields exact dominance by $W_0(y)$. At the comparison point $u$, all scores $s_i(u)=-i/(4N)\le 0$, so each insertion into $t\ge 0$ adds at most $\gamma_{\rm ord}=1/(16N)$, giving $B(u)\le N\gamma_{\rm ord}=1/16$ and leaving terminal gap at least $1/2$. Each individual score has directional derivative magnitude at most $D_0=(2N)^{1/p}$ (on its single block of size $m$, by H\"older) and curvature at most $B_0=2N$; Lemma~\ref{lem:Dgamma}(3) bounds the curvature of $B$ by $2N+64N\cdot(2N)^{2/p}=O(N^{1+2/p})$, with binary competition $J_{1/8}$ still contributing $O(N)$. Dividing the constant gap by this $O(N^{1+2/p})$ curvature proves~\eqref{eq:sharp-pge2} with absolute constants for all $2\le p\le\infty$.
\end{proof}

\subsection{Multi-Group Framework and the Dense Case (\texorpdfstring{$1\le p\le 2$}{1 <= p <= 2})}\label{sec:multigroup-dense}

To prove~\eqref{eq:multigroup-lb}, use $k$ groups ($r=1,\dots,k$) with geometric scales $a_r=\eps_0^{r-1}$, $\eps_0=2^{-20}$, and $b$ hidden directions per group. Write $P_r$ for the Euclidean orthogonal projector onto the span of all completed groups $1,\dots,r-1$, and $E_r=I-P_r$. After an initial linear map $x\mapsto y$, set the group argument $z_r=E_r y/a_r$, construct a convex group function $T_r(z_r)$ for each $r$, and define the full objective
\begin{equation}\label{eq:multigroup-F}
 F(y)=M_{a_k^2/256,\,2}\Bigl(\bigl(a_r^2 T_r(z_r)\bigr)_{r=1}^k\Bigr).
\end{equation}
In batch $i$ of group $r$, simulate by keeping groups $1,\dots,r$, scores $1,\dots,i$ inside group $r$, and only barrier slabs strictly before $(r,i)$ in lexicographic order across all retained groups. At the comparison point, every group score $T_r$ will be negative; at every simulated probe in group $r$, letting $W$ denote the relaxed barrier of group $r$, we establish
\begin{equation}\label{eq:multigroup-dom}
 T_r(z_r)\ge\frac{W+1}{8},\qquad a_l^2 T_l(z_l)\le a_r^2\frac{W+1}{64}\quad(l>r),
\end{equation}
with all retained barriers matching their unrelaxed values and gradients. Because $a_r^2(W+1)/8-a_r^2(W+1)/64>a_k^2/256$, Lemma~\ref{lem:Mlq}(1) ensures exact exclusion of all omitted groups $l>r$ and a terminal gap at least $a_k^2/10$.

\lead{Proof of~\eqref{eq:multigroup-lb} for $1\le p\le 2$ (dense frame)}
Draw a single finite rounded orthonormal frame of length $kb\le d/2$ as in Section~\ref{sec:dense-lb}, grouped consecutively as $h_{ri}$ ($1\le r\le k$, $1\le i\le b$). Set $y=2\sqrt{b}\,d^{1/p-1/2}x$, $\gamma=1/128$,
\[
 W_r(z)=\max_{\|v\|_2\le 1,\;|h_{lj}^\top v|\le\gamma/b\;(l\ge r)}\bigl(v^\top z-\tfrac{1}{2}\|v\|_2^2\bigr),
\]
$s_{ri}(z)=\tfrac{1}{2}-i/(8b)-h_{ri}^\top z$, $B_r(z)=M_{1/(64b),2}(s_r(z))$, and $T_r(z)=J_{1/32}(B_r(z)-1/16,\,W_r(z)-1/16)$. At $y_*=\sum_{r=1}^k a_r\sum_{i=1}^b h_{ri}$, $\|y_*\|_2\le 2\sqrt{b}$ so the preimage lies in $B_p^d$, every linear score is negative, and $W_r(z_r)\le\gamma/(1-\eps_0)<1/16$ (since $E_r$ annihilates earlier groups), making every $T_r<0$.

Enforce the spherical cap test~\eqref{eq:cap-test} simultaneously for the entire frame at threshold $t=8\sqrt{U/d}\le\gamma/(128b)$ (using small $c_0$). At a probe in group $r$ batch $i$, any relaxed retained barrier optimizer has unknown component proportional to the residual projection of $y$ off all known columns, so its unknown pairings are at most $t<\gamma/b$ and every omitted slab passes. Let $R$ be the norm of the remaining projection of $z_r$ off known directions. Then $W\ge R-1/2$ and unknown score pairings are at most $tR$. Because $J_{1/32}(s,t)\ge t$ everywhere (taking $u=0$ in Lemma~\ref{lem:Mlq}(4)), we always have $T_r(z_r)\ge W-1/16$. We now verify exact suffix exclusion and the first part of~\eqref{eq:multigroup-dom} in both regimes:
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \emph{Case $W<8$:} Here $tR\le\gamma/b$, so the current score $s_{ri}$ exceeds every omitted score by more than $1/(64b)$ (excluding omitted scores by Lemma~\ref{lem:Mlq}(1)) and $T_r(z_r)\ge 3/8-\gamma/b-1/(128b)-1/16-1/64=19/64-1/(64b)\ge 9/32$. Retaining both lower bounds gives
\[
 T_r(z_r)\ge\max\bigl\{\tfrac{9}{32},\;W-\tfrac{1}{16}\bigr\}\ge\frac{W+1}{8},
\]
using $9/32\ge(W+1)/8$ for $0\le W\le 1$ and $W-1/16\ge(W+1)/8$ for $W\ge 1$.
\item \emph{Case $W\ge 8$:} Every omitted score is at most $1/2+t(W+1/2)<W-1$, so either a retained score exceeds $W-1/2$ (excluding omitted scores) or $W$ alone determines $T_r$ (by Lemma~\ref{lem:Mlq}(4)); in either subcase, $T_r(z_r)\ge W-1/16>(W+1)/8$.
\end{itemize}
For $l>r$, $\|z_l\|_2\le(a_r/a_l)R$ (as $\operatorname{im}E_l\subset\operatorname{im}E_r$), so $a_l^2 T_l(z_l)\le a_l^2(1/2+(a_r/a_l)(W+1/2))\le a_r^2(W+1)/64$, giving~\eqref{eq:multigroup-dom}.

For smoothness, set $D_*^2=bd^{2/p-1}=O(b^3 U/D_p^2)$. A unit $\ell_p$ step moves $z_r$ by at most $2D_*/a_r$ in $\ell_2$, so $a_r^2 T_r$ has directional slopes $\le 2a_r D_*$, and the barrier and binary competition contribute $O(D_*^2)$ curvature. By~\eqref{eq:V-op} applied to the full frame (as $E_r h_{ri}=h_{ri}$), the Euclidean norm of the score derivative vector is at most $C\sqrt{b}(b_q+\sqrt{kb}/D_p)/a_r$, so $B_r$ contributes $O(b^2 b_q^2+kb^3/D_p^2)$ after scaling by $a_r^2$. The outer maximum~\eqref{eq:multigroup-F} adds $O(D_*^2/a_k^2)$ via $\sum a_r^2\le 2$. Dividing $a_k^2/10$ by this total curvature (replacing failed frame draws by $0$) proves~\eqref{eq:multigroup-lb} for $1\le p\le 2$ (and $\Delta_{d'}$ via Section~\ref{sec:dense-lb}).

\subsection{Reusing Sparse Blocks (\texorpdfstring{$2\le p\le\infty$}{2 <= p <= inf}) and Proof of Corollary~\ref{cor:trans-lb}}\label{sec:multigroup-sparse}

For $2\le p\le\infty$, set $m=\lfloor d/(2b)\rfloor$, $n=2bm$, and $y=2n^{1/p}x_{[n]}$, so $m\ge C_0 bU$ for arbitrarily large fixed $C_0$ by choosing $c_0$ small. Draw $k$ independent groups, each consisting of $b$ uniformly random disjoint signed blocks of size $m$ in $\{1,\dots,n\}$, with signed indicators $h_{ri}$, averages $g_{ri}(v)=h_{ri}^\top v/m$, column matrix $H_r$ (columns $h_{ri}/\sqrt{m}$), and $u_r=\sum_{i=1}^b h_{ri}$. Let $P_r$ project onto the span of $H_1,\dots,H_{r-1}$ and $E_r=I-P_r$.

\begin{lemma}[Geometry and exponential-moment tail for reused blocks]\label{lem:reused-geom}
For sufficiently large $d\ge d_0(a)$, with probability at least $0.999$ all of the following hold simultaneously:
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Every pair of blocks in distinct groups overlaps in at most $4m/b$ coordinates, and $\|H_l^\top H_r\|\le C_1/\sqrt{m}$ for all $l\ne r$.
\item Every concatenation $G$ of distinct group matrices satisfies $\tfrac{1}{2}I\preceq G^\top G\preceq 2I$, and $\|P_r u_l\|_\infty\le 1/16$ for all $l\ge r$.
\item For $1\le r\le k$ and, in the last estimate, $r<l\le k$,
\begin{equation}\label{eq:proj-bounds}
 \|P_r H_r\|\le 2C_1\sqrt{\frac{k}{m}},\qquad
 \|E_r\|_{\infty\to\infty}\le C_2 k,\qquad
 \|P_l-P_r\|_{2\to\infty}\le 4\sqrt{\frac{l-r}{m}}.
\end{equation}
\end{enumerate}
Moreover, under~(1)--(3), every vector $v$ with $\|v\|_\infty\le 1$ and $\|v\|_2\le\sqrt{m}$ satisfies
\begin{equation}\label{eq:exp-moment}
 \sum_{j=1}^n (E_r v)_j^2 e^{|(E_r v)_j|}\le Cm.
\end{equation}
Consequently, for any vector $z$ known before revealing a signed block $g$ from a pool of size at least $bm$ and satisfying $\sum z_j^2 e^{|z_j|}\le Cm$,
\begin{equation}\label{eq:exp-tail}
 \PP\bigl(|g(z)|>\gamma/b\bigr)\le 2e^{-cm/b}\qquad(\gamma=1/128).
\end{equation}
\end{lemma}
\begin{proof}
Conditional on one block support, the product estimate of Section~\ref{sec:disjoint-lb} bounds the overlap MGF at parameter $1$ by $(1+(e-1)/(2b))^m$, giving failure $\le e^{-3m/b}$ per pair. Given supports and one group's signs, pairing $H_l^\top H_r$ with fixed unit vectors produces a signed sum with sum of squared coefficients $\le 4/(bm)$ by the overlap bound and within-group disjointness; $\cosh x\le e^{x^2/2}$ gives two-sided tail $\le 2e^{-bmt^2/8}$, and $1/4$-nets of size $\le 9^b$ per sphere with $t=C_1/(2\sqrt{m})$ yield~(1) across all $k^2\le U^2$ pairs.

For any concatenation $G$, Cauchy--Schwarz over off-diagonal blocks gives $\|G^\top G-I\|\le C_1 k/\sqrt{m}=o(1)$. Writing $P_r=G(G^\top G)^{-1}G^\top$ (each row of $G$ has norm $\le\sqrt{k/m}$), rows of $P_r$ have squared norm $\le 2k/m$ and $\|P_r H_r\|\le 2C_1\sqrt{k/m}$. Conditionally on a good earlier Gram matrix, each coordinate of $P_r u_l$ ($l\ge r$) has tail $\le 2e^{-m/(1024k)}$ at $1/16$, establishing~(2). For $\|E_r\|_{\infty\to\infty}$, $\|GG^\top\|_{\infty\to\infty}\le k$ and replacing $(G^\top G)^{-1}$ by $I$ contributes at most $\sqrt{k/m}\,(2C_1 k/\sqrt{m})\sqrt{2n}\le Ck$ since $kb/m$ is bounded. For the last bound in~\eqref{eq:proj-bounds}, letting $J$ stack groups $r,\dots,l-1$, $P_l-P_r$ projects onto $\operatorname{im}(E_r J)$, whose smallest singular value is $\ge 1/\sqrt{2}$ by the joint Gram bound, while each row of $P_r J$ has norm $\le\sqrt{k/m}\cdot 2C_1\sqrt{k(l-r)/m}=o(\sqrt{(l-r)/m})$, yielding~\eqref{eq:proj-bounds}.

For~\eqref{eq:exp-moment}, write $P_r v=\sum_{l<r,i} c_{li} h_{li}$ with $\sum c_{li}^2\le 2$ (by the Gram bound) and let $z_j=\sum_{l<r,i:j\in B_{li}}|c_{li}|\le 2\sqrt{k}$. Wherever $z_j\ge 4$, the sum of unordered distinct products of these $|c_{li}|$ is at least $z_j^2/4$; squaring and using the $4m/b$ overlap bound across $\le k^2$ pairs yields $\sum_{j:z_j\ge 4} z_j^4\le Ck^2 m/b$. Multiplying this exceptional set by $O(e^{1+2\sqrt{k}})$ gives $o(m)$ since $k^2 e^{2\sqrt{k}}=o(b)$ for fixed $Q\le d^a$ and $d\ge d_0(a)$; elsewhere $|(E_r v)_j|\le 5$ and $\|E_r v\|_2^2\le m$, proving~\eqref{eq:exp-moment}. Finally,~\eqref{eq:exp-tail} follows from the product bound of Section~\ref{sec:disjoint-lb} using $\cosh(\theta z_j)\le 1+\theta^2 z_j^2 e^{|z_j|}$ ($0\le\theta\le 1$) and a small absolute $\theta>0$.
\end{proof}

\lead{Proof of~\eqref{eq:multigroup-lb} for $2\le p\le\infty$ (capped correction and sparse comparison)}
Define the odd $C^1$ clipping $c(t)=t$ on $[0,2]$, $c(t)=\tfrac{5}{2}-\tfrac{1}{2}(3-t)^2$ on $(2,3)$, and $c(t)=\tfrac{5}{2}$ for $t\ge 3$. Set
\begin{equation}\label{eq:sparse-Tr}
 \begin{split}
 H(z)&=\frac{1}{m}\max_{\|v\|_\infty\le 1,\;\|v\|_2\le 4\sqrt{m}}\bigl(v^\top z-2\|v\|_1-\tfrac{1}{2}\|v\|_2^2\bigr),\\
 W_r(z)&=\frac{1}{m}\max_{\substack{\|v\|_\infty\le 1,\;\|v\|_2\le\sqrt{m}\\|g_{lj}(E_r v)|\le\gamma/b\;(l\ge r)}}\bigl(v^\top z-\tfrac{1}{2}\|v\|_2^2\bigr),\\
 s_{ri}(z)&=\tfrac{1}{2}-\frac{i}{8b}-g_{ri}(c(z)),\qquad
 B_r(z)=D_{1/(64b)}(s_{r1}(z),\dots,s_{rb}(z);0),\\
 T_r(z)&=J_{1/32}\Bigl(J_{1/32}\bigl(H(z)+B_r(z)-\tfrac{1}{16},\,2H(z)-1\bigr),\;W_r(z)-\tfrac{1}{16}\Bigr).
 \end{split}
\end{equation}
Note $B_r\le 3+1/64$. Without the Euclidean cap $\|v\|_2\le 4\sqrt{m}$ in $H$, the maximizer has coordinates $\operatorname{sgn}(z_j)\min(1,(|z_j|-2)_+)$ and value $m^{-1}\sum_j(|z_j|-|c(z_j)|)$; whenever this unconstrained maximizer has norm $>4\sqrt{m}$, scaling it to norm $4\sqrt{m}$ yields value $\ge 8$ (since each coordinate's linear coefficient dominates its magnitude). Thus for $H<8$, $H$ equals the uncapped correction and every $H+s_{ri}$ is convex; for $H>4$, $2H-1$ strictly dominates $H+B_r-1/16$ inside the inner $J_{1/32}$ so $B_r$ drops out completely. This proves convexity locally everywhere and hence globally, while keeping correcting slopes in $4\sqrt{m}\,B_2^n$.

At $y_*=\sum_{l=1}^k a_l u_l$, $\|y_*\|_\infty\le 1/(1-\eps_0)<2$ (so feasible). By Lemma~\ref{lem:reused-geom}, $\|z_r-u_r\|_\infty<1/8$, giving $H(z_r)=0$, every $s_{ri}<0$ (so $B_r\le 1/64$), and $W_r(z_r)\le\gamma/(1-\eps_0)<1/16$, hence $T_r<0$ for every $r$.

At a simulated probe in group $r$ before block $i$, every relaxed barrier optimizer $v$ of a retained group $j\le r$ is fixed by the revealed prefix (groups $1,\dots,r-1$ and blocks $1,\dots,i-1$ of group $r$). Define the \emph{prefix-measurable} good event $\mathcal{G}_{r,i}$ requiring the overlap and Gram bounds of Lemma~\ref{lem:reused-geom}(1)--(3) solely among already-revealed blocks (never referencing any unrevealed future block); if $\mathcal{G}_{r,i}$ fails, stop the test (counting this once inside the $0.001$ global geometry failure probability of Lemma~\ref{lem:reused-geom}). Conditional on the revealed prefix on $\mathcal{G}_{r,i}$, each $E_j v$ ($j\le r$) satisfies~\eqref{eq:exp-moment} and every omitted block remains conditionally uniform on its unused pool of size at least $bm$, so~\eqref{eq:exp-tail} applies without biasing future blocks and yields exact agreement of all relaxed barriers. Put $z=z_r$ and let $W$ be its relaxed barrier. If $H\ge 4$ the scores drop out; if $H<4$ and $W\ge 16$ the outer barrier dominates both inner branches. Otherwise ($H<4$ and $W<16$), let $J$ be the first $i-1$ columns of $H_r$, let $w=c(z)$ off their supports and $0$ on them, set $R=\|w\|_2/\sqrt{m}$, and put $v_0=w/\max(3,R)$, $u=-J(J^\top E_r J)^{-1}J^\top E_r v_0$ ($u=0$ if $i=1$), and $v=(v_0+u)/2$. Under the prefix-measurable event $\mathcal{G}_{r,i}$ (whose Gram bound for groups $1,\dots,r-1$ and $J$ gives $J^\top E_r J\succeq\tfrac{1}{2}I$ and $\|P_r J\|\le 2C_1\sqrt{k/m}$), we have $\|u\|_2\le 4C_1\sqrt{k}$ and $\|u\|_\infty\le 4C_1\sqrt{k/m}$, so $v$ is feasible for the relaxed barrier $W$ ($J^\top E_r v=0$). Because $H<4$ implies $\sum_{|z_j|>4}|z_j|\le 12m$, disjointness gives $\|J^\top z\|_2\le 4\sqrt{n}+12\sqrt{m}$, hence $|u^\top z|\le m$ for sufficiently large $C_0$ (as $kb/m\le 1/C_0$), and $\langle w,z\rangle\ge\|w\|_2^2$ yields $W\ge R^2/[2\max(3,R)]-1$, forcing $R\le 35$. Now~\eqref{eq:exp-tail} applies conditionally on the revealed prefix to $w$ across the unknown suffix $i,\dots,b$ of group $r$, making all suffix scores positive and decreasing by at least $(1/8-2\gamma)/b>1/(64b)$, so Lemma~\ref{lem:Dgamma}(2) guarantees exact simulation. Across fewer than $10(Q+1)d^5$ tests,~\eqref{eq:exp-tail} keeps total test failure below $0.001$.

To verify $T_r(z_r)\ge(W+1)/8$ transparently across all regimes, note that $J_{1/32}(s,t)\ge\max(s-1/64,\,t)$ everywhere (Lemma~\ref{lem:Mlq}(4)) and check the three exhaustive cases:
\begin{itemize}
\setlength{\itemsep}{1pt}
\item If $W\ge 1$ (covering both $W\ge 16$ and $1\le W<16$), taking weight $0$ in the outer $J_{1/32}$ gives $T_r\ge W-1/16>(W+1)/8$.
\item If $W<1$ and $H\ge 4$, taking weight $0$ in the inner $J_{1/32}$ gives inner value $\ge 2H-1\ge 7$, so the outer $J_{1/32}$ gives $T_r\ge 2H-1-1/64>6>(W+1)/8$.
\item If $W<1$ and $H<4$, the suffix check applies ($H<4,W<16$), giving $B_r\ge s_{ri}\ge 3/8-1/(128b)$; with $H\ge 0$ and the two $J_{1/32}$ competitions losing at most $2/64$, we get $T_r\ge 3/8-1/(128b)-1/16-2/64>1/4\ge(W+1)/8$.
\end{itemize}
For $l>r$, any slope variable $v$ of $H$ or $W_l$ satisfies $\|v\|_\infty\le 1$, $\|v\|_2\le 4\sqrt{m}$. Setting $w=v-(P_l-P_r)v$ gives $E_r w=E_l v$ (annihilating group $r$), $\|w\|_2\le 4\sqrt{m}$, and $\|w\|_\infty\le 1+16\sqrt{l-r}$ by~\eqref{eq:proj-bounds}. Thus $w/[64(1+\sqrt{l-r})]$ is feasible for the relaxed barrier $W$, yielding $\langle v,z_l\rangle/m\le 64(1+\sqrt{l-r})(a_r/a_l)(W+1/2)$ for both $H$ and $W_l$. Using $T_l\le 3+2H+W_l$ and $j=l-r\ge 1$ gives
\[
 \frac{a_l^2 T_l}{a_r^2}\le 3\eps_0^{2j}+192(1+\sqrt{j})\eps_0^j(W+\tfrac{1}{2})\le\frac{W+1}{64},
\]
verifying~\eqref{eq:multigroup-dom}.

For smoothness along a unit $\ell_p$ direction ($p\ge 2$), the Euclidean speed in $z_r$ is at most $2\sqrt{n}/a_r$. Both support functions have $1$-Lipschitz maximizers in $z$, yielding derivative magnitudes $O(\sqrt{b}/a_r)$ and curvature $O(b/a_r^2)$. For each clipped score $s_{ri}$, block H\"older and $\|E_r\|_{p\to p}\le C_2 k$ (from~\eqref{eq:proj-bounds}, symmetry of $E_r$, and Jensen's inequality) improve the derivative bound to $Ck b^{1/p}/a_r$, so Lemma~\ref{lem:Dgamma}(3) gives curvature $O((b+k^2 b^{1+2/p})/a_r^2)$ for $B_r$. Both binary competitions $J_{1/32}$ use the $O(\sqrt{b}/a_r)$ slope bound and add $O(b/a_r^2)$, while~\eqref{eq:multigroup-F} adds $O(b/a_k^2)$. Dividing $a_k^2/10$ by this curvature (substituting $0$ on failed geometric draws) proves~\eqref{eq:multigroup-lb} for $2\le p\le\infty$. \qed

\begin{proof}[Proof of Corollary~\ref{cor:trans-lb}]
At $\eta=d^{-\alpha_c(p)}$ for fixed $p\in[1,\infty]$, the $k=1$ value of~\eqref{eq:multigroup-lb} is at least $c_p\sqrt{\log d}\,\eta$ (for fixed $1<p\le 2$, $b^2 b_q^2=O_p(d/U)$; at $p=1$, $b^2\log(2d)\le b^3 U$; and for $2\le p\le\infty$ there is no $\log b$ loss). Hence $k=\lfloor c'_p\log\log d\rfloor$ keeps~\eqref{eq:multigroup-lb} above $2\eta$ in $kb-1=\Omega(\sqrt{d/\log d}\,\log\log d)$ rounds. For any fixed $\alpha>\alpha_c(p)$, taking $k=\lfloor c_{p,\alpha}\log d\rfloor\le\lfloor U\rfloor$ keeps~\eqref{eq:multigroup-lb} above $2\eta$ in $kb-1=\Omega(\sqrt{d\log d})$ rounds. The simplex case follows immediately from $p=1$ by the signed-coordinate quotient of Section~\ref{sec:dense-lb}.
\end{proof}

\section{Predictable Sign Bounds on \texorpdfstring{$B_1^d$}{B1d} and the Probability Simplex}\label{sec:simplex-lb}

A Euclidean frame uses the same random columns as optimizer displacements and as slopes. On $B_1^d$ and $\Delta_{d'}$, separating these roles removes the logarithmic loss in Proposition~\ref{prop:dense-lb}. Adapting the predictable multiplicative weights of Peng and Wu~\cite[\S 6.2]{PWLp} to the smooth setting---with an explicit global mass-freeze guard, projected sign slopes, an unweighted Euclidean barrier, and the ordered maximum $D_{1/(64N)}$ of Section~\ref{sec:ord-max}---gives a uniform bound. Section~\ref{sec:fit} then recovers the extra logarithm on the $\ell_1$ ball and simplex.

\begin{theorem}[A uniform lower bound on $B_1^d$, $\Delta_{d'}$, and $1\le p\le 2$]\label{thm:simplex-lb}
Let $1\le p\le 2$, $D=d^{1-1/p}$, $U=\log(10^8(Q+1)d^5)$, $N\ge 2$, and
\[
 m=\lceil C_0 N^2 U\rceil\le d,\qquad H=1+\min\!\left\{\frac{1}{p-1},\,\log\!\left(\frac{d}{m}\right)\right\}
\]
(with $1/(p-1)=\infty$ at $p=1$ and sufficiently large absolute $C_0>0$). Any randomized algorithm using $N-1$ rounds of at most $Q$ global joint value-and-gradient queries on $B_p^d$ can be forced to incur suboptimality at least
\begin{equation}\label{eq:simplex-sharp-lb}
 c\,\frac{\min(N,H)}{N^2+N^3 U/D^2}
\end{equation}
under either error criterion, where $c>0$ is an absolute constant. In particular, at $p=1$ (and on $\Delta_{d'}$ with $d=\lfloor d'/2\rfloor$ via the signed-coordinate quotient) for fixed polynomial width $Q\le d^a$ and $N=d^\theta$ with any fixed $0<\theta<1/2$, we have $H=\Theta_{\theta,a}(U)$ and~\eqref{eq:simplex-sharp-lb} yields the logarithm-free lower bound $\Omega(N^{-3})$.
\end{theorem}

\begin{proof}
Set $\lambda=2^{-10}\min(1,\sqrt{H/N})$, $B=2^{20}d/m$, and $w_1=\mathbf{1}\in\RR^d$. Drawing independent uniform sign vectors $\sigma_1,\dots,\sigma_N\in\{\pm 1\}^d$, define coordinatewise a \emph{predictably guarded} multiplicative-weight process: freeze all coordinates permanently from the first index $i$ where $d^{-1}\sum_{j=1}^d w_{ij}>2$ (taking $\bar w_i=0$ thereafter); prior to that time, set
\[
 \bar w_i=w_i\ind_{\{w_i<B\}},\qquad
 z_i=\frac{\sqrt{m}}{d}\bar w_i\odot\sigma_i,\qquad
 w_{i+1}=w_i+\lambda\bar w_i\odot\sigma_i,
\]
and put $u=\sum_{i=1}^N z_i=\frac{\sqrt{m}}{d\lambda}(w_{N+1}-\mathbf{1})$. Each coordinate freezes individually upon crossing $B$, and all coordinates freeze if the average weight exceeds $2$. Consequently, on every realization (both before and after any global freeze), we have $\bar w_{ij}\le B$ and $\sum_{j=1}^d\bar w_{ij}\le 2d$ deterministically, so $\|z_i\|_\infty\le\sqrt{m}B/d=2^{20}/\sqrt{m}$ and
\[
 \|z_i\|_2^2=\frac{m}{d^2}\sum_{j=1}^d\bar w_{ij}^2\le\frac{m}{d^2}B\sum_{j=1}^d\bar w_{ij}\le 2^{21},
\]
whence $\|z_i\|_2\le 2^{10.5}<2^{20}$ deterministically.

\lead{Feasibility and active-mass event}
Treat triggering the global freeze guard as a failure event, analyzing the unguarded process up to that stopping time. Its independent coordinate martingales satisfy $\EE[w_{N+1,j}^2]\le(1+\lambda^2)^N\le 2(d/m)^{1/2}$ (since $\lambda^2 N\le 2^{-20}H\le 2^{-20}(1+\log(d/m))$), so the terminal average $d^{-1}\sum_j w_{N+1,j}$ has mean $1$ and variance at most $2/\sqrt{dm}$. Stopping the centered average at its first exit from $[0.99,1.01]$ and applying conditional Jensen to its square bounds the exit probability by $2\cdot 10^4/\sqrt{dm}$, which is below $0.0005$ for sufficiently large absolute $C_0$ (as $d\ge m\ge C_0 N^2 U$). Meanwhile, the expected frozen mass per coordinate at termination is at most $\EE[w_{N+1,j}^2]/B\le 2(d/m)^{1/2}/(2^{20}d/m)\le 2^{-19}$; since frozen mass is nondecreasing, Markov's inequality ensures that except with failure probability below $0.001$ (for sufficiently large $C_0$), the global guard never triggers and every active average $d^{-1}\sum_j\bar w_{ij}$ exceeds $0.97$. Furthermore, by Taylor's formula on $[1/2,3/2]$ (linear terms cancel by sign symmetry) and $(p-1)H\le 2$,
\[
 \EE[w_{N+1,j}^p]\le\bigl(1+p(p-1)\lambda^2\bigr)^N\le 2,
\]
so except with failure probability below $0.001$, $\sum_{j=1}^d w_{N+1,j}^p\le 2^{14}d$. On the intersection of these events,
\[
 \|u\|_p\le A,\qquad A=\frac{2^{15}\sqrt{m}}{\lambda D}.
\]

\lead{Objective, tests, and exact simulation}
Let $P_i$ denote the Euclidean orthogonal projector onto $\operatorname{span}(z_1,\dots,z_{i-1})$ (defined identically even if a column vanishes). Set $y=Ax$ and define the projected sign slopes, scores, unweighted Euclidean barrier, and objective
\begin{equation}\label{eq:simplex-lb-F}
 \begin{split}
 r_i&=\frac{(I-P_i)\sigma_i}{\sqrt{m}},\qquad
 s_i(y)=\frac{1}{2}-\frac{i}{8N}-r_i^\top y,\\
 W(y)&=\max_{\|v\|_2\le 1,\;|v^\top z_j|\le 1/(128N)}\bigl(v^\top y-\tfrac{1}{2}\|v\|_2^2\bigr),\\
 F(y)&=J_{1/32}\Bigl(D_{1/(64N)}\bigl(s_1(y),\dots,s_N(y);0\bigr),\,W(y)\Bigr).
 \end{split}
\end{equation}
In batch $i$, simulate with scores $s_1,\dots,s_i$ and slabs $|v^\top z_j|\le 1/(128N)$ strictly before $i$.

For any deterministic vector $v$ given the past, a signed pairing with coefficients having sum of squares $V$ exceeds $t$ in modulus with probability at most $2\exp(-t^2/(2V))$ (since $\cosh x\le e^{x^2/2}$). Applying this conditionally through the draw of each new column (and increasing $C_0$ absolutely) establishes three simultaneous concentration bounds across at most $5(Q+1)d^3$ tests (union failure below $0.001$):
\begin{itemize}
\setlength{\itemsep}{1pt}
\item For every simulated probe $y$ in batch $i$ and every $j\ge i$, $|r_j^\top y|\le\|(I-P_i)y\|_2/(1024N)$ (with failure $\le 2e^{-2U}$ per test, by monotonicity of residual length and $1/\sqrt{m}$). Likewise, every relaxed barrier optimizer $v_0$ (fixed at the start of batch $i$, $\|v_0\|_2\le 1$) satisfies $|v_0^\top z_j|\le 1/(128N)$ for all $j\ge i$ (using $\|z_j\|_\infty\le 2^{20}/\sqrt{m}$), ensuring $W=W_0$ and $\nabla W=\nabla W_0$.
\item By a $1/2$-net of size $\le 5^N$ on $\operatorname{im}P_i$, $\|P_i\sigma_i/\sqrt{m}\|_2\le C_1\sqrt{(N+U)/m}<2^{-28}$ (failure $\le 2e^{-2U}$ per column). Together with $\|z_i\|_2\le 2^{10.5}<2^{20}$ and the active-mass event, this yields $r_i^\top z_i=d^{-1}\sum_j\bar w_{ij}-(P_i\sigma_i/\sqrt{m})^\top z_i\ge 0.97-2^{-8}$, while $r_i^\top z_k=0$ for all $k<i$.
\item For all $l>i$, $|r_i^\top z_l|\le 1/(128N)$ (failure $\le 4e^{-2U}$ per pair on a passing projection test): the unprojected slope $\sigma_i/\sqrt{m}$ has entry magnitude $1/\sqrt{m}$ (giving conditional variance $\le\|z_l\|_2^2/m\le 2^{21}/m<2^{40}/m$), and the subtracted slope $P_i\sigma_i/\sqrt{m}$ has norm $\le 1$ (giving conditional variance $\le\|z_l\|_\infty^2\le 2^{40}/m$); applying the sign bound at half-threshold to both proves the claim.
\end{itemize}

At the feasible comparison point $x_*=u/A$ ($y_*=u$), every score satisfies $s_i(u)\le\tfrac{1}{2}-(0.97-2^{-8})+N/(128N)<0$ and $W(u)\le N/(128N)=1/128$, so $F(u)\le 1/64$ by Lemma~\ref{lem:Dgamma}(2). At any simulated probe $y$ in batch $i$, set $R=\|(I-P_i)y\|_2$, so $W\ge R-1/2$.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \emph{Case 1 ($W<8$):} Then $R<8.5$, so every unknown score $j\ge i$ has $|r_j^\top y|\le 8.5/(1024N)$; hence $s_i,\dots,s_N$ are positive and decrease successively by more than $1/(64N)$. By Lemma~\ref{lem:Dgamma}(2), the full and truncated ordered maxima agree identically in value and gradient and give a positive constant gap over $F(u)\le 1/64$.
\item \emph{Case 2 ($W\ge 8$):} Every omitted score $j>i$ satisfies $s_j\le\tfrac{1}{2}+(W+\tfrac{1}{2})/(1024N)$. Let $t_k^{\rm full}$ and $t_k^{\rm trunc}$ denote the ordered-maximum suffix aggregates immediately after inserting score $k$ in the full ($1,\dots,N$) and truncated ($1,\dots,i$) recursions, with $t_{i+1}^{\rm trunc}=0\le t_{i+1}^{\rm full}\le\tfrac{1}{2}+(W+\tfrac{1}{2})/(1024N)+(N-i)/(64N)$. We distinguish two mutually exclusive subcases:
  \begin{enumerate}
  \setlength{\itemsep}{1pt}
  \item[(a)] \emph{Some retained index $k\le i$ satisfies $s_k\ge t_{k+1}^{\rm full}$.} Take the largest such $k\le i$. Since $t_{k+1}^{\rm trunc}\le t_{k+1}^{\rm full}\le s_k$ (by monotonicity of $D_\gamma$), Lemma~\ref{lem:Dgamma}(2) gives $t_k^{\rm trunc}=t_k^{\rm full}=s_k+1/(64N)$ with identical gradient $\nabla s_k$ (even at exact equality $s_k=t_{k+1}^{\rm full}$), so all earlier insertions $k-1,\dots,1$ produce identical values and gradients in both versions.
  \item[(b)] \emph{Every retained index $k\le i$ satisfies $s_k<t_{k+1}^{\rm full}$.} Then each insertion raises the full aggregate by at most $1/(64N)$, so
  \[
   t_1^{\rm trunc}\le t_1^{\rm full}\le\frac{1}{2}+\frac{W+1/2}{1024N}+\frac{1}{64}<W.
  \]
  Hence $J_{1/32}(\cdot,W)=W$ with identical gradient $\nabla W$ in both versions.
  \end{enumerate}
\end{itemize}
In all cases simulated and true replies coincide identically, and at the final probe $F(y_{\rm out})-F(u)$ is bounded below by an absolute positive constant.

\lead{Curvature and conclusion}
On the projection event, because $q=p/(p-1)\ge 2$, we have $\|r_i\|_q\le(\|\sigma_i\|_q+\|P_i\sigma_i\|_2)/\sqrt{m}\le(D+C_1\sqrt{N+U})/\sqrt{m}$. By Lemma~\ref{lem:Dgamma}(3), $D_{1/(64N)}(s(Ax);0)$ has curvature at most $CNA^2(D^2+N+U)/m$ in $\|\cdot\|_p$, while $W(Ax)$ has slope at most $A$ and curvature at most $A^2$. Including $J_{1/32}$, the total smoothness constant in $\|\cdot\|_p$ is at most
\[
 CA^2\!\left(1+\frac{N(D^2+N+U)}{m}\right)\le\frac{C'}{\lambda^2}\!\left(N+\frac{N^2 U}{D^2}\right)
\]
(using $m=\lceil C_0 N^2 U\rceil$). Substituting $0$ on failed geometric draws, dividing by this uniform smoothness bound, and plugging in $\lambda^2=2^{-20}\min(N,H)/N$ proves~\eqref{eq:simplex-sharp-lb}.
\end{proof}

\subsection{A matching logarithm below the simplex transition}\label{sec:fit}
For a matching lower bound the sign scores must undergo repeated changes of scale. A quadratic penalty can mask a large probe, but its coefficient must decrease between successive scores. We restore the coefficient at the start of each group by randomly thinning the set of coordinates it sees. A second problem is that the optimizer itself would pay too much quadratic cost. We allow each score to fit all previous and future displacements of the optimizer except its own.

\begin{theorem}\label{thm:logsimp}
Let $N=gn\ge2$, $g,n$ positive integers, $U=\log(10^8(Q+1)d^5)$ and $g\le U$. If $d\ge C_*^g N^2 U$ for a sufficiently large absolute $C_*$, then $N-1$ rounds on $B_1^d$ incur error at least $c g^2/(N^3 U)$ under either criterion, even for global joint queries. The result transfers to $\Delta_m$ with $d=\lfloor m/2\rfloor$. Thus for fixed $0<\alpha<3/2$, $\eta=d^{-\alpha}$, the depth on both domains is
\[
 \Theta_{\alpha,a}\bigl((\log d/\eta)^{1/3}\bigr)
\]
at sufficiently large polynomial width, with the lower bound for every $Q\le d^a$.
\end{theorem}
\begin{proof}
Fix a sufficiently large absolute $C_0$ before choosing $C_*$. Put
\[
 \lambda=1/(32\sqrt n),\quad B=C_0 NnU/\lambda^2,\quad c_*=1/(\lambda B),\quad
 \gamma=1/(64N),\quad G=64B,
\]
\[
 R=1000\sqrt G,\quad A=1000\sqrt{G/N},\quad K_*=10^9,\quad
 \delta=10^{-5}/K_* .
\]
Use the clip $c(y)=c_* c_1(y/c_*)$, with $c_1$ the scalar map of Section~\ref{sec:disjoint-lb}. Divide the steps into $g$ consecutive groups of length $n$. Start with all coordinates and at each group boundary retain each surviving coordinate independently with probability $1/64$. Let $S(i)$ be the set for step $i$, $\rho_i=2-((i-1)\bmod n)/n$, and $r_i=-\lambda^{-1}\ind_{S(i)}\odot\sigma_i$ for independent fresh sign vectors.

\lead{A sequence of optimizer displacements}
Start each coordinate weight at one. At sign $i$ multiply it by $1+\theta\sigma_{ik}$ at coordinate $k$, $\theta=8\lambda$. At a restriction multiply by 64 on retention and by zero otherwise. Freeze each coordinate permanently as soon as its weight reaches $(10^8)^g$. Let $z_l$ be the vector of changes divided by $d$ for each of the $N+g-1$ updates in chronological order, writing $z(i)$ for the column of sign $i$. There is an absolute $D_0$ such that weights and changes before division by $d$, with sign changes additionally divided by $\theta$, are bounded by $D_0^g$.

The weights are independent coordinate martingales with second moments at most $(1+\theta^2)^N64^{g-1}\le100^g$. The expected frozen weight per coordinate is at most $10^{-6g}$. Thus except with probability $2(N+1)\exp(-c d/D_0^{2g})$ the active weight sum divided by $d$ exceeds $.95$ at each sign and the final average is at most two, by bounded-variable concentration. Positive active weights belong to $S(i)$. With $x_*=\sum_l z_l$ this gives
\[
 \|x_*\|_1\le3,\quad r_i^\top z(i)\le-7,\quad
 \|z(i)\|_\infty\le c_*,\qquad (G+4B)\|z(i)\|_2^2\le .01.
\]
The last two follow from $\|z(i)\|_\infty\le\theta D_0^g/d$, $B\lambda^2=C_0 NnU$ and the dimension hypothesis.

For the projector $P$ onto the column span, except with probability $8N^2\exp(-cd/(N^2D_0^{4g}))$, we have
\begin{equation}\label{eq:lev}
 \max_k\|P e_k\|^2\le1/(100N).
\end{equation}
Indeed form the matrix of $d z_l$, dividing sign columns by $\theta$. Its rows are independent. In each row distinct entries have zero expected product by conditioning before the later update. Each expected square exceeds $1/2$ by Jensen on active weight and conditional multiplier variance (one after scaling signs, 63 for restrictions). Concentrate each entry of the normalized Gram matrix to $1/(16N)$ using the bounded rows entrywise. The least eigenvalue is at least $1/4$ by row sums and each squared row norm is at most $2ND_0^{2g}$. The projector formula gives~\eqref{eq:lev}, also for any subspan. Here and below unmarked norms are Euclidean.

Set slab widths $\delta_l=\delta/N$ for signs and $\delta/g$ for restrictions. For any $v$ of length at most $\sqrt d/\lambda+R$ fixed before column $l$,
\begin{equation}\label{eq:fit-slab}
 |v^\top z_l|\le\delta_l
\end{equation}
except with conditional probability $2e^{-2U}$. The centered independent summands have bounds $D_0^g |v_k|/d$ times $\theta$ for signs and one otherwise. Since $R\le\sqrt d/\lambda$, the respective deviation thresholds are $C^g\sqrt{U/d}$ and $C^g\sqrt{nU/d}$, within the widths by $g\sqrt n\le N$ and large $C_*$. For $v=r_i$ against a previous column condition just before sign $i$ and use its independent signs with the same bounds on the column entries. This proves the same estimates.

\lead{Fitting columns by restricting slopes}
For a set of columns $J$ let $\mathcal C(J)=\{v:|z_l^\top v|\le\delta_l,\ l\in J\}$ and $\mathcal B_i=\{v:\|v-r_i\|\le R,\ \|v\|_\infty\le A\}$ with $r_0=0$. Put
\begin{align*}
 Q_i(y)&=G\|y\|^2/2+B\rho_i\|c(y)_{S(i)}\|^2+r_i^\top c(y),\\
 L_i^J(x)&=\max_{v\in\mathcal B_i\cap\mathcal C(J)}(v^\top x-Q_i^*(v)),\\
 W^J(x)&=\max_{v\in\mathcal B_0\cap\mathcal C(J)}(v^\top x-\|v\|^2/(2G)),
\end{align*}
where $Q_i^*$ is the convex conjugate. With $\mathcal I$ all column labels, let $\mathcal I_i$ omit just the label of $z(i)$. At $x$ equal to three times the input use
\begin{equation}\label{eq:fit-f}
 J_{1/32}\left(D_\gamma\big((1-i/(4N)+L_i^{\mathcal I_i}(x))_{i=1}^N;0\big),
                    K_* W^{\mathcal I}(x)\right).
\end{equation}
By~\eqref{eq:fit-slab} each full score domain contains $r_i$ on the simultaneous tests. Also $R\ge A\ge\sqrt{2U}/\lambda$ and $N A^2=10^6G$. Replace the objective by zero if such feasibility fails. In simulations take zero for an empty score domain.

The coordinate second derivatives of $Q_i$ lie in $[G/2,2G]$ almost everywhere. The coefficient of $c''$ is bounded by $4B(3c_*/2)+1/\lambda=7/\lambda$ and $|c''|\le1/c_*$, while squared derivatives cost at most $4B$. Thus $\nabla Q_i$ is bijective by strong convexity and coercivity against linear forms, with inverse $\nabla Q_i^*$ of Lipschitz constant $2/G$. Testing a displacement $(v'-v)/(2G)$ at the conjugate maximizer proves $1/(2G)$-strong convexity of $Q_i^*$. The restricted maxima have unique optimizers giving their gradients, with Lipschitz constant at most $2G$ by the two variational inequalities. This also controls $\ell_1$ to $\ell_\infty$ smoothness. Since slopes have infinity norm at most $A$, Lemmas~\ref{lem:Dgamma} and~\ref{lem:Mlq} give curvature $O(G+NA^2)=O(B)$ including the fixed factors. At $x_*$ the barrier is at most $2\delta$ and each fitted score term is at most $2\delta+Q_i(z(i))\le-6$ by the slabs and conjugacy. Thus the feasible input $x_*/3$ gives value at most $\max(N\gamma,2K_*\delta)\le1/32$.

The batch centers are fixed before the simulator draws any restriction
immediately preceding sign $i$. Reveal this restriction, if present,
and then sign $i$. Retain scores through $i$ and impose only the columns $J$ strictly before sign $i$ in the barrier and retained scores, still deleting each score's own column. The barrier and earlier scores do not use sign $i$. The current
relaxed score can use it because its own slab is deleted. Thus every
relaxed maximizer is fixed before each missing column it must satisfy. In particular only earlier scores and the barrier need the test against the current column. Thus~\eqref{eq:fit-slab} preserves retained values and gradients. It remains to exclude the missing scores.

\lead{Large barrier}
Write $H(y)=W^\varnothing(y)$, $Z_J b=\sum_{l\in J}b_l z_l$ and $p_J(b)=\sum_{l\in J}\delta_l|b_l|$. Then
\[
 W^J(x)=\min_b\{H(x-Z_J b)+p_J(b)\}.
\]
The penalty is coercive. At a minimizer $v=\nabla H(x-Z_J b)$ satisfies all old slabs and $v^\top Z_J b=p_J(b)$ by coordinate optimality, proving equality by substitution. Suppose $W^J(x)\ge1$ and fix this residual $y=x-Z_J b$ before sign $i$. Every omitted score is at most $1+p_J(b)+r_l^\top y+2h_{\mathcal B_0}(y)$ since $Q_l^*\ge0$ and $v-r_l\in2\mathcal B_0$ for $v\in\mathcal B_l$. The sign tests give $|r_l^\top y|\le\sqrt{2U}\|y\|/\lambda\le A\|y\|\le h_{\mathcal B_0}(y)$. Also $h_{\mathcal B_0}(y)\le H(y)+R^2/(2G)=H(y)+500000$. Thus omitted scores plus $N\gamma$ are strictly below $K_*W^J(x)$. As in the large-barrier case of Theorem~\ref{thm:simplex-lb}, either a retained insertion erases the suffix, including its derivative, or the barrier dominates both aggregates.

\lead{Small barrier}
Suppose $W^J(x)<1$ and let $H_\square$ denote $H$ with only the box constraint. At the last minimizing residual the radius is inactive, since testing zero in the variational inequality gives $H(y)\ge\|\nabla H(y)\|^2/(2G)$. Also $B\|c(y)\|^2\le (2B/G)H_\square(y)$ everywhere by the coordinate quadratic up to $A/G$ and monotonicity beyond it, since $3c_*/2<A/(2G)$. Before sign $i$ minimize
\[
 H_\square(y)+B\rho_i\|c(y)_{S(i)}\|^2+p_J(b),\qquad y=x-Z_J b .
\]
This is convex by the curvature bounds inside the breakpoints and constant clipping outside them. Its minimum $V$ is at most two by testing the preceding residual. Fix a minimizing $b,y$ and let $v_0$ be the gradient of the first two terms in $y$. Then $v_0\in\mathcal C(J)$ and $v_0^\top Z_J b=p_J(b)$.

For any $l\ge i$ the maximum of $v^\top y-Q_l^*(v)$ over the box alone equals
\[
 H_\square(y)+B\rho_l\|c(y)_{S(l)}\|^2+r_l^\top c(y).
\]
Indeed the unconstrained coordinate derivative is strictly increasing and equals $Gy_k$ beyond the clipping interval. The box truncates it at $|y_k|=A/G$ and extends the value linearly. Adding $p_J(b)$ thus upper bounds each omitted $L_l$. For the current score we need a lower estimate. Its box optimizer is $v_*=v_0+z$ with $z_k=r_{ik}c'(y_k)$.

Let $E=\{k:|y_k|\le A/(2G)\}$ and $I_E$ the coordinate projector. At most $N$ coordinates lie outside $E$, each costing at least $A^2/(8G)$ in $H_\square(y)\le2$. For an orthonormal basis matrix $U_J$ of the old span, \eqref{eq:lev} gives $U_J^\top I_E U_J\succeq .99I$ by summing lost row norms squared. Conditional on the prefix, a half-net of size at most $5^{2N}$ and $|c'|\le1$ give $\|U_J^\top z\|\le C_2\sqrt{N+U}/\lambda$ except with probability $2e^{-2U}$. Correct by
\[
 h=I_E U_J(U_J^\top I_E U_J)^{-1}U_J^\top z,\qquad v=v_*-h ,
\]
using zero for an empty span. Then $v$ has the old pairings of $v_0$, and
$\|h\|\le2C_2\sqrt{N+U}/\lambda\le A/8$, $\|h\|^2/G\le1/(64N)$ by $N\le Un$, $G\lambda^2=64C_0 NnU$ and large $C_0$.

On $E$ the box optimizer has coordinate magnitudes at most $A/2+7/\lambda\le3A/4$. Elsewhere it is unchanged. For the radius, the clipped vector $Gy$ at threshold $A$ has length at most $\sqrt{2G H_\square(y)}\le2\sqrt G$ and the extra quadratic gradient has length at most $4B\|c(y)\|\le8(B/G)\sqrt G$. On $|y_k|\le A/G$, $|z_k-r_{ik}|\le |y_k|/(\lambda c_*)=B|y_k|$, costing at most $2(B/G)\sqrt G$ in norm, and elsewhere at most $\sqrt N/\lambda\le\sqrt G$. Thus $\|v-r_i\|<R$. Since $y-\nabla Q_i^*(v_*)$ vanishes on $E$, conjugate smoothness bounds the loss by $\|h\|^2/G$. Restoring the old pairings gives
\[
 L_i^J(x)\ge V+r_i^\top c(y)-1/(64N).
\]

\lead{Excluding the suffix}
At this fixed residual put $w_l=\|c(y)_{S(l)}\|^2$, $w=w_i$. Except with probability $2e^{-U}$ per sign,
\[
 |r_l^\top c(y)|\le\sqrt{2U w_l}/\lambda\le 1/(64N)+B w_l/(64n)\quad(l\ge i).
\]
At the first subsequent restriction, all later $w_l$ are at most $w/8+3Uc_*^2$ except with probability $e^{-U}$. Divide squared entries by $3c_*^2$ and use $1+(e^z-1)/64\le\exp((e-1)z/64)$ for $0\le z\le1$ in exponential Markov, then use nesting. The current score is at least $1-i/(4N)+V-2/(64N)-Bw/(64n)>1/2$ since $V\ge Bw$. Within the group the quadratic term drops by at least $Bw/n$ at every later index. In later groups the drop is at least $3Bw/4-6BUc_*^2$. Since $BUc_*^2=1/(C_0 Nn)$ and $w_l\le w$, comparison with the omitted upper bounds gives margin at least $(l-i)/(8N)$. Backward induction bounds the omitted aggregate by the maximum of $(N-i)\gamma$ and each later score plus $(l-i)\gamma$. The current insertion therefore erases it exactly.

All auxiliary minimizers can be chosen deterministically before the indicated fresh signs. Besides the weight and Gram events there are at most $100(Q+1)d^4$ tests of signs, restrictions, slabs and projections. Their unconditional union bound, using the indicated prefix estimates without conditioning on earlier successes, gives total failure below $.01$ for sufficiently large $C_*$. The terminal probe has value at least $1/2-1/64$ in either regime. Divide by the common curvature bound and apply Section~\ref{sec:lb} to get $\Omega(1/B)=\Omega(g^2/(N^3U))$.

For fixed $\alpha<3/2$ positive, choose $g$ a sufficiently small multiple of $\log d$ rounded down and $N$ a small multiple of $(\log d/\eta)^{1/3}$ rounded up to a multiple of $g$. The dimension condition holds since $2\alpha/3<1$. The signed-coordinate map of Section~\ref{sec:dense-lb} transfers the lower bound and Theorem~\ref{thm:simplex-ub} supplies the upper bound.
\end{proof}

\subsection{The first logarithmically many rounds}\label{sec:short-simp}
The estimate in Theorem~\ref{thm:logsimp} requires enough rounds to form a logarithmic number of groups. With fewer rounds, one can thin more aggressively and expose the new sign only on the surviving coordinates.

\begin{theorem}\label{thm:short-simp}
Fix $0<\xi<1/4$. For $1\le T\le d^{1/2-\xi}$ the minimax error on $\Delta_{d+1}$ and $B_1^d$ under either criterion at sufficiently large polynomial width is
\[
 \Theta_{a,\xi}\left(\min\{T^{-2},\log(2d)/T^3\}\right).
\]
The upper bound uses interior gradients. The lower bound holds for any $Q\le d^a$ global joint queries per round.
\end{theorem}
\begin{proof}
For the upper bound we supplement Theorem~\ref{thm:simplex-ub} in the range $T\le2B$, $B=\log(2mT)$. Keep its scales, acceptance criterion and mass updates. At scale $t$, $h=1/t$, take the old mass $C$ deterministic and sample the normalized vectors from $C+h\Pois(p/h)$ with independent components. On acceptance use $X=C+h\Pois(w/h)$, $w=\min(p',2p)$ coordinatewise. This tilt costs $\exp(O(B))$ by the same likelihood calculation.

Use the insertions of Section~\ref{sec:simplex-accept} with $b_*=\max\{\log 2,B/t\}$. Group all rare coordinates of log ratio at most $2b_*$ together and use intervals $(2^j b_*,2^{j+1}b_*]$ thereafter. Split the reserved counts from the increments of $X$. The first group costs $\exp(O(B))$ since $k\le t$ and $tb_*=O(B)$, including the rounding of $T$. The others have $\sum b k\le4B$ as before. The same finite meshes therefore work. Also $\sum k\le t$ and the omitted mass from $k<1$ has size $O(h\log(2t))$, since there are $O(\log(2t))$ groups through $b=B$ and the larger ones have total $k\le4$. Its squared size is $O(1/t)$.

Now $H_l(C+p')\le\EE H_l(X+r)$ by Jensen. Apply the comparison of Section~\ref{sec:simplex-sum} with deterministic mass floor $|C|\ge t$. The insertion cost is $O(h^2\sum k/t)$, the ordinary increment costs $O(h\sum_i w_i/t)$ and the omitted mass costs $O(1/t^2)$. Thus
\[
 H_l(C+p')-H_l(C)\le(l+\bar g)^\top p'+O(t^{-2}).
\]
No change of the old law is needed. The posterior substitution and the stopped sum over $31t$ acceptances give a gap contribution $O(t^{-2})$ after division by $32t$. Across scales the ratio is $4/32$. This proves $O(T^{-2})$ in $O(T)$ rounds. A constant reduction of the internal budget and the initial linear minimizer for bounded $T$ give the asserted round count.

For the lower bound take $N=T+1\le(\log d)/64$ and put
\[
 U=\log(10^8(Q+1)d^5),\qquad b=(\log d)/(4N),\qquad
 B=C_0 NU/b,\qquad c_*=1/B,\qquad\gamma=1/(64N).
\]
From $S_0=[d]$ produce $S_i$ by independent retention with probability $e^{-b}$ at step $i$ and draw fresh independent signs $\sigma_i$. Use the scaled clip of Section~\ref{sec:fit}. Define
\[
 s_i(x)=1-i/(4N)+B\|c(x)_{S_{i-1}}\|^2-\sum_{j\in S_i}\sigma_{ij} c(x_j),\quad
 H(x)=8\sum_j(|x_j|-|c(x_j)|).
\]
Use $H+D_\gamma(s_1,\ldots,s_N;0)$. The coordinate slopes of each score have magnitude at most four, and the only negative curvature comes from the clipping interval where $|c''|=B$ and the negative part costs at most $4B$. There $H$ contributes $8B$. Lemma~\ref{lem:Dgamma} gives convexity and smoothness $O(B+N)=O_a(N^2)$ in the one-norm.

Simulate through the current score. For a fixed probe before a fresh restriction put $w_i=\|c(x)_{S_{i-1}}\|^2$. A sign $\zeta$ retained with probability $e^{-b}$ and zero otherwise has $\log\EE e^{z\zeta}\le2z^2/b$. For $|z|\le b/2$ use $\cosh z-1\le z^2 e^{|z|}/2$, and otherwise use $|z|$. Thus the absolute sign term is at most
\[
 \sqrt{8Uw_i/b}\le1/(64N)+Bw_i/64
\]
except with probability $2e^{-U}$ for sufficiently large $C_0$. Divide the squared entries by $3c_*^2$ to put them in $[0,1]$. A normalized entry $z$ after retention has log moment at parameter $b/2$ at most $e^{-b}(e^{b/2}-1)z\le bz/16$. Consequently $w_{i+1}\le w_i/8+6Uc_*^2/b$ except with probability $e^{-U}$. Since $BUc_*^2/b=1/(C_0N)$, these inequalities give $s_i>1/2$ and $s_i-s_{i+1}>\gamma$ throughout the suffix. Apply the estimates at each future step conditional on its own prefix. The union bound costs at most $3(Q+1)N^2e^{-U}$. Lemma~\ref{lem:Dgamma} gives identical replies.

The number of coordinates surviving every restriction with every sign positive has mean $d^{3/4}2^{-N}\ge\sqrt d$ and variance at most its mean. With probability at least $.999$ for large $d$ there are at least $100B$ such coordinates. Their uniform probability vector is unchanged by clipping, incurs zero correction and has each score at most $.01$. Its value is at most $.01+N\gamma$. Division by the smoothness bound proves the quadratic lower estimate. For $T\ge(\log d)/128$ take $g$ a sufficiently small multiple of $\xi\log d$ rounded down in Theorem~\ref{thm:logsimp} and round $T+1$ up to a multiple of $g$. The dimension hypothesis follows from $T\le d^{1/2-\xi}$. The ranges overlap for large $d$. For the simplex use the signed-coordinate quotient, reducing $\xi$ slightly to absorb the constant dimension factor.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:lp} and~\ref{thm:bodies}]
For $1\le p\le2$ put $D_p=d^{1-1/p}$. Inverting the dense bound of Proposition~\ref{prop:dense-lb} amounts, up to logarithms, to imposing $N^2\eta\lesssim1$, $N^3\eta\lesssim D_p^2$ and $N^2\lesssim d$ simultaneously. Taking the smallest of the three resulting depths gives the first row. Proposition~\ref{prop:seq-acc}, Theorems~\ref{thm:simplex-ub}, \ref{thm:small-p} and~\ref{thm:uniform-p}, and~\eqref{eq:high-acc-ub} give the corresponding upper bounds. Theorem~\ref{thm:logsimp} sharpens the $\ell_1$ ball and simplex rows below saturation.

For $2\le p\le\infty$, invert~\eqref{eq:sharp-pge2} up to its dimension cutoff. Propositions~\ref{prop:seq-acc} and~\ref{prop:fw} attain these powers until~\eqref{eq:high-acc-ub} takes over. Solving for the first $\alpha$ giving exponent $1/2$ yields the last column. Corollary~\ref{cor:trans-lb} supplies the logarithmic lower estimates there and above it.

On all bodies combine Proposition~\ref{prop:universal-lb} with Proposition~\ref{prop:fw} and~\eqref{eq:high-acc-ub}. The norm conversion in Section~\ref{sec:model} changes tolerances by constant factors, preserving the powers attained by the simplex and cube.
\end{proof}

\section{The cube transition and the role of global probes}\label{sec:transition-up}
At the cube threshold $\eta=d^{-1/2}$, Frank--Wolfe costs order $\sqrt d$ in the worst-case upper estimate. To improve this bound we must smooth at a cost proportional to the variance of one coordinate. Controlling the expected squared maximum displacement instead would spend the logarithm we seek to save.

\begin{theorem}\label{thm:transition-up}
Let $\ell=\log(2d)$. In each of the following settings $O(T)$ rounds of width polynomial in $d,T$ suffice for normalized error $O(d/(\ell T^3))$, for either criterion.
\begin{enumerate}
\item On $B_\infty^d$ with its defining norm, only interior gradients and smoothness on the cube are required.
\item On any known compact convex body of diameter at most one in the given norm, the objective is globally convex and smooth in that norm and gradients may be queried throughout the affine hull.
\end{enumerate}
For $0<\eta\le1$ a single polynomial width in $d$ suffices for depth
\begin{equation}\label{eq:cube-depth}
 O\left(\min\left\{\eta^{-1},\left(\frac d{\ell\eta}\right)^{1/3},
              \sqrt d\,\ell^{3/2}(\ell+\log(1/\eta))\right\}\right).
\end{equation}
In particular the cube depth at $\eta=d^{-1/2}$ is $O(\sqrt d/\ell^{1/3})$. The lower bound in Corollary~\ref{cor:trans-lb} leaves a factor $O(\ell^{1/6}/\log\ell)$ as $d\to\infty$.
\end{theorem}

Normalize to $L=1$. Work on $[0,1]^d$ for the cube, absorbing the factor four of the affine rescaling. For the second setting it suffices to use the difference norm, since its primal norm is larger and its dual smaller. Write $f=l+f_0$ up to a constant, with the known linear functional $l$ of Section~\ref{sec:conv}. In particular $\|\nabla f_0\|_1\le1$ on the rescaled cube. We first give a common algorithm and then verify the two perturbation laws.

\subsection{Averaging posterior predictions over time}\label{sec:dyadic}
Round $T$ up to a power of two and fix $e=Cd/(\ell T^3)$. Choose the table precision and, for global probes, the truncation ball as in Section~\ref{sec:observ} before forming the finite game of Section~\ref{sec:finite-game}. Let $u$ be the random optimizer under any prior. Run scales $t=1,2,4,\ldots,T$, skipping those with $h=d/(\ell t^3)>1/64$. Start from the initial linear minimizer and pass the last point of each scale to the next. Within a scale start at mass $C_0=1$. Number the desired acceptances $1\le i\le t$ and set
\[
 w_i=128i^2/t^3,\qquad C_i=1+\sum_{b\le i} w_b,\qquad \theta_i=w_i/C_i.
\]
In particular $1+128/3\le C_t\le129$. A trial at index $i$ uses the current point $x$, posterior mean $p$ before the batch and $\theta=\theta_i$. Query a pool of independent perturbations with mean parameter $\tilde x=(1-\theta)x+\theta p$. After seeing the replies, update the mean to $p'$ and form $x'=(1-\theta)x+\theta p'$. Both laws below specify a nonnegative charge $J_i$. If $J_i>\ell$ reject, retaining the information but leaving $x$ and $i$ unchanged. Otherwise accept $x'$ and advance $i$. Cap the total number of trials at $C_*T$ for an absolute constant and return the linear minimizer on abort.

We need three properties of the perturbations. The first two concern a smoothed value $B_i(x')$ at index $i$, with $B_{i-1}(x)$ for the preceding index and $B_0$ at entry. Write $\bar g_i$ for the expected residual gradient at the new law. For fixed histories and objectives we require
\begin{align}
 |B_i(x')-f(x')|&\le Ch,\label{eq:sm-budget}\\
 B_i(x')-(1-\theta)B_{i-1}(x)-\theta f(u)
 &\le\theta(l+\bar g_i(x'))^\top(p'-u)+Ch\theta .\label{eq:sm-tan}
\end{align}
The first bound includes $i=0$. Finally the log second moment of the likelihood ratio of the new sampling law relative to the queried law must be at most $C J_i$, and the expected sum of $J_i$ in the scale, including rejections and conditional on entry, must be $O(d/(ht^2))$.

\lead{The common cost calculation}
On the cube put $b_h(z)=h+\min(z,1-z)$ and
\[
 J_i=\frac{\theta_i^2}{h}\sum_{k=1}^d
             \frac{(p'_k-p_k)^2}{b_h(\tilde x_k)} .
\]
Work in one coordinate, denoting its posterior mean after acceptance $b$ by $P_b$. Pad all unreached indices by the posterior at the cap. These are bounded stopping times, so the sampled means are a martingale by iterated conditioning. At $i=1$ the sum of expected squared changes is at most one by telescoping. Before division by the outside $h$, the cost is $O(1/(t^6h))=O(t^{-2})$ since $h\ge t^{-4}$.

For a dyadic block $j\le i<2j$ truncated at $t$, $j\ge2$, put
\[
 W=\sum_{j/2\le b<j}w_b\ge c j^3/t^3,\qquad
 V=W^{-1}\sum_{j/2\le b<j} w_b P_b.
\]
The accepted mixture retained throughout the block gives $b_h(\tilde x_k)\ge W\min(V,1-V)/129$. Conditional on reaching the block and its entry history, the sum of expected squared increments through the block is at most $P_{j-1}(1-P_{j-1})$ by telescoping. Moreover, without conditioning on reaching it,
\[
 \EE\left[P_{j-1}/V+(1-P_{j-1})/(1-V)\right]\le2
\]
with $0/0=0$. Convexity of the reciprocal bounds the first ratio by the weighted average of $P_{j-1}/P_b$, each of expectation at most one by conditioning. A zero earlier mean forces all later means to vanish. The same holds for complements. At a zero denominator the actual increments vanish. Dropping the entry indicator on this nonnegative bound and using $\theta_i^2\le Cj^4/t^6$ gives cost $O(j/t^3)$ per coordinate before division by $h$. Summing over dyadic $j$ proves the required estimate.

For global probes take the affine chart of Section~\ref{sec:global-val} on the whole body, with $rB_2^d\subset K\subset B_2^d$, $r^{-1}=\poly(d)$ and reference point zero. For any history $\mathcal H$ put
\[
 V(\mathcal H)=\EE[uu^\top\mid\mathcal H]+(r^2/d)I .
\]
For every admissible Hessian $H$, $\tr(H V)\le2$ simultaneously, since $u$ and the $r e_k$ are displacements in $K-K$ and $z^\top H z\le1$ for each such $z$. Let $V_b$ denote this matrix after acceptance $b$, with $V_0$ at entry. Set $S_0=V_0$ and
\[
 S_i=(1-\theta_i)S_{i-1}+\theta_i V_{i-1},\qquad
 J_i=\theta_i^2(p'-p)^\top S_i^{-1}(p'-p)/h .
\]
The covariance $h S_i$ stays fixed through rejections at that index. Query $N(\tilde x,hS_i)$ and change the mean to $x'$ on acceptance. Completing a Gaussian square gives log second moment exactly $J_i$.

For $i=1$ the conditional expected sum of the outer products of increments is bounded by $V_0$ in positive semidefinite order, by testing each direction. For a later dyadic block the analogous bound at entry is $V_{j-1}$. Throughout it
\[
 S_i\succeq (W/129)\bar V,\quad \bar V=W^{-1}\sum_{j/2\le b<j}w_b V_{b-1},
 \qquad \EE\tr(\bar V^{-1} V_{j-1})\le d.
\]
Indeed $z^\top A^{-1}z=\max_y(2z^\top y-y^\top Ay)$ proves convexity of inversion in matrix order. Apply it and condition each trace term at $b-1$, using the stopped matrix martingale, padded as above. Thus the same summation costs $O(d/(ht^2))$. In both cases expected rejections per scale are $O(d/(\ell ht^2))=O(t)$, so Markov's inequality gives abort probability below $.01$ for large enough $C_*$.

\subsection{Global probes and changing covariance}
Use $B_i(x)=\EE f(x+\sqrt h S_i^{1/2} Z)$ with standard normal $Z$ and $\bar g_i$ the corresponding expected residual gradient. Each $S_i$ inherits the trace bound. Jensen and Gaussian integration by parts give $f(x)\le B_i(x)\le f(x)+h$, since the derivative along covariance $v S_i$ is $\EE\tr(\nabla^2 f\,S_i)/2\le1$. For~\eqref{eq:sm-tan} couple fresh mathematical copies at a fixed history by
\[
 Y\sim N(x,hS_{i-1}),\quad R=S_i-(1-\theta)^2S_{i-1}
 =\theta(V_{i-1}+(1-\theta)S_{i-1}),\quad
 Y'=(1-\theta)Y+\theta p'+\sqrt h R^{1/2}Z
\]
with independent $Z$. Then $Y'\sim N(x',hS_i)$. Taking the two tangents at $Y'$ against $Y,u$ leaves the extra term
$\EE\nabla f(Y')^\top\sqrt h R^{1/2}Z=h\EE\tr(\nabla^2 f(Y')R)\le4h\theta$.
For Lipschitz gradients first mollify by smooth averages of translates and pass to the limit by the quadratic growth bound. This argument uses gradients outside the body.

\subsection{A clipped product law for the cube}\label{sec:clip-law}
A normal with variance proportional to distance from a face has useful local sensitivity, but a large variance change can make the second likelihood moment infinite. We give the unprojected laws a common exponential tail. For $h\le w\le1-h$ put $b=w(1-w)$, $a_w=\sqrt{b/h}$ and
\[
 U_w(z)=w+\begin{cases}
 \sqrt{hb}\,z,& |z|\le a_w,\\
 \operatorname{sign}(z)(b+hz^2)/2,& |z|>a_w ,
 \end{cases}
 \qquad Y_w(z)=\clip_{[0,1]}U_w(z).
\]
The two formulas and first derivatives match, $1/2\le\partial_w U_w\le3/2$, and clipping occurs only outside the central interval. For scalar standard normal $Z$, $A(w)=\EE Y_w(Z)$ satisfies $c\le A'(w)\le3/2$ by the central interval $a_w\ge\sqrt{1-h}$ and dominated differentiation. Since $\EE U_w=w$ and clipping changes a value by at most $h Z^2/2$, $|A(w)-w|\le h$. Define $w(x)$ by $A(w(x))=2h+(1-4h)x$ for $0\le x\le1$, and $Y(x,z)=Y_{w(x)}(z)$. This inverse exists, is uniformly Lipschitz and has $w(x)(1-w(x))\asymp b_h(x)$ by the mean bound and its reflection.

\lead{Likelihood before clipping}
Write $P_x$ for the law of $U_{w(x)}(Z)$. We claim
\begin{equation}\label{eq:lik-clip}
 \log\EE_{P_x}[(dP_{x'}/dP_x)^2]\le C(x'-x)^2/(hb_h(x)).
\end{equation}
For $r=|y-w|$, change of variables gives density
\[
 p_w(y)=(2\pi h B)^{-1/2}\exp(-E/(2h)),\qquad
 (B,E)=\begin{cases}(b,r^2/b),& r\le b,\\(2r-b,2r-b),& r>b.\end{cases}
\]
The log density is continuous, with piecewise derivative in $w$ bounded by $C/h$ since $b\ge h/2$. Write $w=w(x)$, $w'=w(x')$, $\delta=|w'-w|$, $u=\delta/\sqrt{hb}$. For $\delta\ge b/8$ the pointwise log ratio is bounded by $C\delta/h=O(u^2)$. Otherwise $b$ stays comparable along the segment. At $y=U_{w'}(z)$ the log ratio $R=\log(p_{w'}(y)/p_w(y))$ satisfies $|R|\le C u(1+|z|+u)$. Indeed the derivative at $\tilde w$ is bounded by $C/b+(C/h)\min(1,|y-\tilde w|/b)$. In the central interval use $|y-\tilde w|\le\delta+C\sqrt{hb}|z|$, and outside use $1\le C\sqrt{h/b}|z|$. For $u\ge1$ the Gaussian exponential moment gives $\EE_{w'}e^R\le e^{C'u^2}$. For $u<1$,
\[
 \EE_{w'}e^R-1=\EE_{w'}(e^R+e^{-R}-2)\le\EE_{w'}R^2 e^{|R|}\le C'u^2 .
\]
Since $\EE_{w'}e^R$ is the desired second moment, this proves~\eqref{eq:lik-clip}. Multiply over coordinates to obtain the charge bound.

\lead{Smoothing at the trace scale}
For a scalar function $D$ and standard normal density $\phi$, let
\[
 K_D(z)=\phi(z)^{-1}\int_z^\infty(D(t)-\EE D(Z))\phi(t)\,dt.
\]
Integration by parts gives $\EE[a(Z)(D(Z)-\EE D(Z))]=\EE[a'(Z)K_D(Z)]$ for bounded Lipschitz $a$ and the bounded $D$ below. At negative $z$ use the opposite tail. For the common argument coupling $Y'=Y(x',z)$, $Y=Y(x,z)$ we have almost everywhere
\begin{equation}\label{eq:stein}
 |\partial_zY'\,K_{Y'}|\le Ch,\qquad
 |\partial_zY'\,K_{Y'-Y}|\le Ch|x'-x| .
\end{equation}
Indeed $|Y'-w'|\le Ch(a_{w'}|z|+z^2)$, hence $|K_{Y'}|\le Ch(a_{w'}+1+|z|)$ by integration of the first two normal tail moments. Also $|\partial_zY'|\le h\max(a_{w'},|z|)$ and it vanishes for $|z|>\sqrt{2/h}$. This proves the first bound. For the second, $|\partial_wY_w-1|\le C\min(1,|z|/a_w)$ including clipping, so
\[
 |K_{\partial_w Y_w}(z)|\le C\min((1+|z|)^{-1},1/a_w).
\]
The two bounds follow respectively from the normal tail-to-density ratio and integration of $(1+|z|)/a_w$. Multiply by $|\partial_zY'|$ and integrate in $w$ between the two parameters using Fubini and the uniform derivative bound. The cost is at most the integral of $Ch(1+a_{w'}/a_w)$, hence $O(h|x'-x|)$ because
\[
 \int_{[w,w']}\frac{|dv|}{\sqrt{v(1-v)}}\le C\frac{|w'-w|}{\sqrt{w'(1-w')}} .
\]
This last estimate follows by integrating $v^{-1/2}+(1-v)^{-1/2}$.

Use independent coordinates, and let $B_i(x)=l(x)+\EE f_0(Y(x,Z))$ and $\bar g_i(x)=\EE\nabla f_0(Y(x,Z))$ at every index. Convexity of $B_i$ is unnecessary. For~\eqref{eq:sm-budget} Jensen and $\|\EE Y-x\|_\infty\le2h$ give the lower estimate. For the upper estimate take the tangent at $Y$ and condition on all coordinates except one in each product with $Y_i-\EE Y_i$. The first bound in~\eqref{eq:stein} limits their sum by $Ch\,\EE\tr\nabla^2 f_0(Y)\le Ch$, since averaging the Hessian quadratic form over uniform signs gives its trace. For~\eqref{eq:sm-tan} use both tangents at $Y'$. The mean of $Y'-(1-\theta)Y-\theta u$ differs from $\theta(p'-u)$ by at most $2h\theta$ in maximum norm. For the centered terms split $Y'-(1-\theta)Y=\theta Y'+(1-\theta)(Y'-Y)$ and apply both bounds of~\eqref{eq:stein} with $|x'_i-x_i|\le\theta$. This costs $O(h\theta)$ by the same trace estimate. To justify the Hessians even on faces, first contract toward the center by a factor $1-\delta$ and add smooth noise supported in the maximum-norm ball of radius $\delta/4$ before evaluating $f_0$, averaging over this noise. The smooth averages retain both derivative bounds and converge in value and gradient uniformly as $\delta\downarrow0$.

\subsection{What the batch must reveal}\label{sec:observ}
On acceptance the second moment is at most $\exp(C\ell)$. We need an observable approximation to $\bar g_i(x')$ even though $x'$ depends on the data. Conditional on the pre-batch history and a representative, a polynomial pool suffices for simultaneous dual error at most $\zeta=(100dT)^{-10}$ at all admissible new parameters, except with probability at most $\zeta$.

For the cube record the unprojected draws and use table gradients at the clipped points. For the global experiment the finite table covers a Euclidean ball of polynomial radius in $d,T$, with globally admissible representatives. Omit samples outside that ball from the average by assigning them zero contribution. In the chosen chart the residual gradients grow at most linearly with polynomial coefficient, $\|S_i\|_{\op}\le2$ and the means are in the unit ball. Gaussian tails thus make the omitted expected slopes uniformly smaller than $\zeta/10$ under every new law. In both cases the remaining coordinates are polynomially bounded. Truncate likelihoods at $M$ polynomially large, using $\EE[L^2]/M$ to bound $\EE[L\ind_{L>M}]$ for likelihood $L$. Choose coordinate precision small enough for dual error $\zeta/10$, and table errors smaller by another factor $M$. Use a deterministic inverse-polynomial mesh in the admissible means of log cardinality $O(d\log(2dT))$. Coupling the same noise gives Lipschitz dependence of the gradient expectation, by the inverse bound for $w(x)$ or translation in the global chart. The bounded-sample estimate of Section~\ref{sec:poisson-batch} and a union bound over coordinates and mesh points give the claim. Project estimates to a fixed dual ball of constant radius on the cube and polynomial radius globally, increasing accuracy and decreasing failure probability by polynomial factors as needed so expected error on an active trial is $O(\zeta)$. There is no conditioning on acceptance.

In~\eqref{eq:sm-tan}, replacing $\bar g_i$ by this observable vector costs $O(\theta\zeta)$ in expectation with the acceptance indicator. The resulting pairing has expectation zero because $p'$ is the conditional mean given the full batch. Add $C h$ to $B_i-f(u)$ so that the potential dominates the gap and exceeds it by at most $2Ch$. Multiply~\eqref{eq:sm-tan} by $C_i$ and telescope, holding on rejections. The smoothing cost is $O(h\sum_iw_i)=O(h)$ and the estimation cost $O(C_*T\zeta)=O(h)$. By nonnegativity we may drop incomplete paths at the end. Thus the expected gap times the completion indicator is bounded by the incoming expected gap times its entry indicator divided by $C_t$, plus $O(h)$. Between scales $h$ falls eightfold while $C_t>40$. The first executed scale has $h>1/512$ and the initial gap is bounded, so iteration gives $O(d/(\ell T^3))$ on completion with its indicator, also valid if all scales are skipped. Markov's inequality, the abort estimate and Lemma~\ref{lem:minimax} prove the error bound.

Finally combine Proposition~\ref{prop:fw} and Theorem~\ref{thm:fixed-width-ub}. The middle term in~\eqref{eq:cube-depth} is needed only for $\log(1/\eta)=O(\ell)$, since beyond a sufficiently large multiple of $\ell$ it grows exponentially in that logarithm while the last term grows linearly. Its required width is therefore a fixed polynomial in $d$.

\section{Width and precision in growing dimension}\label{sec:fixed-d}

The cutting-plane method has a useful interpretation for wide batches.
Before seeing the cuts we would like to hit the interior of every convex
subset of the current region that could retain a large fraction of its
volume. A cut through a probe precludes that probe from being interior
to the next region. The issue is the dimension dependence of the
number of probes. A grid in an affine chart can cost a factor $d^{O(d)}$,
already too large at width $e^d$.

\subsection{How deep is the mean of a sample?}\label{sec:sample-depth}

For a convex body $A$ write $\mu_A$ for uniform probability on $A$.
Its half-space depth at $x$ is
$q_A(x)=\inf_{H\ni x}\mu_A(H)$ over closed half-spaces.
We will sample averages in a larger body $P$. Conditional on every
summand falling in $A\subseteq P$, we need the average to lie well
inside $A$, as measured by $q_A$. A larger sample makes this
conditioning more expensive but allows a much smaller polytope to
capture the likely averages.

\begin{lemma}[Depth of an empirical mean]\label{lem:depth-mean}
Let $X$ be the mean of $2n$ independent uniform points in a
$d$-dimensional convex body $A$, with $n\ge1$. Then
\[
 \EE\log\frac1{q_A(X)}\le e\log 2\,(1+d/n).
\]
\end{lemma}
\begin{proof}
Let $f_j$ be the density of the mean of $j$ such points. These densities
are log-concave by Brunn--Minkowski on the parallel fibers of $A^j$,
including the constant density for $j=1$. The Minkowski average of two fibers lies in the fiber over the midpoint. Apply the volume inequality
in Section~\ref{sec:quotient} and use continuity in the interior.

Given $X=x$, let $\nu_x$ be the conditional law of the first $n$
points and $\lambda_x$ its common one-point marginal. The conditional
law of all $2n$ points is uniform on the fiber of the averaging map,
by disintegration in orthogonal coordinates. Thus each point has
conditional mean $x$. For almost every $x$, the density of $\nu_x$
relative to $\mu_A^{\otimes n}$ at a tuple with mean $y$ is
\[
                   \frac{2^d f_n(2x-y)}{f_{2n}(x)} .
\]
Indeed the other half has independent mean of density $f_n$ before
conditioning. Write $D(\cdot\|\cdot)$ for relative entropy. By
subtracting $D(\nu_x\|\lambda_x^{\otimes n})\ge0$ and then using
concavity of $\log f_n$ we obtain
\begin{equation}\label{eq:block-entropy}
 nD(\lambda_x\|\mu_A)\le D(\nu_x\|\mu_A^{\otimes n})
 \le d\log 2+\log f_n(x)-\log f_{2n}(x).
\end{equation}
The second half has the same conditional mean $x$ as the first.
The right side has expectation at most $d\log 2$ by Jensen applied to
$f_n(X)/f_{2n}(X)$, whose expectation is at most one.

Every half-space through $x$ has $\lambda_x$-mass at least $1/e$.
Indeed a scalar projection of the first point on the fiber has a
continuous distribution with log-concave survival function $F$ by the
same volume inequality applied to half-space truncations of the fiber.
For the projected random variable $V$ this gives
$\log F(\EE V)\ge\EE\log F(V)=-1$.
The projection is nonconstant for interior $x$, since the fiber
contains a relative neighborhood of the constant tuple.
For any such half-space $H$, grouping the entropy integral over
$H,H^c$ and using binary entropy at most $\log 2$ gives
\[
 D(\lambda_x\|\mu_A)\ge
 \lambda_x(H)\log(1/\mu_A(H))-\log 2 .
\]
Take the supremum over directions and average~\eqref{eq:block-entropy}.
\end{proof}

\begin{lemma}[One set of probes for all large convex subsets]\label{lem:wide-net}
For any full-dimensional compact convex $P\subset\RR^d$, $b>0$ and
integer $n\ge1$, there is a set of at most
\begin{equation}\label{eq:wide-count}
 \exp\bigl(2nb+C(1+d/n+\log(2d+b))\bigr)
\end{equation}
points in $\ri P$ meeting the interior of every convex body
$A\subseteq P$ with $|A|\ge e^{-b}|P|$. Here $C$ is absolute.
\end{lemma}
\begin{proof}
Let $\beta=\exp(-4(1+d/n))$. By Lemma~\ref{lem:depth-mean} and Markov's
inequality the set $G=\{x\in A:q_A(x)\ge\beta\}$ contains the mean
of $2n$ uniform points of $A$ with probability at least $1/2$.
It therefore has probability at least $e^{-2nb}/2$ under the law of
the mean of $2n$ independent uniform points of $P$. The latter law
does not depend on $A$.

\lead{A finite family inside the possible retained sets}
Map a maximum-volume simplex of $P$ to the standard simplex. Vertex
replacement gives $P\subset[-1,1]^d$ and $|P|\ge1/d!$. Put
\[
 \rho=\frac{\beta e^{-b}}{2^{d+8}d!\,d}.
\]
A strip of width $8\rho$ has $\mu_A$-mass below $\beta/2$.
Indeed, integrate along a coordinate where the unit normal has
magnitude at least $1/\sqrt d$ to bound the volume by
$8\rho\sqrt d\,2^{d-1}$. Consequently in any unit direction $u$
the top cap of $A$ of mass $\beta/2$ has
$u^\top y\ge\sup_{x\in G}u^\top x+8\rho$ for every point $y$ in it.

Choose a $\rho/(2\sqrt d)$-net of unit directions of size at most
$(1+4\sqrt d/\rho)^d$. By independent sampling in $A$ and a union
bound, some list of
\[
 M=\left\lceil(2/\beta)\big(1+d\log(1+4\sqrt d/\rho)\big)\right\rceil
\]
points hits the top cap in all net directions. In every direction
the support function of their hull exceeds that of $G$ by at least
$7\rho$, since both are $\sqrt d$-Lipschitz on the sphere.
In particular $G+7\rho B_2^d$ is contained in the hull.

Fix $x_0\in G$. Move every vertex a fraction $\rho/(4\sqrt d)$
toward $x_0$. This moves it by at most $\rho/2$ and places a ball of
radius $7\rho^2/(4\sqrt d)$ about it in $A$ by convexity. Round each
new vertex to the nearest point of a fixed coordinate grid of spacing
$\rho^2/(4d)$ in $[-2,2]^d$. The rounding distance is at most
$\rho^2/(4\sqrt d)$. Thus the rounded hull lies in $\ri A$ and still
contains $G$ in its interior by the support margin. This argument
includes bodies touching the boundary of $P$.

\lead{Hitting the finite family}
The number $N$ of possible rounded hulls satisfies
$\log N\le C_1 M d\log(C_1 d/\rho)$, by listing their vertices with
repetitions. Take $\lceil 2e^{2nb}(1+\log N)\rceil$ independent
means from $P$. The probability that some such hull of mean-law mass
at least $e^{-2nb}/2$ is missed is at most $e^{-1}$. Every probe lies
in $\ri P$ almost surely. Fix a successful list. Taking logarithms and
using $\log(1/\rho)=O(d\log(2d)+b+d/n)$ proves~\eqref{eq:wide-count}.
This is an existence argument in the free-computation model. The
finite family and its probabilities concern only the known $P$, so a
list may be fixed before the batch without information about the loss.
\end{proof}

\subsection{From volume decrease to a feasible output}\label{sec:wide-cuts}

\begin{proof}[Proof of~\eqref{eq:width-all-ub}]
Start with the slab $K_0$ of~\eqref{eq:K0} after one interior gradient.
In the diameter-one normalization its oscillation is at most one by
the affine bound and $0\le F\le1/2$. Maintain a region $P$, initially
$K_0$. In a batch use the probes of Lemma~\ref{lem:wide-net}. If any
gradient vanishes, return that point. For every probe $x_j$ with
gradient $g_j$ retain the half-space
$g_j^\top(y-x_j)\le0$. All minimizers remain. The retained volume is
less than $e^{-b}|P|$, since no probe can be interior to the retained set.

With $S=\log(1+Q)$ take $n=\lceil C_2 d/S\rceil$ and $b=S/(8n)$.
Choose $C_2$ sufficiently large relative to the constant
in~\eqref{eq:wide-count}, then require $S\ge C_3\log(2d)$ for
sufficiently large $C_3$. Indeed $2nb=S/4$, $d/n\le S/C_2$ and
$\log(2d+b)\le\log(2d)+\log(1+S)$. The log count is then at most
$3S/4\le\log Q$. At every width we can alternatively probe the
centroid, which removes at least $1/e$ of the volume by the
survival-function argument of Lemma~\ref{lem:depth-mean}, so we
can always take $b=1/4$. For $S<C_3\log(2d)$ the quantity $S^2/d$
is bounded. Taking the better available rule gives
$b\gtrsim 1+\min\{S,S^2/d\}$ for all $Q$.

Stop when the volume is less than
$(\eta/(1+\eta))^d|K_0|$, which takes at most
$1+\lceil d\log(1+1/\eta)/b\rceil$ batches including initialization.
Each $z\in K_0$ satisfies $g_j^\top(z-x_j)\le1$. If $y\in K_0$
satisfied all cuts with right side $-\eta$, then
$(y+\eta K_0)/(1+\eta)$ would lie in the retained region, contradicting
its volume. By separating the compact convex image
$\{(g_j^\top(y-x_j))_j:y\in K_0\}$ from the closed orthant with
all coordinates at most $-\eta$, obtain nonnegative weights
$w_j$ summing to one with
$\sup_{y\in K_0}\sum_j w_jg_j^\top(x_j-y)<\eta$.
Take $y$ optimal and apply convexity to return $\sum_j w_jx_j$.
All nonterminal regions have positive volume, so their interior
probes lie in $\ri K$. This gives~\eqref{eq:width-all-ub}.
\end{proof}

\subsection{How much can one batch cut?}\label{sec:volume-opt}

For a body $P$ and a set $X$ of at most $Q$ probes in its interior,
let $v(P,X)$ be the supremum of $|A|/|P|$ over convex bodies
$A\subseteq P$ with $X\cap\ri A=\varnothing$. This is exactly the
worst fraction one can retain with an arbitrary closed half-space
through each probe. Indeed, each probe is excluded from the interior
of the intersection. Conversely, separation from $\ri A$ supplies a
half-space through each probe containing $A$.

\begin{proposition}[Optimal worst-case volume decrease]\label{prop:volume}
Put $S=\log(1+Q)$ and $b_*=1+\min\{S,S^2/d\}$. For absolute $c,C>0$,
\[
 e^{-Cb_*}\le \inf_X v(B_2^d,X)
 \le \sup_{P\subset\RR^d}\inf_X v(P,X)\le e^{-cb_*},
\]
where $P$ ranges over convex bodies. In particular a retained
volume fraction of at most $1/10$ can be enforced with $\exp(O(\sqrt d))$
probes.
\end{proposition}
\begin{proof}
For $S\ge C_3\log(2d)$ use Lemma~\ref{lem:wide-net} with the choices
in Section~\ref{sec:wide-cuts}, which give
$b\asymp\min\{S,S^2/d\}$. One centroid always gives retained fraction
at most $1-1/e$, by the survival-function argument of
Lemma~\ref{lem:depth-mean}. For $S<C_3\log(2d)$, $S^2/d$ is bounded
by an absolute constant. This proves the upper bound.

For the lower bound we adapt the two-radius argument of
Matou\v{s}ek~\cite[pp.~46--47]{Mat} to a variable mass threshold
and volume on the ball. A largest slab between consecutive probe
coordinates in any direction, including the two end slabs, has
volume fraction at least $1/(Q+1)$. This suffices for $S$ bounded or
$S\ge c_1d$ with any fixed $c_1>0$. Otherwise take $S$ sufficiently
large and $c_1$ sufficiently small. Put
\[
 r=8\sqrt{S/d},\qquad a=4r\sqrt{S/d}=32S/d.
\]
Choose a unit vector $u$ such that every probe $x$ of length at most
$r$ satisfies $u^\top x<a$. Indeed, for a uniform direction the failure
probability for each such probe is at most
$\exp(-(d-1)a^2/(2r^2))\le e^{-4S}$ by the spherical cap bound
of Section~\ref{sec:dense-lb}. Intersect the cap $u^\top y\ge a$
of the unit ball with the half-spaces
$(x/\|x\|_2)^\top y\le r/2$ for probes longer than $r$. The resulting
set misses all probes. The discarded half-spaces cost in total at
most $Qe^{-4S}\le e^{-3S}$ in volume fraction, by conditioning a
uniform point on its radius.

The original cap has volume fraction at least $c_2 e^{-C_2da^2}$.
To see this, integrate the density proportional to
$(1-t^2)^{(d-1)/2}$ from $a$ to $a+1/\sqrt d\le1/2$. Its normalizing
integral is $O(1/\sqrt d)$ by Gaussian comparison and
$\log(1-t^2)\ge-2t^2$ on this interval. Since $da^2=1024 S^2/d$,
choose $c_1$ so small that $C_2 da^2\le S$. For sufficiently large
$S$ the removed volume is at most half the cap volume. This gives
the required lower bound.
\end{proof}

This obstruction concerns a single batch of unrestricted cuts. Such
cuts need not be consistent with gradients of one smooth objective.
In particular it gives no lower bound against algorithms exploiting
the sizes of the gradients or using information across batches.

\begin{corollary}[Weak nets for volume and surface area]\label{cor:sphere}
For a probability measure $\mu$ let $N_\mu(\delta)$ be the minimum
number of points in $\RR^d$ meeting every convex Borel set of
$\mu$-mass at least $\delta$. For $d\ge2$, let $\sigma$ be normalized
area on $S^{d-1}$ and $\mu_P$ uniform volume on a convex body $P$.
For $0<\delta\le1/10$ and $b=\log(1/\delta)$,
\[
 \log N_\sigma(\delta)\asymp
 \log N_{\mu_{B_2^d}}(\delta)\asymp
 \sup_P\log N_{\mu_P}(\delta)\asymp b+\sqrt{db}
\]
with absolute constants. The upper bound extends to log-concave
probability densities attaining a finite maximum and having compact
positive superlevel sets.
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:wide-net} use $b+\log 2$ and
$n=\lceil\sqrt{d/b}\rceil$. A convex Borel set of mass at least
$\delta$ contains the convex hull of a compact subset of the body
of mass at least $\delta/2$. This gives the volume upper bound.

The same upper bound holds for a probability density $f$ that is
log-concave with maximum $M=f(z)$ and compact positive superlevel
sets. Indeed, $\sqrt{M f(x)}\le f((x+z)/2)$ gives
$\int\sqrt{M f(x)}\,dx\le 2^d$. Choose $J=O(d+b)$ large enough that
$2^{d-J/2}\le\delta/2$. Then $\{f<M2^{-J}\}$ has mass at most
$\delta/2$. For $P_j=\{f\ge M2^{-j-1}\}$ the sum
$\sum_{j=0}^{J-1} M2^{-j}\ind_{P_j}$ is at most $4f$ everywhere
and at least $f$ on $\{f\ge M2^{-J}\}$. Thus any convex set of
mass at least $\delta$ has volume fraction at least $\delta/8$ in
some $P_j$ of positive volume. The union of the volume nets for
these bodies suffices, at an additive cost $\log J$ in log size.

For the sphere take a compact portion $E$ of the set on the sphere
of area at least $\delta/2$ in normalized units. Fix $z\in E$.
Segments from $z$ to $x\in E$ sweep out a fraction
\[
 \int_E(1-z^\top x)\,d\sigma(x)
\]
of the ball. Indeed the Jacobian of $(t,x)\mapsto z+t(x-z)$ relative
to surface area and $dt$ is $t^{d-1}(1-z^\top x)$, and the open
segments are disjoint for distinct $x\ne z$. The cap of angular
radius $\delta/4$ about $z$ has mass at most $\delta/4$. The angle
density is proportional to $\sin^{d-2}$, nondecreasing on $[0,\pi/2]$,
so its integral up to $s\le\pi/2$ is at most $s/\pi$ after
normalization. Off the cap $1-z^\top x\ge c\delta^2$.
Thus $\conv E$ occupies at least $c'\delta^3$ of the ball. Apply
the volume upper bound with this mass.

For both lower bounds the construction in
Proposition~\ref{prop:volume} misses the probes themselves. Use open
slabs in the slab argument. Probes outside the ball may be discarded.
The same cap estimates hold for $\sigma$, replacing $(d-1)/2$ in
the coordinate density by $(d-3)/2$ in the large dimension argument.
Restrict the half-spaces to the closed ball, retaining the spherical
part of the cap. For a net with $Q$ points these estimates force
$b\le C(1+\min\{S,S^2/d\})$, giving the result for large $b$.

For bounded $b$ take $S_0=c_3\sqrt d$ with $c_3>0$ sufficiently
small. If $S\le S_0$, use $S_0$ in the cap construction for large
$d$. Both coordinate densities near zero are $O(\sqrt d)$ by
integrating over $[0,1/\sqrt d]$ for a lower bound on the normalizing
integral. The retained mass is at least
$1/2-O(c_3)-e^{-3S_0}>1/10$. This forces $S>c_3\sqrt d$.
The slab bound covers bounded dimensions and ensures $Q\ge2$, so
$S\asymp\log Q$.
\end{proof}

\subsection{A hidden ball at each scale}\label{sec:ball-tree}

For the opposite direction, the next center can lie in any of many
disjoint balls. Even global probes learn nothing about the descendants
of that center unless they come close to it. We use a single smoothing
at the end so that a probe outside a ball has \emph{exactly} the same
reply for every continuation.

\begin{lemma}\label{lem:ball-tree}
For $S=\log(1+Q)$, all bodies in their difference norm satisfy
\[
 T_Q(K,\eta)\ge c\left(1+\frac{\log_+(c_0/(d\eta))}{1+S/d}\right).
\]
For the Euclidean unit ball with its defining norm one may replace
$d\eta$ by $\eta$ inside the logarithm. Both constants are absolute.
\end{lemma}
\begin{proof}
Work first in Euclidean dimension $m$. Put $M=1000(Q+1)$ and
$\theta=M^{-1/m}/64$. Take $M$ points in $\tfrac12 B_2^m$ separated
by at least $16\theta$. A maximal separated set covers the half-ball
at radius $16\theta$ and thus has size at least $(32\theta)^{-m}$.
Choose $u_1,\ldots,u_J$ independently and uniformly from these points.
Set $c_1=0$, $R_j=\theta^{j-1}$ and $c_{j+1}=c_j+R_ju_j$. Use
\[
 B_j(x)=R_j\big(\|x-c_{j+1}\|_2-2\theta R_j\big),\qquad
 B=\max\{0,B_1,\ldots,B_J\}.
\]
The convex function $B$ is $1$-Lipschitz and vanishes at
$c_{J+1}\in B_2^m$, since every center after $c_{j+1}$ lies within
$\theta R_j/(2(1-\theta))<\theta R_j$ of it. Use the globally
unit-smooth objective $\mu B_\mu$ with $\mu=\theta R_J^2$ and the
Moreau envelope convention of Section~\ref{sec:high-prec}.

Given the first $j-1$ choices, fix the next batch, allowing the output
as a probe. The probability of coming within $5\theta R_j$ of
$c_{j+1}$ is at most $(Q+1)/M$ by disjointness. Otherwise, throughout
the $\mu$-neighborhood of each probe, $r=\|x-c_{j+1}\|_2/R_j\ge4\theta$
and for every $k>j$,
\[
 B_k(x)\le R_j^2\theta(r+\theta)< R_j^2r/2\le B_j(x).
\]
The proximal points of both the prefix and the full maximum lie in
that neighborhood. Hence their smoothed replies agree and the gap
for $\mu B_\mu$ is at least $2\mu\theta R_j^2\ge\theta^{4J}$.

Take $J\ge4$ and include the output in a budget of $\lfloor J/2\rfloor$
batches. At each level try the next pending batch. On a miss commit
the prefix replies, and on a hit freeze the level without committing
any replies, retrying at the next level. This is the coupling in
Section~\ref{sec:high-prec} with one batch per level. The algorithm
sees only committed replies. The expected number of hits is at most
$J/1000$, so with probability at least $0.998$ all batches are covered.
The finite-family argument of Section~\ref{sec:lb} applies.

On the Euclidean ball take $m=d$. On any other body use
Lemma~\ref{lem:quotient} with $k=d$ to obtain an affine image containing
$B_2^m$, with $m\ge c_1d$ and linear part of norm at most $C_1\sqrt d$
from the difference norm. In the finitely many smaller dimensions the
simplex chart of Section~\ref{sec:global-val} gives this with an enlarged
absolute $C_1$. Pull back and divide by $C_1^2d$. The terminal center
has a feasible lift, and any global probe maps to one global probe.
Thus the gap is at least
$c_2 d^{-1}\exp(-C_2J(1+S/d))$, without the factor $d^{-1}$ for the
Euclidean ball. Take $J$ the integer part of
$\log_+(c_2/(3d\eta))/(C_2(1+S/d))$ with the corresponding Euclidean
adjustment. This gives gap greater than $2\eta$ whenever $J\ge4$.
For smaller ratios use the zero-query obstruction of Section~\ref{sec:conv}.
\end{proof}

\begin{corollary}[Wide batches on norm balls]\label{cor:norm-width}
On $B_p^d$ in its defining norm, the conclusion of
Lemma~\ref{lem:ball-tree} holds with $d\eta$ replaced by
$H_p\eta$, where $H_p=d^{\max\{2/p-1,0\}}$. Thus
\eqref{eq:width-match} holds for $S\ge\sigma d$ and
$0<\eta\le H_p^{-1-\xi}$ with constants independent of $p$.
For $2\le p\le\infty$ the full range $0<\eta\le1$ is covered
with constants depending only on $\sigma$.
\end{corollary}
\begin{proof}
For $p\le2$ multiply coordinates by $d^{1/p-1/2}$. The image contains
the Euclidean ball and the squared operator norm into Euclidean space
is $H_p$.

For $p\ge2$ an inscribed Euclidean ball can be too small. We need
only a feasible packing of increments and a feasible terminal center.
Multiply coordinates by $d^{1/p-1/2}$ as before. Now the operator
norm into Euclidean space is one, and the image $P$ satisfies
\[
 d^{-1/2}[-1,1]^d\subseteq P\subseteq B_2^d,\qquad
 |P|\ge v^d |B_2^d|
\]
for an absolute $0<v<1$. Indeed
$e^{-d/2}|B_2^d|\le\int_{\RR^d} e^{-d\|x\|_2^2/2}\,dx=(2\pi/d)^{d/2}$.
Choose the $M$ separated points in $P/2$ with
$\theta=vM^{-1/d}/64$. The covering argument gives at least
$(v/(32\theta))^d\ge M$ choices. As $0\in P$ and
$\sum_jR_j/2<1$, convexity puts $c_{J+1}=\sum_j R_j u_j$ in $P$
for every sequence of choices. All comparisons, proximal points
and probes are still Euclidean. The fixed factor $v$ only changes
the absolute constant in the exponent of the gap.

In either range, the upper bound~\eqref{eq:width-all-ub} applies at
tolerance $\eta/4$ in the difference norm. For the lower bound use
$\log(1/(H_p\eta))\ge\xi\log(1/\eta)/(1+\xi)$ in the stated range,
with equality of the logarithms when $H_p=1$.
\end{proof}

\subsection{Combining the width ranges}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:width}]
If $U\ge c_3d$ for a sufficiently small fixed $c_3>0$,
Lemma~\ref{lem:ball-tree} implies~\eqref{eq:width-all-lb}, since
$\min\{\sqrt{d/U},d/U\}\le C/(1+S/d)$. This includes bounded
dimensions on decreasing $c_3$ as needed.

Suppose $U<c_3d$. Put $V=\log(2\cdot10^5d^3)$.
For $\eta\le e^{-80V}$ use~\eqref{eq:extended-high}.
For larger $\eta$, apply Proposition~\ref{prop:universal-lb} at $k=d$.
Its parameter $t'=16\sqrt{\log(10^5(Q+1)d^4)/\lfloor d/3\rfloor}$
is comparable to $\tau=\sqrt{U/d}$ and at most $b^2/100$ by the
choice of $c_3$. In its notation $A^2\ge c_4t'$ by the geometric
sum and $\log(1/s)\le C_4t'$. Put
\[
 L_0=\log_+\frac{c_5\tau}{d\eta}\le80V,\qquad
 N=1+\lfloor c_6 L_0/\tau\rfloor.
\]
For small enough absolute $c_6$, $N=O(\sqrt{d\log d})\le m/2$ and
\[
 s^{N-1}\ge\max\{e^{-L_0/2},d^{-1/4}\}
        \ge \frac{\log(2N)}{dt'}.
\]
Here $m=\lfloor d/3\rfloor$, $V=O(\log d)$ and $dt'\gtrsim\sqrt{d\log d}$. If $N\ge2$,
the gap is at least $c_7(\tau/d)e^{-L_0/2}>2\eta$ on choosing
$c_5<c_7/2$. Otherwise one necessary query suffices for the bound.
This proves~\eqref{eq:width-all-lb}.

Finally, for $S\ge\sigma d$ the coefficient $1/(1+S/d)$ is comparable
to $d/S$ and $d^2/S^2\le\sigma^{-1}d/S$. For $\eta\le d^{-1-\xi}$,
$\log(1/(d\eta))\ge\xi\log(1/\eta)/(1+\xi)$. The additive one absorbs
absolute shifts inside the logarithm. Corollary~\ref{cor:norm-width}
gives the stated refinement for norm balls.
This proves~\eqref{eq:width-match}.
\end{proof}

\subsection{Why the simplex behaves differently at reciprocal dimension}

At $Q=\lceil e^d\rceil$ and $\eta=1/d$, even the best randomized
algorithm needs order $\log d$ rounds on the cube by
Corollary~\ref{cor:norm-width}. On the simplex a constant number
suffices. The reason is that a batch can examine all empirical
averages of a small linear number of vertices. The grid is familiar
from Bernstein approximation on the simplex~\cite{KLS}. Here we
translate and contract it at each step and use smoothness to charge
the vertices one at a time.

\begin{proposition}\label{prop:vertex-grid}
Let $K$ be the convex hull of $m$ known points and have diameter
$B>0$ in the given norm. For integers $k,T\ge1$, $T+1$ rounds
of interior gradients and width at most
$Ck(T+1)^2\binom{m+k-1}{k}$ suffice deterministically for normalized
gap at most $3B^2/(k(T+1))$.
\end{proposition}
\begin{proof}
Use the first round for the affine term at $o$. Start at $x_0=o$.
At step $j=1,\ldots,T$ let $h=2/(j+1)$. Among all candidates
$(1-h)x_{j-1}+h w$, where $w$ averages $k$ vertices with
repetitions, choose $x_j$ of least estimated value. There are at
most $\binom{m+k-1}{k}$ multisets. Quadrature from
Section~\ref{sec:conv} with $2k(T+1)^2$ subintervals per candidate
makes the selection loss at most $B^2/(k(T+1)^2)$.

Write a minimizer $u$ as the mean of a random vertex. In the ideal
candidate $(1-h)x_{j-1}+hu$ replace each of the $k$ copies of $u$
in its average by an independent such vertex. All intermediate
points are feasible. Each displacement has conditional mean zero
and norm at most $hB/k$. By~\eqref{eq:smooth-pair} the total
expected increase is at most $h^2B^2/(2k)$. The best grid point
does at least as well as the average. By convexity the gaps satisfy
\[
 e_j\le (1-h)e_{j-1}+h^2B^2/(2k)+B^2/(k(T+1)^2).
\]
The first step removes the initial gap. Multiplying by $j(j+1)$
and summing bounds $T(T+1)e_T$ by $3TB^2/k$.
\end{proof}

In particular let $m\le C_0 d$, $B\le2$, $S\ge\sigma d$ with
$C_0,\sigma$ fixed. Choose $k=\lfloor c d\rfloor$ for a sufficiently
small fixed $c>0$. The logarithm of the number of multisets is at most
$k\log(e(m+k)/k)\le\sigma d/2$. A sufficiently large constant $T$
then achieves $1/d$, with the polynomial overhead absorbed for large
$d$. Thus on every such polytope in its difference norm, and on
$B_1^d$ and $\Delta_{d+1}$ in $\ell_1$, for fixed $\alpha>0$,
\[
 T_Q(K,d^{-\alpha})=
 \begin{cases}
  \Theta(1),&0<\alpha\le1,\\
  \Theta(1+(d/S)\log d),&\alpha>1.
 \end{cases}
\]
Here $T_Q$ uses the indicated norm and constants may depend on $C_0,\sigma,\alpha$. For the second
line use Theorem~\ref{thm:width} with $0<\xi<\alpha-1$ and absorb
the fixed norm conversions. The first uses the affine obstruction.

\subsection{All widths in fixed dimension}

\begin{proposition}\label{prop:fixed-d}
On any body of positive dimension $d$ in its difference norm, for $Q\ge1$ and $0<\eta\le1$, the depth is
\[
 \Theta_d\left(1+\frac{\log(1/\eta)}{\log(1+Q)}\right).
\]
The upper bound is deterministic with interior gradients. The lower constant is absolute, even for global joint probes. No finite worst-case depth and width suffice for exact optimization.
\end{proposition}
\begin{proof}
Map $K$ affinely onto $[-1,1]$, so the linear part has norm two. On this interval prescribe zero endpoint values and extend affinely outwards with slopes $-1,1$. In a current interval of center $c$, radius $h$, equal endpoint values and endpoint slopes $-h,h$, choose a child with center $c\pm h/4$ by a fresh fair bit, of radius $k=h/8$. On each discarded piece of length $D$, moving inward, retain the outer sign and let the derivative magnitude stay at $h$ for length
\[
 t=(3h^2/8-kD)/(h-k)-h/8,
\]
decrease linearly to $k$ over length $h/4$, then stay at $k$. For $D/h=5/8,9/8$ the corresponding $t/h$ are $3/14,1/7$. Both pieces integrate in magnitude to $3h^2/8$, restoring the invariant. After $J$ bits fill the last interval by the matching quadratic of curvature one. The derivative is nondecreasing and $7/2$-Lipschitz. Dividing by 16 and composing with the affine map gives global unit smoothness and gap at least $8^{-2J}/32$ outside the last open interval.

Fix the seed and include the output as one more batch. Reveal bits until the open interval contains no current probe or all bits are known. Replies outside, including at the endpoints, are then determined. Conditional on a stopped prefix the unused bits remain fair. The chance that a batch needs more than $j$ new bits is at most $\min(1,Q2^{-j})$, by disjointness of the $2^j$ descendants. Summing gives at most $2+\log_2 Q$ bits in expectation (or interpolate the sum between consecutive powers of two). With $J=\lceil10(T+1)(2+\log_2 Q)\rceil$, Markov's inequality bounds the chance of revealing all bits by $1/10$. Averaging over seeds and inverting the gap proves both lower claims, using also the zero-query obstruction of Section~\ref{sec:conv}.

For the upper bound use~\eqref{eq:width-all-ub} and observe that
$d/(1+\min\{S,S^2/d\})=O_d(1/S)$ for $S\ge\log 2$.
\end{proof}

\section{Euclidean error at an integer budget}\label{sec:exact}
In this section $K=B_2^d$ has radius one, $L=1$, and all norms are Euclidean. For each criterion let $E_{d,Q}(T)$ denote the infimum over algorithms of the worst-case expected gap or the smallest uniform tolerance with success probability at least $2/3$, respectively. Use superscript $G$ for globally convex, globally smooth losses with global joint queries and $F$ for losses smooth only on $K$ with interior gradients. Restriction and oracle simulation give $E^G\le E^F$. We also consider globally smooth losses with only interior gradients, whose risk lies between these two.

\begin{theorem}\label{thm:integer}
Put $a_1=2$, $a_{i+1}=1+\sqrt{1+a_i^2}$, $A_i=\sum_{j\le i}a_j$, $A_0=0$, and for $T\ge1$ set
\[
 k=(1+\sqrt{1+4A_T})/2,\quad D=k^2,\quad c=D/(D-1),\quad R_T=1/(2(D-1)).
\]
For either criterion, all $d,Q,T\ge1$ and an absolute $C$,
\begin{equation}\label{eq:integer}
 (1-CT^2\log(2d(Q+1))/d)R_T\le E^G_{d,Q}(T)\le R_T .
\end{equation}
The upper bound uses just one interior gradient per round under the global promise. For $Q\le d^a$ with fixed $a$, the limit at each fixed $T$ is $R_T$, and the depth at tolerance $R_T$ is exactly $T$ eventually for $T=o((d/\log d)^{1/3})$, also with the interior oracle under this promise.

If $T\to\infty$ and $T\sqrt{\log(2d)/d}\to0$, both $E^G$ and $E^F$ equal $(1+o(1))/T^2$ for sufficiently large polynomial width in $d$. The upper bound for $E^F$ holds for arbitrary $T\to\infty$ with width polynomial in $d,T$.
\end{theorem}

The sequential upper value is the indicator-of-a-ball specialization of OptISTA~\cite[Theorem~1]{Opt}. We give the details because feasibility of the probes and the slack in the projection estimate matter below. The lower bound has to accommodate a known constraint and arbitrary parallel queries. We adapt the tilted supports of~\cite{PWEuc} so that a proximal displacement can consume almost the entire lead of one score over the next.

\subsection{Projected acceleration under the global promise}\label{sec:project}
Since $a_i^2=2A_i$, define
\[
 d_i=A_i-a_i/2,\quad b_i=1-d_i/D,\quad
 \kappa_i=a_i/(2a_{i+1})\ (i<T),\quad \kappa_T=a_T/(2k).
\]
Start at $p_0=w_0=y_0=0$. With $\Pi$ denoting projection on $K$, compute
\begin{equation}\label{eq:opt}
\begin{aligned}
 x_i&=(A_{i-1}p_{i-1}-a_i w_{i-1})/A_i,&
 g_i&=\nabla f(x_i),& t_i&=a_i g_i,\\
 y_i&=\Pi(y_{i-1}-b_i t_i),&
 s_i&=(y_{i-1}-y_i)/b_i,& r_i&=t_i-s_i,\\
 w_i&=w_{i-1}+s_i,& p_i&=x_i-s_i/a_i .
\end{aligned}
\end{equation}
Return $y_T$. In $A_i p_i$ the coefficient of $-s_j$ starts at $a_j/2$ and increases by $a_l$ at each subsequent step $l$. Thus
\[
 p_i=\sum_{j\le i}\frac{1-d_j/A_i}{1-d_j/D}(y_j-y_{j-1}),\qquad
 y_T=(1-1/k)p_T-w_T/k .
\]
For $x_i$ omit the last summand. The coefficients are positive and decreasing with first coefficient strictly below one, so summation by parts puts the probes in the interior. The terminal identity uses $D=A_T+k$.

Write $p^0(x)=x-\nabla f(x)$ and $B(x)=f(x)-\|\nabla f(x)\|^2/2$. Compare the global upper model $B(x)+\|v-p^0(x)\|^2/2$ with the tangent at $z$ and minimize their difference over $v$. This gives
\begin{equation}\label{eq:interp-global}
 B(x)\ge f(z)+\nabla f(z)^\top(p^0(x)-z)+\|\nabla f(z)\|^2/2 .
\end{equation}
The minimizing $v$ need not be feasible, a genuine distinction on restricted domains~\cite{DroriOpen}. Fix an optimizer $u$, $q=p^0(u)$ and $V=B(u)$. At $z=x_i$ use $x=x_{i-1},u$ with weights $A_{i-1},a_i$, omitting zero weights. Substitution of $p_i-p^0(x_i)=r_i/a_i$ and summation give
\[
 A_T(B(x_T)-V)\le\sum_i\left[t_i^\top(-w_{i-1}-q)-\|t_i\|^2/2\right]
                  +\sum_{i<T}\kappa_i r_i^\top t_{i+1}.
\]
Mix the two upper models at $x_T,u$ with weights $1-1/k,1/k$, evaluating each at its center translated by $(-w_T-q+\kappa_T r_T)/k$. The arguments average to $y_T$. Convexity bounds $D(f(y_T)-V)$ by the last right side plus $\|w_T+q-\kappa_T r_T\|^2/2$. Substituting $t_i=s_i+r_i$ telescopes the squares of $w_i$, giving
\begin{equation}\label{eq:slack}
\begin{aligned}
 D(f(y_T)-V)\le{}&\tfrac12\|q\|^2-\sum_i h_i(w_i+q)^\top r_i
                  +\sum_{i<T}\kappa_i r_i^\top s_{i+1}\\
 &-\tfrac12\left(\sum_i\|r_i\|^2-2\sum_{i<T}\kappa_i r_i^\top r_{i+1}
                                      -\kappa_T^2\|r_T\|^2\right),
\end{aligned}
\end{equation}
where $h_i=1$ except $h_T=1+\kappa_T$. Projection gives $-b_i r_i=y_{i-1}-b_it_i-y_i$ in the normal cone of the ball at $y_i$. If $r_i\ne0$ then $\|y_i\|=1$ and $r_i=-\|r_i\|y_i$. Thus $r_i^\top s_{i+1}\le0$, and
\[
 w_i=-y_i/b_i+\sum_{j<i}(1/b_{j+1}-1/b_j)y_j,\qquad
 r_i^\top w_i\ge c\|r_i\|,
\]
since $b_i$ decreases and $1/b_1=c$.

The bracket is at least $v^\top Mv$ for $v_i=\|r_i\|$ and tridiagonal $M$ with diagonal one except $M_{TT}=1-\kappa_T^2$ and neighboring entries $-\kappa_i$. We have $Ma=h$ and $h^\top a=D-1$ by $a_{i-1}^2=a_i^2-2a_i$ (take $a_0=0$) and $\kappa_T a_T=k-1$. Hence, with $s=h^\top v$,
\[
 v^\top Mv=\sum_i h_i v_i^2/a_i+
 \sum_{i<T}\kappa_i a_i a_{i+1}(v_i/a_i-v_{i+1}/a_{i+1})^2
 \ge s^2/(D-1).
\]
Writing $m=\|q\|$ gives
\[
 D(f(y_T)-f(u))\le(m^2-D\|\nabla f(u)\|^2)/2+(m-c)s-s^2/(2(D-1)).
\]
For an interior optimum $m\le1$ and the bound is at most $1/2$. Otherwise $q=mu$ with $m\ge1$ by optimality, and $m^2-D(m-1)^2=c-(D-1)(m-c)^2$. Completing the square gives at most $c/2=DR_T$.

\subsection{A lower bound with quadratic angular loss}\label{sec:angular}
Take $N=T+1$, $U=\log(10^5(Q+1)d^3)$ and $t=8\sqrt{U/d}$. We can assume $Tt\le1/100$, since otherwise the lower bound is vacuous for large enough $C$. Use the finite orthonormal frame of Section~\ref{sec:dense-lb}, now denoted $v_1,\ldots,v_N$, with $P_i$ projecting off columns before $i$. Choose the coefficients backwards by
\[
 C_N=c^2/(2D-k),\quad C_{i+1}=(1-1/a_i)C_i,\quad
 G_i^2=C_i/a_i\ (i\le T),\quad G_N^2=C_N/k,
\]
with positive slopes. Then $C_i-C_{i+1}=G_i^2$ and
\begin{equation}\label{eq:radius-exact}
 \sum_i C_i^2/G_i^2=c^2,\qquad C_N-G_N^2/2-(c-1)^2/2=R_T.
\end{equation}
Indeed $\sum_{j\le i}a_j C_j=2A_i C_{i+1}$ by induction. Add $kC_N$ for the first identity and use $D=k^2$ for the second. The small excess of $c$ over the unit radius accounts for the last proximal cost.

Put $\rho=1024T^2t^2$, $\beta=1-64T^2t^2$, and
\[
 B_i=(1-\rho)\beta^2 C_i,\quad g_i=(1-\rho)\beta G_i,\quad
 \alpha_i=5t\sum_{j=i}^N g_j .
\]
For $i<j$ we will use
\begin{equation}\label{eq:lead}
 B_i-B_{i+1}-g_i^2=\rho\beta G_i g_i>3t\alpha_1g_i,\qquad
 \alpha_i-\alpha_j\ge(2g_i+g_j)t .
\end{equation}
In fact $i+1\le a_i\le2i$, hence $(T+1)^2/2\le D\le4T^2$, $D\ge4$ and $1/(8T^2)\le C_N\le4/T^2$. The backward product gives $C_1\le(T+1)C_N$. Thus $G_i$ decrease up to $T$, $G_T\ge1/(5T^{3/2})$, $G_N\le\sqrt2 G_T$, and $\max G_i\le3/\sqrt T$. These bounds and $N\le2T$ give~\eqref{eq:lead}.

Define
\begin{align*}
 W_i(y)&=\max\{n^\top y:P_i n=n,\ \|n\|\le1,\ |v_j^\top n|\le t\ (j\ge i)\},\\
 S_i(y)&=B_i-g_i v_i^\top y+\alpha_i W_i(y),\quad F(y)=\max(0,S_1(y),\ldots,S_N(y)),\\
 f(x)&=\min_y\{F(y)+\|y-x\|^2/2\}.
\end{align*}
The envelope is globally unit smooth as in Section~\ref{sec:euclid-lb}. Take $u=\sum_i(\beta C_i/G_i+10Nt^2\sqrt N\,c)v_i$. By~\eqref{eq:radius-exact}, $\|u\|\le(\beta+10N^2t^2)c\le c$. Since $\alpha_i/g_i\le10Nt$ and $W_i(u)\le t\sqrt N\,c$, we have $F(u)=0$. Testing $u$ at $x=u/c$ yields $\min_K f\le(c-1)^2/2$.

\lead{Why the envelope conceals the remaining columns}
In batch $i$ retain only scores and slabs through $i$, including slab $i$ in every retained support. Use the resulting envelope for the simulated replies. For each simulated query $x$ impose~\eqref{eq:cap-test} at both prefixes
\[
 |v_j^\top x|\le t\|P_i x\|\ (j\ge i),\qquad
 |v_j^\top x|\le t\|P_{i+1}x\|\ (j>i).
\]
The query precedes the choice of column $i$ in the simulation. Include the output at prefix $N$. For each fixed seed the unconditional union bound is $4(Q+1)N^2e^{-dt^2/16}\le d^{-2}$ by the rounded cap estimate. We never condition a cap test on previous successes.

Let $y$ be the simulated proximal point and $R=\|P_{i+1}y\|$. Rotational symmetry in the remaining space and uniqueness force $P_{i+1}y$ to align with $P_{i+1}x$ with nonnegative multiplier, vanishing if the latter is zero. Thus $|v_j^\top y|\le tR$ for $j>i$. If $R>0$, every maximizing normal in a retained support has residual in this same direction or zero and meets the omitted slabs. If $R=0$, zeroing the residual preserves its value. Hence the retained support values are correct, $W_i(y)\ge R$ by the residual unit vector, and $W_j(y)\le R$ for $j>i$.

Write the simulated supporting vector as
\[
 x-y=\sum_{j\le i}p_j(-g_j v_j+\alpha_j n_j)
\]
with weights on active scores, unused weight on zero, and $n_j$ maximizing the corresponding relaxed support. This follows by taking directional derivatives of a compact maximum of affine functions and separating from the convex hull of active slopes. Projection gives $\|P_{i+1}x\|\le R+\alpha_1$. Slab $i$ and the first cap test imply
\[
 v_i^\top y\le v_i^\top x+g_i+t\alpha_1\le g_i+2tR+3t\alpha_1 .
\]
Thus $S_i(y)\ge B_i-g_i(g_i+2tR+3t\alpha_1)+\alpha_iR$, strictly above $B_j+(tg_j+\alpha_j)R$ for every $j>i$ by~\eqref{eq:lead}.

Equality of the maxima at $y$ alone would be insufficient. At $R=0$ put $m_j=\|P_{i+1}n_j\|$, $M=\sum p_j\alpha_jm_j$. If $M>0$, replace each residual by $(m_j/M)P_{i+1}x$. The combination is preserved, no length increases since $\|P_{i+1}x\|\le M$, and the second cap test guarantees all missing slabs. At $M=0$ all used residuals already vanish. Hence $x-y\in\partial F(y)$ in every case. The true proximal point, gradient and value therefore agree with the simulation, proving transcript agreement by induction.

For the final output $x$ take $n=P_Nx/\|P_Nx\|$ or zero at zero residual. The last cap test makes this normal feasible. The affine minorant with slope $-g_Nv_N+\alpha_Nn$ has value at least $B_N$ at $x$ and squared slope at most $(1+35t^2)g_N^2$. Its envelope gives
\[
 f(x)-\min_K f\ge B_N-(1+35t^2)g_N^2/2-(c-1)^2/2
                    \ge (1-O(T^2t^2))R_T,
\]
using~\eqref{eq:radius-exact}, $C_N/R_T=2c/(2-1/k)\le2$ and $1-(1-\rho)\beta^2\le1152T^2t^2$. Averaging over the finite family proves~\eqref{eq:integer} for both criteria, absorbing $d^{-2}$ for expectation.

Writing $D_T$ for the terminal $D$, we have $D_T-D_{T-1}\ge a_T\ge T+1$, whence $R_{T-1}/R_T\ge1+1/(4T)$ for $T\ge2$. The relative loss at $T-1$ is $o(1/T)$ in the stated range, proving the integer claim, with $T=1$ covered by the affine obstruction. For fixed positive $\eta$ the eventual global depth is the least $T$ with $R_T\le\eta$, including equality. Finally $a_{i+1}=a_i+1+O(1/a_i)$ gives $R_T=T^{-2}(1+O(\log(2T)/T))$. This also proves the asymptotic lower bound for the restricted class.

\subsection{Recovering the leading constant without an extension}\label{sec:asym-euclid}
The comparison in~\eqref{eq:interp-global} requires room for a displacement by a gradient. We reserve that room inside the ball, shorten an update when its gradient is large, and charge the lost steps to changes in the optimizer prediction.

Fix $\delta_T=T^{-1/20}$, the target $e=(1+\delta_T)/T^2$ and the finer precision $\zeta=T^{-20}$. In Section~\ref{sec:finite-game} take $\tau=\zeta$ and $\delta\le\zeta/32$ for diameter two. Thus the transfer error and each comparison error are at most $\zeta$, as are all gradient errors, including in the separate accelerated solve below. Form this game and take an arbitrary prior. Denote the random optimizer by $u$ and its posterior means immediately before and after a trial by $z,z'$. Padding stopped paths with holds, telescoping conditional second moments gives
\[
 \EE\sum\|z'-z\|^2\le\EE\|u\|^2\le1 .
\]
Use $T$ trials, $\sigma=T^{-1/5}$ and $R=1-\sigma/2$. If $\|z\|>1-\sigma$ at the beginning of a trial, exit to Proposition~\ref{prop:seq-acc} centered at $z$ for $\lceil T\sigma^{1/4}\rceil$ steps. The conditional mean squared distance to $u$ is at most $1-\|z\|^2\le2\sigma$, so the conditional expected gap is $O(\sigma^{1/2}/T^2)$.

Otherwise maintain $\|p\|\le R$, mass $A$ and a bit $b$, all initially zero. For the proof keep $B\ge f(p)$, initially $f(0)$, such that when $b=1$,
\[
 f(v)\le B+\|v-p\|^2/2\quad(v\in K).
\]
Choose $a>0$ by $A'=A+a$, $a^2=A'+bA$. Put $h=a/A'$, $y=(1-h)p+hz$, $r=h\sigma/2$. Then $\|y\|\le R-r$. Obtain $g$ within $\zeta$ of $\nabla f(y)$ and update the posterior, retaining the information in every case.
\begin{itemize}
\item If $\|g\|\le r$, take $p'=y-g$ and $b'=1$.
\item If $\|g\|>r$ and $\|z-z'\|\le\sigma/8$, take the shortened step $p'=y-rg/\|g\|$, $b'=0$.
\item Otherwise reject, keeping $p,A,b,B$ unchanged.
\end{itemize}
On acceptance update the mass and put $B'=\ell_y(p')+\|p'-y\|^2/2+2\zeta$ with $\ell_y(v)=f(y)+g^\top(v-y)$. The upper model and completion of a square prove the invariant, with no value query.

On a full step $B\ge\ell_y(p)+b\|g\|^2/2-2\zeta$. For $b=1$ compare the tangent at $y$ with the invariant at $p+g\in K$, and for $b=0$ use $p$. Therefore
\begin{align*}
 A'B'-AB-a\ell_y(z')
 &\le a g^\top(z-z')-(A'+bA)\|g\|^2/2+4A'\zeta\\
 &\le\|z-z'\|^2/2+4A'\zeta .
\end{align*}
For a shortened step the bound before the precision term is
\[
 a\|g\|\sigma/8-A'(r\|g\|-r^2/2)\le-a^2\sigma^2/(16A')\le-\sigma^2/16 .
\]
On either acceptance $a,g$ and the indicator are observable. In expectation replace $g^\top z'$ by $g^\top u$ with these weights, then use $\ell_y(u)\le f(u)+2\zeta$. The unobserved $f(y)$ cancels in this replacement. Since $\sqrt{A'}-\sqrt A\le\sqrt2$, summing up to the last state before any separate solve yields, with $S$ shortened steps,
\[
 \EE[A(B-f(u))+\sigma^2 S/16]\le1/2+O(T^3\zeta).
\]
Both terms are nonnegative. Thus $\EE S=O(\sigma^{-2})$, and expected rejections are at most $64/\sigma^2$ by the squared variation bound.

On nonexit paths discard if shortened steps plus rejections exceed $T^{3/4}$, returning the initial linear minimizer. This has probability $O(T^{-7/20})$. Among acceptances at most $1+S$ start at $b=0$, while at $b=1$ the increase of $\sqrt A$ is at least $1/\sqrt2$. On retained nonexit paths $A\ge(T-1-2T^{3/4})^2/2$, and we return $p$. Including exits, the expected gap times the nondiscard indicator is at most $(1+O(T^{-1/10}))/T^2$.

For large $T$, Markov's inequality at the prescribed $e$ and the discard bound give success probability at least $\delta_T/3$ for each prior. Apply the separation proof of Lemma~\ref{lem:minimax} with failure threshold $1-\delta_T/3$ and approximate the mixture to within $\delta_T/12$ on every representative. Each representative then has success probability at least $\delta_T/4$ at gap $e$. Run $\lceil100\log(2T)/\delta_T\rceil$ independent copies in parallel with the slab safeguard. The probability of no success is at most $(2T)^{-25}$. Otherwise the final comparison batch gives representative gap at most $e+2\zeta$ and original gap at most $e+3\zeta$. The bounded gap on failure preserves the leading constant in expectation. The cost including initialization is $T+O(T^{19/20})$ rounds. Reducing the internal budget to fit the prescribed one preserves the asymptotics. This completes Theorem~\ref{thm:integer}. In particular the leading depth is $(1+o(1))/\sqrt\eta$ if $\eta\to0$ and $\eta d/\log(2d)\to\infty$.

\section{How much can the first batch save?}\label{sec:gain}
At one round the angular loss in Section~\ref{sec:angular} is sharp even for a pair of probes. In expectation a cap argument alone loses a factor of $\log d$ at bounded width. We will control the improvement available from an exceptional response.

\begin{theorem}\label{thm:gain}
For one batch of $Q\ge2$ probes on the Euclidean unit ball, under either criterion,
\[
 \frac16-E_{d,Q}(1)=\Theta\bigl(\min\{1,(\log Q)/d\}\bigr)
\]
for both models of Section~\ref{sec:exact}. For the one-batch expectation statement the infimum is over query and output rules jointly measurable in replies and the private seed. For any fixed $T$ under the global smoothness promise the same relation holds with $R_T,E_{d,Q}(T)$ in place of $1/6,E_{d,Q}(1)$, with constants depending on $T$, for success probability $2/3$. For expectation at $T>1$ this last equivalence holds for $Q\ge\max(2,d^\delta)$ with any fixed $\delta>0$, with constants also depending on $\delta$. In every case the upper bound on error uses interior gradients and only the first batch has width greater than one.
\end{theorem}

For the lower bound on the success tolerance take $t=8\sqrt{\log(10^5(Q+1)(T+1)^2)/d}$ in Section~\ref{sec:angular}. The same union bound is below $1/10$, sufficient for this criterion, and the loss is $O_T((\log Q)/d)$. When $Tt>1/100$ nonnegativity suffices. For expectation at $Q\ge d^\delta$, \eqref{eq:integer} suffices. It remains to construct the improved algorithm and prove the expectation obstruction at one round for $Q\le d^{1/10}$.

\subsection{An interpolation inequality on a closed ball}
\begin{lemma}\label{lem:lift}
For convex unit smooth $f$ on a Euclidean ball, $x,u,y$ in the ball, $v=u-x$ and $w=y-x$,
\[
 f(y)-f(u)-\nabla f(x)^\top(y-u)
 \le\inf_{0\le t<1}\frac{\|w-tv\|^2}{2(1-t^2)} .
\]
For each triple equality is possible with a globally smooth loss.
\end{lemma}
\begin{proof}
For a segment in the interior, subdivide it into pieces shorter than its distance to the boundary. On each piece the displacements by gradient differences needed in the two tangent comparisons of Section~\ref{sec:conv} stay in the ball. Thus $\|\Delta g\|^2\le\Delta g^\top\Delta x$, or $\|2\Delta g-\Delta x\|\le\|\Delta x\|$. Sum by the triangle inequality and pass to boundary limits. After translating $x$ to zero and subtracting its tangent and $\|z\|^2/4$, the remaining gradient has norm at most $\|z\|/2$. Integrating on a path from $v$ to $w$ bounds the desired difference by
\[
 (\|w\|^2-\|v\|^2)/4+\tfrac12\int\|z\|\,\|dz\| .
\]
For $v^\top w\le0$ use the two radii via zero to get $\|w\|^2/2$, attained by the squared positive part of the projection on $w/\|w\|$ divided by two (zero if $w=0$).

For $v^\top w>0$ identify their plane with $\mathbb C$ and take the continuous square root $z(s)=\sqrt{(1-s)v^2+s w^2}$ starting at $v$. The angle is below $\pi/2$, so the segment avoids zero and the branch ends at $w$. On a common ray take the straight segment. In the planar case the translated section is a disk of center $b$ and radius $R\ge|b|$. At an interior maximum of $|z-b|^2$ above $R^2$ one would have $z'=\mathrm i a(z-b)$ with real $a\ne0$ and $z''=-(z')^2/z$. But
\[
 (|z-b|^2)''=2|z'|^2(1+\operatorname{Re}((z-b)/z))>0
\]
since $|z-b|>|b|$. Thus the path is feasible. The integral is $|w^2-v^2|/2$, giving
\[
 (\|w\|^2-\|v\|^2+\sqrt{(\|w\|^2+\|v\|^2)^2-4(v^\top w)^2})/4.
\]
This is the infimum by differentiation at $t=2v^\top w/(\|w\|^2+\|v\|^2+|w^2-v^2|)$, with the limit at one for $v=w$. It is half the positive part of the largest eigenvalue of $ww^\top-vv^\top$, attained by half the squared projection on a top eigenvector or by zero.
\end{proof}

In particular $x=0$, $t=1/2$ and $y=\Pi(-3\nabla f(0)/2)$ give gap at most $\|u\|^2/6$ by projection, since the remaining term is $(\nabla f(0)+2y/3)^\top(y-u)\le0$. Hence $E^F_{d,1}(1)\le1/6=R_1$.

\subsection{Antipodal probes and a shifted projection}\label{sec:pair}
Set $J=\min(d,\log Q)$, $\alpha=\sqrt{J/d}/64$, $\gamma=1/(80000D^4)$,
$\rho=\min(R_T\alpha/2048,\gamma/512)$ and $h=2\rho/D$. Query $\lfloor Q/2\rfloor$ independent uniform antipodal pairs $\pm\rho w$ and select $s$ minimizing $g_s^\top s$ for $g_s=\nabla f(s)$. Write $g_0=\nabla f(0)$ and $G=\|g_0\|$ for analysis. Always $g_s^\top s\le\rho^2$, and with probability at least $2/3$,
\begin{equation}\label{eq:pair}
 g_s^\top s\le-\alpha\rho G+\rho^2 .
\end{equation}
Indeed, one pair with $|g_0^\top w|\ge\alpha G$ suffices by smoothness. In normalized Gaussian coordinates along $g_0$ (the zero case is immediate), if $Q<e^8$ it suffices that the first absolute coordinate exceed $1/4$ before normalization and the remaining sum of squares be at most $8d$. The probability exceeds $(1-1/(2\sqrt{2\pi}))7/8>2/3$. Otherwise use a first coordinate in $[\sqrt J/4,\sqrt J/2]$ and remaining sum at most $2d$. By the normal density and Markov's inequality this has probability at least $.04\sqrt J Q^{-1/8}$, whose product with $\lfloor Q/2\rfloor$ exceeds $\log 3$.

If $\|g_s\|\le R_T/3$ return zero with gap at most $G<R_T/2$. If $\|g_s\|\ge12D$ return $y=-g_s/\|g_s\|$. The residual after subtracting $g_s$ has gradient norm at most $1+\rho$ on $K$, so
\[
 f(y)-f(u)\le-\|g_s\|\|y-u\|^2/2+(1+\rho)\|y-u\|
 \le (1+\rho)^2/(2\|g_s\|)<R_T/2 .
\]
Otherwise $R_T/4\le G\le16D$ and~\eqref{eq:pair} implies $g_s^\top s\le-10\rho^2$.

For $T=1$ return $y=\Pi(s/2-3g_s/2)$. Lemma~\ref{lem:lift} at $s$ with $t=1/2$ gives
\[
 f(y)-f(u)\le(g_s+2y/3-s/3)^\top(y-u)+(\|u\|^2+\rho^2)/6-s^\top y/3 .
\]
The first term is nonpositive. Always $s^\top y\ge-\rho^2$. On~\eqref{eq:pair} it is at least $(3\alpha\rho G/2-\rho^2)/\max(1,3G/2+2\rho)\ge4\rho^2$, since $\alpha G\ge512\rho$ and $\rho\le\alpha/128$. Thus the gap is at most $R_1-7\rho^2/6$ on this event and $R_1+\rho^2/2$ always.

For $T>1$ use~\eqref{eq:opt} with $x_1=s$, keeping $w_0=y_0=0$. This adds $2s/A_i$ to the increment formulas for $x_i,p_i$. The unused weight at zero is at least $(D-A_i)/((D-1)A_i)\ge1/(kA_i)$, so probes remain interior. The terminal identity has $y_T+2s/D$ on the left, and the bound~\eqref{eq:slack} for this shifted output gains $2g_s^\top s$ on the right from the first tangent. Return it if $\|y_T\|\le1-h$. Otherwise write $n=y_T/\|y_T\|$ and return $y=y_T+2s/D-hn$, which is feasible.

To verify that this last correction preserves the gain, denote by $\Delta$ the slack from $c/2$ of the right side of~\eqref{eq:slack} less $D\|\nabla f(u)\|^2/2$. The common translation of the model centers changes by $-hn$, so
\begin{align*}
 D(f(y)-f(u))&\le c/2+2g_s^\top s-\Delta-khP+Dh^2/2,\\
 P&=(-w_T-q+\kappa_T r_T)^\top n\ge c-kh-q^\top n-\kappa_T v_T .
\end{align*}
The last bound uses the expansion of $w_T$ and $1/b_T\le k$. If $\|u-y_T\|<1/(100D^2)$ the gap is at most $(1+16D)(1/(100D^2)+2h)<R_T/2$. Otherwise $1-u^\top n\ge\|u-n\|^2/2\ge\gamma$.

For a boundary optimum $q=mu$, put $S=(\sum_i h_i v_i)/(D-1)$. Retaining the completed square, the last term of the weighted Cauchy--Schwarz remainder and the loss in $-q^\top r_T\le m v_T$ gives
\[
 \Delta\ge (D-1)(m-c-S)^2/2+(v_T-Sa_T)^2/(2a_T)+\gamma v_T .
\]
Consequently $m-c\le v_T/a_T+3\sqrt\Delta$, so $P\ge\gamma-kh-3\sqrt\Delta-2v_T$. Since $kh\le\gamma/256$, $2khv_T\le\Delta/2$ and $3kh\sqrt\Delta\le\Delta/2+9Dh^2/2$, we have $\Delta+khP-Dh^2/2\ge kh(\gamma-6kh)\ge0$. For an interior optimum $\Delta\ge(c-1)v_T$, $P\ge c-1-kh-\kappa_Tv_T$, and $kh<(c-1)/4$ gives the same nonnegativity. Thus the gap is at most $R_T-6\rho^2/D$ on~\eqref{eq:pair} and $R_T+2\rho^2/D$ always. In either case averaging preserves a gain of order $\rho^2=\Theta_T(J/d)$.

\subsection{A distribution of smooth losses for one batch}\label{sec:mask}
It remains to bound the expected gain when $2\le Q\le d^{1/10}$, for large $d$. The objective will contain a random function drawn once, so repeated queries give identical replies. The construction works at arbitrary distances and for nearly coincident probes.

Let $b=\sqrt{2/3}$, $c_0=1/\sqrt3$, $g=2b/3$, $\lambda=2c_0/3$. For orthonormal $e,v$ write $n=be-c_0 v$, $u=be+c_0 v$ and $y=be$. The loss
\[
 f_*(x)=-g e^\top x+(n^\top x)_+^2/2
\]
has $\nabla f_*(u)=-u/3$, $\nabla f_*(y)=-\lambda v$ and $f_*(y)-f_*(u)=1/6$, since $n^\top u=1/3$, $n^\top y=2/3$. We hide the sign of $v$ below an angular threshold and penalize the directions needed to exploit an occasional response above it.

Choose mutually orthogonal spaces $W,W_1,W_2$ of dimension $m=\lfloor d/4\rfloor$ and $e,v$ in their orthogonal complement, all by a common uniform rotation. Write $P,P_1,P_2$ for the projections. Put $t=A\sqrt{\log(2Q)/d}$ with a large absolute $A$, taking $d$ large enough that $2t<1/4$. Let $\tau/t$ have a fixed smooth density compactly supported in $(1,2)$. The average below is part of the loss. Define
\[
 H(a,r)=\EE_\tau\max_{s\ge0}
   \{sa-(1+\tau^2)s^2/2+(r-\tau s)_+^2/8\}.
\]
For $r=\|w\|$ the last term is the supremum over $z\in W$ of $z^\top w-2\|z\|^2-\tau s\|z\|$. The joint penalty minus $s^2/2+\|z\|^2$ is $(\tau s+\|z\|)^2/2+\|z\|^2/2$, convex for $s\ge0$. Thus the maximizing pair is unique and continuous in the input by coercivity and strict convexity. Comparing at both optimizers gives the pair as gradient. The loss of dual objective away from its maximizer is at least $(\Delta s)^2/2+\|\Delta z\|^2$ by strong convexity. Optimizing the input increment against this cost gives a convex upper quadratic model of curvature $\operatorname{diag}(1,I_W/2)$, also after averaging.

At $r=0$ the positive square is multiplied by $\EE_\tau(1+\tau^2)^{-1}$. For $r>0$, $a/r\le2$, differentiation in the region $\tau s\le r$ gives a maximizer in that region and
\begin{equation}\label{eq:hinge}
 H_a(a,r)=\EE_\tau\frac{(a-\tau r/4)_+}{1+3\tau^2/4}.
\end{equation}
In particular for $a\le tr/4$ the value is $r^2/8$ and the gradient is independent of the hidden direction.

\lead{A random function with transverse derivatives}
In orthonormal coordinates on $W$ take independent standard Gaussian tensors $A_j$ of order $j$ (independent entries). For $w\ne0$ put
\[
 Z(w)=d^{-1/2}\sum_{j\ge1}j^{-6} Z_j(w),\qquad
 Z_j(w)=\|w\|^2\langle A_j,(w/\|w\|)^{\otimes j}\rangle,\qquad Z(0)=0.
\]
For deterministic $w_i=r_i\theta_i\ne0$, $\|\theta_i\|=1$, the rows of derivatives in orthonormal directions perpendicular to all $w_i$ are independent normal vectors with covariance $K/d$, where
\begin{equation}\label{eq:kernel}
 K_{ij}=r_i r_j\sum_{l\ge0}(l+1)^{-11}\langle\theta_i,\theta_j\rangle^l .
\end{equation}
Indeed one tensor slot becomes the perpendicular vector divided by $r_i$. Distinct slots have zero cross covariance, giving the factor $j$ in the derivative variance. This reasoning applies to singular $K$ as well.

We justify the series and a dimension-independent bound on $\operatorname{Lip}(\nabla Z)$. On the annulus $1/2\le\|w\|\le2$ the tensor multiplying $A_j$ and its first three derivatives on unit arguments have Euclidean norm at most $Cj^3$, by the product rule and bounded derivatives of normalization. Thus the Gaussian process $D^2 Z_j(w)[a,b']$ on three unit spheres has standard deviation at most $Cj^3$, and increments of standard deviation at most $Cj^3$ times the maximum distance of the three arguments. Use the segment for distances below $1/2$ and the pointwise estimate otherwise.

At level $l\ge0$ take nets of mesh $2^{-l}$ with at most $(1+2^{l+1})^{3m}$ triples by packing. Use Gaussian tails on the initial net and on all pairs at consecutive levels within $3\cdot2^{-l}$. Except with probability $e^{-c(d+j)}$, initial magnitudes are at most $C'j^3\sqrt{d+j}$ and all such increments are at most $C'j^3 2^{-l}\sqrt{(l+1)(d+j)}$. Indeed the logarithm of the number of pairs is $O((l+1)d)$, absorbed by a large $C'$ before summing the geometric tail. Chaining nearest points and using continuity bounds the Hessian norm by $C''j^3\sqrt{d+j}$ everywhere off zero by homogeneity. Almost surely only finitely many bounds fail, each exceptional term having a finite bound on the sphere. Since $\sum j^{-3}\sqrt{1+j/d}<\infty$, the Hessians converge uniformly on compact annuli, as do gradients and values by homogeneity. The gradient extends by zero at zero and integration on segments, splitting at zero if necessary, gives a Lipschitz gradient. The resulting derivatives agree with the mean-square Gaussian sums above. With probability at least $1-e^{-c'd}$ the Lipschitz constant is at most an absolute $C_2$ by the union bound.

Condition on this last rotation-invariant Lipschitz event, independently of the spaces in intrinsic coordinates, and take $\sigma>0$ with $\sigma C_2\le1/8$. Use the loss
\begin{equation}\label{eq:mask}
\begin{aligned}
 f(x)={}&-g e^\top x+H(n^\top x,\|Px\|)+\|Px\|^2/8+\sigma Z(Px)\\
        &+\|P_1x\|^2/8+3\|P_2x\|^2/8 .
\end{aligned}
\end{equation}
The quadratic on $W$ plus $\sigma Z$ has curvature between $1/8$ and $3/8$ in the two Taylor inequalities, so the full loss is convex and globally unit smooth by orthogonality. Write $\mathcal P=P+P_1+P_2$. At $y,u$ the positive square changes by a relative $O(t^2)$, as does its derivative. Taking the tangent of the first two terms at $y$ and using the other penalties gives, uniformly for $\|z\|\le1$,
\begin{equation}\label{eq:loss-mask}
 f(z)-f(u)\ge1/6-Ct^2-\lambda v^\top z+\|\mathcal P z\|^2/16 .
\end{equation}
This comparison needs no optimality assertion for $u$ in~\eqref{eq:mask}.

\subsection{Controlling all linear combinations of the responses}
Fix the seed and the probes. Let $X$ be their span of dimension $p\le Q$ and omit zero probes, whose gradients are $-ge$. Write $r_i=\|Px_i\|$, $\theta_i=Px_i/r_i$, $s_i=H_a(n^\top x_i,r_i)$ and use~\eqref{eq:kernel}. The empty list requires no estimates. We show, on a good event depending only on $W$, that
\begin{equation}\label{eq:rare}
 \EE[ss^\top\mid W]\preceq C K/(d(2Q)^{10}) .
\end{equation}
This comparison of quadratic forms avoids any separation hypothesis on the probes.

Require
\begin{equation}\label{eq:subspace}
 \left|(d/m)\|Px\|^2-\|x\|^2\right|\le d^{-1/4}\|x\|^2\qquad(x\in X).
\end{equation}
Each of $P,P_1,P_2$ fails the analogous test with probability at most $C\exp(-c\sqrt d)$. For a fixed unit vector the squared length is the ratio of sums of $m$ and $d$ squares of standard normals from the same sample. The moment generating function $(1-2z)^{-m/2}$ at $z=\pm c_1 a$ gives relative deviation $a\in(0,1/2)$ with probability at most $2e^{-c_2 m a^2}$ for the numerator, and similarly for the denominator. Take $a=d^{-1/4}/10$ and a $1/4$-net of size $9^p$. The norm of a symmetric form is at most twice its maximum absolute quadratic form on this net by expansion. This proves the claim.

Under~\eqref{eq:subspace}, $L_0:PX\to W^\perp$ defined by $L_0(Px)=(I-P)x$ is well defined. Its squared singular values are $(D_0/m)(1+O(d^{-1/4}))$, where $D_0=d-m$, so $\|L_0\|\le2$ for large $d$. Conditional on $W$, $n$ is uniform on the unit sphere of $W^\perp$, integrating over the other blocks. The projection of $\sqrt{D_0}n$ onto the range of $L_0$ has density proportional to
\[
 (1-\|z\|^2/D_0)_+^{(D_0-p-2)/2}.
\]
Indeed the two independent sums of squared normals of sizes $p,D_0-p$ have densities proportional to $u^{j/2-1}e^{-u/2}$ for size $j$. Changing to their sum and first share gives the beta density with parameters $p/2,(D_0-p)/2$, with independent uniform direction. On $\|z\|^2\le2p$ the displayed expression is at least $\exp(-\|z\|^2/2-Cp^2/D_0)$ by $\log(1-x)\ge-x-x^2$ for $0\le x\le1/2$. This ball has standard normal probability at least half. On the whole space the expression is bounded above by $\exp(-(1-(p+2)/D_0)\|z\|^2/2)$. Since $p^2/D_0\le1$, normalization costs only a constant relative to this wider normal. Applying $L_0^\top$ and inflating to the largest variance shows that the density of $L_0^\top n$ is bounded by a constant times that of $N(0,\sigma_0^2 I_{PX})$, where $\sigma_0^2=\|L_0\|^2/(D_0-p-2)\asymp1/d$. The determinant cost is $(1+O(d^{-1/4}))^p=O(1)$.

Put $h(z)=\EE_\tau[(\sigma_0 z-\tau/4)_+/(1+3\tau^2/4)]$. By~\eqref{eq:hinge}, $s_i=r_i h(\langle L_0^\top n,\theta_i\rangle/\sigma_0)$ on the spherical support. Use this same scalar formula everywhere in the dominating Gaussian experiment. For standard normal $Z_0$,
\[
 \EE|h^{(j)}(Z_0)|^2\le C d^{-1}(2Q)^{-10}\qquad(0\le j\le11).
\]
Indeed all derivatives vanish below $t/(4\sigma_0)\ge c A\sqrt{\log(2Q)}$. The function is bounded by $\sigma_0|z|$, its first derivative by $\sigma_0$, and higher derivatives by $C_j\sigma_0(\sigma_0/t)^{j-1}$ by differentiating at the integration endpoint $4\sigma_0 z/t$ in the variable $\tau/t$. A sufficiently large $A$ gives the bound by Gaussian tails.

Expand in normalized probabilists' Hermite polynomials as in Section~\ref{sec:quotient}, with coefficients $c_l$. For standard normals of correlation $r$ the product expectation of the two copies of $h$ is $\sum_l c_l^2 r^l$ by the generating function and $L^2$ approximation. Integrating by parts eleven times gives $l!c_l^2/(l-11)!\le\EE|h^{(11)}(Z_0)|^2$ for $l\ge11$. The zeroth estimate covers the other indices, hence $c_l^2\le C (l+1)^{-11}/(d(2Q)^{10})$. Each matrix $(r_i r_j\langle\theta_i,\theta_j\rangle^l)_{ij}$ is a tensor Gram matrix. Summation and density domination applied to each squared linear combination prove~\eqref{eq:rare}. In particular $s\in\operatorname{range}K$ almost surely by testing the null space, and for the Moore--Penrose inverse
\begin{equation}\label{eq:pinv}
 \EE[s^\top K^\dagger s\mid W]\le C Q/(d(2Q)^{10})
\end{equation}
by taking a trace.

\subsection{Reflection and the hidden sign}
Grant $e$ after the batch. For an arbitrary output $z$, let $z_0$ be its projection on $\mathcal S=\operatorname{span}(e,x_i,\nabla f(x_i):i\le Q)$. In the expectation of the right side of~\eqref{eq:loss-mask} we may replace $z$ by $z_0$ for a lower bound. To see this, rotate the draw by an independent uniform orthogonal map $U$ fixing $X$ pointwise. Conditional on the original draw compare $U$ and $U(2P_{\mathcal S}-I)$, identically distributed by right invariance. The two transformed experiments give identical values, gradients and $e$. Pulling their common output back gives opposite perpendicular components and equal projections onto $\mathcal S$. Average the linear term and apply convexity to the penalty. Rotation invariance of the original law proves the assertion without a span restriction on algorithms.

Let $\mathcal B$ be the event that $be^\top x_i+c_0|v^\top x_i|>tr_i/4$ for some probe. Off $\mathcal B$ flipping $v$ preserves every reply, including at equality, by the threshold in~\eqref{eq:hinge}. Thus $\EE[\ind_{\mathcal B^c}v^\top z_0]=0$. Conditional on $W$ satisfying~\eqref{eq:subspace}, $r_i\ge\|x_i\|/4$ and $be\pm c_0v$ are individually uniform on the sphere in $W^\perp$. The cap estimate and a union bound give
\[
 \PP(\mathcal B\mid W)\le C(2Q)^{-12},\qquad
 \EE[\ind_{\mathcal B}\|P_Xv\|^2\mid W]\le C/d .
\]
For the second bound use Cauchy--Schwarz and $\EE[\|P_X v\|^4\mid W]\le C Q^2/d^2$ by the fourth moments along an orthonormal basis of $X$.

Require all three subspace tests and that the matrix of derivatives of $Z$ in $W\ominus PX$, at the listed $Px_i$, have Gram matrix at least $c K$. Before conditioning, whitening on the range of $K$ gives $m-p$ independent standard normal rows after scaling by $\sqrt d$. The same squared-normal and net argument as in~\eqref{eq:subspace}, now with fixed distortion and rank at most $Q$, bounds failure by $Ce^{-c'd}$. The rows vanish on the null space. Conditioning on the Lipschitz event increases failure by at most a factor two. Denote the intersection by $\mathcal A$, with $\PP(\mathcal A^c)=O(d^{-3})$.

On $\mathcal A$ write $z_0=a e+x+\sum_i l_i\nabla f(x_i)$ with $x\in X$ and $x'=\sum_i l_i x_i$. The projections onto $W_1,W_2$ equal $P_1(x+x'/4)$ and $P_2(x+3x'/4)$. Thus $\|x\|\le C\|\mathcal P z_0\|$ by the two subspace tests. In $W\ominus PX$ only the derivatives of $\sigma Z$ contribute, as all other $W$ gradients are radial. Hence $l^\top K l\le C\|\mathcal P z_0\|^2$, and
\[
 |v^\top z_0|=|v^\top x-c_0 l^\top s|
 \le C(\|P_X v\|+\sqrt{s^\top K^\dagger s})\|\mathcal P z_0\| .
\]
On $\mathcal B\cap\mathcal A$ complete a square against the penalty in~\eqref{eq:loss-mask}. The expected loss is $O(1/d)$ by~\eqref{eq:pinv} and the preceding cap bound, dropping indicators only on nonnegative terms and retaining the test on $W$. On $\mathcal B\cap\mathcal A^c$ the linear loss is bounded by a constant times the exceptional probability. This gives expected gap at least $1/6-Ct^2-C/d$. The objective distribution is independent of the seed. The Gaussian series and its derivatives are measurable limits, and the minimum on $K$ is an infimum over a countable dense set. Joint measurability therefore permits integration over seeds and selection of a single hard loss. This finishes Theorem~\ref{thm:gain}. The argument fixes $X$ before the draw, which explains its one-batch scope.

\paragraph*{Remaining gaps.}
For $\log d\ll \log Q\ll d$, the volume bound and the
polynomial-width algorithm need not match the lower bound of
Theorem~\ref{thm:width}. At exponential width the all-body comparison
still loses a factor $d$ in accuracy inside the lower logarithm.
On the cube at $\eta=d^{-1/2}$ the upper-to-lower ratio is of order $(\log d)^{1/6}/\log\log d$. The covariance proof for other bodies uses off-domain probes. It leaves open whether interior gradients suffice for the same cubic bound on every body. On the Euclidean ball the shortened-step argument recovers the leading constant as $T$ grows. At fixed $T>1$ it does not give the OptISTA constant assuming smoothness only on the ball. For expected error with a bounded batch, extending the one-round reflection argument would require controlling the probe span after it has become dependent on the hidden directions.

\paragraph*{Scope of the numerical checks.}
The accompanying checks concern finite instances of the Poisson
change of law, matrix estimates for changing frames, interpolation on
a ball and the Euclidean projection recurrence. They also compare
prefix and full proximal solutions for finite trees on a line and
check one-dimensional sample-mean densities, a planar sector integral
and finite dyadic level weights. Comparing the exponent
formulas identifies their transition points once the bounds are given.
The smoothing and coupling arguments, the OptISTA upper bound and
the lower bound against arbitrary randomized algorithms have separate
proofs in the paper. The finite calculations alone do not establish
the minimax statements.

\paragraph*{Author Contributions and Use of AI.}
Qian Peng and Peiwei Wu conceived the research program, shaped the framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}